\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Tensor spectra and arithmetic motives}}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\one}{\mathbf 1}
\newcommand{\Sp}{\mathsf S}

\newcommand{\ord}{\preccurlyeq}
\newcommand{\bp}{\boxtimes}
\newcommand{\pow}[2]{#1^{\boxtimes #2}}

\newcommand{\ch}{\operatorname{Hom}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\makeatletter
\let\MSauthors\@setauthors
\def\@setauthors{\MSauthors\par\vspace{2pt}\centerline{\normalfont\small\scshape Research Manuscript}\par\nobreak\vspace{2pt}
\centerline{\normalfont\small\href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}}}
\makeatother
\title[Tensor spectra and arithmetic motives]{Tensor spectra and arithmetic motives}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}

\address{Independent Researcher, Medellín, Colombia}
\date{December 31, 2026}

\begin{document}
\begin{abstract}
We relate restriction of tensor spectra to connected components of realization groups. Three sites detect connected equality in the reductive case. For elliptic products we identify fibers of descent. For numerical motives a finite representation test detects preservation of rational simples once the groups are given. Simultaneous quartic twists preserve all such simples under two explicit arithmetic conditions, yet the index of the target group is unbounded. Determinant characters of cyclic covers measure the cost of uniform lifting. In a quotient by transfers algebraic correspondences realize a change of symmetry invisible to individual cut ranks.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}\label{s:intro}
An invariant measured after a realization can lose the component group, the lattice of degrees or the sign of an interchange. We use the local restriction order of categorical arithmetic tensor geometry to separate these effects. A density criterion is useful only when the group comparison and any required algebraic cycles can be supplied. For numerical simplicity we retain the attribution to O'Sullivan in \cite[Question~6.3]{KahnCL}.

Let $K$ be a field, $k\ge2$, and $\cC$ an essentially small additive
$K$-linear symmetric monoidal category with biadditive $K$-bilinear tensor
product and nonzero unit $\one$. A state has the form
$T:\one\to X_1\otimes\cdots\otimes X_k$. We write $T\ord U$ if one
morphism at each site takes $U$ to $T$. The semiring $\Sp_k(\cC)$
uses mutual restriction, direct sum in disjoint blocks at all sites and
sitewise product $\bp$. Write $\Delta_k(\cC)$ for the zero- and
unit-preserving monotone homomorphisms to $\R_{\ge0}$, with pointwise topology.

A character here is a point of the indicated spectrum. An
inclusion at a site is a monomorphism into a possibly larger object.
Write $\Delta_k^{\rm inc}$ for the characters invariant under all
such inclusions. In a semisimple category each inclusion splits,
so this subspace is the entire spectrum. We use the notation
\[
 D_{k,K}(G)=\Delta_k(\mathsf{Rep}_K G),\qquad
 \mathcal D_k(K)=D_{k,K}(1)
\]
for finite-dimensional algebraic representations of an affine group
scheme over $K$ and for ordinary vector spaces, respectively. An
ordinary fiber fixes restriction to the trivial representations.
A superscript $\mathrm{inc}$ on $D_{k,K}$ imposes the same
inclusion condition. The sitewise operation $T\bp U$ applies the symmetry to reorder
the factors of $T\otimes U$ into consecutive pairs of like sites.
For a linear algebraic group $G$ we write
$G^\circ$ for its identity component and $\rk G$ for the dimension
of a maximal torus after passage to an algebraic closure. A symmetric
tensor functor takes states and local maps forward. Composition with
its map on semirings therefore pulls characters of the target back to
the source. For a valuation $v$ its rational rank means
$\dim_{\Q}((\operatorname{im}v)\otimes_{\Z}\Q)$, using additive values
on nonzero elements. In the neutral Tannakian setting a finite-monodromy
object is one on which the Tannaka group acts through a finite quotient.
This condition tests information lost on passage to the identity component.

A different question is whether every character extends across a
realization functor. For a connected reductive group over an algebraically closed
field of characteristic zero, this question changes at arity three.
Here the valuation is the one on rational functions of the
homogeneous space of frames, obtained from a character in
Theorem~\ref{t:subval}. With two sites its maximum rational rank
is the absolute rank of the group. The extra site inserts a contribution
from its dimension.

\subsection{Main results}
We begin with the identity component, whose action is visible on three sites. The finite quotient requires a separate test on objects with finite monodromy.

\begin{introtheorem}[Connected detection]\label{T}
Consider an exact symmetric tensor functor between semisimple neutral
Tannakian categories over a field extension in characteristic zero.
Dense image on spectra by pullback at three sites is equivalent to
surjectivity at every arity at least two. Together with full
faithfulness on finite-monodromy objects after extending coefficients,
it is equivalent to full faithfulness after extending coefficients.
For closed immersions of algebraic groups with reductive identity
components, three sites test equality of the identity components.
\prooflink{s:subfive}
\end{introtheorem}

For abelian varieties we apply this to both realization groups and
categories of correspondences. Write $h^1(A)$ for the first
cohomological summand of the motive of $A$. Monodromy here means
the Zariski closure of the Galois image on the indicated realization.
A potential Tate class is a class, with the usual twist by its
codimension, fixed by an open subgroup of the absolute Galois
group. All statements about these classes in characteristic zero
use rational coefficients, extended to $\Q_\ell$ in the
$\ell$-adic realization. The arithmetic group and the algebraic
cycles still have to be determined in any proposed application.

\begin{introtheorem}[Three-site comparisons]\label{U}
Let $A$ be an abelian variety of positive dimension over a finitely
generated subfield of $\C$. Mumford--Tate at $\ell$ is equivalent to
dense image at three sites from connected $\ell$-adic monodromy to
the Mumford--Tate group. For rational numerical motives generated by
$h^1$ over $\C$ or the algebraic closure of the ground field,
respectively, density at three sites for the Hodge or connected
$\ell$-adic realization, together with triviality of finite monodromy
in the source, is equivalent to Hodge or potential Tate on all powers.
\prooflink{s:appfive}
\end{introtheorem}

The finite part admits a different analysis for products of elliptic
curves. Here CM means complex multiplication. We allow
transfers of geometric divisor products by taking finite sums
of their pushforwards along finite field extensions. Kahn's fullness results \cite{KahnFull} allow us to compute
a quotient explicitly. A group acting trivially on an entire spectrum
at small arity can have free orbits at larger arity.

\begin{introtheorem}[Elliptic descent]\label{V}
For a product of pairwise geometrically nonisogenous elliptic curves
over a number field $K$, let $D$ be the compositum of the CM fields
and $H=\operatorname{Gal}(KD/K)$. With rational coefficients,
passage from the geometric to the arithmetic numerical Lefschetz
spectrum with transfers is the quotient by $H$. It is a homeomorphism
at two sites. In the presence of a non-CM factor, every fiber size
$[H:J]$, $J\le H$, occurs at each arity $k\ge4$.
\prooflink{s:kahn}
\end{introtheorem}

A two-site test becomes sufficient when the connected groups
already have the same commutant. For an extension $L/K$ of
characteristic-zero fields and a $K$-vector space $V$, let
$U\subseteq\mathrm{GL}(V)$ and $I\subseteq U_L$ be closed
algebraic groups with reductive identity components. The
commutant consists of all linear endomorphisms commuting with
the action. In the abelian case $K$ is the field of definition,
$\bar K$ its algebraic closure, $\operatorname{End}^0$ denotes
the rational endomorphism algebra and $Z(-)$ its center.

\begin{introtheorem}[Two sites and components]\label{Y}
For $I\subseteq U_L$ as in Theorem~\ref{t:vizrank}, with identical
commutants for the connected groups after scalar extension, density
at two sites is equivalent to $I^\circ=(U^\circ)_L$. For $H^1$ of an
abelian variety over a finitely generated subfield of $\C$ this gives
two-site tests for the three connected comparisons in Theorem~\ref{U}.
For either cycle assertion, after geometric bijectivity at two sites
it suffices to check membership in the cycle span for at most
$\dim_\Q Z(\operatorname{End}^0_{\bar K} A)-1$ specified invariant
vectors.
\prooflink{s:viarithmetic}
\end{introtheorem}

The preceding criteria depend on groups whose dimensions may be difficult to determine. A single Frobenius torus can certify the required rank when the stabilizer is known.

\begin{introtheorem}[A good place and a finite list]\label{AC}
For an abelian variety over a number field, simultaneous Mumford--Tate,
rational Hodge and potential Tate on all powers, with the comparisons
at every prime, are equivalent to the existence of a finite list as
in Corollary~\ref{c:ixfinite} with connected reductive stabilizer
$U$ in the similitude group, and one good place where the Frobenius
roots have multiplicative rank $\rk U$. The list consists of algebraic tensors in the first cohomology
and its dual, including a basis of geometric rational endomorphisms.
Here multiplicative rank means rank modulo torsion. For a product the weight
contribution is counted only once, with the independence test of
Corollary~\ref{c:ixproduct}.
\prooflink{s:ixcompute}
\end{introtheorem}

Changing a form preserves the geometric factors while changing the action of the component group. We isolate the effect of this twist.

\begin{introtheorem}[Forms and two-dimensional blocks]\label{AG}
Fix an abelian variety over a number field. Its arithmetic forms up
to isogeny have the groups of Theorem~\ref{t:formgroupseven},
classified relative to the geometric data by continuous twisting.
Under the geometric block hypothesis of Section~\ref{s:galoisfull7},
the Hodge, de Rham--Betti, $\ell$-adic and Ogus comparisons of
Proposition~\ref{p:kahnreal} hold for every such form. The hypothesis
includes products of elliptic curves with geometrically simple factors
whose full geometric endomorphism algebra is a totally real field
of degree equal to the dimension.
\prooflink{s:galoisfull7}
\end{introtheorem}

We next apply the comparison to the simplicity variant of Kahn’s question, with the connectedness assumption made explicit.

\begin{introtheorem}[Simplicity on a Lefschetz subcategory]\label{BN}
For the rational numerical categories generated by the first
motive of an abelian variety over $k\subseteq\C$ in
Section~\ref{kh13:sec}, suppose the source group is connected.
Preservation of all simples, density on three-site spectra and
full faithfulness are equivalent. For explicit Weil restrictions
the map on two-site spectra is surjective while the three-site
rank discrepancy is unbounded. For arbitrary source groups,
once the two groups are supplied, equality of identity components
and a finite list of restriction tests decide preservation of
rational simples. Products of $s$ simultaneously twisted CM
surfaces can preserve every rational simple at group index
$2^{s-1}$. On one fourfold a specified graph admits a Lefschetz
projector precisely after the ground field contains a square
root of $-1$.\prooflink{kh13:sec}
\end{introtheorem}

A single fiber can replace the bijectivity test in Theorem~\ref{t:viarith}.
We also bound the degrees of the cycle classes needed when the
spectral comparison itself is unavailable. The bound is uniform
even when the endomorphism algebra changes.

\begin{introtheorem}[A single bidegree on one power]\label{CR}
Let $A$ be an abelian variety of dimension $g\ge1$. Put
\[
 D_g=\max\left\{2,\binom{g+1}{2},
 \left\lfloor\frac{(g+2)(g+1)^{(g+1)/2}}{2^{g+1}}\right\rfloor\right\}.
\]
Over $\C$, the rational Hodge conjecture in codimension $D_g$
on $A^{2D_g}$ is equivalent to its validity on all powers in
every codimension. Over a finitely generated subfield of $\C$,
surjectivity onto potential Tate classes in this same bidegree at
one prime implies the rational Hodge conjecture on all complex powers
and potential Tate on all powers at every prime. In either test it
suffices to take the summand with degree one on every factor.
\prooflink{mot20:sec}
\end{introtheorem}

A related exact question quantifies a finite obstruction invisible to
positive spectral values. At two sites consider a nonzero auxiliary
state which, tensored on both sides, allows every restriction by
subgroup maps between ambient states to be performed by ambient maps.
The same auxiliary state must be returned exactly in every conversion.
A two-site state in representations of $J$ is a map from the dual
of the first factor to the second. Its rank is the dimension of
its image and it contains the unit when the image contains a
nonzero $J$-fixed vector.

\begin{introtheorem}[Cost of a uniform lift]\label{CU}
For a closed inclusion $I\subseteq J$ over an algebraically closed
field of characteristic zero, with reductive identity components,
the least rank of such an auxiliary state whose image contains the
unit is
\[
                             [J:I],
\]
including infinite index. Finiteness is equivalent to density of
the three-site spectral comparison. For the cycle comparisons
after a singleton fiber as in Proposition~\ref{mot20:fiber}, the
same minimum holds without the unit requirement.
\prooflink{lift20:sec}
\end{introtheorem}

For unitary products the invariant calculation and the
realization of determinant classes must be carried out together.
The signature records the two multiplicities of the embeddings
of the imaginary quadratic field on holomorphic one-forms.
A bound on generator codimension below is uniform in the number
of copies. The sharpness assertion concerns the whole family.

\begin{introtheorem}[Mixed unitary products]\label{ht21:CV}
Let $A$ be geometrically isogenous to a finite product of powers
of simple abelian varieties with geometric rational endomorphism
algebra an imaginary quadratic field. Allow different fields and
signatures
\[
 (1,0),\quad(2,1),\quad(2,2),\quad(3,1),\quad(3,2),\quad(3,3)
\]
up to interchange. In signature $(3,3)$ assume the existence of a
compatible polarization of Hermitian determinant $-1$ modulo norms.
On all powers the rational Hodge ring over $\C$ is generated by
algebraic classes of codimension at most seven. The bound is sharp.
Over a finitely generated subfield of $\C$ the same holds for
potential Tate classes at every prime, and the Mumford--Tate
conjecture holds. For a certified list of quintics as in
Section~\ref{prod20:sec}, the product of the Jacobians of the
cubic covers $y^3=f_i(x)$ has, for $j$ distinct indices taken
once, exactly $j(j-1)$ independent classes modulo divisor products
in codimension four, in either realization.
\prooflink{ht21:sec}
\end{introtheorem}

We now remove the condition on the unit and allow a general auxiliary state. At three or more sites its summands carry the relevant permutation action.

\begin{introtheorem}[Uniform lifting without a unit]\label{co21:main}
Under the group hypotheses of Theorem~\ref{CU}, let $I$ have
finite index $n$ in $J$. For $k\ge3$ a nonzero auxiliary state
lifts every $k$-site restriction from $I$ to $J$ exactly when the
$J$-set of its indecomposable summands on minimal supports admits a
$J$-map to $J/I$. One pair of permutation diagonals suffices to test
this property. Every nontrivial cut rank is a multiple of $n$, and
all minima $n$ are attained simultaneously. At two sites a nonzero
image module works exactly when some positive direct multiple is
induced from $I$. For normal $I$ the least possible rank, as the
inclusion varies with index $n$, is $n/d$, where $d$ is the largest
integer with $d^2\mid n$.
\prooflink{co21:sec}
\end{introtheorem}

The uniform lifting problem also detects an arithmetic degree.
For the next result we take Tate classes fixed over a specified
field. The distinction from potential classes changes the first
codimension in which divisor products fail to span.

\begin{introtheorem}[Connectedness and Tate classes on four copies]\label{add22:main}
Let $Y$ be the product of $j\ge1$ distinct certified cubic-cover
Jacobians of Corollary~\ref{ht21:mixed}, each taken once. Write
$\Delta_i$ for the quintic discriminants, $K=\Q(\zeta_3)$ and
\[
 M=K\big((\Delta_i/\Delta_1)^{1/6}:2\le i\le j\big).
\]
For every prime the connected monodromy field over $\Q$ is $M$.
Over any number field $F\supseteq K$ the minimum uniform lifting
rank from connected to full monodromy is $[FM:F]$ at two sites
and at every cut in higher arity. The weights of Tate classes on
$Y^4$ over $F$ determine this degree, and three copies do not
always suffice. In the example of dimension $264$ the degree
over $K$ is $6^{65}$. For this example over $K$ the first classes outside divisor
products occur on six copies in codimension $24$.
\prooflink{add22:sec}
\end{introtheorem}

The number of copies required to measure the lifting cost
can decrease as the degree of a cover grows. The following
result uses every primitive deck eigenspace on each factor.
For a cover of prime power degree $q$, its new part is the
connected kernel of the norm to the cover of degree $q/p$,
where $p$ is the prime dividing $q$. Its first cohomology is the
sum of the primitive deck eigenspaces. This choice fixes the
rational model in the arithmetic assertion.

\begin{introtheorem}[Detecting a uniform rank by Tate weights]\label{sp23:main}
Let $q\ge3$ be a prime power and $q<n<2q$, $n\ge5$,
$\gcd(n,q)=1$. Let $Y$ be a nonempty product of pairwise geometrically
nonisogenous new parts of Jacobians of $y^q=f_i(x)$, for monic
$f_i\in\Q[x]$ of degree $n$ with Galois group $S_n$. Put
$K=\Q(\zeta_q)$, $m=\operatorname{lcm}(2,q)$ and write $\Delta_i$
for the polynomial discriminants. On every power the rational
Hodge classes are algebraic, as are the rational Tate classes
over any number field at every coefficient prime. Over a number field $F\supseteq K$ the
distinguished fiber for connected inside full monodromy is a
singleton and the minimum uniform rank at two sites and at
every cut in higher arity equals
\[
  [F((\Delta_i/\Delta_1)^{1/m}:i>1):F].
\]
The least positive number of copies sufficient uniformly to
recover this degree from the determinant weights of Tate classes is
\[
 \begin{array}{c|cccc}
 q&3&4&5,7,8,9&\ge11\\ \hline
 \text{copies}&4&3&2&1 .
 \end{array}
\]
For each $q$ the degree is unbounded as the number of factors grows.
\prooflink{sp23:sec}
\end{introtheorem}

An even cohomological degree can still carry a negative
interchange after passage to the quotient by transfers.
The quotient identifies maps whose difference factors through
a free module for the cyclic group ring. Its two coordinates
are the multiplicity spaces of the trivial lattice and the
augmentation ideal, with regular summands discarded. The
corresponding parities are zero and one. A neutral diagonal of
size $m$ is $\sum_{i=1}^m e_i^{\otimes k}$ on trivial factors.
The cost of a specified conversion is the least such size
needed on the input, with the same nonzero auxiliary returned
on the output. This affects the cost of performing one
correspondence at each of several sites. We keep the same coordinates and
the same local maps in the comparison.

\begin{introtheorem}[The first degree detecting a crossing]\label{inn24:main}
Let $A$ be an abelian variety over a finite field of square
order $q$, and $\ell$ an odd prime away from the characteristic.
Suppose geometric Frobenius on $H^1(\bar A,\Z_\ell)$ divided by
one of $\pm\sqrt q$ has order dividing $\ell$.
Write $a,b,c$ for the multiplicities of the trivial,
augmentation and regular lattices of the cyclic group of order
$\ell$. Work with even geometric cohomology of all powers,
twisted to weight zero, and algebraic correspondences modulo
cohomological transfers from the extension of degree $\ell$.
The first even degree containing a line with negative
self-interchange in this quotient is
\[
 D=\begin{cases}
 2 & ab>0,\\
 \ell+1 & a=0,\ bc>0,\\
 \infty & b(a+c)=0 .
 \end{cases}
\]
For finite $D$, four sites in degree $D$ suffice for a pair
of integral algebraic classes that are locally isomorphic
by rational $\ell$-adic correspondences before taking the quotient.
In the quotient their least neutral diagonal size for
local conversion of $n$ copies with a nonzero auxiliary state
returned exactly is $2^n$ for all $n\ge1$.
Replacing the induced crossing on the parity coordinates by
the ordinary flip gives size one and equality of all
ordinary-crossing graded spectral values.
\prooflink{inn24:sec}
\end{introtheorem}

To quantify the effect of the change of symmetry we fix the support available to the auxiliary and vary the number of copies.

\begin{introtheorem}[Exact cost at every length]\label{price25:main}
In the finite-threshold case of Theorem~\ref{inn24:main},
for every $r\ge1$ there are two states on $2r+2$ sites
with rationally locally isomorphic integral representatives.
For $n\ge1$ copies and an auxiliary state supported on at most
$2^j$ parity tuples, $0\le j\le2r$, the exact neutral
diagonal costs are $2^{2r-j}$ with the ordinary flip and
$4^{rn}$ with the symmetry induced by the transfer quotient.
The latter cost holds even without a support bound.
\prooflink{price25:sec}
\end{introtheorem}

The transfer quotient also realizes a comparison which no
single cut sees. It requires just three sites at the first
degree at which an odd line is available.

\begin{introtheorem}[Three sites in the transfer quotient]\label{app26:main}
In the finite-threshold case of Theorem~\ref{inn24:main},
there are algebraic states of equal single-site ranks which
are equivalent with exact return under ordinary interchange.
Under the induced symmetry neither direction holds, even at
any common positive power. The extra diagonal costs in the
two directions have different asymptotic rates when the
matrix multiplication exponent exceeds two.
\prooflink{app26:sec}
\end{introtheorem}

\section{Proof strategy and dependencies}\label{s:dep}

Each row gives a route to a main result. The left column names the input, the middle column records the operation, and the shaded boxes link to the corresponding statements. The hypotheses of each row are those of the linked result.
\begin{center}
\begin{tikzpicture}[box/.style={rectangle,draw,rounded corners=2pt,align=center,minimum height=8mm,text width=41mm,font=\small},link/.style={-Stealth,thin}]
\node[box,draw=citeblue,dashed] (a0) at (0,-0.0){Tannakian groups};
\node[box] (b0) at (5.15,-0.0){Restriction of spectra};
\node[box,thick,text width=28mm,fill=black!6] (c0) at (9.7,-0.0){Theorem~\ref{T}};
\draw[link] (a0) -- (b0);\draw[link] (b0) -- (c0);
\node[box,draw=citeblue,dashed] (a1) at (0,-1.15){Elliptic fullness};
\node[box] (b1) at (5.15,-1.15){Component action};
\node[box,thick,text width=28mm,fill=black!6] (c1) at (9.7,-1.15){Theorem~\ref{V}};
\draw[link] (a1) -- (b1);\draw[link] (b1) -- (c1);
\node[box,draw=citeblue,dashed] (a2) at (0,-2.3){Numerical motives};
\node[box] (b2) at (5.15,-2.3){Three-site criterion};
\node[box,thick,text width=28mm,fill=black!6] (c2) at (9.7,-2.3){Theorem~\ref{BN}};
\draw[link] (a2) -- (b2);\draw[link] (b2) -- (c2);
\node[box,draw=citeblue,dashed] (a3) at (0,-3.4499999999999997){Parity and transfer};
\node[box] (b3) at (5.15,-3.4499999999999997){Exact return};
\node[box,thick,text width=28mm,fill=black!6] (c3) at (9.7,-3.4499999999999997){Theorem~\ref{app26:main}};
\draw[link] (a3) -- (b3);\draw[link] (b3) -- (c3);
\end{tikzpicture}
\end{center}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Spectra, components and commutants}}
{\centering\small\scshape Spectra, components and commutants\par}\nopagebreak
\section{Detecting the connected subgroup by restriction of spectra}\label{s:subfive}

A realization functor can create invariant tensors. We ask how to
detect this from the induced map on spaces of characters, without
specifying any characters in advance. Even a proper subgroup may
account for every character of the ambient group at two sites.
Starting at three sites the obstruction is much stronger. We will
measure it by counting independent scalar values on a homogeneous
space. At the end of the section we return to fullness of realization
functors in the sense relevant to \cite{KahnFull}.

\subsection{Direction of the map and compactness}
Let $L/K$ be a field extension and let $R\colon\mathcal A\to\mathcal B$
be an exact symmetric tensor functor between neutral Tannakian
categories over $K$ and $L$, respectively, inducing the given field
inclusion. Fix $k\ge2$. Applying $R$ to the entire diagram of a state
preserves local restrictions, sums, products, identities and inclusions.
Thus precomposition gives a continuous map
\[
 R^*\colon\Delta_k^{\rm inc}(\mathcal B)
                 \longrightarrow\Delta_k^{\rm inc}(\mathcal A).
\]
For $j\colon H\hookrightarrow G_L$ we apply this to restriction of
actions after scalar extension. We write $j_!$ for the resulting map
from $D_{k,L}^{\rm inc}(H)$ to $D_{k,K}^{\rm inc}(G)$. We use the
same notation for twisted forms described below. The arrow on
characters therefore runs in the direction of the subgroup inclusion.

\begin{prop}[Compactness for a generating image]\label{p:subproper}
Suppose every object of $\mathcal B$ is a subquotient of some $R X$.
Then $R^*$ is closed and inverse images of compact sets are compact.
\end{prop}
\begin{proof}
Choose a neutral fiber functor on $\mathcal B$ and representatives of
states in a small skeleton. For $i<k$ let $W_{ik}(X)$ be coevaluation
with $X$ at $i$, $X^\vee$ at $k$ and units elsewhere.
For a state $U$ on $(Y_1,\ldots,Y_k)$ choose
$V_i\subset R X_i$ with a surjection $V_i\to Y_i$. In fixed bases over
$L$ let $N$ be the number of entries of the array of $U$.

Fix $F\in\Delta_k^{\rm inc}(\mathcal B)$. By
Theorem~\mbox{B~\cite{companion2}}, choose a valued field over
$L$ with trivial norm on $L^\times$ and a tensor automorphism
of the extended fiber functor at each site, called its frame.
The last frame can be the identity. Applied to the state array,
these frames give an array whose value under the integral
character of that theorem is $F$ of the state. On underlying vector spaces split each surjection linearly
and extend the map $V_i\to Y_i$ linearly to $R X_i$. The matrix of the
$i$th frame on $Y_i$ is the product of this extension, the frame on
$R X_i$, and the section into $V_i\subset R X_i$, in that order.
Indeed the frame preserves $V_i$ and commutes with its quotient.
The two outside matrices have entries of norm at most one. The middle
matrix for $i<k$ is precisely the framed array of $R W_{ik}(X_i)$ in
dual bases. By \mbox{(4.4)~\cite{companion2}} its largest entry norm is at most
$(R^*F)(W_{ik}(X_i))$. Ultrametricity, the trivial norm on $L$, and
the upper bound of \mbox{(4.4)~\cite{companion2}} now give
\begin{equation}\label{eq:subbound}
 F(U)\ \le\ N\prod_{i<k}(R^*F)(W_{ik}(X_i)).
\end{equation}
If a leg vanishes the state has value zero.

Above a compact set the bounds place all coordinates in compact
intervals. The character identities, inequalities and inclusion
equalities are closed, as is the condition on the image. This proves
compactness by the product theorem. For closedness take a net in a
closed subset of the source whose images converge to $y$. Pass to a
convergent subnet in the product of copies of $[0,\infty]$ indexed by
states. For each coordinate separately the right side of
\eqref{eq:subbound} converges to a finite number. The limit lies in
the finite part of the product, hence in the given closed subset by
the same character conditions. Its image is $y$.
\end{proof}

\subsection{The number of independent values}
For the next two results $K$ is algebraically closed of characteristic
zero and $J$ is a connected reductive group over $K$. Write
\[
 P_J=J^k,\quad X_J=P_J/\operatorname{diag} J\simeq J^{k-1},
 \quad A_J=K[X_J],\quad L_J=K(X_J).
\]
We use $g_i g_k^{-1}$ as coordinates and the left action on points,
so $(p\cdot a)(x)=a(p^{-1}x)$ on functions. Choose opposite maximal
unipotents $U^-,U$ associated with a maximal torus $T$ of $J$.
In $P_J$ take $U_J=U^-\times U^{k-1}$ and $B_J=T^k U_J$.
Put $r_J=\dim T$ and
\[
 d_k(J)=\frac{(k-2)\dim J+k r_J}{2}.
\]
The unipotent invariants provide both a bound and a list of functions
on which the bound can be realized. This use of invariants belongs
to the theory of Luna--Vust and Knop \cite{VLV,KnopSub}. In particular
the determination of an invariant valuation by its restriction to
the field of unipotent invariants has a classical antecedent in
\cite{KnopSub}. We give the calculation needed for these spaces and
construct the attaining characters explicitly.

\begin{lem}[An open chart and regular test functions]\label{l:subrank}
One has $L_J^{U_J}=\operatorname{Frac}(A_J^{U_J})$ and
$\operatorname{trdeg}_K L_J^{U_J}=d_k(J)$. There are $d_k(J)$
algebraically independent regular $B_J$-eigenfunctions in $A_J$.
\end{lem}
\begin{proof}
In coordinates $x_1,\ldots,x_{k-1}\in J$ on $X_J$, factor
$x_1=h_1 t_1 h_k^{-1}$ on the big cell $U^- T U$ with
$h_1\in U^-$, $t_1\in T$ and $h_k\in U$. For $2\le i<k$ further
require $x_i h_k\in U T U^-$ and write $x_i h_k=h_i t_i n_i^-$.
These are nonempty open conditions and the factorizations and
inverses are regular there by the big cell theorem
\cite[Theorem~21.84 and Summary~21.86]{MilneAG}.
For $u\in U_J$ the changed coordinates are $u_i x_i u_k^{-1}$.
Uniqueness gives the new $h_i$ as $u_i h_i$ for all $i$, leaving
the remaining coordinates fixed. Thus the open set is equivariantly
\[
 U_J\times T^{k-1}\times(U^-)^{k-2}
\]
with left translation on the first factor. An invariant rational
function is independent of that factor. Indeed the identity
$b(uh,z)=b(h,z)$ on independent generic points becomes
$b(h',z)=b(h,z)$ on substituting $u=h'h^{-1}$, and one may specialize
$h'$ to a constant where the denominator remains generically nonzero.
Since $\dim U^-=(\dim J-r_J)/2$, the last two factors have total
dimension $(k-1)r_J+(k-2)(\dim J-r_J)/2=d_k(J)$.

For $b\in L_J^{U_J}$ the nonzero denominator ideal
$\{a\in A_J:ab\in A_J\}$ is $U_J$-stable. It contains a nonzero
finite-dimensional submodule by local finiteness. This submodule
contains a nonzero fixed vector $a$ by triangularization and the
triviality of all characters of a unipotent group
\cite[\S\S4,16]{MilneAG}. Both $a$ and $ab$ are invariant.
Finally $T^k$ normalizes $U_J$, so the invariant ring is spanned by
its torus weight vectors, each a $B_J$-eigenfunction. They generate
the invariant field, and a maximal algebraically independent subfamily
has the asserted size.
\end{proof}

For an additive valuation $v$ its rational rank means the dimension
over $\Q$ of the span of its value group in $\R$. For $F\in D_{k,K}(J)$ let $\mathcal R_F$ be the invariant
integral character on arrays over $L_J$ corresponding to $F$.
To recall the construction, choose a realization by frames $g$
and a valued-array character $Q$ as in the proof of
Proposition~\ref{p:subproper}. For arrays $U$ over $A_J$ use
$\mathcal R_F(U)=\sup_{h\in P_J(K)}Q(U(hg))$. For an array over
$L_J$ divide the value after clearing a common denominator by
the value of that denominator. Independence of the realization
and positivity on nonzero scalars follow from
Theorem~\mbox{6.2~\cite{companion2}}. The scalar valuation of
Proposition~\mbox{6.3~\cite{companion2}} is
$v_F(a)=-\log\mathcal R_F(a)$ for $a\in L_J^\times$. Complete reducibility in
characteristic zero lets us use the full spectra throughout the
reductive case.

\begin{thm}[Sharp dimension on each ordinary fiber]\label{t:subval}
For each $f\in\cD_k(K)$ the maximum rational rank of $v_F$ over
$F\in D_{k,K}(J)$ restricting to $f$ is $d_k(J)$. Every finite list
of nonzero rational functions gives a joint valuation image which is
a finite union of closed rational polyhedral cones of dimension at
most $d_k(J)$, independent of $f$. For any list of $d_k(J)$
algebraically independent regular $B_J$-eigenfunctions this image has
nonempty interior in $\R^{d_k(J)}$.
\end{thm}
\begin{proof}
For a nonzero regular function $a$, take the finite-dimensional
$P_J$-module spanned by its translates. The scalar formula of
Lemma~\mbox{11.1~\cite{companion2}} applied to $\mathcal R_F$ expresses $v_F(a)$ as the
minimum of the values of the nonzero highest vectors extracted from
$a$. These are elements of $A_J^{U_J}$, since the module consists of
regular functions. Passing to quotients shows that $v_F(L_J^\times)$
is already the value group on $(L_J^{U_J})^\times$. Elements of
rationally independent values are algebraically independent over $K$.
Indeed distinct monomials with nonzero constant coefficients have
distinct values, so their sum has a unique term of least value and
cannot vanish. Lemma~\ref{l:subrank} gives the upper bound.

Corollary~\mbox{6.4~\cite{companion2}} gives polyhedrality and independence of
$f$. A rational cone of dimension $m$ contains $m$ linearly independent
rational vectors. Take their linear combination with positive
coefficients linearly independent over $\Q$. The coordinates of the
result span a space of rational dimension $m$, since the matrix of
these vectors has a rational left inverse. Thus each cone has
dimension at most $d_k(J)$.

For attainment write $d=d_k(J)$ and let $a_1,\ldots,a_d$ be a list
as in the statement. The case $d=0$ follows from existence in
Theorem~\mbox{B~\cite{companion2}}. Otherwise extend the list to a transcendence basis
of $L_J/K$. Choose positive real numbers $\alpha_1,\ldots,\alpha_d$
such that $1,\alpha_1,\ldots,\alpha_d$ are linearly independent over
$\Q$. Give $a_i$ value $\alpha_i$ and the remaining basis elements
value zero in the Gauss valuation, trivial on $K$. Extend to $L_J$
as in the valuation extension argument preceding
Proposition~\mbox{16.3~\cite{companion2}}. Denote the resulting valuation by $v_0$
and extend it by Gauss to $L_J(y)$ with $v_0(y)=1$.

Choose a cocharacter $\lambda$ of $T^k$ pairing positively with all
positive roots for $B_J$, by clearing denominators in the open
rational chamber. For a torus take $\lambda=0$. If $m_i$ is the
$\lambda$-weight of $a_i$, every translate of $a_i$ is a sum of a
scalar multiple of $a_i$ and components of weights strictly less
than $m_i$. To see this, use the dense big cell
$U_J^{\rm op} T^k U_J$ in $P_J$. The two right factors preserve the
line of $a_i$. The orbit map of the left factor in ordered negative
root coordinates is polynomial with constant term $a_i$. Conjugation
by $\lambda(z)$ multiplies each root coordinate by $z$ to a strictly
negative power. Comparing coefficients in
\[
 \lambda(z)\cdot(u\cdot a_i)
 =z^{m_i}(\lambda(z)u\lambda(z)^{-1})\cdot a_i
\]
gives strictly smaller weights for all nonconstant terms. The asserted
linear condition is closed in the finite-dimensional translate span,
so holds on the whole group.

Let $\xi$ be the generic point of $X_J$, represented by a tuple with
last member $1$. Use the tuple $g=\lambda(y^N)\xi$, multiplying all
members on the right by the inverse of the last one if necessary.
For $p\in P_J(K)$ decompose $p^{-1}\cdot a_i=\sum_m b_{im}$ into
$\lambda$-weights. Then
\[
 a_i(pg)=\sum_m y^{-Nm} b_{im}(\xi),\qquad
 b_{i m_i}\in K a_i.
\]
For each lower weight space the values of all nonzero vectors are
bounded below uniformly in $p$ by the least value of a fixed basis,
since $K$ is trivially valued. There are finitely many such spaces.
Choose an integer $N>0$ large enough that for each $i$ and every
nonzero lower component
\[
 v_0(b_{im})-Nm>\alpha_i-Nm_i .
\]
It follows that $v_0(a_i(pg))\ge\alpha_i-Nm_i$ for all $p$, with
equality at the identity. With absolute value $\exp(-v_0)$ choose
any integral character extending $f$ by Theorem~\mbox{B~\cite{companion2}} and evaluate
at $g$. Lemma~\mbox{6.1~\cite{companion2}} on scalars gives
$v_F(a_i)=\alpha_i-Nm_i$. The common independent parameter $1$ in
the choice of the $\alpha_i$ ensures rational independence even after
these integral shifts. A rational cone containing this vector must
span all of $\R^d$, for otherwise its span has a nonzero rational
annihilator. This proves attainment and the interior assertion.
\end{proof}

\subsection{The image of a subgroup}
A numerical bound on the source alone would be insufficient for a
comparison. The following formula controls every finite list of
scalar values in the target by a finite list in the source.

\begin{prop}[Restriction of translated functions]\label{p:subimage}
Let $K\subset L$ be algebraically closed fields of characteristic
zero, $G/K$ and $H/L$ connected reductive, and $j\colon H\hookrightarrow
G_L$ a closed immersion. Write $\iota\colon X_H\to (X_G)_L$ for
the induced map. For $0\ne a\in A_G$ choose an $L$-basis $b_1,\ldots,b_m$
of the span of
\[
 \big\{\iota^*(p\cdot a):p\in P_G(K)\big\}
\]
consisting of elements of this set. Then
\begin{equation}\label{eq:submin}
 v_{j_!F}(a)=\min_{1\le t\le m}v_F(b_t).
\end{equation}
On any finite list in $L_G^\times$, the joint valuation image of
$j_!F$ as $F$ ranges above any fixed ordinary character over $L$ is
a finite union of closed rational polyhedral cones of dimension at
most $d_k(H)$, independent of that ordinary character.
\end{prop}
\begin{proof}
The span is finite by local finiteness on $A_G$. The identity point
of $X_H$ maps to the identity coset, whose $P_G(K)$-orbit is all
of $X_G(K)$. Some translate therefore restricts to a nonzero function.
Realize $F$ at the generic tuple for $H$ with integral character
$\mathcal R_F$ on $L_H$ by Theorem~\mbox{6.2~\cite{companion2}}. Composing the frames
with $j$ realizes $j_!F$ over this same field. This follows by
evaluating each $G$-representation on the image of the tuple. By
Lemma~\mbox{6.1~\cite{companion2}} the desired value is the infimum of the values
under $v_F$ of the displayed restrictions, with value $+\infty$
assigned to zero. Every linear combination of the $b_t$ has value at
least their minimum because the coefficients lie in $L$. Since each
$b_t$ occurs, this proves \eqref{eq:submin}.

For fractions subtract the two formulas for numerator and denominator.
Apply Theorem~\ref{t:subval} to all basis functions simultaneously.
Subdivide the resulting cones by the finitely many weak inequalities
selecting the minima. On each piece the output is a rational linear
map. The image of a finitely generated rational cone is again such a
cone, of dimension at most that of the original piece. This proves
the assertion including independence of the ordinary character.
\end{proof}

We now allow arbitrary fields of characteristic zero, with absolute
rank always taken on the geometric identity component. Let $G/K$ be
an affine algebraic group and $\eta$ an $L$-valued fiber functor on
$\mathsf{Rep}_K G$. Set $G_\eta=\operatorname{Aut}^{\otimes}(\eta)$.
For a closed subgroup $j\colon H\hookrightarrow G_\eta$ over $L$,
write $j_!$ for pullback by the functor $X\mapsto\eta(X)|_H$.
The usual scalar extension is included. The identity components of
$G$ and $H$ are assumed reductive. Their representations are completely
reducible. Over an algebraic closure one can average an equivariant
retraction for the identity component over the finite component group.
Over the original field existence of a retraction descends by solving
the linear equivariance and retraction equations.

\begin{thm}[Detection of the identity component]\label{t:subdetect}
In this setting the following are equivalent.
\begin{enumerate}
\item $j_!\colon D_{k,L}(H)\to D_{k,K}(G)$ is surjective.
\item The image of $j_!$ is dense.
\item For $k=2$ one has $r_H=r_G$. For $k\ge3$ one has
      $H^\circ=G_\eta^\circ$ under $j$.
\end{enumerate}
If these conditions fail, a single nonempty open subset disjoint from
the image meets the fiber of every ordinary character of $K$.
\end{thm}
\begin{proof}
Choose algebraic closures $\bar K\subset\bar L$ compatible with the
given inclusion. The torsor of isomorphisms from the usual fiber
functor to $\eta$ over $L$ has a point over $\bar L$ by
\cite[Theorem~3.2]{DM}. Indeed it is a torsor under a group of finite
type, hence of finite type, and nonempty after a faithfully flat
extension. Choose such a point. Put $G_0=(G_{\bar K})^\circ$ and
$H_0=(H_{\bar L})^\circ$. The chosen isomorphism yields a closed
immersion $i\colon H_0\hookrightarrow (G_0)_{\bar L}$. There is a
commutative square
\[
\begin{array}{ccc}
 D_{k,\bar L}(H_0)&\xrightarrow{\ i_!\ }& D_{k,\bar K}(G_0)\\
 \downarrow q_H && \downarrow q_G\\
 D_{k,L}(H)&\xrightarrow{\ j_!\ }&D_{k,K}(G).
\end{array}
\]
Indeed the tensor isomorphism identifies the states obtained by
following the two routes on representations. The two vertical arrows
are open surjections by Proposition~\mbox{8.3~\cite{companion2}} followed by
Theorem~\mbox{16.5~\cite{companion2}}. Each quotient by a group of homeomorphisms
is open because the saturation of an open set is open.

If $H^\circ=G_\eta^\circ$, the top arrow is surjective by
Proposition~\mbox{16.4~\cite{companion2}} applied to scalar extension of
$\mathsf{Rep}_{\bar K}G_0$. If $k=2$ and the ranks agree, factor
the top arrow into the subgroup map over $\bar L$ and this same
surjective scalar restriction. A maximal torus of $H_0$ is a maximal
torus of $(G_0)_{\bar L}$. By Proposition~\mbox{5.3~\cite{companion2}} every positive
evaluation of the ambient group is induced by evaluation at the same
point for $H_0$, since the image of each matrix has unchanged weights
on that torus. This proves surjectivity in both cases.

Suppose the third condition fails. Inclusion of tori gives
$r_H\le r_G$. For $k\ge3$ a proper closed subgroup of a connected
algebraic group has strictly smaller dimension, since the latter is
irreducible and the groups are smooth in characteristic zero. Hence,
also including the rank drop for $k=2$, we have
\[
 d_k(H_0)<d_k(G_0)=d.
\]
Choose the $d$ functions $a_1,\ldots,a_d$ of Lemma~\ref{l:subrank}
for $G_0$ over $\bar K$. Denote their joint valuation map by $w$.

We explain why the two quotients on the right cannot fill the missing
directions. The preimage $q_G^{-1}(\operatorname{im} j_!)$ is the
saturation of $\operatorname{im} i_!$ under the component and Galois
actions, by the square and surjectivity of $q_H$. Conjugation by a
component representative acts on $X_{G_0}$ by simultaneous conjugation
of all entries. Galois acts by transport of coefficients. For either
action the value of a fixed regular function at a transformed character
is its value at the original character on the inversely transported
function, using the corresponding action on functions. Indeed one
can transport the generic tuple and the integral character on arrays
by the induced field isomorphism. The resulting character on states
is the given twist, by functoriality of evaluation, and the transported
integral character is invariant since the isomorphism permutes the
translates. Uniqueness in Theorem~\mbox{6.2~\cite{companion2}} gives the claim
on scalars. Inner conjugation by $G_0(\bar K)$ acts trivially, as it
is the simultaneous left action of the diagonal tuple on $X_{G_0}$
and the valuation is invariant.

Every product of the two actions reduces to a single Galois transport
and a single component action, since Galois permutes the components.
Choose finitely many component representatives over $\bar K$. The
lists obtained from $(a_1,\ldots,a_d)$ by these conjugations and
then Galois transport are finite in number. Indeed the functions,
representatives and their coordinate formulas have coefficients in
a finite extension of $K$. This is the step that permits an infinite
Galois group. By Proposition~\ref{p:subimage} applied to all the
resulting lists, the image under $w$ of the saturation lies in a
finite union $C$ of closed cones of dimension strictly less than $d$.
The set $w^{-1}(\R^d\setminus C)$ is open by
Proposition~\mbox{6.3~\cite{companion2}}. It meets every ordinary fiber over
$\bar K$ by Theorem~\ref{t:subval}, since a finite union of proper
linear subspaces has empty interior. Its image under $q_G$ is open
and disjoint from $\operatorname{im}j_!$. Every ordinary character
over $K$ lifts to one over $\bar K$ by Theorem~\mbox{16.5~\cite{companion2}}
for the trivial group. Thus this open set meets every desired fiber,
and density fails.
\end{proof}

\subsection{Two sites and the effect of descent}
At two sites one can strengthen the question from surjectivity to
uniqueness of lifts. Over an algebraically closed field the Weyl
group records exactly the additional obstruction for connected
groups. The field hypothesis matters even for rank one.

\begin{prop}[Two-site bijectivity over a common field]\label{p:subtwo}
For connected reductive $H\subset G$ over the same algebraically
closed field $K$ of characteristic zero, the map $j_!$ at $k=2$ is
bijective if and only if $H=G$.
\end{prop}
\begin{proof}
Surjectivity gives equal rank by Theorem~\ref{t:subdetect}.
Choose a common maximal torus $T$ and write
$V=\ch_{\rm Ab}(X^*(T),\R)$. Both groups have centralizer of $T$
equal to $T$, so $W_H\subset W_G$. Proposition~\mbox{5.3~\cite{companion2}}
identifies the map with $V/W_H\to V/W_G$. If $H$ is proper, the
root decomposition on the common torus and one-dimensionality of
the root spaces give a root $\alpha$ of $G$ absent from $H$.
The root system of $G$ is reduced, so no root of $H$ is proportional
to $\alpha$. The hyperplane $\alpha=0$ in $V$ therefore contains a
point on no $H$-root hyperplane. This includes the case of no
$H$-roots. Such a point has trivial stabilizer in $W_H$ by simple
transitivity on chambers, but it is fixed by the nontrivial
reflection $s_\alpha$ of $W_G$. Thus $s_\alpha\notin W_H$.
For a $G$-regular point $x$, the two points $x,s_\alpha x$ now
belong to distinct $W_H$-orbits in a single $W_G$-orbit. This
contradicts injectivity. We have used the standard root and chamber
theorems \cite[\S21 and Appendix~C]{MilneAG}. The converse follows
from the identity map.
\end{proof}

The following examples distinguish information carried by the ground field from information carried by the connected group.

\begin{ex}[Two losses of information]\label{ex:subexceptions}
The norm-one torus of $\C/\R$ embeds into $\mathrm{SL}_{2,\R}$
by multiplication on the real plane. Over $\C$ its two-site map
is $\R\to\R/\{\pm1\}$ by the two weights $1,-1$ on the standard
module. Complex conjugation acts by negation on the torus lattice
and trivially on the ambient Weyl quotient, since the standard
module is real and its character $e^x+e^{-x}$ separates the orbits.
Theorem~\mbox{16.5~\cite{companion2}} therefore makes the real map a homeomorphism
despite the proper connected inclusion. In a different direction,
over an algebraically closed field of characteristic zero the
inclusion $J\hookrightarrow J\times C$ for $J$ connected reductive
and $C$ a nontrivial finite constant group gives a homeomorphism for
every $k$. Indeed the action of $C$ in
Proposition~\mbox{8.3~\cite{companion2}} is trivial. Thus finite components
require a separate test even when all arities are available.
\end{ex}

\subsection{Fullness after extending coefficients}
Return to the tensor functor $R\colon\mathcal A\to\mathcal B$ at
the beginning of the section. From now on both categories are
semisimple and the fields have characteristic zero. Say that $R$
is fully faithful after extension of coefficients if for every $X,Y$
the natural map
\begin{equation}\label{eq:subhom}
 \ch_{\mathcal A}(X,Y)\otimes_K L
   \longrightarrow\ch_{\mathcal B}(R X,R Y)
\end{equation}
is bijective. This formulation allows the target scalars of a
realization to be larger than the source scalars.

Call an object finite if the Tannaka group of the full tensor
subcategory it generates is finite. For an object $X$ let $X_{\rm fin}$
denote its largest finite subobject. To construct it, work in any
finitely generated full Tannakian subcategory containing $X$, with
neutral fiber $\omega$ and group $G$. The subspace
$\omega(X)^{G^\circ}$ is $G$-stable by normality and factors as a
representation through the finite group scheme $G/G^\circ$.
Every finite subobject lies in it because the image of a connected
group in a finite group in characteristic zero is trivial.
This description is independent of the chosen subcategory. Indeed
a quotient of algebraic groups maps the identity component onto the
identity component, as the image is closed, connected and of finite
index after algebraic closure. The quotient assertion for enlarging
the subcategory follows from \cite[Proposition~2.21(a)]{DM}.
We use full Tannakian subcategories closed under subquotients here
and below.

\begin{cor}[A tensor generator and a change of coefficients]\label{c:subcoeff}
Suppose $\mathcal A$ has a tensor generator $X_0$ and $\mathcal B$
is generated by $R X_0$. For a neutral fiber $\omega_{\mathcal B}$
put $\eta=\omega_{\mathcal B}R$, $G_\eta=\operatorname{Aut}^\otimes(\eta)$
and $H=\operatorname{Aut}^\otimes(\omega_{\mathcal B})$.
Then $H\hookrightarrow G_\eta$ is a closed immersion. For $k\ge3$
the following are equivalent.
\begin{enumerate}
\item $R^*\colon\Delta_k(\mathcal B)\to\Delta_k(\mathcal A)$
      is surjective, or equivalently has dense image.
\item $H^\circ=G_\eta^\circ$.
\item For every $X$, every map $\one\to R X$ in $\mathcal B$
      factors through $R(X_{\rm fin})$.
\end{enumerate}
Moreover \eqref{eq:subhom} is bijective for every pair if and only
if $H=G_\eta$.
\end{cor}
\begin{proof}
By Tannakian reconstruction and the tensor generator criterion
\cite[Theorem~2.11 and Proposition~2.20]{DM}, the two groups act
faithfully as closed subgroups of $\mathrm{GL}(\eta(X_0))$.
For $G_\eta$ this may also be checked over an algebraic closure
by the isomorphism torsor. The natural map from $H$ to $G_\eta$ is
therefore a closed immersion. These are groups of finite type with
reductive identity components by semisimplicity. In detail, the
unipotent radical of the geometric identity component is characteristic
there and hence normal in the whole geometric group. It descends to
the ground field by uniqueness. In any simple module it has nonzero
invariants by triangularization over an algebraic closure and base
change of invariants. Normality then makes the whole module invariant.
Applying this to the simple summands of a faithful generator forces the
radical to be trivial. This argument applies to the neutral source
group and to $H$, and the source conclusion transfers to $G_\eta$
over the algebraic closure. Theorem~\ref{t:subdetect} now gives the
first equivalence.

We spell out the invariant spaces used in the remaining implications.
For every object $Z$ there are canonical identifications
\begin{align*}
 \ch_{\mathcal A}(\one,Z)\otimes_K L&=\eta(Z)^{G_\eta},\\
 \eta(Z_{\rm fin})&=\eta(Z)^{G_\eta^\circ},\\
 \ch_{\mathcal B}(\one,R Z)&=\eta(Z)^H .
\end{align*}
For the first two, extend to $\bar L$ and identify the two source
fiber functors there. Invariants commute with field extension since
they are the kernel of the difference between the coaction and
$v\mapsto v\otimes1$. Identity components commute with field extension
in characteristic zero. The assertions follow from reconstruction
and the definition of the finite part, then descend by faithful
flatness. The third identity is reconstruction in the target.
The second condition therefore implies the third, and $H=G_\eta$
implies bijectivity of \eqref{eq:subhom} by taking $Z=X^\vee\otimes Y$.

For both converses we give the stabilizer argument. It is the
subspace construction in Chevalley's theorem on closed subgroups
\cite[proof of Theorem~4.27]{MilneAG}. In the coordinate ring $L[G_\eta]$ choose a
finite-dimensional right translation module $M$ containing ideal
generators of the defining ideal $I(H)$. Such an $M$ exists by
local finiteness. Put $W=M\cap I(H)$. This space is $H$-stable. Its
stabilizer in $G_\eta$ is $H$, since for a geometric point $g$
stabilizing $W$ the right translate $x\mapsto b(xg)$ of every chosen
generator $b$ still vanishes on $H$. Evaluating at the identity gives
$b(g)=0$ for each generator. The geometric assertion suffices because
closed algebraic subgroups in characteristic zero are smooth.

Complete reducibility for $H$ gives an $H$-equivariant projector
$e\in\operatorname{End}_L(M)$ with image $W$. To apply the displayed
identities to this projector one must account for the possibility
that $M$ is defined only over $L$. Every $G_\eta$-module is a summand
of some $\eta(X)$, since the faithful module $\eta(X_0)$ tensor
generates, finite sums of its mixed tensor powers come from
$\mathcal A$, and subquotients split by complete reducibility.
Consequently $\operatorname{End}_L(M)$ embeds equivariantly into
$\eta(X^\vee\otimes X)$ by extending by zero on a stable complement.
Under the third condition the image of $e$ is fixed by $G_\eta^\circ$,
so the same holds for $e$. Thus $G_\eta^\circ$ preserves $W$ and
lies in $H$. This proves the second condition. If instead
\eqref{eq:subhom} is bijective for every pair, the same argument
makes $e$ fixed by all of $G_\eta$, giving $G_\eta=H$.
\end{proof}

The last step removes both the generator and the generation
hypothesis on the target. In particular the passage to larger and
larger tensor subcategories does not require a compatible choice of
extensions of a given character at every intermediate stage.

\begin{cor}[Spectra and fullness in arbitrary size]\label{c:subfull}
For an exact symmetric tensor functor $R$ as above between semisimple
neutral Tannakian categories in characteristic zero, the following
are equivalent.
\begin{enumerate}
\item For some $k\ge3$ the image of
$R^*\colon\Delta_k(\mathcal B)\to\Delta_k(\mathcal A)$ is dense.
\item For every $k\ge2$ this map is surjective.
\item For every object $X$ of $\mathcal A$ every map $\one\to R X$
      factors through $R(X_{\rm fin})$.
\end{enumerate}
In the first condition it even suffices that the image be dense on
one prescribed ordinary fiber of the target, in its relative topology.
Full faithfulness after extension of coefficients is equivalent to
these conditions together with bijectivity of \eqref{eq:subhom} on
finite objects. If every finitely generated full Tannakian
subcategory of $\mathcal A$ has connected group, surjectivity at
three sites alone is equivalent to full faithfulness after extension
of coefficients.
\end{cor}
\begin{proof}
Let $\mathcal B'$ be the full Tannakian subcategory generated by the
image, and for a finite list $S$ of objects write $\mathcal A_S$ and
$\mathcal B_S$ for the subcategories generated by $S$ and $R(S)$.
Each has a tensor generator, the direct sum of the list. Every object
of $\mathcal B'$ is a subquotient of some $R X$. Indeed finite sums,
tensor products and duals of images are again images, and taking
their subquotients gives a full tensor subcategory closed under
subquotients. The map from the spectrum of $\mathcal B$ onto that
of $\mathcal B'$ is surjective by Proposition~\mbox{16.3~\cite{companion2}}.
Thus Proposition~\ref{p:subproper} for the functor to $\mathcal B'$
shows that the original image in $\Delta_k(\mathcal A)$ is closed.

If the first condition holds, restriction to each $\mathcal A_S$
has dense image by continuity and the surjectivity of
Proposition~\mbox{16.3~\cite{companion2}} on the source category $\mathcal A$.
This restriction factors through $\Delta_k(\mathcal B_S)$.
Corollary~\ref{c:subcoeff} proves the third condition for objects
in $\mathcal A_S$, since $\mathcal B_S$ is full and contains their
finite parts after applying $R$. Letting $S$ vary proves it for all
objects. For the variant with one ordinary fiber, restriction to
$\mathcal A_S$ is still onto that fiber since extension preserves
the values on sums of units. Failure of equality of the two identity
components for $S$ would give a missed relatively open set there by
Theorem~\ref{t:subdetect}. This proves the same implication.

Conversely, the third condition restricts to each pair of
subcategories, again by fullness and independence of the finite
part. For a character of $\mathcal A$ and a neighborhood given by
finitely many state evaluations, choose $S$ containing all their
legs. Corollary~\ref{c:subcoeff} gives equality of identity components
for the groups attached to this finite list. By
Theorem~\ref{t:subdetect} the restricted character lifts to
$\mathcal B_S$ for every $k\ge2$, including two sites because equality
of identity components implies equality of ranks.
Extend this lift to $\mathcal B$
by Proposition~\mbox{16.3~\cite{companion2}}. Its pullback agrees exactly on the
chosen states. This gives density and hence surjectivity by closedness.
The second condition implies the first immediately.

Finally, for $Z=X^\vee\otimes Y$ the equality
$\ch_{\mathcal A}(\one,Z_{\rm fin})=\ch_{\mathcal A}(\one,Z)$
via inclusion follows because the image of the unit is finite.
The third condition gives the analogous equality for $R(Z_{\rm fin})$
inside $R Z$. Consequently \eqref{eq:subhom} for $(X,Y)$ identifies
by rigidity with that for $(\one,Z_{\rm fin})$. This proves sufficiency
of the finite test. Conversely bijectivity for every pair makes every
map $\one\to R Z$ a linear combination over $L$ of maps from the
source, each factoring through $R(Z_{\rm fin})$. It also implies the
finite test. Under the connectedness hypothesis all finite objects
are sums of the unit, for which the coefficient map is the ordinary
scalar extension of matrices.
\end{proof}

In a fullness question for a realization, the significance of this
criterion is that extending every character at one arity tests the
entire connected part of the comparison. The finite test concerns
actual morphisms. Example~\ref{ex:subexceptions} explains why an
argument using all arities can still leave it undecided. When
applying this to a category defined by correspondences one must
establish the stated semisimplicity, the existence of the tensor
realization on that quotient and the identification of the morphism
spaces with the proposed classes of correspondences. The criterion
itself supplies no algebraicity theorem for these classes.

\begin{proof}[Proof of Theorem~\ref{T}]
Apply Theorem~\ref{t:subdetect} to closed immersions and Corollary~\ref{c:subfull} to arbitrary semisimple neutral categories.
\end{proof}

\section{Three-site tests for abelian varieties}\label{s:appfive}
The comparison in Section~\ref{s:subfive} has two different uses in
the theory of cycles. One compares the connected groups of two
realizations. The other compares invariant tensors in a realization
with the image of algebraic correspondences. We give precise tests for
both, including the part invisible to character restriction. We use
the classical comparison theorems for abelian varieties throughout.

\subsection{A numerical measure of a connected discrepancy}
Let $A$ be an abelian variety of positive dimension over a finitely
generated subfield $K\subset\C$. Choose an algebraic closure inside
$\C$ and a prime $\ell$. Put $V=H^1_B(A_\C,\Q)$ and use the comparison
isomorphism with $V_\ell=H^1_{\rm \acute et}(A_{\bar K},\Q_\ell)$.
Write $M=\operatorname{MT}(V)$ and let $H$ be the identity component
of the Zariski closure of the Galois image on $V_\ell$. Then
\[
 H\ \subseteq\ M_{\Q_\ell}\ \subseteq\ \mathrm{GL}(V_\ell).
\]
For the first inclusion use the theorem of Deligne on absolute Hodge
cycles \cite{DeligneFive} or Andr\'e's motivated version \cite{AndreMot}.
Moonen \cite[Theorems~2.2.7, 3.3.1 and (3.3)]{MoonenFive} also credits
Piatetski-Shapiro and Borovoi for the inclusion. Reductivity of $H$
uses Faltings \cite{FaltingsFive}. The Mumford--Tate group
$M$ is connected reductive by polarizability.

For a reductive group $G$ in characteristic zero define $\rho_k(G)$
by extending to an algebraic closure, taking the identity component
and maximizing the rational rank of its invariant valuation on one
ordinary fiber. We take the component before forming the function
field, as in Theorem~\ref{t:subval}. Its formula gives
\[
 \rho_k(G)=\tfrac12\big((k-2)\dim G+k\,\operatorname{rk}G\big).
\]
The rank is absolute. This number is independent of the ordinary
character and of further algebraically closed extensions. In particular
it is a rank of valuations, with no assertion that the entire character
space has this topological dimension.

\begin{thm}[Mumford--Tate at one prime]\label{t:mtfive}
The Mumford--Tate conjecture for $(A,\ell)$, in the form of
\cite[Conjecture~3.2.4]{MoonenFive}, is equivalent to each of the
following assertions.
\begin{enumerate}
\item The map $D_{3,\Q_\ell}(H)\to D_{3,\Q}(M)$ has dense image.
\item The map $D_{k,\Q_\ell}(H)\to D_{k,\Q}(M)$ is surjective for
      every $k\ge3$.
\item $\rho_3(H)=\rho_3(M)$.
\end{enumerate}
The rank discrepancy is given exactly by
\[
 2\big(\rho_3(M)-\rho_3(H)\big)
   =\dim M-\dim H+3\big(\operatorname{rk}M-\operatorname{rk}H\big).
\]
\end{thm}
\begin{proof}
The conjecture is $H=M_{\Q_\ell}$. Apply
Theorem~\ref{t:subdetect} to the displayed inclusion over the
coefficient extension. Both groups are connected, giving the first
two equivalences. Subtraction gives the formula. Each difference on
the right is nonnegative, since a torus in a subgroup is a torus in
the ambient group. Vanishing forces equality of dimensions. An
inclusion of connected algebraic groups of the same dimension is
an equality, by irreducibility after algebraic closure.
\end{proof}

Thus one could use dimension alone once the groups were computed.
The additional content of the three-site statement is its formulation
as extension of characters and, on failure, the open set supplied by
Theorem~\ref{t:subdetect}. It does not supply a method of computing
the Galois closure from finitely many Frobenius elements.

\subsection{Algebraic correspondences and the finite part}
For the Hodge assertion take $F=\C$. For the potential Tate assertion
take $F=\bar K$. In each case form $\mathcal N_F$, the rigid
pseudo-abelian category generated by $h^1(A_F)$ and Tate twists inside
rational numerical motives. Use the modified symmetry which removes
the cohomological sign on odd pairs. Concretely the degree projectors
are obtained by interpolation in pullback by $[2]$, whose eigenvalues
on degree $i$ are $2^i$. These polynomial formulas are valid as
numerical projectors because a homologically zero correspondence is
numerically zero. They commute with degree-preserving maps and split
parity on products by K\"unneth. Multiplying the ordinary interchange
by $-1$ on odd pairs makes the ungraded realization symmetric, with
coherence furnished by the parity rule.

Here are the reasons this example satisfies the categorical hypotheses.
Numerical and Betti homological equivalence coincide on complex abelian
varieties by Lieberman \cite{LiebermanFive}. The same conclusion holds
for cycles over $\bar K$ tested numerically over $\bar K$. Indeed
a complementary cycle over $\C$ detecting a nonzero intersection
can be spread over a finite type integral $\bar K$-scheme, one component
at a time. Shrink to get flat families. Intersecting with a fixed cycle
from $A_{\bar K}^m$ gives constant degree on the fibers by compatibility
of specialization and intersection \cite[\S10]{FultonFive}, so a closed
point over $\bar K$ detects the same nonzero intersection. Comparison
identifies vanishing of classes with vanishing after scalar extension
to $\Q_\ell$. The realizations thus descend faithfully. Semisimplicity
is Jannsen's theorem \cite{JannsenFive}, so the additive realizations
are exact. A polarization gives a nonzero pairing onto the Tate line,
which splits, so $h^1$ is a tensor generator even with twists. Every
$h(A_F^m)$ belongs to this category. Indeed the cup map from tensor
powers of degree one onto each degree is induced by the diagonal,
and surjects in realization by the exterior algebra description.
It is an epimorphism by exact faithfulness and splits by semisimplicity.

For Hodge take $R_B$ with target the full Tannakian subcategory of
polarizable rational Hodge structures generated by $V$. For Tate
take $R_\ell$ with target $\operatorname{Rep}_{\Q_\ell}(H)$.
This second realization is defined on cycles over $\bar K$ because
each such cycle descends to a finite extension. Its class is therefore
fixed by $H$. Conversely the classes fixed by $H$ are exactly the
classes fixed by an open Galois subgroup. Indeed the preimage of the
identity component is open of finite index, and the Zariski closure
of any finite-index subgroup contains the identity component.
The target in each case is generated by the image of $h^1$, by
Tannakian reconstruction and the faithful defining representations.

\begin{thm}[Hodge and potential Tate on all powers]\label{t:cyclesfive}
For either $R=R_B,R_\ell$, put $D=\Q,\Q_\ell$, respectively, and
write $\mathcal B$ for its target. The following are equivalent.
\begin{enumerate}
\item On every power of $A$, all rational Hodge classes, respectively
all potential Tate classes with the appropriate twists, are spanned
over $D$ by algebraic cycles over $F$.
\item $R$ is fully faithful after scalar extension on morphisms.
\item $R^*\colon\Delta_3(\mathcal B)\to\Delta_3(\mathcal N_F)$
has dense image and every finite-monodromy object of $\mathcal N_F$
is a sum of copies of the unit.
\item For the Betti fiber group $G_F$ of $\mathcal N_F$ one has
$\rho_3(G_F)=\rho_3(M)$, respectively $\rho_3(G_F)=\rho_3(H)$,
and $G_F$ is geometrically connected.
\end{enumerate}
\end{thm}
\begin{proof}
Fullness supplies each invariant as the image of a morphism from
the unit into the appropriate degree summand of a twisted power.
By definition such a morphism is an algebraic cycle modulo numerical
equivalence, projected to that summand. The projectors themselves
are algebraic, so this proves the first assertion.

Conversely use rigidity to write a morphism between realizations
as an invariant vector of $R(X^\vee\otimes Y)$. There is a split
embedding of $X^\vee\otimes Y$ into a finite direct sum of twisted
powers of $h(A_F)$, since duals are furnished by Poincar\'e duality
and the category is generated using sums, tensors and summands.
Under this embedding the invariant is a tuple of classes. Only
weight zero contributes for Hodge structures. In the Tate case a
class fixed after finite extension has weight zero as well. To see
this, spread the variety and extension over a smooth finite type
integral base over $\Z[1/\ell]$ with good reduction after shrinking.
A fixed vector of the generic lisse representation is fixed by the
fundamental group of this normal base, since the generic Galois
group surjects onto it. At a closed point Frobenius acts on
degree $i$ twisted by $r$ with eigenvalues of absolute value
$q^{(i-2r)/2}$ by purity \cite{DelW}. Eigenvalue one forces $i=2r$.
Thus the first condition lifts each coordinate by linear combinations
of algebraic cycles. Applying the splitting and undoing rigidity
lifts the original morphism. Injectivity after scalar extension follows
from the rational Betti embedding of numerical correspondences and
comparison.

By Corollary~\ref{c:subfull} only the finite test remains after
density. Both target groups are connected, so a finite object maps
to a trivial representation. Fullness on finite objects then lifts
a basis of maps from the unit after scalar extension. Equivalently
$\dim_\Q\ch(\one,X)=\dim_D R X$ for finite $X$. The unit-isotypic
summand exhausts $X$ by faithfulness. Conversely, for sums of units
the scalar comparison is the matrix identity. A finite-type group
has only trivial finite representations exactly when its geometric
component group is trivial, since a nontrivial finite quotient has
a nontrivial regular representation. Finally apply the same
dimension and rank argument as in Theorem~\ref{t:mtfive} to the
closed immersion of the target group into the source group after
coefficient extension, identified using comparison.
\end{proof}

\subsection{Separating the two gaps}
Betti classes of cycles on powers of $A_\C$ are already obtained
over $\bar K$. Indeed any given cycle spreads over a connected smooth
parameter variety over $\bar K$ after shrinking. The complex fibers at
the given point and a $\bar K$-point are algebraically equivalent by
the family definition, so have the same cohomology class. Applying
this argument to products identifies the numerical correspondence
spaces by Lieberman's theorem, preserving composition and idempotents.
Write $G$ for the common group. Since algebraic tensors are Hodge
tensors, $H\subset M_{\Q_\ell}\subset G_{\Q_\ell}$ and
\[
 \rho_3(G)-\rho_3(H)
   =\big(\rho_3(G)-\rho_3(M)\big)
      +\big(\rho_3(M)-\rho_3(H)\big).
\]
Both summands are nonnegative integers. The second vanishes exactly
for Mumford--Tate. Vanishing of the first says that $M=G^\circ$.
Together with the common finite test this is the Hodge assertion.
Thus potential Tate on all powers is equivalent to Hodge on all
powers together with Mumford--Tate at the given prime. This implication
pattern is classical, cf.\ \cite{MoonenFive,MilneFive}. Here we obtain
an additive expression in valuation ranks and equivalent character
extension tests. Establishing vanishing in new cases requires further
input.

\begin{proof}[Proof of Theorem~\ref{U}]
Use Theorems~\ref{t:mtfive} and~\ref{t:cyclesfive}, with the modified symmetry on numerical motives described above.
\end{proof}

\section{Arithmetic descent for elliptic realizations}\label{s:kahn}
In Section~\mbox{16.7~\cite{companion2}} the field of definition of the curves was
$\C$. There was still a Galois action because we had split the CM
tori in the \emph{coefficient} field. Over a number field a second
action enters, this time through the field of definition of the
endomorphisms. The two actions can change precisely the same signs
on torus weights. They have different effects on the arrays in the
remaining factor. Keeping track of this difference will give a
finite quotient of the Hodge spectrum, and explicit states on which
the size of the quotient can be measured.

\subsection{From fullness to equivalences}
Let $K\subset\overline\Q\subset\C$ be a number field and $X/K$ a
nonempty product of elliptic curves. Repetitions are allowed for
the moment. We use the numerical Chow--Lefschetz category of
Milne and Kahn in the form of \cite[Definition~4.4, (4.3)--(4.4),
Theorem~3]{KahnCL}. Write $\mathcal L_K(X)$ for its full rigid
tensor subcategory generated by $Lh^1(X)$, closed under sums and
summands, with rational coefficients and the modified symmetry
making ordinary cohomology symmetric monoidal. The same category
is generated by $Lh(X)$. This follows from the Chow--K\"unneth
decomposition of the abelian variety and the tensor description
of its higher cohomology \cite[Corollary~4.1]{KahnCL}.
Its correspondences on powers are Galois-invariant geometric sums
of products of divisor classes, modulo numerical equivalence.
They include transfers of such products. The smaller category
defined using products of divisors over $K$ itself occurs in
\cite[Corollary~4.1]{KahnCL}. We compare them in
Section~3~\cite{series3}.

For a characteristic-zero field $R$ write $\mathcal L_K(X)_R$
for extension of the morphism spaces to $R$ followed by idempotent
completion. The symbol $\mathcal L_{\C}(X_\C)$ always denotes
extension of the ground field of the variety, with coefficients
still rational. We use the full Tannakian subcategories generated
by the following objects in the sense of \cite[\S6]{KahnFull}.
\begin{itemize}
\item $\mathcal B_{\rm Hdg}$ is generated by Betti $H^1(X_\C,\Q)$
with its polarizable Hodge structure.
\item $\mathcal B_{\rm dRB}$ is generated by the triple consisting
of $H^1_{\rm dR}(X/K)$, the rational Betti space, and their period
comparison over $\C$. Morphisms are pairs of maps over $K$ and
$\Q$ compatible with the comparison.
\item $\mathcal B_{\rm Og}$ is generated in $\mathrm{Og}(K)$ by
the de Rham space with its crystalline Frobenius data at almost
all unramified places of good reduction. Morphisms are $K$-linear
and respect the local Frobenius operators away from a finite set.
The category is $\Q$-linear. The evident forgetful functor has
values in $K$-spaces.
\item $\mathcal B_\ell$ is generated by
$H^1_{\mathrm{\acute et}}(X_{\overline\Q},\Q_\ell)$ with the
continuous action of $\operatorname{Gal}(\overline\Q/K)$, for
each prime $\ell$.
\end{itemize}
We use the first three categories over $\Q$ and the fourth over
$\Q_\ell$. In particular, each local Frobenius operator in the
Ogus construction is part of the structure respected by the
morphisms. Forgetting all of them changes the restriction order
on states.

\begin{prop}[The elliptic realization categories]\label{p:kahnreal}
There are tensor equivalences
\begin{align*}
 \mathcal L_\C(X_\C)&\simeq\mathcal B_{\rm Hdg},\\
 \mathcal L_K(X)&\simeq\mathcal B_{\rm dRB},
 &\mathcal L_K(X)&\simeq\mathcal B_{\rm Og},\\
 \mathcal L_K(X)_{\Q_\ell}&\simeq\mathcal B_\ell .
\end{align*}
Each induces a homeomorphism of state spectra in every arity. In
particular, the generated Ogus category has a rational neutral
fiber functor. For every $\ell$ the pullback from
$\Delta_k(\mathcal B_\ell)$ onto $\Delta_k(\mathcal L_K(X))$ is
surjective.
\end{prop}
\begin{proof}
We detail the inputs to the equivalences. The geometric assertion
uses the Hodge theorem for all powers of products of elliptic
curves, due to Imai \cite{ImaiCat}, with the earlier attribution to
Tate recorded in \cite[Introduction]{KahnFull}. The arithmetic
inputs are the fullness theorems and semisimplicity in
\cite[Theorem~1, Proposition~3.2(c)--(d), Proposition~5.1,
Remark~5.2 and \S6]{KahnFull}, including Demarche's contribution
to the Ogus case. The de Rham--Betti case also follows independently
from \cite[Theorem~5.13(i)]{KSVdRB}. We explain how to use the
cycle-class form of these results with descent. In particular it
suffices to invoke generation by divisors geometrically.

Every morphism between tensor words in the realized $H^1$ and its
dual is a class on a power of $X$ after applying duality and
K\"unneth projectors. Indeed a polarization identifies the dual
with $H^1(1)$, and rigidity moves all the source factors to the
target. A word with $d$ remaining factors and twist $j$ is a
summand of $H^d(X^d)(j)$. Classes from the unit vanish unless
$d=2j$. For Hodge structures this follows from weight, and
for de Rham--Betti objects it follows from
\cite[Proposition~4.8 and Theorem~5.13(i)]{KSVdRB}. For the two
Frobenius realizations take a good place away from the exceptional
set, also away from $\ell$ in the \'etale case. An invariant is
fixed by geometric Frobenius in the \'etale convention, or by
the linear iterate of crystalline Frobenius on the twisted
space in the Ogus convention. The Frobenius eigenvalues on an
elliptic curve in degree one have complex modulus $\sqrt{q}$
over a residue field of order $q$ in either cohomology. Indeed
the Frobenius endomorphism satisfies its elliptic characteristic
polynomial and the Hasse bound gives the asserted modulus
\cite[Theorem~7.3]{SutherlandK}.
On the twisted word this gives $q^{d/2-j}$, forcing $d=2j$
for a nonzero fixed vector. We use the linear residue-field
iterate here, retaining the full semilinear structure for
the actual morphisms. The relevant projectors and
pairings already belong to the Lefschetz category. Fullness on
powers gives a linear combination of cycle classes over the
ground field with the indicated coefficients.

For clarity take one algebraic cycle $z$ over $K$ in this
combination. Its complex Betti class is a sum of products of
geometric divisor classes. Representatives of the latter can
be chosen over $\overline\Q$. Indeed only N\'eron--Severi
classes are needed, and the components of the Picard scheme
over $\overline\Q$ acquire no new components over $\C$.
Equivalently one may spread the finitely many line bundles
over a connected smooth base of finite type over $\overline\Q$
and specialize at a closed point. Their first Chern classes
are constant on the connected complex base since each bundle
is on the product with a fixed variety. Choose a finite Galois
extension $K'/K$ defining the resulting sum $b$ of products.
Comparison identifies the classes of $z_{K'}$ and $b$ in
\'etale cohomology. Hence every Galois conjugate of $b$ has
the class of $z_{K'}$ there. The normalized transfer
$[K':K]^{-1}\operatorname{Tr}_{K'/K} b$ has the class of $z$.
Comparison back to Betti and de Rham yields the same equality
in the other underlying vector spaces. Faithfulness of the
forgetful functors suffices for equality of the corresponding
morphisms. This argument is linear in coefficients, including
$\Q_\ell$. Projecting back to the prescribed words gives
fullness with the correspondences of Definition~4.4 of
\cite{KahnCL}. Faithfulness follows from the agreement of
homological and numerical equivalence for these correspondences
\cite[Theorem~3]{KahnCL}.

The realized $H^1$ is semisimple by \cite[Lemma~6.1]{KahnFull}.
Thus the Tannakian category it generates is semisimple, by
\cite[Proposition~3.2(c)]{KahnFull}. Every object in it is a
summand of a finite sum of tensor words. The projector lifts
by fullness, is idempotent by faithfulness and splits in the
source. This proves essential surjectivity. Transporting the
rational Betti fiber functor of the source gives the stated
neutrality. A tensor equivalence and its quasi-inverse identify
the state semirings, including the local maps and evaluations.
Their pullbacks are inverse and continuous for the topology of
pointwise convergence.

Finally let $G_X$ be the rational Betti group of $\mathcal L_K(X)$.
The category $\mathcal L_K(X)_R$ is equivalent to
$\operatorname{Rep}_R((G_X)_R)$. Indeed, by reconstruction
\cite[Theorem~2.11]{DM}, the rational category is
$\operatorname{Rep}_{\Q}(G_X)$. The comodule equations for
equivariant maps are linear equations with coefficients in
$\Q$, so their kernels commute with field extension. Thus
the natural functor after scalar extension is fully faithful.
The extended representation on $H^1$ is faithful and tensor
generates. Its group is reductive with possibly finitely many
components, so subquotients of tensor words split. The
completion under summands gives essential surjectivity.
Proposition~\mbox{16.4~\cite{companion2}} now applies to the extended Betti
functor with $R=\Q_\ell$. Semisimplicity on both sides makes
invariance under inclusions automatic, proving the surjection.
\end{proof}

The field of an actual realization with enlarged coefficients
requires a separate check. For instance the de Rham--Betti
category with spaces over $K$ and $R$ inside $\overline\Q$ has
endomorphism field $K\cap R$ on the unit
\cite[Definition~2.1]{KSVdRB}. Ordinary extension of coefficients
in a rational tensor category has endomorphism field $R$ on the
unit. This difference explains the ground field in the following
consequence.

\begin{cor}[Geometric de Rham--Betti coefficients]\label{c:kahnksv}
Let $\Q\subset R\subset\overline\Q$ contain at most one of the
distinct CM fields of the elliptic factors. For $X_{\overline\Q}$
take the de Rham--Betti object with spaces over $\overline\Q$
and $R$, respectively. Its generated category is equivalent to
$\mathcal L_\C(X_\C)_R$.
\end{cor}
\begin{proof}
By \cite[Theorem~5.13(ii) and Proposition~4.8]{KSVdRB} the
corresponding de Rham--Betti group is reductive and the
realization on the generated category of Andr\'e motives is
full. All motivated classes on powers are Hodge after Betti
realization, and all Hodge classes there are products of
divisor classes and their linear combinations. Such divisors
can be represented over $\overline\Q$ by the specialization
argument above. Thus the spaces of motivated correspondences
over $\overline\Q$ agree under Betti realization with the
geometric Lefschetz spaces, and this remains true after tensoring
with $R$ and taking corners by idempotents. Splitting projectors
as in Proposition~\ref{p:kahnreal} proves the equivalence.
\end{proof}

\subsection{The two actions on the spectral parameters}
From now on take the factors of $X$ pairwise nonisogenous over
$\overline\Q$. As in Section~\mbox{16.7~\cite{companion2}},
index the $r$ non-CM factors by $a$ and the $s$ CM factors by
$b$. Let $D_b$ be the CM field of the latter factor, oriented by
its action on holomorphic differentials. Take their compositum
$D$, with $D=\Q$ if $s=0$, and put
\[
 \Gamma_D=\operatorname{Gal}(D/\Q),\qquad
 W_k=\R^k/\R(1,\ldots,1).
\]
Let $\chi_b$ on $\Gamma_D$ be $+1$ on the elements fixing
$D_b$ pointwise and $-1$ on the remaining elements. The group
\[
 H=\operatorname{Gal}(KD/K)\ \subseteq\ \Gamma_D
\]
acts through restriction to $D$. For any coefficient field $R$
of characteristic zero choose an embedding $D\hookrightarrow\bar R$,
put $D_R=R D\subset\bar R$ and set
$\Gamma_R=\operatorname{Gal}(D_R/R)\subseteq\Gamma_D$.
Thus $D_R$ is one splitting field inside $\bar R$. In particular
one can have $D_{\Q_\ell}=\Q_\ell$. Put $B=\mathrm{SL}_2^r$,
with the trivial group allowed, and form
\[
 Y_{k,R}=D_{k,D_R}(B)\times W_k\times W_k^s .
\]
For $r=0$ the first factor is the ordinary spectrum
$\mathcal D_k(D_R)$. For any $r$, the action we need is
\begin{equation}\label{eq:kahnact}
 (\sigma,h)(F,v,(w^b)_b)
 =\bigl(\sigma F,v,(\chi_b(\sigma)\chi_b(h) w^b)_b\bigr),
 \qquad (\sigma,h)\in\Gamma_R\times H .
\end{equation}
Here $\sigma F$ is conjugation of coefficients in both the state
and the representation, with the convention of
Theorem~\mbox{16.5~\cite{companion2}}. The two finite groups commute even
when their images in $\Gamma_D$ intersect.

\begin{thm}[Arithmetic and geometric quotients]\label{t:kahnformula}
For every $k\ge2$ there are homeomorphisms
\begin{align*}
 \Delta_k(\mathcal L_\C(X_\C)_R)&\simeq Y_{k,R}/\Gamma_R,\\
 \Delta_k(\mathcal L_K(X)_R)&\simeq Y_{k,R}/(\Gamma_R\times H).
\end{align*}
Pullback along geometric base change is the further quotient by
$H$. At three sites one may replace $D_{3,D_R}(B)$ by
$\mathcal D_3(D_R)\times(\R_{\ge0}^3)^r$, with conjugation on
the ordinary character alone. At $R=\Q$ the two spectra are
those of $\mathcal B_{\rm Hdg}$ and either $\mathcal B_{\rm dRB}$
or $\mathcal B_{\rm Og}$, respectively. At $R=\Q_\ell$ the
second is the spectrum of $\mathcal B_\ell$.
\end{thm}
\begin{proof}
First compute the connected group and its component action.
The geometric endomorphism algebra is
$\Q^r\times\prod_b D_b$ because there are no geometric
homomorphisms between distinct factors. For a CM factor the field
of definition of all its endomorphisms is $K D_b$
\cite[Example~1]{KahnCL}. Indeed differentiation on the tangent
line identifies its endomorphism field with an embedded copy of
$D_b$ in $\overline\Q$. A nonzero endomorphism is an isogeny and
has nonzero differential in characteristic zero. This description
is Galois equivariant, proving the assertion. Thus $KD$ is the
smallest common field of definition. By
\cite[Theorem~5(b) and (0.1)]{KahnCL} the rational Betti group
fits in an exact sequence
\[
 1\longrightarrow U\longrightarrow G_X\longrightarrow H
   \longrightarrow 1 .
\]
Here $U$ centralizes the geometric endomorphism algebra and
preserves the polarization up to one common multiplier. On
non-CM factors it permits every invertible two-by-two matrix
with the specified determinant. On CM factors the centralizer
acts by field multiplication with the specified norm. Indeed
each CM plane is one-dimensional over $D_b$, and on a plane
the multiplier of a nonzero alternating form is the determinant.
A square root of the common multiplier over an algebraic closure
therefore gives the surjective central isogeny
\[
 B\times\prod_b
   \ker(\operatorname{Res}_{D_b/\Q}\mathbb G_m
                        \xrightarrow{\mathrm{Nm}}\mathbb G_m)
   \times\mathbb G_m \longrightarrow U
\]
of Theorem~\mbox{16.8~\cite{companion2}}. Its kernel consists of the
simultaneous scalar signs. This proves connectedness of $U$
and identifies it with the geometric Betti group. The inclusion
$U\to G_X$ gives the base change functor since both representations
on the generating cohomology are identified by the chosen Betti
comparison.

To compute conjugation by a component one can use the action on
geometric endomorphisms. The component quotient in Kahn's sequence
is the image of Galois on that algebra
\cite[\S5.5]{KahnCL}. Concretely, after extending Betti coefficients
to $\Q_\ell$, Proposition~\ref{p:kahnreal} identifies $G_X$
with the algebraic monodromy group. Its dense Galois subgroup
acts on geometric endomorphisms by the usual Galois action,
by functoriality of \'etale cohomology. Its finite image there
is precisely $H$. The kernel contains $U$, hence equals $U$ by
the component count. This also verifies the action after any
algebraically closed coefficient extension since the algebra and
its normalizer in the Betti representation are rational. In
particular, every component preserves each factor plane, and on a
CM plane it interchanges the two eigenlines exactly when
$\chi_b(h)=-1$. On the connected cover the resulting automorphism
fixes common scalars and acts by inversion on precisely those
norm-one tori. On each $\mathrm{SL}_2$ factor the conjugation
is inner over the algebraic closure, since multiplying an
invertible matrix by a scalar can make its determinant one.
An inner twist gives an isomorphic state. No choice of a
homomorphic section of the component sequence is required.

Over $\bar R$ apply Proposition~\mbox{8.3~\cite{companion2}} to the component
sequence, Proposition~\mbox{8.1~\cite{companion2}} to the cover and
\mbox{(8.5)~\cite{companion2}} to the split tori. The geometric parameters
are $D_{k,\bar R}(B)\times W_k\times W_k^s$. The component
action is the $H$-part of \eqref{eq:kahnact}. The first potential
$v$ prices the common scalar, and each $w^b$ prices the two
opposite CM weights using the orientation of
Section~\mbox{16.7~\cite{companion2}}. Under coefficient Galois automorphisms
the split group $B$ is defined over $\Q$ and each CM orientation
changes by the corresponding sign. This gives the stated
coefficient action. These identifications commute with restriction
and inflation since they were obtained by evaluating on the
corresponding states. In particular, geometric base change induces
the component quotient.

It remains to descend the coefficients. The subgroup
$\operatorname{Gal}(\bar R/D_R)$ acts only on the first factor.
Its quotient there is $D_{k,D_R}(B)$ by
Theorem~\mbox{16.5~\cite{companion2}}. The orbit map is open since saturations
of open sets are unions of translates, so its product with the
identity on the potentials is a quotient map. The residual finite
quotients by $\Gamma_R$ and $H$ commute, proving both topological
claims by the same theorem. For $k=3$ apply
Proposition~\mbox{8.4~\cite{companion2}} over $\bar R$ before descending.
The arms are read from even wires defined over $\Q$ and only
the ordinary character changes under conjugation. Finally apply
Proposition~\ref{p:kahnreal} to the indicated specializations.
\end{proof}

For example, if $K\cap D=\Q$ and $R=\Q$, then $H=\Gamma_D$.
The product action permits independent conjugation of the first
factor and sign changes on $W_k^s$. Descent of the first factor
gives the simpler arithmetic space
\[
 D_{k,\Q}(B)\times W_k\times(W_k^s/\Gamma_D).
\]
This separates the coefficient field from the signs while retaining
all dependencies among the CM fields. For general $K$ such
separation can fail. A pointwise computation measures the failure.

\subsection{Exact fibers and a four-site test}
For $F\in D_{k,D_R}(B)$ let $\Gamma_{R,F}\le\Gamma_R$ be the
stabilizer of $F$. For $w=(w^b)_b$ put
$\Gamma_w=\bigcap_{b:\,w^b\ne0}\ker\chi_b\le\Gamma_D$,
with empty intersection $\Gamma_D$. Denote the map from the
geometric to the arithmetic spectrum by $\pi_R$.

\begin{prop}[Fiber formula]\label{p:kahnfiber}
The number of geometric points above the arithmetic class of
$(F,v,w)$ is
\[
 [H:H\cap(\Gamma_{R,F}\Gamma_w)].
\]
In particular $\pi_\Q$ is a homeomorphism at two sites. At three
sites $\pi_\Q$ is injective exactly when $H$ acts trivially on
$\mathcal D_3(D)$.
\end{prop}
\begin{proof}
An $h\in H$ fixes the geometric orbit precisely when some
$\sigma\in\Gamma_R$ fixes $F$ and gives the same signs as $h$ on
the nonzero potentials. This says
$h\in\Gamma_{R,F}\Gamma_w$. The product is a subgroup because
$\Gamma_D$ is abelian. Orbit--stabilizer gives the index.

At two sites the split group $B$ over $\bar R$ has positive
evaluations of the representation ring as its characters by
Proposition~\mbox{5.3~\cite{companion2}}. All simple labels, their formal characters
and the torus are defined over $\Q$. Hence conjugation fixes every
point, also after descent to $D_R$. For $R=\Q$ this gives
$\Gamma_{\Q,F}=\Gamma_D$ and every orbit is a singleton. The
quotient topology proves the assertion. At three sites the arms
are fixed and the only remaining action on $F$ is the one on
$\mathcal D_3(D)$. If it is trivial on $H$, the index is one.
Conversely choose every CM potential nonzero. Then $\Gamma_w=1$
because the CM fields generate $D$. If some $h\in H$ moves an
ordinary character, the index for that character is greater than
one.
\end{proof}

The two-site conclusion has a useful qualification. If $H\ne1$,
geometric base change on the categories is not full. For some CM
factor the geometric endomorphism algebra is $D_b$ and the
arithmetic one is $\Q$. The quotient on two-site spectra cannot
detect this loss. With at least one non-CM factor, four sites
give enough room to record an arbitrary subfield of the splitting
field by a cross-ratio. The argument uses only a flattening rank
as its ordinary character.

\begin{thm}[Realization of every component stabilizer]\label{t:kahnsharp}
Assume $r\ge1$ and $k\ge4$. For each subgroup $J\le H$ there
exists a geometric rational-coefficient character whose stabilizer
under $H$ is exactly $J$. In particular the sizes of the fibers of
$\pi_\Q$ are precisely the indices $[H:J]$. The largest is
$[KD:K]$. The characters realizing all these indices may be
chosen with the same ordinary restriction and the same nonzero
CM potentials.
\end{thm}
\begin{proof}
Take $\lambda\in D^J$ generating $D^J$ over $\Q$, different from
$0,1$. Such an element exists by the primitive element theorem and
translation by a rational constant. Its stabilizer in $\Gamma_D$
is $J$. First construct a character for one copy of $\mathrm{SL}_2$
over $D$. Write $[ij]$ for the determinant of the two covectors
at sites $i,j$ written as rows in the standard basis. The
invariant tensors
\[
 U=[12][34],\qquad V=[13][24],\qquad C_c=U-cV
\]
are viewed as multilinear functions of four covectors, so they
belong to the tensor product of four standard planes. Use
trivial lines elsewhere. At the four sites choose first rows
\[
 (1,0),\quad (0,1),\quad (1,1),\quad (1,1-\lambda).
\]
If the rows are denoted by $\ell_i$, direct substitution gives
$U(\ell)=-\lambda$ and $V(\ell)=-1$. Thus $C_c(\ell)=c-\lambda$.
Complete the rows to matrices $g_i$ of determinant one over
$D^J$, for example by using $(0,1)$ when the first entry is
one and $(-1,0)$ at the second site.

On each representation apply $g_i$ before taking the standard
diagonal weight decomposition. Give the first four sites weight
parameter $u>\frac12\log 15$ and the remaining sites parameter
zero. Use the flattening rank for the first site against the
others. Proposition~\mbox{3.1~\cite{companion3}} gives a character $F_\lambda$.
Indeed intertwiners commute with each $g_i$ and preserve the
torus weights, the weights add on tensor products, and rank is
a monotone character by the direct sum and Kronecker product
formulas for matrices. The weights on a standard plane are $1$
on the first coordinate and $-1$ on the second. If $c\ne\lambda$
the block of weight $(1,1,1,1)$ is a nonzero scalar. If
$c=\lambda$ it vanishes, and the other fifteen possible blocks
have weight sum at most two. The maximum and sum bounds in
Lemma~\mbox{4.1~\cite{series1}}, applied with these filtrations, yield
\[
 F_\lambda(C_\lambda)\le15 e^{2u}<e^{4u}
      \le F_\lambda(C_c)\qquad(c\ne\lambda).
\]
Every automorphism in $J$ fixes the construction since ranks
are unchanged by conjugation and the chosen matrices have entries
in $D^J$. Conversely, for $\sigma\notin J$ the state
$\sigma^{-1} C_\lambda=C_{\sigma^{-1}\lambda}$ proves
$\sigma F_\lambda\ne F_\lambda$. This proves exactness of the
stabilizer.

Pull back to $B$ by restricting representations to the selected
factor. The same stabilizer calculation holds, since all the
test states inflate through the projection to that factor.
Fix $v$ and any tuple of nonzero $w^b$. Then $\Gamma_w=1$ and
Proposition~\ref{p:kahnfiber} gives stabilizer $H\cap J=J$.
The ordinary character remains the chosen cut rank throughout.
The upper bound on all fiber sizes follows from the finite
quotient in Theorem~\ref{t:kahnformula}.
\end{proof}

This calculation concerns the distinction between two categories
whose fullness properties are already known. It neither requires
a conjectural equality of periods nor deduces one from the spectral
comparison. The arithmetic component group can be read on a finite
collection of spectral fibers in the mixed family. To see the same
descent issue directly on cycles we turn to the algebra of transferred
intersections.

\begin{proof}[Proof of Theorem~\ref{V}]
At $R=\Q$ use Theorem~\ref{t:kahnformula}, Proposition~\ref{p:kahnfiber} and Theorem~\ref{t:kahnsharp}.
\end{proof}

\section{Two sites with a prescribed commutant}\label{s:vi}
The preceding examples show how the finite action can be
invisible at two sites. For the comparison of realization
groups we can first work with the smaller datum of a rank.
The two-site test of Theorem~\ref{t:subdetect} sees the rank of an
inclusion. A proper subgroup can have full rank, even inside a
simple group. For the groups attached to $H^1$ of an abelian variety
one has an additional measurement, the algebra of endomorphisms
of the defining representation. We first explain exactly what this
measurement buys. We then determine which components can be seen in
the fibers of a two-site map.

\subsection{Using the endomorphism algebra}
For a subgroup $B\subseteq\mathrm{GL}(V)$ write
$E_B(V)=\operatorname{End}_B(V)$ for its full commuting algebra,
including the noninvertible endomorphisms. Here and below the
inclusion is an inclusion of algebraic groups. Scalar extension
commutes with forming $E_B(V)$, since invariance in
$V^\vee\otimes V$ is the kernel of the difference of the coaction
and the trivial coaction.

\begin{thm}[Two sites and Zarhin's lemma]\label{t:vizrank}
Let $L/K$ be an extension of fields of characteristic zero, let
$U\subseteq\mathrm{GL}(V)$ over $K$ and $I\subseteq U_L$ be closed
with reductive identity components, and suppose
\[
 E_{I^\circ}(V_L)=E_{U^\circ}(V)\otimes_K L.
\]
Then the following are equivalent.
\begin{enumerate}
\item $D_{2,L}(I)\longrightarrow D_{2,K}(U)$ has dense image.
\item This map is surjective.
\item $\rho_2(I)=\rho_2(U)$.
\item $I^\circ=(U^\circ)_L$.
\item $D_{k,L}(I)\longrightarrow D_{k,K}(U)$ is surjective for
every $k\geq 2$.
\end{enumerate}
If the conditions fail, for every such $k$ there is an open set
missed by the map which meets every ordinary fiber of the target.
\end{thm}
\begin{proof}
Theorem~\ref{t:subdetect} identifies the first two conditions with
equality of absolute ranks. This is the third condition by
Theorem~\ref{t:subval}. Extend to an algebraic closure of $L$. The
two connected groups act faithfully on the same space, with equal
commuting algebras by the kernel calculation. Their ranks are equal.
These are precisely the hypotheses of the key lemma of Zarhin
\cite[\S5]{ZarhinVI}, in the form recalled in
\cite[Lemma~3.2.3]{TangVI}. We include a proof of the
lemma in this setting.

Call the connected groups $B\subseteq C$ and choose a maximal torus
$T$ of $B$, also maximal in $C$ by equality of ranks. Put
$L_B=\Z\Phi(B,T)$ inside $X^*(T)$. Group the weight spaces of the
faithful module according to their cosets modulo $L_B$. Each such
sum is $B$-stable. Indeed its Lie algebra preserves the sum since
root operators shift by roots of $B$, and the stabilizer in $B$ of
the sum consequently has full dimension and equals $B$ by
connectedness in characteristic zero. The projections onto these sums
belong to the commuting algebra of $B$, hence to that of $C$. Each
root operator of $C$ acts nontrivially somewhere by faithfulness.
It must take some weight vector to a nonzero vector in the same
coset, so every root of $C$ belongs to $L_B$.

For completeness, $\Phi(B,T)$ is a closed subsystem of $\Phi(C,T)$.
The root spaces for roots of $B$ agree with those in $C$ by dimension
one, and the bracket of two such spaces spans the space at their sum
when that sum is a root. These facts and the root-string property
are the usual characteristic-zero root theory
\cite[\S21]{MilneAG}, \cite[\S\S8--9]{HumphreysVI}. Write a root $\alpha$ of $C$
as a sum of a minimal number of roots of $B$, allowing both signs.
For a Weyl-invariant positive definite inner product, one summand
$\beta$ satisfies $(\alpha,\beta)>0$. If $\alpha\ne\beta$ then
$\alpha-\beta$ is a root by the root-string property and reducedness.
Its expression is shorter, so induction puts it in $\Phi(B,T)$.
Closedness puts $\alpha$ there too. Thus the groups have equal
root spaces and common torus, hence the same dimension. This gives
equality of the two connected
subgroups. Equality of the defining ideals descends by faithful
flatness, proving the fourth condition. That condition implies the
fifth by Theorem~\ref{t:subdetect}, and the fifth implies the second.
The missed open set follows from the same theorem at each arity.
\end{proof}

The implication from rank and commutant to group equality belongs
to Zarhin. Its use with Faltings's theorem in the Mumford--Tate
problem is also classical. See
\cite[4.2.5--4.2.5.1]{VasiuVI} and \cite[\S3.2]{TangVI}.
The point here is that a character extension problem at just two
sites supplies the rank hypothesis. The commutants must be taken
for the connected groups. Passing to the full group too early can
reduce the algebra by an action of the components.

\subsection{The sizes of the geometric fibers}
For the rest of this section work over a common algebraically closed
field $P$ of characteristic zero. Let $J$ have reductive identity
component $B$, let $T$ be a maximal torus of $B$, and put
\[
 \mathfrak a_T=\ch_{\rm Ab}(X^*(T),\R),\qquad
 \widetilde W_J=N_J(T)/C_J(T),\qquad
 \Omega_J=\operatorname{im}\bigl(J/B\longrightarrow
                      \operatorname{Out}(B)\bigr).
\]
Here the last action is induced by conjugation, modulo inner
automorphisms of $B$. We use geometric points for the finite groups.
For $B$ itself we write $W_B=\widetilde W_B$. Including the action on
the connected center of $B$ in the definition of $\Omega_J$ is
essential, even when $B$ is a torus.

\begin{thm}[Geometric fibers and outer actions]\label{t:vifinite}
There is an exact sequence and a homeomorphism
\[
 1\longrightarrow W_B\longrightarrow\widetilde W_J
   \longrightarrow\Omega_J\longrightarrow1,\qquad
 D_{2,P}(J)\simeq\mathfrak a_T/\widetilde W_J .
\]
Let $I\subseteq J$ be closed with reductive identity component and
of the same rank. Choose $T$ in $I^\circ$. The points above $[x]$
under $D_{2,P}(I)\to D_{2,P}(J)$ are indexed by
\[
 \widetilde W_I\backslash \widetilde W_J/
                    \operatorname{Stab}_{\widetilde W_J}(x).
\]
Their maximum number is $[\widetilde W_J:\widetilde W_I]$, attained
on a dense open set. When $I$ is connected this map is bijective
exactly when $I=B$ and $\Omega_J=1$. When $I^\circ=B$, the maximum
fiber size is $[\Omega_J:\Omega_I]$ at \emph{every} arity $k\geq2$.
\end{thm}
\begin{proof}
Conjugacy of maximal tori in $B$ gives $J=B N_J(T)$. Consider the
surjection from $N_J(T)$ to $\Omega_J$. An element of $C_J(T)$
acts on $B$ by an automorphism fixing $T$ pointwise. It preserves
each root subgroup and hence a Borel containing $T$. The induced
based root datum automorphism is trivial, so the automorphism is
inner by the description using pinnings
\cite[Theorem~23.46 and Corollary~23.47]{MilneAG}. This also holds
for a torus, where the automorphism is the identity. Conversely,
if $n\in N_J(T)$ acts by conjugation by $b\in B$, then $b$ also
normalizes $T$ and $b^{-1}n$ centralizes $B$. Thus the kernel is
$N_B(T)C_J(T)$. Quotienting by $C_J(T)$ gives the exact sequence,
since $N_B(T)\cap C_J(T)=T$. In particular the extended group is
finite and its action on $\mathfrak a_T$ is faithful by definition
and the fact that the character lattice separates torus maps.

Proposition~\mbox{5.3~\cite{companion2}} writes a character on $B$ as a positive
evaluation of the weights of an image. Twisting a representation by
a representative in $N_J(T)$ transports all its weights by the
induced lattice automorphism. Thus the component action on
$\mathfrak a_T/W_B$ is exactly the action induced by this normalizer.
Proposition~\mbox{8.3~\cite{companion2}} gives the asserted homeomorphism with
the quotient topology. For the inclusion of equal rank the chosen
torus is maximal in both groups. The image space of a two-site arrow
keeps the same $T$-weights when the action is restricted to $I$, so
the map is the orbit projection for
$\widetilde W_I\subseteq\widetilde W_J$. The orbit through $x$ is
the set of cosets $w\operatorname{Stab}(x)$, and passing to
$\widetilde W_I$-orbits gives the double cosets in the statement.
The number is bounded by the index. Outside the finitely many
proper fixed subspaces of the nonidentity elements the stabilizer
is trivial. This invariant dense open subset has dense open image
in the quotient and gives equality.

If $I$ is connected it lies in $B$. The map factors through
$D_{2,P}(B)$ and the first factor is surjective by equal rank.
Bijectivity of the composite forces bijectivity of the first factor,
so $I=B$ by Proposition~\ref{p:subtwo}. The index then gives the
remaining condition in both directions.

Finally suppose $I^\circ=B$. In any arity inner twists act trivially
on states, by simultaneous isomorphisms on the legs. By
Proposition~\mbox{8.3~\cite{companion2}} our map is therefore the projection
\[
 D_{k,P}(B)/\Omega_I\longrightarrow D_{k,P}(B)/\Omega_J .
\]
Every fiber has at most $[\Omega_J:\Omega_I]$ points. At two sites
the class modulo $W_B$ of a vector with trivial $\widetilde W_J$-stabilizer
has trivial $\Omega_J$-stabilizer. To produce such a character at $k$
sites, group the last $k-1$ legs into one and apply that two-site
character. Grouping preserves local restrictions, the unit and
products by tensor functoriality and symmetry. For a direct sum, the
grouped last leg has mixed summands in addition to the two pure
summands. The tensor has zero coordinates on the mixed summands, so
projection onto the pure ones and inclusion give mutual restrictions.
Thus the resulting character is additive. This construction is
equivariant for twists and injective on characters, since a two-site
state can be padded by $k-2$ units before grouping. Hence the lifted
character still has trivial stabilizer and its orbit realizes the
index.
\end{proof}

A component acting by inner automorphisms has now disappeared at
every arity. Recovering it requires data other than the multiplicity
of a spectral fiber. For a tensor generator with the same commutant
on both sides there is a particularly small supply of such data.

\section{Finite components and integral degrees of tensors}\label{s:vilattice}
We stay over $P$ and suppose that $J\subseteq\mathrm{GL}(V)$ is
faithfully represented, $B=J^\circ$ is reductive and
\[
 E=E_B(V)=E_J(V).
\]
The equalities concern actual endomorphisms of $V$. They imply that
every isotypic projector for $B$ commutes with all of $J$.
The key distinction in what follows is between a lattice and its
rational span. The latter loses precisely the index that will enter
the finite condition.

\subsection{Central characters of a fixed generator}
Write $V=\bigoplus_{i=1}^s V_i$ for the nonzero $B$-isotypic
summands. The algebra $E$ is a product of matrix algebras on
multiplicity spaces, so
\[
 S=Z(E)^\times\simeq(\mathbf G_m)^s
\]
acts by arbitrary independent scalars on the $V_i$. The $V_i$
are $J$-stable and $S$ centralizes $J$. In a tensor word $W$ on
the letters $V_i,V_i^\vee$, its degree $a(W)\in\Z^s$ counts the
occurrences of $V_i$ minus those of $V_i^\vee$ in coordinate $i$.
This is the character of $S$ on the entire word. Allow the empty
word. For $D=B,J$ define
\[
 \Lambda_D=\{a(W)\mid W^D\ne0\}\subseteq\Z^s.
\]
The interpretation of central characters through tensor gradings
goes back to Saavedra Rivano \cite{SaavedraVI} and Deligne--Milne
\cite[\S5]{DM}. Milne \cite[2.1--2.4]{MilneCentVI} describes the
universal group using all simple objects. We need an integral
presentation using a single generator and a comparison of two groups
acting on that generator.

\begin{prop}[The central part of the component group]\label{p:vilattice}
Each $\Lambda_D$ is a subgroup, and there are canonical identifications
and an exact sequence
\begin{align*}
 \Z^s/\Lambda_D&\simeq X^*(Z(D)),\\
 \Lambda_B/\Lambda_J&\simeq X^*(Z(J)/Z(B)),\\
 1\longrightarrow Z(J)/Z(B)&\longrightarrow\pi_0(J)
           \longrightarrow\Omega_J\longrightarrow1 .
\end{align*}
The kernel in the last line is central. In particular
\[
 |\pi_0(J)|=|\Omega_J|\,[\Lambda_B:\Lambda_J].
\]
\end{prop}
\begin{proof}
A tensor product of nonzero invariant vectors is nonzero and invariant,
which adds degrees. A trivial line generated by an invariant admits
an equivariant retraction by complete reducibility, which supplies a
nonzero invariant in the dual word. This negates the degree. For $J$
complete reducibility follows by averaging a $B$-equivariant retraction
over the components, with division by their number allowed in $P$.
Together with the empty word this proves the subgroup assertion.

Every element of $C_J(B)$ belongs to $E^\times$. As an element of
$J$ it commutes with $E=E_J(V)$, so it belongs to $S$. Conversely
all of $S$ commutes with $J$. Hence
\[
 C_J(B)=J\cap S=Z(J),\qquad Z(B)=B\cap S.
\]
The kernel of conjugation modulo inner automorphisms on $B$ consists
of the classes of elements $bc$ with $b\in B$ and $c\in C_J(B)$.
This proves the central exact sequence, including the inclusion
$Z(B)\subseteq Z(J)$ required to form the quotient.

We claim that the common kernel in $S$ of the characters in
$\Lambda_D$ is $S\cap D$. The latter fixes the invariant vectors
in the definition, proving one inclusion. Conversely an element $z$
in the common kernel fixes all invariants in every mixed word on
$V,V^\vee$, since the expansion into words on the summands is
$D$-stable. We spell out the stabilizer argument. By Chevalley's
theorem \cite[Theorem~4.27]{MilneAG}, $D$ is the stabilizer of a
subspace $L$ in a rational $\mathrm{GL}(V)$-module $Y$. Such a
module is a subquotient of a finite sum of mixed words by
\cite[Proposition~2.20]{DM}. It is a direct summand by complete
reducibility for $\mathrm{GL}(V)$. A $D$-equivariant projector
$Y\to L\subseteq Y$ exists by complete reducibility for $D$.
Extend it by zero on the complement of $Y$. As an endomorphism of
the sum of words it is a tuple of $D$-invariant mixed tensors.
Thus $z$ fixes the projector under conjugation and preserves its
image $L$, proving $z\in D$.

For a subgroup $\Lambda\subseteq\Z^s$, the common kernel of its
characters in $S$ has character group $\Z^s/\Lambda$. Indeed Smith
normal form changes coordinates so the equations are
$z_i^{d_i}=1$ for the nonzero diagonal entries $d_i$, leaving the
remaining coordinates free. This also proves that no torsion is
lost by using points over $P$. The claim gives the first
identification, with quotient map given by restriction. The
characters on $Z(J)$ trivial on $Z(B)$ are precisely the characters
of the quotient, so the kernel of
$\Z^s/\Lambda_J\to\Z^s/\Lambda_B$ gives the second identification.
The quotient $Z(J)/Z(B)$ embeds in a finite group, and the same
normal form identifies its order with that of its character group.
This gives the order formula.
\end{proof}

We can now replace the condition on all finite objects in
Theorem~\ref{t:cyclesfive} by a bounded number of individual tests.
The bound counts vectors tested, and the lengths of the tensor words
supporting them are a separate issue.

\begin{cor}[One vector per lattice generator]\label{c:vivectors}
Let $I\subseteq J$ be connected reductive and suppose
$E_I(V)=E_J(V)$. Decompose $V$ into $I$-isotypic summands and
define $\Lambda_I$ using these summands. Choose a $\Z$-basis
$a_1,\ldots,a_r$ of $\Lambda_I$ and, for each $a_j$, one nonzero
$I$-fixed vector $u_j$ in a word of that degree. Then $I=J$ if and
only if both conditions hold.
\begin{enumerate}
\item $D_{2,P}(I)\to D_{2,P}(J)$ is bijective.
\item Every $u_j$ is fixed by $J$.
\end{enumerate}
Here $r=s-\dim Z(I)$. If $I$ contains the homotheties, then
$r\le s-1$ and every word carrying an invariant has equally many
primal and dual letters.
\end{cor}
\begin{proof}
Equality implies both conditions. Conversely bijectivity gives equal
rank and then $I=B$ and $\Omega_J=1$ by
Theorem~\ref{t:vifinite}. By Proposition~\ref{p:vilattice} the
vectors exist, and the second condition gives
$a_j\in\Lambda_J$ for every basis element. Since $\Lambda_J$ is a
subgroup contained in $\Lambda_I$, this forces equality. The order
formula gives $\pi_0(J)=1$, as desired. The rank formula follows by
taking free ranks in the character presentation for $I$, which is
also valid for $I$ by itself. Homotheties contribute a central torus
of dimension one and act by the sum of the coordinates of the degree
as an exponent. On a nonzero invariant this exponent must vanish.
\end{proof}

In the presence of the first condition, $J=I Z(J)$, so on the whole
$I$-fixed space of a word the remaining action is scalar. This
explains why one arbitrary nonzero vector suffices even in a large
invariant space. If the central characters of $I$ are known,
$\Lambda_I$ is the kernel of their map from $\Z^s$, a calculation
which must retain any finite orders. One can then search through words
of each required degree until finding an invariant, provided invariant
spaces can be computed. The proposition guarantees termination of this
search. It gives no algorithm for certifying algebraicity of a class.

\begin{ex}[Unbounded first separating degree]\label{ex:vilength}
Take $b,n\ge2$, a primitive $n$th root $\zeta\in P$, and the
following groups on $P^3$,
\[
 B=\{\operatorname{diag}(x,xt,xt^b)\mid x,t\in P^\times\},
 \qquad J=B\langle\operatorname{diag}(1,1,\zeta)\rangle .
\]
The first two entries recover $x,t$, so the finite factor meets $B$
trivially. The weights are distinct, the commuting algebras are both
diagonal, and $\Omega_J=1$ because $J$ is abelian. The map from
$B$ to $J$ on spectra is bijective at every arity by
Proposition~\mbox{8.3~\cite{companion2}}. The equations for a $B$-invariant are
$a_1+a_2+a_3=0$ and $a_2+ba_3=0$, and $J$ additionally requires
$n\mid a_3$. Thus
\[
 \Lambda_B=\Z(b-1,-b,1),\qquad \Lambda_J=n\Lambda_B .
\]
Any separating word has length at least the sum of the absolute
values of its degree coordinates, hence at least $2b$. The word
$V_1^{\otimes(b-1)}\otimes(V_2^\vee)^{\otimes b}\otimes V_3$
attains the bound. Decomposing a mixed word into these one-dimensional
summands proves the same lower bound without prescribing the summands.
Even fixing the dimension and the index leaves the minimal length
unbounded in this group-theoretic setting.
\end{ex}

\section{Two-site criteria for abelian varieties}\label{s:viarithmetic}
Return to Section~\ref{s:appfive}. Let $A$ have positive dimension
over a finitely generated $K\subset\C$, fix $\bar K\subset\C$,
and fix a prime $\ell$. We use $V=H^1_B(A_\C,\Q)$,
$V_\ell=H^1_{\rm \acute et}(A_{\bar K},\Q_\ell)$ and comparison.
As before, $H$ is the connected $\ell$-adic monodromy group, $M$
the Mumford--Tate group including homotheties and $G$ the Betti
fiber group for the category generated by $h^1$ of $A$ in rational
numerical motives with modified symmetry. The identification of the
categories over $\bar K$ and $\C$ on this generator and the closed
inclusions
\[
 H\subseteq M_{\Q_\ell}\subseteq G^\circ_{\Q_\ell}
              \subseteq G_{\Q_\ell}\subseteq\mathrm{GL}(V_\ell)
\]
are those of Section~\ref{s:appfive}. The two outer terms of the
following chain of commutants can be computed independently.

\begin{lem}[The common commutant]\label{l:vizcentral}
Put $E_A=(\operatorname{End}_{\bar K}(A_{\bar K})\otimes_\Z\Q)^{\rm op}$,
acting by pullback on $V$. Then
\[
 E_G(V)=E_{G^\circ}(V)=E_M(V)=E_A,\qquad
 E_H(V_\ell)=E_A\otimes_\Q\Q_\ell .
\]
\end{lem}
\begin{proof}
Choose a finite extension $K'/K$ in $\bar K$ defining a basis of the
rational geometric endomorphism algebra. There is such a finite basis
since endomorphisms act faithfully on rational Betti homology, as
one sees by lifting the complex torus maps to their universal covers.
Enlarge $K'$ to put its Galois image in $H$. Indeed the inverse image
of $H$ under the representation is a closed subgroup of finite index,
hence open. The closure of the restricted image is then exactly $H$.
The full closure is a finite union of translates of the restricted
closure, forcing equal dimension, and $H$ is connected.

Apply the isogeny theorem of Faltings
\cite{FaltingsFive} in its finitely generated characteristic-zero form
\cite[Theorem~2.2.7]{MoonenFive} over $K'$. On the rational Tate
module its commuting algebra is the geometric endomorphism algebra
tensored with $\Q_\ell$. Dualizing to $V_\ell$ takes the opposite
algebra. Commuting with the restricted image is equivalent to
commuting with its Zariski closure, since the commutation equations
are closed. This proves the assertion for $H$.

Each geometric endomorphism induces a correspondence over $\bar K$,
projected to degree one by the algebraic projectors of
Section~\ref{s:appfive}. Its pullback therefore commutes with $G$.
After tensoring with $\Q_\ell$ we have
\[
 E_A\otimes\Q_\ell\ \subseteq\
 E_G(V)\otimes\Q_\ell\ \subseteq\
 E_{G^\circ}(V)\otimes\Q_\ell\ \subseteq\
 E_M(V)\otimes\Q_\ell\ \subseteq\ E_H(V_\ell).
\]
The two endpoints agree by the first part, so every inclusion is an
equality. Faithful flatness gives the rational identities.
\end{proof}

The use of geometric endomorphisms is forced by passage to connected
monodromy. Over the original field the endomorphism algebra may be
smaller, and that smaller algebra would leave a gap in the argument.
We can now record the precise arithmetic tests.

\begin{thm}[Three comparisons at two sites]\label{t:viarith}
For each row below let $f$ be the indicated map and let
$\delta=\rho_2(\text{target group})-\rho_2(\text{source group})$.
\[
\begin{array}{ccl}
 &f&\text{equality when }\delta=0\\[2pt]
 \mathrm{MT}&D_{2,\Q_\ell}(H)\longrightarrow D_{2,\Q}(M)
       & H=M_{\Q_\ell}\\
 \mathrm{Hdg}&D_{2,\Q}(M)\longrightarrow D_{2,\Q}(G)
       & M=G^\circ\\
 \mathrm{Tate}&D_{2,\Q_\ell}(H)\longrightarrow D_{2,\Q}(G)
       & H=(G^\circ)_{\Q_\ell}
\end{array}
\]
In each row density, surjectivity, $\delta=0$ and the displayed
group equality are equivalent. The defects are nonnegative integers
and $\delta_{\rm Tate}=\delta_{\rm Hdg}+\delta_{\rm MT}$.
The first row tests Mumford--Tate at $\ell$. In the second and third
rows one must append geometric connectedness of $G$ to obtain,
respectively, the rational Hodge conjecture on all powers and
potential Tate at $\ell$ on all powers, with cycles over $\C$ and
$\bar K$, respectively.

Equivalently, in either of the last two rows extend both groups to
$P=\overline{\Q}_\ell$ and write $I=M_P$ or $H_P$ as appropriate.
The corresponding cycle assertion holds exactly when
\begin{enumerate}
\item $D_{2,P}(I)\to D_{2,P}(G_P)$ is bijective, and
\item the vectors of Corollary~\ref{c:vivectors} for $I$ are in
the $P$-span of algebraic cycle classes in their respective
realizations.
\end{enumerate}
Once the first test holds, at most
$\dim_\Q Z(E_A)-1$ vectors are required in the second.
\end{thm}
\begin{proof}
Lemma~\ref{l:vizcentral} gives all the commutant equalities needed
for Theorem~\ref{t:vizrank}. Its application to the three inclusions
proves the rowwise assertions. Subtracting absolute ranks along the
chain proves additivity, and inclusions of tori prove nonnegativity.
The first equality is the conjecture in Theorem~\ref{t:mtfive}.
For the other two rows, adjoining geometric connectedness replaces
equality with the identity component by equality with the entire
group. These are precisely the fullness conditions of
Corollary~\ref{c:subcoeff} and Theorem~\ref{t:cyclesfive}.

For the equivalent tests, equality after extension to $P$ descends
to the original comparison field by faithful flatness. Suppose
the first test holds. Theorem~\ref{t:vifinite} gives
$I=(G_P)^\circ$, so $I$ contains the homotheties coming from $M$.
The number $s$ of summands in Corollary~\ref{c:vivectors} equals
$\dim_\Q Z(E_A)$ because the center of the commutant commutes with
base change and splits into $s$ scalar factors over $P$. The claimed
bound follows.

It remains to check the meaning of the vector test over $P$.
The isotypic projectors lie in $E_A\otimes P$, hence are algebraic
correspondences with extended coefficients. Each word supporting
a test has $d$ primal and $d$ dual factors for some $d$. The
polarization identifies $V^\vee$ with $V(1)$, and likewise in the
other realization. K\"unneth therefore embeds that word as an
algebraically projected summand of
$H^{2d}(A^{2d})(d)$ with coefficients extended to $P$. In degree
zero use the unit. In this summand the $G_P$-invariants are exactly
the projected cycle span by Tannakian reconstruction and the
description of maps from the unit in Theorem~\ref{t:cyclesfive}.
Projection preserves the cycle span, so membership there is equivalent
to $G_P$-invariance. Corollary~\ref{c:vivectors} finishes the proof.
No descent of an individual vector with $P$-coefficients is needed.
\end{proof}

The component test in the last formulation has a useful refinement
when the Rosati involution constrains the center. In particular,
a single scalar factor leaves no room for a central component after
the geometric two-site test.

\begin{cor}[A polarizable special case]\label{c:virosati}
Suppose the geometric two-site map of either cycle row is bijective.
If the Rosati involution of a polarization fixes $Z(E_A)$ pointwise,
then $\pi_0(G_P)$ is elementary abelian of order at most $2^{s-1}$,
where $s=\dim_\Q Z(E_A)$. In the vector test it suffices to use a
basis of the image of $\Lambda_I$ in $(\Z/2)^s$, choosing invariant
vectors for any lifts in $\Lambda_I$. In particular if $Z(E_A)=\Q$,
geometric bijectivity alone is equivalent to the corresponding cycle
assertion.
\end{cor}
\begin{proof}
Under bijectivity $G_P=I Z(G_P)$ and $Z(G_P)\subseteq S$ by
Theorem~\ref{t:vifinite} and Proposition~\ref{p:vilattice}.
The polarization pairing takes values in a Tate line and is motivic,
so each $z\in Z(G_P)$ acts by a similitude of multiplier $\nu(z)$.
Its adjoint therefore satisfies $z^\dagger z=\nu(z)1$. The adjoint
on geometric endomorphisms is Rosati, by the defining duality of
the polarization. Since it fixes the center pointwise, the entries
of $z$ in $S$ satisfy $z_i^2=\nu(z)$ for every $i$. Dividing by
the homothety $z_1$ leaves a sign vector with first entry one.
The group $Z(G_P)$ modulo the homotheties thus embeds in
$\{\pm1\}^{s-1}$, and its further quotient by the image of $Z(I)$
is $\pi_0(G_P)$. This proves the order and exponent bounds.

On a word with an $I$-invariant, homotheties act trivially. The
central action on the word therefore depends only on the degree
modulo two. Triviality on the chosen lifts implies triviality on
the entire image by multiplicativity of characters. This verifies
the original basis test, and the converse follows from equality of
the groups. For $s=1$ the order bound is one, proving the last claim.
\end{proof}

These tests separate a rank computation, an action on a root datum
and a central index. In particular the finite tests are conditional
reductions of the cycle problem. The torus example gives a limitation
for general groups, without asserting that such examples occur as
groups of abelian motives.

\begin{proof}[Proof of Theorem~\ref{Y}]
Theorem~\ref{t:vizrank} proves the first assertion. Apply
Lemma~\ref{l:vizcentral} to the three inclusions, then
Theorem~\ref{t:viarith} to obtain the cycle-span tests. The count
uses the integral degrees of Corollary~\ref{c:vivectors}, once the
outer action has been removed by Theorem~\ref{t:vifinite}.
\end{proof}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Certificates over finite fields}}
{\centering\small\scshape Certificates over finite fields\par}\nopagebreak
\section{Certifying the comparison from a single good place}\label{s:ix}
We now return to Theorem~\ref{Y}. The rank in the two-site test
admits a concrete arithmetic description.
A good reduction supplies a lower bound. A finite collection of
algebraic correspondences supplies an upper bound, since every
correspondence imposes equations on a group of tensor automorphisms.
For a reductive upper bound the remaining tests when the ranks
agree concern the commutant and the components. We explain how to arrange the former
and how to recognize the latter.

Take $A/K$ of dimension $g>0$ over a number field $K\subset\C$.
Keep $V,M,G$ of Section~\ref{s:appfive}, write $H_\ell$ for the
connected monodromy group denoted there by $H$, and write $E$ for
the algebra $E_A$ on $V$ from Lemma~\ref{l:vizcentral}, given by pullback of geometric endomorphisms
with rational coefficients. Fix a polarization over $K$.
Its pairing has values in a Tate line. We therefore have
$G\subseteq\mathrm{GSp}(V)$, allowing the line to transform by
the multiplier.

\subsection{Frobenius tori and the two-site number}
Let $x$ be a finite place of good reduction, with residue field
of cardinality $q$ and characteristic $p$. Write $P_x(X)$ for
the monic characteristic polynomial of geometric Frobenius on
$V_\ell$ for $\ell\ne p$. Equivalently use arithmetic Frobenius
on the rational Tate module, by duality. We use the classical
good reduction and Weil theorems in this convention
\cite{MilneKAV,DelW,ZywinaIX}. The polynomial lies in $\Z[X]$,
is independent of $\ell$, and every complex conjugate of every root
has modulus $\sqrt q$. Define
\[
 \Phi_x=\langle\alpha:P_x(\alpha)=0\rangle\subset\overline\Q^\times,
 \qquad r_x=\dim_{\Q}(\Phi_x\otimes_\Z\Q).
\]
Thus torsion relations carry no rank. This distinction matters
when a Frobenius element belongs to a nonidentity component.

\begin{lem}[Serre's Frobenius tori in the two-site formula]\label{l:ixrank}
For every prime $\ell$ and every finite set $S$ of finite places,
\[
 \rho_2(H_\ell)=\max_{x\notin S,\ A\ {\rm good\ at}\ x}r_x .
\]
The same maximum is obtained after every finite extension of $K$.
In particular a value computed at $x\mid p$ bounds
$\rho_2(H_p)$ from below.
\end{lem}
\begin{proof}
First take $\ell\ne p$ and choose an embedding of the splitting
field in $\overline{\Q}_\ell$. Frobenius acts semisimply by the
semisimplicity of Frobenius for abelian varieties over finite fields.
In a diagonalizing basis the closure of its powers is a closed
subgroup of a split torus. A monomial of exponent
$m\in\Z^{2g}$ is trivial on this closure exactly when
$\prod_i\alpha_i^{m_i}=1$, by density of the powers. The character
group is the quotient by this kernel, hence isomorphic to $\Phi_x$.
Indeed the restrictions of Laurent monomials span the coordinate ring
and distinct characters are linearly independent. Its free rank is
the dimension of the identity torus. This torus lies in $H_\ell$,
giving $r_x\le\rk H_\ell$. At a place above $x$ of residue degree
$f$ the eigenvalues are raised to the $f$th power, so the free
rank is unchanged.

For two primes $\ell_1,\ell_2$, make both monodromy groups
connected by passing to the compositum of the finite extensions
cut out by the two component groups. Restriction to a finite-index
subgroup preserves the identity component. Indeed finitely many
translates of its closure cover the original closure, so the two
identity components have the same dimension and one contains the
other. Serre's maximality theorem for Frobenius tori, also due in
this form to Chi \cite[Corollary~3.8]{ChiIX}, as recalled in \cite[Theorem~3.1.5]{TangVI}, gives places of
density one with maximal torus for each prime over this extension.
Intersect the two sets and discard places above $S$, bad reduction
and both residue characteristics. A place in the intersection
has a single multiplicative rank equal to both absolute ranks.
Its restriction to $K$ has the same multiplicative rank.
Thus the common rank is attained outside $S$. For any given $x$,
choose an auxiliary prime different from its residue characteristic
to bound $r_x$ by that common rank. Theorem~\ref{t:subval} gives
the formula. The finite-index argument proves the assertion about
extensions as well.
\end{proof}

The proof uses no identification of an unramified $\ell$-adic
operator at $x$ with a $p$-adic Galois element when $x\mid p$.
It also avoids asserting density one over a field on which
monodromy has components. For the classical rank argument,
including a worked computation, see Zywina
\cite[Lemma~3.3, Proposition~4.4 and the example on p.~11]{ZywinaIX}.
The next step uses a group defined by the supplied cycles, so
the Mumford--Tate group need not be known at the outset.

\subsection{The upper bound and the component test}
We use geometric components throughout. As in Section~\ref{s:vi},
$E_B(V)$ denotes the full commutant of $B$ on $V$.
A closed rational subgroup $U$ of $\mathrm{GSp}(V)$ can serve
as an upper bound as soon as $G\subseteq U$. For instance the
centralizer in $\mathrm{GSp}(V)$ of a basis of $E$ contains $G$,
since graphs of endomorphisms give algebraic correspondences.

\begin{thm}[A single-place comparison with prescribed commutant]\label{t:ixcert}
Suppose $G\subseteq U\subseteq\mathrm{GSp}(V)$ over $\Q$,
$U^\circ$ is reductive and $E_{U^\circ}(V)=E$.
The following conditions are equivalent.
\begin{enumerate}
\item At one place of good reduction $r_x=\rk U$.
\item For some $\ell$ the map
$D_{2,\Q_\ell}(H_\ell)\to D_{2,\Q}(U)$ has dense image.
\item For every $\ell$ one has
\[
 H_\ell=M_{\Q_\ell}=(G^\circ)_{\Q_\ell}=(U^\circ)_{\Q_\ell}.
\]
\end{enumerate}
Under these conditions Mumford--Tate holds at every prime, and
$D_{k,\Q_\ell}(H_\ell)\to D_{k,\Q}(U)$ is surjective for every $k\ge2$.
The Hodge and potential Tate assertions of
Theorem~\ref{t:cyclesfive} on all powers then hold exactly when
$G$ is connected. In particular they hold if $U$ is connected.
\end{thm}
\begin{proof}
For every $\ell$ one has
\[
 H_\ell\subseteq M_{\Q_\ell}\subseteq
 (G^\circ)_{\Q_\ell}\subseteq (U^\circ)_{\Q_\ell}.
\]
By Lemma~\ref{l:ixrank} a place in the first condition forces
equality of the extreme ranks for every $\ell$. By
Lemma~\ref{l:vizcentral} the commutant of $H_\ell$ is
$E\otimes_\Q\Q_\ell$, which is the commutant of the right endpoint
by assumption. Theorem~\ref{t:vizrank} gives equality of the
endpoints and surjectivity at all arities. The second condition
gives equality of the extreme ranks at one prime by the same
theorem. The maximum in Lemma~\ref{l:ixrank} then supplies the
first condition. The third condition implies the second directly
by Theorem~\ref{t:subdetect}. Finally all the three-site numbers
agree, and Theorem~\ref{t:cyclesfive} identifies the remaining
condition with connectedness of $G$. If $U$ is connected,
$U=U^\circ=G^\circ\subseteq G\subseteq U$, proving the last claim.
\end{proof}

When the cycle conclusion holds it also yields the usual spanning
assertion for classes fixed over $K$. Write such a class as a finite
$\Q_\ell$-linear combination of classes of cycles over a common
finite Galois extension $L/K$. Average over $\operatorname{Gal}(L/K)$.
The class is unchanged and each averaged cycle class comes from
pushforward to $K$ divided by $[L:K]$, by the pullback formula for
finite Galois extension. This argument applies to each power and
each codimension with its Tate twist.

\subsection{Finite lists of cycles}
An algebraic tensor means the realization of a morphism from the
unit to a tensor word in $h^1$ and its dual in the common numerical
category of Section~\ref{s:appfive}. Projection to a summand and
inclusion back into a word are allowed. A tensor specifying an
endomorphism is included by rigidity. Thus every proposed tensor
comes with an algebraic source. In particular a Hodge tensor of
unknown algebraicity cannot be inserted into the list on the
strength of its Hodge type.

\begin{cor}[Existence and completion of a finite certificate]\label{c:ixfinite}
The simultaneous Mumford--Tate, Hodge and potential Tate assertions
above for all primes and powers are equivalent to the existence
of a finite list of algebraic tensors including a basis of $E$,
whose pointwise stabilizer $U$ in $\mathrm{GSp}(V)$ is connected
reductive, and one good place with $r_x=\rk U$.
If a list already satisfies Theorem~\ref{t:ixcert}, including the
rank equality, and $U$ has components, connectedness of $G$ is
equivalent to the following test. For each nonidentity component
of $U$ some algebraic tensor is moved by one representative.
In that case at most $|\pi_0(U)(\overline\Q)|-1$ additional
tensors suffice to cut out $G$.
\end{cor}
\begin{proof}
The intersection of the stabilizers of all algebraic tensors is
$G$ by Tannakian reconstruction \cite[Theorem~2.11]{DM}.
To spell out the use of the generator, a linear automorphism of
$V$ acts on words by tensor products and contragredients.
Fixing all the specified tensors is equivalent by rigidity to
commuting with every map between words. This holds on sums by
taking matrix entries and on summands by commuting with their
idempotents. It defines a natural tensor automorphism on the
whole category, since the polarization supplies the Tate line
as a summand and the category is semisimple. Conversely a tensor
automorphism fixes every map from the unit. The argument works
after scalar extension to any coefficient algebra.

The sum of the defining ideals in the coordinate ring of
$\mathrm{GSp}(V)$ is finitely generated. Each generator uses
only finitely many ideals, so a finite list already cuts out $G$.
Adjoin a basis of $E$. If the simultaneous assertions hold, then
$G=M$ by Theorem~\ref{t:cyclesfive} and the inclusions, and
$H_\ell=M_{\Q_\ell}$. Thus this list gives a connected reductive
group and Lemma~\ref{l:ixrank} provides a place. Conversely any
list as stated gives $G\subseteq U$ and
\[
 E\subseteq E_{U^\circ}(V)\subseteq E_M(V)=E,
\]
where the last equality is Lemma~\ref{l:vizcentral}.
Theorem~\ref{t:ixcert} now applies.

For the completion assertion work over $\overline\Q$.
We already have $U^\circ=G^\circ$, so $U^\circ$ fixes every
algebraic tensor. All elements of a right coset $uU^\circ$ have
the same effect on each such tensor. If $G$ is connected, every
representative outside $U^\circ$ lies outside the intersection
of stabilizers, giving the required tensor. Conversely the chosen
tensors exclude all nonidentity cosets and leave $U^\circ$
untouched. Since $G$ contains $U^\circ$, the resulting intersection
equals $G=U^\circ$. This equality descends to $\Q$.
\end{proof}

Finiteness here provides a criterion for a proposed collection
of cycles. It supplies neither a degree bound for finding the
cycles nor a terminating search when the conjectures are unknown.
Even the initial basis of $E$ requires a proof of completeness.
A failed test at a finite list of primes gives only lower bounds
on the maximum in Lemma~\ref{l:ixrank}.

\section{Computing the lower bound and combining factors}\label{s:ixcompute}
A numerical approximation to the arguments of the roots does not
establish multiplicative independence. Two exact calculations are
available. The valuations at primes over $p$ give the answer by a
rational matrix. Sometimes the Galois action leaves only two possible
answers, in which case one coefficient of the polynomial may
distinguish them.

\subsection{The slope calculation}
Pair the roots with multiplicity as
$\alpha_i,q/\alpha_i$ for $1\le i\le g$. This follows from the
polarization. More explicitly Frobenius is a semisimple similitude
of multiplier $q$, so eigenvectors for eigenvalues with product
different from $q$ are orthogonal. A self-paired eigenspace has a
nondegenerate alternating form and hence even dimension.
Let $L$ split $P_x$ and put $z_i=\alpha_i^2/q$.
For each finite place $w$ of $L$ over $p$ let $v_w$ be its additive
valuation, with any positive normalization. Write
\[
 B_x=\left(\frac{v_w(z_i)}{v_w(q)}\right)_{w\mid p,\ 1\le i\le g}
     =\left(2\frac{v_w(\alpha_i)}{v_w(q)}-1\right)_{w,i}.
\]

\begin{prop}[Slope vectors and the weight contribution]\label{p:ixslopes}
One has $r_x=1+\rk_\Q B_x$. In particular $1\le r_x\le g+1$.
The formula is unchanged if the splitting field is enlarged,
if the pairs are reordered, or if either representative of a
pair is used.
\end{prop}
\begin{proof}
This is the slope-vector formula of Dupuy, Kedlaya and
Zureick-Brown \cite[Proposition~3.1]{AngleIX} with the weight
contribution restored. Here are the details, allowing repeated
roots. The subgroup of $\Phi_x$ generated by $q,z_1,\ldots,z_g$
contains the squares of all the roots, since $\alpha_i^2=qz_i$
and $(q/\alpha_i)^2=q/z_i$. It has the same free rank as $\Phi_x$.
Absolute values at any complex embedding separate the infinite
cyclic factor generated by $q$ from the subgroup generated by
the $z_i$, which all have absolute value one.

Both $\alpha_i$ and $q/\alpha_i$ are algebraic integers, so they
are units away from $p$. For integers $n_i$, the product
$z=\prod_i z_i^{n_i}$ has valuation zero everywhere finite exactly
when $B_x n=0$. In that case it is a unit of $L$ and has modulus one
at every archimedean embedding. By Kronecker's argument all positive
powers of $z$ have monic integral minimal polynomials of bounded
degree and bounded coefficients, since their conjugates have
modulus one. There are finitely many such polynomials and hence
finitely many possible powers. Thus $z$ is torsion. The converse
follows by multiplying valuations by the order of $z$. Clearing
denominators now identifies the free rank of the subgroup generated
by the $z_i$ with the column rank of $B_x$. Extension duplicates
normalized rows, permutations reorder columns and changing the
representative negates the corresponding column.
\end{proof}

This calculation can also be read as a linear test on the
relations among the pairs. The Galois-invariant slope subspace
in \cite[\S3]{AngleIX} explains why a small subgroup of the
Galois group can suffice for that test.

\begin{lem}[A signed permutation test]\label{l:ixsigned}
Assume $P_x$ has $2g$ distinct roots. Give $\Q^g$ the action
of the Galois group of its splitting field which sends $e_i$
to $e_j$ or $-e_j$ according as $\alpha_i$ goes to $\alpha_j$
or $q/\alpha_j$. If this representation, or its restriction to
some subgroup, is irreducible over $\Q$, then $r_x$ is $1$ or
$g+1$. The second case holds exactly when some $z_i$ has
infinite order. It suffices for this that the coefficient of
$X^g$ in $P_x$ be prime to $p$.
\end{lem}
\begin{proof}
The map $e_i\mapsto z_i\otimes 1$ to
$L^\times\otimes_\Z\Q$ is equivariant, since swapping the members
of a pair inverts its ratio. Its kernel is therefore either
everything or zero. Its image has dimension $r_x-1$ by the first
paragraph of the preceding proof. This proves both alternatives.
If all ratios are torsion, all $2g$ roots have valuation $v_w(q)/2$
at every $w\mid p$. Each term in the $g$th elementary symmetric
polynomial then has valuation $g v_w(q)/2>0$, so its rational
integer sum is divisible by $p$.
\end{proof}

For example, transitivity on the pairs together with one independent
swap suffices. Conjugating that swap supplies the sign change at
each coordinate. For any invariant subspace and vector $a$ in it,
subtracting a sign-changed copy yields $2a_i e_i$. One nonzero
coordinate therefore supplies a basis vector, and transitivity
supplies them all. This gives a short proof of irreducibility even
when the full splitting field has high degree.

\subsection{A common good place for a product}
The normalization by $q$ separates the single weight contribution
shared by a product. A direct sum of the individual ranks would
count this contribution more than once. Independence of the
remaining columns has to be checked in a common splitting field.

\begin{cor}[Independence of slope spaces]\label{c:ixproduct}
Let $A=\prod_{i=1}^m A_i$ over $K$, with all factors of positive
dimension. For each $i$ take a connected reductive upper bound
$G_i\subseteq U_i\subseteq\mathrm{GSp}(V_i)$ as in
Theorem~\ref{t:ixcert}, with the required commutant.
Assume that at a common good place the matrices $B_{i,x}$,
formed in a common splitting field, have ranks $\rk U_i-1$
and that their column spaces form a direct sum. Then
$M=G$ is the group
\[
 U=\{(u_i)\in\prod_i U_i:\nu_i(u_i)=\nu_j(u_j)
                         \text{ for all }i,j\},
\]
where $\nu_i$ denotes the multiplier. The simultaneous assertions
of Theorem~\ref{t:ixcert} hold for $A$ and all its powers.
\end{cor}
\begin{proof}
The factor projectors are algebraic, and the actions on their
images preserve the tensors defining $G_i$. All polarization
pairings take values in the same Tate line. This proves $G\subseteq U$
for the direct sum polarization. Each $U_i$ contains the scalar
torus because $M_i$ does, and its multiplier on scalars is the
square. Over $\C$ the Hodge cocharacter of $V_i$, inverted if necessary,
has multiplier $t$ on $t\in\mathbf G_m$, since the two paired
Hodge types have weights zero and one for this cocharacter.
It belongs to $M_{i,\C}$ by definition, and splits $\nu_i$.
Thus $U_{i,\C}$ is isomorphic as a variety to
$\ker(\nu_i)_\C\times\mathbf G_m$ by multiplying by this section.
The kernel is connected by projection from a connected variety.
Using the sections with common parameter identifies $U_\C$
as a variety with $\prod_i\ker(\nu_i)_\C\times\mathbf G_m$,
so $U$ is connected.

Over an algebraic closure the product $\prod_i U_i^{\rm der}$
is connected semisimple and lies in $U$, since each multiplier
is trivial on commutators. It is exactly the kernel of
$U\to\prod_i (U_i/U_i^{\rm der})$. The unipotent radical of $U$
maps trivially to this product of tori and is therefore a
connected normal unipotent subgroup of the semisimple kernel,
so is trivial. To compute the
rank, the common scalar torus together with the identity components
of the kernels of $\nu_i$ in maximal tori of $U_i$ gives a torus
of dimension $1+\sum_i(\rk U_i-1)$, since the intersection is
finite. Conversely project any torus of $U$ to each factor and
enlarge the images to maximal tori. The equal-multiplier equations
in their product have codimension $m-1$, since the multipliers
are surjective there. This proves the rank formula.

Concatenate the matrices $B_{i,x}$. By the direct sum hypothesis
and Proposition~\ref{p:ixslopes} we obtain
$r_x=1+\sum_i(\rk U_i-1)=\rk U$. Thus $M\subseteq U$ has full
rank by Lemma~\ref{l:ixrank}. A maximal torus of $M_{\overline\Q}$
is maximal in $U_{\overline\Q}$. For each $i$ the sign acting by
$-1$ on $V_i$ and $1$ elsewhere has common multiplier one and is
central in $U$. It lies in this maximal torus since the centralizer
of a maximal torus of a connected reductive group is that torus
\cite{MilneAG}. Every geometric endomorphism therefore commutes
with all these signs, as it commutes with $M$. Its off-diagonal
blocks vanish. Its diagonal blocks come from geometric endomorphisms
of the factors by projection and inclusion. Each such block commutes
with $U_i$ by hypothesis, proving $E\subseteq E_U(V)$. Conversely
$M\subseteq U$ implies $E_U(V)\subseteq E_M(V)=E$. Now apply
Theorem~\ref{t:ixcert} to the product.
\end{proof}

This proof also explains why individual good places do not combine
formally. Repeating a factor with a nonzero slope space repeats
the same columns at every common place. The resulting dependence
reflects the diagonal action required by the maps between the copies.

\begin{proof}[Proof of Theorem~\ref{AC}]
Use the rank formula of Lemma~\ref{l:ixrank} in
Theorem~\ref{t:ixcert}. Corollary~\ref{c:ixfinite} supplies the
finite list in the converse direction and the connectedness
condition in the forward direction. Proposition~\ref{p:ixslopes}
and Corollary~\ref{c:ixproduct} give the product assertion.
\end{proof}

\section{A genus-two certificate from small finite fields}\label{s:ixexample}
A surface gives a short calculation in which every step can be
checked directly. The conclusion for the Jacobians below has
important antecedents. Serre's large-image theorem applies in
dimension two with geometric endomorphism ring $\Z$
\cite{SerreIX}. Zarhin proves the algebraicity of Tate and Hodge
classes on all powers in the hyperelliptic setting used here,
in fact by products of divisors
\cite[Theorems~8.1 and 9.1]{ZarSimpleIX}. The purpose of the
calculation is to exhibit the separate inputs to the two-site
test, including a particular reduction attaining its maximum.

\subsection{A polynomial test with two independent swaps}
For a genus-two curve of good reduction at an odd rational prime
$p$, write the Weil polynomial of its Jacobian as
\[
 P(X)=X^4+uX^3+vX^2+puX+p^2 .
\]
If $N_j$ counts points of the smooth complete curve over
$\mathbb F_{p^j}$, the trace formula and Newton's identities give
\[
 u=N_1-p-1,\qquad 2v=N_2-p^2-1+u^2.
\]
Indeed the first two power sums of the four roots are $-u$ and
$u^2-2v$, and $H^1$ of the curve identifies with that of its
Jacobian. The signs here use geometric Frobenius on cohomology.

\begin{cor}[A quartic test for a quintic model]\label{c:ixgenus}
Let $A$ be the Jacobian of the smooth completion of $y^2=f(x)$
over $\Q$, where $f\in\Z[x]$ is monic of degree five. Suppose
two squarefree reductions of $f$ have factorization types $(5)$
and $(2,3)$. Take an odd prime $p$ with squarefree reduction
of $f$, possibly one of these two primes. Put
\[
 D=u^2-4(v-2p),\qquad N=(v+2p)^2-4pu^2 .
\]
If $p\nmid v$, $D,N>0$, and $D,N,DN$ are all nonsquares in
$\Q$, then $r_p=3$ and
\[
 G=M=\mathrm{GSp}(V),\qquad H_\ell=\mathrm{GSp}(V_\ell)
 \quad\text{for every }\ell .
\]
All conclusions of Theorem~\ref{t:ixcert} for connected $U$ hold.
In particular this applies to $f=x^5+ax+b$ under the stated tests.
\end{cor}
\begin{proof}
Squarefree reduction at $p$ and odd characteristic give a
smooth double cover with simple branch points at the five roots
and at infinity. In the coordinate $t=1/x$ the equation at infinity
is $(yt^3)^2=t(t^5 f(1/t))$, with the parenthesis a unit at zero.
Thus the complete curve has good reduction of genus two by
Riemann--Hurwitz, and its relative Jacobian gives good reduction of $A$.

At a squarefree reduction the roots remain distinct in a splitting
field modulo a place above the prime. Inertia fixes their reductions
and hence each root. A Frobenius element permutes the reductions
in cycles of the irreducible factor degrees. Thus the Galois group
of $f$ contains a five-cycle and, by cubing an element of type
$(2,3)$, a transposition. Label the roots by $\Z/5\Z$ so the
cycle is translation by one. Conjugating the transposition gives
all edges of a fixed nonzero difference. They form a connected
graph since that difference generates $\Z/5\Z$. Edge transpositions
generate all transpositions by conjugation along paths. Hence
the group is $S_5$. Zarhin's theorem
\cite[Theorem~2.1]{ZarJacIX} gives
$\operatorname{End}_{\overline\Q}(A)=\Z$.

For $U=\mathrm{GSp}(V)$ the commutant is scalar. Indeed over an
algebraic closure any nonzero vector extends to a symplectic basis,
so the symplectic group acts transitively on nonzero vectors and
the standard representation is irreducible. The group $U$ is
connected reductive of rank three. In a symplectic basis the
diagonal entries of a maximal torus are $s,t,\nu/s,\nu/t$.
Connectedness and reductivity also follow from the surjection
$\mathbf G_m\times\mathrm{Sp}_4\to U$ by multiplication, with
finite central kernel.

It remains to verify the rank at the specified prime. Let
$\tau_1,\tau_2$ solve $T^2+uT+v-2p=0$, interchanged over
$\Q$ in $F=\Q(\sqrt D)$. Then
\[
 \begin{aligned}
 P(X)&=\prod_{i=1}^2(X^2-\tau_iX+p),\qquad d_i=\tau_i^2-4p,\\
 d_1d_2&=(v-2p)^2-4p\big(u^2-2(v-2p)\big)+16p^2=N.
 \end{aligned}
\]
The integer $N$ is nonsquare in $F$. In fact
$(a+b\sqrt D)^2=N$ with $a,b\in\Q$ forces $ab=0$, making one
of $N,DN$ a rational square. If either $d_i$ were square in $F$
then both would be squares by conjugacy, contradicting the
product test. Consequently $F(\sqrt{d_1},\sqrt{d_2})/F$ has
degree four. To see the second degree explicitly, a square root
of $d_2$ in $F(\sqrt{d_1})$ would have form $a+b\sqrt{d_1}$
with $ab=0$, giving a square among $d_2,d_1d_2$ in $F$.
The field is the splitting field of $P$, since a root $\alpha$
recovers its pair sum $\alpha+p/\alpha$. The two independent
signs swap the members of the respective pairs. An extension
of the nontrivial automorphism of $F$ exchanges the pairs.
There are four distinct roots since $D N\ne0$ and two quadratics
with different pair sums cannot share a nonzero root. The
signed action is irreducible by the sign-change argument following
Lemma~\ref{l:ixsigned}. As $p\nmid v$, that lemma gives $r_p=3$.
Theorem~\ref{t:ixcert} finishes the proof.
\end{proof}

The two reductions establishing the geometric endomorphism ring
serve a different purpose from the one providing the rank.
They can overlap. The following calculation uses just two rational
primes in total.

\begin{ex}[A reduction at three]\label{e:ixpilot}
Consider $f=x^5-x+1$. On $\mathbb F_3$ every value is one,
so there are six affine points and the point at infinity. Put
$\mathbb F_9=\mathbb F_3[i]$ with $i^2=-1$. The entries in each
array are indexed by $a=0,1,2$ downwards and $b=0,1,2$ across.
For $x=a+bi$ the identity $x^3=a-bi$ gives $x^4=a^2+b^2$.
Hence $f(x)=1+(a^2+b^2-1)(a+bi)$ and the arrays are
\[
 \big(f(a+bi)\big)=
 \begin{pmatrix}1&1&1\\1&2+i&2-i\\1&i&-i\end{pmatrix},
 \qquad
 \big(\#\{y:y^2=f(a+bi)\}\big)=
 \begin{pmatrix}2&2&2\\2&0&0\\2&2&2\end{pmatrix}.
\]
The nonzero squares are $1,-1,i,-i$, by squaring the eight
nonzero elements. In particular $f$ has no root over $\mathbb F_9$,
so has no factor of degree one or two over $\mathbb F_3$.
Every reducible quintic has such a factor. Thus the reduction
is irreducible. Over $\mathbb F_7$ one has
\[
 f=(x^2+x+3)(x^3-x^2-2x-2).
\]
The quadratic discriminant is $3$ modulo seven, a nonsquare.
The cubic takes values $5,3,5,3,3,4,5$ at the seven residues
in order, so this is the squarefree type $(2,3)$.

Including infinity gives $N_1=7$ and $N_2=15$ at three. Thus
$u=3$, $v=7$, and
\[
 P_3=X^4+3X^3+7X^2+9X+9,\qquad D=5,\quad N=61.
\]
The two distinct primes $5,61$ and their product are nonsquares,
and $3\nmid7$. Corollary~\ref{c:ixgenus} applies, including
$\ell=3$. In this example the Lie algebra of $\mathrm{Sp}_4$
has a free two-by-two block and two symmetric two-by-two blocks
in a symplectic basis, of dimensions $4,3,3$. The multiplier adds
one dimension. Therefore the common values in
Theorem~\ref{t:subval} are
\[
 \rho_k=\tfrac12\big(11(k-2)+3k\big)=7k-11
 \quad(k\ge2),\qquad \rho_2=3,\qquad \rho_3=10 .
\]
\end{ex}

\subsection{A single irreducible quintic and a maximal Frobenius torus}\label{s:ixextra}

The test by a quartic Weil polynomial admits a shortcut for certain
genus-two reductions. The five finite branch points already carry a
faithful record of the action on the two-torsion. One can therefore
look for a rotation of the two reciprocal pairs before computing
even the first point count. The argument uses the classical
description of hyperelliptic two-torsion recalled by Zarhin
\cite[proof of Theorem~5.1]{ZarModRes} and the signed representation
of Lemma~\ref{l:ixsigned}, in the context of angle ranks
\cite{AngleIX}. We include the argument to specify exactly what the
factorization detects.

\begin{prop}[A local test from the branch divisor]\label{p:localix}
Let $q=p^m$ with $p$ odd, $p\ne 5$, and $m$ odd. Let $f$ be an
irreducible quintic over $\mathbb F_q$. The four Frobenius roots of
the Jacobian of the smooth completion of $y^2=f(x)$ generate a
multiplicative group of rank three. Equivalently the identity
component of the Zariski closure of Frobenius is a maximal torus
in $\operatorname{GSp}_4$.
\end{prop}

\begin{proof}
The roots $r_1,\dots,r_5$ are distinct since finite fields are perfect.
The double cover has six simple branch points including infinity,
hence genus two by Riemann--Hurwitz. Put $P_i=(r_i,0)$ and denote
the point above infinity by $O$. The divisors of $x-r_i$ and $y$
are $2P_i-2O$ and $\sum_i P_i-5O$. Thus the classes $[P_i-O]$
have order dividing two and sum to zero. Any further relation would
give a nonempty proper subset $S$ for which $\sum_{i\in S}P_i-|S|O$
is principal. A realizing function is regular off $O$, hence has
the form $A(x)+B(x)y$ over the algebraic closure, with $A,B$
polynomials. Nonzero summands have pole orders $2\deg A$ and
$2\deg B+5$ with different parities. The bound $|S|\le4$ forces
$B=0$, whereas a polynomial in $x$ has even order at each $P_i$.
This rules out such a divisor. The four-dimensional quotient of the
permutation module by the constant line therefore gives the entire
two-torsion, since multiplication by two is separable of degree
$2^4$ on an abelian surface.

Frobenius acts by a five-cycle. Reducing its characteristic polynomial
$P$ on the $2$-adic Tate module modulo two thus gives
\[
 \overline P(X)=\frac{X^5-1}{X-1}=\Phi_5(X).
\]
The order of $2$ modulo $5$ is four, so this reduction is irreducible
and separable. The monic integral polynomial $P$ is irreducible over
$\Q$ and the Galois group of its splitting field contains a four-cycle,
by the Frobenius factorization rule. No root can be fixed by
$z\mapsto q/z$, since it would then have degree at most two.
The four-cycle commutes with this involution, hence the involution
is its square, the only element of order two in the centralizer of
a four-cycle. In cyclic order the roots are consequently
$\alpha,\beta,q/\alpha,q/\beta$.

Write $z=\alpha^2/q$ and $w=\beta^2/q$. The kernel of
\[
  \Q^2 \longrightarrow \overline{\Q}^{\times}\otimes_{\Z}\Q,
  \qquad e_1\longmapsto z\otimes 1,\quad e_2\longmapsto w\otimes 1
\]
is invariant under $e_1\mapsto e_2$, $e_2\mapsto-e_1$. This
rotation has irreducible minimal polynomial $X^2+1$ over $\Q$,
so the kernel is zero or the whole plane.

Suppose $z$ is torsion. At a place above two, $\alpha$ reduces
to an element of order five, and $q$ reduces to one. The reduction
of $z$ therefore has order five. The order of $z$ is divisible by
five, so $\Q(\alpha)$ contains a primitive fifth root of unity.
Both fields have degree four, forcing
$\Q(\alpha)=\Q(\zeta_5)$. This field is unramified at $p\ne5$.
At a place above $p$, the discrete valuation with value group
$\Z$ consequently satisfies $v(p)=1$. Then
$2v(\alpha)=v(q)=m$, impossible for odd $m$.

The kernel is thus zero. All complex absolute values of $z,w$
are one by the Weil bounds, so adjoining $q$ gives a third
independent element. The four roots generate a group containing
$z,w,q$ and generated by $\alpha,\beta,q$. The rank is exactly
three. By Lemma~\ref{l:ixrank}, or directly by diagonalizing the
four distinct roots and taking the rank of their character group,
this is the dimension of the connected Frobenius torus. The Weil
pairing places it in a group of rank three, as asserted.
\end{proof}

The valuation argument detects an actual restriction on the residue
characteristic. The next computation also shows why a successful
test for the permutation action need not suffice for a torus.

\begin{ex}[The ramified prime]\label{e:exceptionix}
Over $\mathbb F_5$ the polynomial $x^5-x+1$ is separable and a root
$r$ satisfies $r^5=r-1$. The orbit of $r$ has length five, proving
irreducibility. The curve has eleven points over $\mathbb F_5$.
Over $\mathbb F_{25}$ take $x=u+vt$ with $t^2=2$ and
$u,v\in\mathbb F_5$. Then $x^5-x+1=1-2vt$ has norm $1-8v^2$.
The quadratic character of a nonzero element is that of its norm
since $12=6\cdot2$. The five norm characters, ordered by
$v=0,1,-1,2,-2$, are $1,-1,-1,1,1$. The second count is
$26+5=31$. The Frobenius traces are thus $-5,-5$ for powers one
and two. Newton's identity gives middle coefficient
$(25+5)/2=15$, hence
\[
 P(X)=X^4+5X^3+15X^2+25X+25,\qquad
 P(X)P(-X)=5^4\Phi_5(X^2/5).
\]
Every normalized square is torsion and the rank is one.
\end{ex}

The local shortcut and the global endomorphism calculation use the
same permutations for different purposes. This permits a uniform
choice of certificates over a family. We distinguish the search over
all primes from a bounded sieve, which will be evaluated exactly in
Section~\ref{s:gpu6}.

\begin{cor}[Two factorization patterns]\label{c:globalix}
Let $f\in\Z[X]$ be monic of degree five. Its Galois group on the
roots is $S_5$ if and only if both of the following occur at
squarefree reductions.
\begin{enumerate}
\item At an odd prime $p\ne5$ the polynomial is irreducible.
\item At an odd prime $s$ the degrees are $(2,3)$ or $(2,1,1,1)$.
\end{enumerate}
When these tests succeed, the Jacobian of $y^2=f(x)$ over $\Q$
admits the single-place comparison of Theorem~\ref{t:ixcert}
with the polarization and place $p$. In particular the two-site
rank is three at every coefficient prime.

For $f=X^5+aX+b$, among the pairs of integers $|a|,|b|\le B$,
$B\ge2$, at most $O(B^{3/2}\log B)$ fail the two tests when the
primes are unrestricted.
\end{cor}

\begin{proof}
At a squarefree reduction a Frobenius element permutes the roots
in cycles of lengths the factor degrees. Indeed distinct roots
remain distinct, so inertia fixes each root, and the residue field
orbits give exactly the irreducible factors. The first place supplies
a five-cycle. At the second place the cube of the indicated element
is a transposition. Conjugating it by powers of the five-cycle gives
the edges $\{i,i+d\}$ on $\Z/5\Z$ for a fixed $d\ne0$. They form
a connected graph since $d$ generates that group. Edge transpositions
generate the transposition of the endpoints of every simple path,
by conjugating the last edge by the preceding ones. Thus the group
contains all transpositions. Conversely, Chebotarev's theorem
\cite{ChebRes} gives infinitely many primes for each of these
classes in $S_5$, allowing the omission of $2,5$ and all prime
divisors of the discriminant.

The smooth model at $p$ has good reduction, as follows on the
finite chart by separability and at infinity from the equation
$v^2=u^6 f(1/u)$ with simple zero at $u=0$. Its Jacobian has good
reduction as well. Zarhin's theorem \cite{ZarJacIX} gives geometric
endomorphism ring $\Z$. The polarization permits the full group
$\operatorname{GSp}_4$, whose standard representation is absolutely
irreducible and whose rank is three. Its commutant is thus exactly
$\Q$. Proposition~\ref{p:localix} gives the matching lower bound.
This verifies the hypotheses of Theorem~\ref{t:ixcert} without
requiring the full splitting group of the quartic in
Corollary~\ref{c:ixgenus}.

For the asserted frequency use classical quantitative Hilbert
irreducibility. Over $\Q(a)$ the critical points $\beta$ of
$X^5+aX$ satisfy $\beta^4=-a/5$ and have distinct critical
values $4a\beta/5$. The Morse polynomial theorem
\cite[Theorem~4.4.5]{SerreRes} gives generic group $S_5$ on
adjoining the parameter $b$. To see the exceptional set explicitly,
remove the discriminant locus from the parameter plane and take the
finite \'etale cover of orderings of the five roots. Its generic
fiber is transitive under the arithmetic Galois action on orderings,
so this cover is integral. For every proper maximal subgroup $D$
of $S_5$ the quotient by $D$ is integral of degree $[S_5:D]>1$.
If a specialization has proper group, its action on orderings fixes
a coset in one of these quotients. That coset gives a rational point
over the specialization. The exceptional set is therefore contained
in a finite union of images of these covers and the discriminant
locus, a thin set. Cohen's bound for integral points of thin sets
\cite{CohenRes,SerreRes}, in dimension two
\cite[Theorem~3.4.4]{SerreRes}, gives the result.
\end{proof}

The quantitative estimate concerns the availability of the two
patterns. It supplies no bound here on the least pair of primes.
The comparison for these Jacobians is consistent with existing
theorems on abelian surfaces and on hyperelliptic Jacobians
\cite{ZarSimpleIX}. The finite witness singles out one maximal
Frobenius torus directly from the branch points.

\addtocontents{toc}{\protect\newpage}

\section{Realizing the components of an arithmetic form}\label{s:galois7}
Section~\ref{s:vi} describes the effect of a component group once it is
given. For abelian varieties one can ask a converse question. Fix the
geometric isogeny class and the ground field. Which extensions of the
geometric group actually occur as the variety varies in that class?
There is a relative classification using the endomorphism algebra,
Galois action and the group of the chosen geometric object. The
extension itself matters, since even a trivial outer action can come
from an extension with no section.

\subsection{Descent in the isogeny category}
Work over a number field $K\subset\C$, fix an algebraic closure in
$\C$ and put $\Gamma=\operatorname{Gal}(\bar K/K)$. In this section we
use the covariant rational Tate module $V=V_\ell A$ of a fixed
positive-dimensional $A/K$ and write $\rho$ for its representation.
It is the dual of the degree-one cohomology used earlier, so it
generates the same rigid category. Write
$D=\operatorname{End}^0_{\bar K}(A)$, acting on $V$. Its Galois action
is conjugation by $\rho$. Give $D^\times$ the discrete topology.
Our constructions use the classical theory of twisting, in particular
the context of Mazur, Rubin and Silverberg \cite{MRSGalSeven} and
Fit\'e \cite{FiteGalSeven}, and rational Galois descent as in
Kahn \cite{KahnGalSeven}. For the connectedness fields of twists in
the $\ell$-adic setting see Silverberg and Zarhin \cite{SZGalSeven}.
We give the precise descent argument needed
for quasi-isogenies.

\begin{lem}[Forms with fixed geometric isogeny class]\label{l:formsseven}
The $K$-isogeny classes of varieties geometrically isogenous to $A$
are in bijection with $H^1_{\rm cont}(\Gamma,D^\times)$. A cocycle
$c$ gives the representation $\rho_c(\sigma)=c_\sigma\rho(\sigma)$
in geometric coordinates. For every finite Galois extension $L/K$
over which all geometric endomorphisms are defined, the classes
becoming isogenous to $A$ over $L$ are exactly those represented by
cocycles inflated from $\operatorname{Gal}(L/K)$.
\end{lem}
\begin{proof}
For $B$ in the indicated class let $f:B_{\bar K}\to A_{\bar K}$
be an isomorphism in the rational isogeny category. Then
$c_\sigma=f\,\sigma(f)^{-1}$ satisfies
$c_{\sigma\tau}=c_\sigma\sigma(c_\tau)$. The maps defining $f$ are
defined over a finite extension. Replacing $f$ by $bf$ replaces $c$
by $b c_\sigma\sigma(b)^{-1}$, precisely the equivalence relation in
the pointed set above. The action on Tate modules gives the formula
for $\rho_c$. If two cocycles agree after this adjustment, the
composite of one chosen identification with the inverse of the other
is Galois invariant between the two forms. Clearing denominators and
descending the graph gives a rational isogeny over $K$.

For the converse, the inverse image of $1$ under $c$ is an open
subgroup by continuity and the cocycle equation. Take a normal open
subgroup inside it acting trivially on $D$, and let $L$ be its fixed
field. The action factors through a finite group since a finite
basis of $D$ is defined over a finite extension. Thus $c$ factors
through $\Pi=\operatorname{Gal}(L/K)$. The Weil restriction
$\operatorname{Res}_{L/K} A_L$ has geometric coordinates indexed by
$\tau\in\Pi$, with Galois acting by left translation on the indices
and by conjugation on the entries. In rational coordinates take
the column $i$ with entries $c_\tau^{-1}$ and the row $r$ with
entries $c_\tau/|\Pi|$. Then $ri=1$ and
\[
          \sigma(i)=i c_\sigma,\qquad
          \sigma(r)=c_\sigma^{-1} r
\]
by the cocycle equation applied to $\tau=\sigma(\sigma^{-1}\tau)$.
Consequently $ir$ is a rational idempotent over $K$. It splits
there, since the image of an integral multiple is an abelian
subvariety and the rational idempotent restricts to the identity
on this image. On the image $B$ the row $r$ gives a geometric
identification $f$ with inverse $i$ and the prescribed cocycle.
It is defined over $L$. Conversely taking $f$ over a proposed $L$
gives a cocycle trivial over $L$, proving the last assertion.
\end{proof}

\subsection{A finite union of cosets}
We now distinguish three groups on this same vector space. Use the
geometric numerical tensor group after scalar extension to $\Q_\ell$,
its numerical Lefschetz counterpart, or the identity component of the
algebraic $\ell$-adic monodromy group. Denote the chosen group by $B_0$,
which need not be connected in the first two cases. The geometric
categories are taken over $\bar K$ with the symmetry of
Section~\ref{s:appfive}. The arithmetic groups for a form are,
respectively, its numerical group over $K$, its transferred Lefschetz
group over $K$, and its full algebraic monodromy group. Use the
identification of Lemma~\ref{l:formsseven} in each case.

\begin{thm}[Realization of extensions in a fixed class]\label{t:formgroupseven}
The full list of arithmetic groups on the chosen module, up to the
changes of geometric identification, is
\[
 J_c=\bigcup_{\sigma\in\Gamma} B_0\,c_\sigma\rho(\sigma),
 \qquad c\in Z^1_{\rm cont}(\Gamma,D^\times).
\]
The union has only finitely many distinct cosets. Over an algebraic
closure of the coefficients its component group is the subgroup of
$N_{\mathrm{GL}(V)}(B_0)/B_0^\circ$ generated by
$B_0/B_0^\circ$ and the images of the $c_\sigma\rho(\sigma)$.
In the numerical case its further quotient by $B_0/B_0^\circ$
is the image of the twisted Galois action on all geometric algebraic
tensors. In the Lefschetz case that quotient is already the image on
$D$, with action $u\mapsto c_\sigma\sigma(u)c_\sigma^{-1}$.
\end{thm}
\begin{proof}
For either motivic group take all mixed tensor words in $V,V^\vee$.
Their geometric invariant spaces are the geometric cycle spaces in
the corresponding category, by rigidity and reconstruction. Here
cycles are projected to the specified summands of cohomology, as in
Theorem~\ref{t:cyclesfive}, using the polarization for duals. Homological
and numerical equivalence agree on the powers in question. The
Galois action on the cycle spaces of the form, written in the chosen
coordinates, is given by $\rho_c$. In particular it normalizes their
common pointwise stabilizer $B_0$. That stabilizer description follows
from complete reducibility and the projector argument of
Proposition~\ref{p:vilattice}. A finite list of those tensors already
cuts it out by the ascending chain condition on ideals in the
coordinate ring of the general linear group. Each tensor in that
list is a finite linear combination of classes of cycles defined
over finite extensions. A common open subgroup of $\Gamma$ thus
fixes the list. This proves finiteness of the coset union, which is
a closed subgroup because $\rho_c$ normalizes $B_0$.

Its invariant spaces are precisely the geometric ones fixed by
Galois. These are the arithmetic cycle spaces. Indeed representatives
can be chosen over a finite Galois extension and their normalized
transfer has the prescribed class by averaging. The converse follows
by restriction. In the Lefschetz category this step uses transferred
products as in \cite[Definition~4.4]{KahnCL}. Both the coset union and
the arithmetic group have reductive identity components, the former
by finite index and the latter by semisimplicity. Their equality
follows by the same stabilizer argument. The kernel of the action on
all geometric tensors is the inverse image of $B_0$. For Lefschetz
tensors one can test this on $D$ by \cite[Theorem~5(b)]{KahnCL}.
The twisted action is the actual endomorphism action on the form
and the order of its image is the degree of the endomorphism field.
Since $B_0$ centralizes $D$, equality of the quotient orders suffices.

In the monodromy case restrict to the open subgroup killing the
cocycle. The connected closure is unchanged for a finite-index
subgroup by the dimension argument in Lemma~\ref{l:ixrank}. Hence
the twisted closure has the same identity component $B_0$ and each
of its components meets the dense image. This gives the same formula.
In all three cases $J_c^\circ=B_0^\circ$. Taking the quotient gives
the asserted description, and changing the cocycle representative
conjugates the formula by an element of $D^\times$, which centralizes
$B_0$. Effectivity in Lemma~\ref{l:formsseven} proves that every
entry of the list occurs.
\end{proof}

The parametrization classifies forms. Different classes can have the
same group. The formula determines the extensions from the base
representation and the geometric group and is not a procedure to
compute either input from equations. For a geometric isogeny class
without a $K$-model up to isogeny the list is empty.

\subsection{Invisible components and an extension without a section}
Let $A=E^m$ for a non-CM elliptic curve $E/K$. Then
$D=M_m(\Q)$ with trivial action. In each of the three cases
$B_0=\mathrm{GL}_2$ acting on the first factor of
$\Q_\ell^2\otimes\Q_\ell^m$ by the elliptic results of
Section~\ref{s:kahn}. One obtains the following exact test.

\begin{cor}[Projective multiplicity action]\label{c:formprojective}
The possible component groups for $E^m$ are precisely the projective
images of finite-image continuous representations
$c:\Gamma\to\mathrm{GL}_m(\Q)$. Their full groups are the images
of $\mathrm{GL}_2\times c(\Gamma)$ by tensor product. For every
finite Galois extension $L/K$ its group occurs for $m=[L:K]$.
Every component acts trivially on the geometric character spectrum
in all arities after algebraic closure of the coefficients.
\end{cor}
\begin{proof}
The cocycle equation is the homomorphism equation and the original
Galois matrices act on the first factor. The intersection of the
two factor groups inside the tensor representation consists exactly
of common scalar matrices. Indeed commuting with all matrix units
on both factors forces a scalar. This proves the description from
Theorem~\ref{t:formgroupseven}. The regular permutation representation
of the given Galois group is faithful even projectively, since a
permutation matrix is scalar only for the identity permutation.
Representatives of components from the second factor centralize
the first. Inner automorphisms therefore exhaust the action on the
connected group. Apply Proposition~\mbox{8.3~\cite{companion2}}.
\end{proof}

A trivial outer action alone does not give a splitting. We illustrate this issue with a prescribed finite component group.

\begin{ex}[A nonsplit extension with trivial outer action]\label{e:formnonsplit}
For some number field $K$ there is a form of $E^4$ in the isogeny
category whose group is a geometrically nonsplit extension of
$(\Z/2)^4$ by $\mathrm{GL}_2$ for each of the three choices above.
\end{ex}
\begin{proof}
Take $X=\operatorname{diag}(1,-1)$ and $Y$ the interchange matrix
of order two, so $XY=-YX$. On $\Q^2\otimes\Q^2$ generate $F$ by
$X,Y$ in each of the two positions. Every word has the form
$\pm X^aY^b\otimes X^cY^d$ with exponents zero or one. The sixteen
unsigned matrices are linearly independent because $1,X,Y,XY$
are a basis of $M_2(\Q)$, and $-1$ occurs as a commutator.
Thus $|F|=32$ and $F/\{\pm1\}=(\Z/2)^4$. Realize $F$ over some
number field by the symmetric group construction following
Theorem~7.4~\cite{series3}, and use this representation as the cocycle.
One may take $E$ to be the base change of the last elliptic curve
of Lemma~7.2~\cite{series3}.

If a section existed over the algebraically closed coefficients,
its values on the four generators would have the form
$A_i\otimes F_i$ with $F_i$ the indicated matrices and $A_i$ invertible
of size two, absorbing any scalar sign. Since these values commute,
$A_1,A_2$ anticommute, $A_3,A_4$ anticommute and the two pairs
commute across pairs. The first pair has no common invariant line,
since nonzero scalars cannot anticommute. Its commutant is scalar
by Schur's lemma. The last two matrices would be scalars, a
contradiction. Thus a trivial action on spectra does not even decide
splitting of the extension.
\end{proof}

\section{Four fullness comparisons with two-dimensional simple blocks}\label{s:galoisfull7}
The elliptic proof in Section~\ref{s:kahn} uses a plane for each
non-CM isogeny factor. The same dimension can occur after splitting
the endomorphism algebra of a much larger variety. We give a product
criterion in this setting. In the Ogus case we use individual
comparisons and a single Frobenius torus for the whole product.
This avoids assuming that a priori the joint Ogus group is connected.

\subsection{The geometric hypothesis}
In this section take $A$ over a number field $K$ and use degree-one
cohomology again. Remove multiplicities in the geometric isogeny
decomposition, keeping the following factors.
\begin{enumerate}
\item A product $C$ of pairwise geometrically nonisogenous CM
elliptic curves, possibly empty.
\item Pairwise geometrically nonisogenous simple factors $A_i$
with the following property. Over an algebraic closure of the
coefficients their degree-one space decomposes as
\[
 V_i=\bigoplus_{a\in I_i} W_a\otimes M_a,\qquad
 \dim W_a=2,\qquad
 \operatorname{End}^0_{\bar K}(A_i)^{\rm op}\otimes\overline\Q
       =\prod_{a\in I_i}\operatorname{End}(M_a)
\]
in Betti coordinates. The polarization pairs different summands
orthogonally and on each is the product of a nondegenerate
alternating form on $W_a$ and a nondegenerate symmetric form on
$M_a$. Take the $I_i$ disjoint.
\end{enumerate}
All factors, maps and endomorphisms can be defined after a finite
extension. The second condition includes non-CM elliptic curves and
simple varieties of dimension $g$ whose full geometric endomorphism
algebra is a totally real field of degree $g$. Indeed the Betti space
has dimension two over the field. Rosati fixes it pointwise, since a
nontrivial involution would admit a nonzero element $x$ with
$x^\dagger=-x$, making the trace of $x^\dagger x$ negative over the
totally real field. Its primitive idempotents after scalar extension
are thus self-adjoint, giving orthogonality and a nondegenerate
alternating form on each plane. Repetitions simply enlarge multiplicity
spaces using the product polarization. Degree-one realizations respect
isogenies and these descriptions transport through the comparison
isomorphisms.

For clarity on priority, the divisor-generation question and its
endomorphism criteria have a long history, including Ribet
\cite{RibetGalSeven}. Independence arguments for products in
$\ell$-adic cohomology include the work of Lombardo
\cite{LombGalSeven}. We use Kahn's formulation in terms of Lefschetz
groups \cite[Propositions~3.2, 3.7 and Theorem~4.1]{KahnFull}.
The de Rham--Betti literature includes the results of Kreutz, Shen
and Vial \cite{KSVdRB}. In the Ogus application we use Tang's
individual theorem \cite{TangVI}. The more general implication for
number fields proposed by Chen \cite{ChenGalSeven} is not needed.

On the full degree-one module let $U$ be the group centralizing all
geometric endomorphisms and preserving the polarization up to a
common multiplier. By \cite[(0.1) and Theorem~5]{KahnCL} it is the
geometric Lefschetz group. Over algebraically closed coefficients
its description is
\begin{equation}\label{eq:planesgroupseven}
 U=\{((g_a),u)\in\prod_a\mathrm{GL}(W_a)\times U_C
                  :\det(g_a)=\nu(u)\ \text{for every }a\}.
\end{equation}
Here $U_C$ is the CM group of Theorem~\ref{t:kahnformula} on the
geometric side, and if $C$ is empty we take $U_C=\mathbb G_m$ with
$\nu$ the identity. Indeed the commuting algebra of each matrix
algebra is the algebra on its plane and each plane contributes the
determinant as multiplier. On CM summands the centralizer is the
product of the field multiplication tori with a common norm.
After splitting, each CM pair has coordinates $(x,\nu/x)$. Thus
$U_C$ is a connected torus. Projection to $U_C$ has kernel
$\prod_a\mathrm{SL}(W_a)$ and has a section over the splitting field
using $\operatorname{diag}(\nu,1)$ in every plane. In particular $U$
is connected reductive.

\begin{lem}[Two ways to exclude identifications of planes]\label{l:planesgroupseven}
Over an algebraically closed field of characteristic zero let
$J\subseteq U$ be a closed subgroup with reductive identity component
and surjecting onto $U_C$. Either of the following conditions gives
$J=U$.
\begin{enumerate}
\item $J$ is connected, the planes are irreducible for $J$ and
distinct planes are pairwise nonisomorphic for $J$.
\item $J$ has rank $\rk U$ and its projection on each plane contains
the special linear group.
\end{enumerate}
\end{lem}
\begin{proof}
In both cases $J^\circ$ still projects onto $U_C$, by finite index.
In the first case its connected center acts on each plane by scalars.
The derived Lie algebra must project onto $\mathfrak{sl}_2$ there.
Indeed it is semisimple, it cannot act trivially by irreducibility
and every proper subalgebra of $\mathfrak{sl}_2$ is solvable by
dimension. In the second case the projections of $J^\circ$ contain
the special linear groups by finite index and connectedness, giving
the same Lie algebra conclusion.

Decompose the derived Lie algebra into its simple ideals. For each
plane exactly one ideal maps isomorphically onto $\mathfrak{sl}_2$.
The images are commuting ideals, and the kernel on a nonzero
contributing simple ideal is zero. Every ideal contributes because
the derived Lie algebra has zero projection to $U_C$ and the total
representation is faithful. If an ideal contributes to two planes,
their representations on the derived Lie algebra are isomorphic,
since $\mathfrak{sl}_2$ has only one irreducible two-dimensional
module up to isomorphism. The center of the Lie algebra acts on both
by the same scalar, half the differential of the common determinant.
The intertwiner is then equivariant for $J^\circ$ since its stabilizer
has full Lie algebra. This contradicts the first condition.

Under the second condition, let $h$ be the number of simple ideals
and $n$ the number of planes. The connected center maps with finite
kernel to $U_C$ because in the kernel its coordinates are scalars
of determinant one on each plane. Hence
\[
 \rk J\le \dim U_C+h\le \dim U_C+n=\rk U .
\]
Equality forces $h=n$, excluding any repeated ideal. In both cases
the whole product of special linear groups is contained in $J^\circ$
by equality of the derived Lie algebras and connectedness. Surjection
to $U_C$ now gives equality.
\end{proof}

\subsection{The arithmetic comparison}
We use the four generated categories and the rational transferred
Lefschetz category of Section~\ref{s:kahn}, now for $A$. The individual
Ogus input will come from the separate real and quaternionic cases
in Tang's proof. It is important here to use those results in their
full range, since the dimension of an individual factor may be composite.

\begin{thm}[Products and their arithmetic forms]\label{t:glfullseven}
Under the stated geometric hypothesis all four equivalences of
Proposition~\ref{p:kahnreal} hold for $A$. Explicitly,
\begin{align*}
 \mathcal L_\C(A_\C)&\simeq\mathcal B_{\rm Hdg},&
 \mathcal L_K(A)&\simeq\mathcal B_{\rm dRB},\\
 \mathcal L_K(A)&\simeq\mathcal B_{\rm Og},&
 \mathcal L_K(A)_{\Q_\ell}&\simeq\mathcal B_\ell
 \qquad\text{for every }\ell .
\end{align*}
In particular the connected $\ell$-adic group is the extension of
the Mumford--Tate group, and this group equals $U$ in Betti
coordinates. All assertions hold for arbitrary multiplicities and
forms up to isogeny. The equivalences induce homeomorphisms on
the corresponding spectra in every arity.
\end{thm}
\begin{proof}
We first work over a sufficiently large finite Galois extension $L/K$
on which all the indicated geometric data are defined. For the
$\ell$-adic comparison at a fixed prime, enlarge it to obtain
connected monodromy. For de Rham--Betti enlarge it as in
\cite[Lemma~6.2 and \S6.3]{KahnFull}, applied to the entire
degree-one object. In detail, extension to $\overline\Q$ gives a
connected group by Andr\'e's finite torsor argument there. A finite
quotient would give a comparison point in a finite torsor, hence
a comparison matrix over $\overline\Q$ and a trivial object after a
choice of Betti basis. The group over $\overline\Q$ in this argument
refers to extension of the field of the de Rham space, keeping
rational Betti coefficients. The descending system of algebraic
subgroups stabilizes at a finite extension by Noetherianity, since
the finite-dimensional subobjects and maps descend to finite
extensions. These enlargements can depend on the realization. The
Hodge group with homotheties is already connected.

For these three realizations the group of the generated category,
after splitting coefficients, is a connected reductive subgroup $J$
of $U$ with commutant exactly the geometric endomorphism algebra
acting by pullback, extended to the coefficient field. Here we use
semisimplicity and degree-one fullness as recorded in
\cite[Lemma~6.1 and \S6]{KahnFull}. For Hodge structures the
degree-one assertion follows from the analytic description of
abelian varieties, for $\ell$-adic cohomology from Faltings \cite{FaltingsFive} and
for de Rham--Betti from the analytic subgroup theorem
\cite[Corollary~5.11]{KSVdRB}. The
endomorphism assertion for general tensor words has not been used.
Commutation with the geometric endomorphisms and compatibility
with the polarization give the inclusion. The group projects
onto $U_C$ by the elliptic theorem applied to the whole CM
subproduct and Tannakian duality for the full generated subcategory.
When $C$ is empty this is surjectivity to the Tate torus, since
no nonzero power of the Tate line is trivial by the weight
argument of Proposition~\ref{p:kahnreal}.

Projecting by a primitive matrix idempotent in each multiplicity
algebra gives $W_a$ in the split representation. Its commutant is
the corresponding corner of the full commutant, hence scalar.
Complete reducibility implies irreducibility. The off-diagonal
corners between distinct planes vanish, so they are nonisomorphic.
Lemma~\ref{l:planesgroupseven}(1) gives $J=U$. In particular the
geometric Hodge classes on all powers are spanned by geometric
divisor products, by the Lefschetz description of the invariant
spaces. Equality of invariant spaces descends from the splitting
field by faithful flatness. The two connected groups for Hodge and
$\ell$-adic cohomology have the asserted identification by comparison.

We next verify the individual Ogus comparison for every nonelliptic
simple factor $A_i$. Put $g=\dim A_i$, let $D_i$ be its geometric
rational endomorphism division algebra, let $F$ be the center,
$e=[F:\Q]$ and $m^2=[D_i:F]$. The split central idempotents
correspond to the $e$ embeddings of $F$, and all the matrix factors
have size $m$. The orthogonality in the geometric hypothesis makes
each central idempotent self-adjoint. The Rosati involution thus fixes
$F$ pointwise. Consequently $F$ is totally real. Indeed its elements
act by self-adjoint operators for the positive definite real form
obtained from the polarization and the complex structure, since they
commute with that structure. All their eigenvalues are real and each
embedding occurs.

Counting dimensions in the split representation and then regarding
the rational Betti space as a module over a division algebra gives
\[
              2g=2em,\qquad em^2\mid 2g .
\]
The divisibility follows by choosing a basis over $D_i^{\rm op}$.
Thus $m=1$ or $m=2$. In the first case $D_i=F$ and $g=e$.
In the second case $g=2e$ and $D_i$ is quaternionic. To see the
last assertion, take a nonzero element $u$ of reduced trace zero.
The degree-two characteristic identity gives $u^2\in F^\times$.
Conjugation by $u$ is an involution with two-dimensional fixed
space $F[u]$, as seen after diagonalizing $u$ over a splitting
algebraic closure. Take a nonzero vector $v$ in its negative
eigenspace. Then $uv=-vu$, and $v$ has reduced trace zero by
invariance of the trace under conjugation. Thus $v^2\in F^\times$.
The spaces $F[u]$ and $F[u]v$ are the two eigenspaces, giving the
quaternion presentation.

These are precisely the hypotheses needed here from Tang
\cite[Propositions~4.2.2 and 4.2.5 of
\href{https://arxiv.org/abs/1510.01357}{\textup{arXiv:1510.01357}}]{TangVI}
in the real field and quaternion cases respectively. The varieties
are geometrically simple and polarized over a number field. Tang's
conclusion identifies absolute Tate tensors with Hodge tensors under
comparison. A morphism from the unit to a mixed word in the individual
Ogus category over $L$ gives such a tensor, since it is fixed by
semilinear Frobenius away from finitely many places. By the Hodge
part already proved, its class is a rational combination of projected
divisor products. The divisor classes on all powers are defined
rationally over $L$ once all endomorphisms are defined. Indeed a
polarization identifies the rational N\'eron--Severi space with the
symmetric rational endomorphisms and normalized transfer descends
invariant classes. Conversely algebraic classes define Ogus morphisms.
This proves the individual comparison over every sufficiently large
field. For elliptic factors and the entire CM subproduct we have
Proposition~\ref{p:kahnreal}.

Denote the generated $\Q$-linear category by $\mathcal O$,
its de Rham fiber functor to $L$-spaces by $\omega$ and the group
$\operatorname{Aut}^{\otimes}(\omega)$ over $L$ by $J_L$. We write
$J$ for its extension to an algebraic closure. The coefficient
distinction matters here \cite[\S6.4]{KahnFull}. For any two objects
$X,Y$ we have a natural isomorphism
\begin{equation}\label{eq:ogusdescseven}
 L\otimes_{\Q}\ch_{\mathcal O}(X,Y)
       \ \xrightarrow{\ \sim\ }\ \ch_{J_L}(\omega X,\omega Y).
\end{equation}
We detail the descent. By Tannakian reconstruction
\cite[Theorem~3.9]{DM}, $\mathcal O$ is the representation category
of its gerbe of fiber functors. Over $L$ the point $\omega$ identifies
that gerbe with the classifying gerbe of $J_L$. Let $H$ be the
right-hand space of \eqref{eq:ogusdescseven}. Forming it commutes
with flat base change since equivariance is the kernel condition
given by the difference of the two coaction maps on linear maps.
Over $L\otimes_{\Q}L$ the two pullbacks of $\omega$ are locally
tensor isomorphic for the faithfully flat topology. Such an
isomorphism $a$ carries a map $f$ in the first pullback of $H$ to
$a_Y f a_X^{-1}$ in the second. The result is independent of $a$
by equivariance of $f$. These local identifications therefore glue
and satisfy the cocycle condition by composition. A descended map
gives a morphism of the two gerbe representations, since after
this cover the maps agree on the overlap and commute with all
automorphisms. Conversely any such morphism supplies a descended
map. Faithfully flat descent of vector spaces now gives
\eqref{eq:ogusdescseven}. In particular, if a rational subspace
of algebraic morphisms exhausts the right-hand space after scalar
extension, its rational cokernel vanishes by faithful flatness.

The group is contained in the de Rham form of $U$ because algebraic
endomorphisms commute with Frobenius and the polarization takes
values in the Tate line. It is reductive up to components by
semisimplicity of degree one
\cite[Lemma~6.1 and Proposition~3.2(c)]{KahnFull}, using the degree-one input of Andr\'e
\cite[Theorem~7.1.7.5]{AndreBookGalSeven}. The individual
comparison and the elliptic theorem imply that the projection to
each individual factor group, and to the whole CM subproduct, is
onto. Indeed all their mixed invariant tensors coincide with the
Lefschetz tensors. The pointwise stabilizer argument in
Proposition~\ref{p:vilattice} identifies the individual groups,
and the full generated subcategories give surjective maps by
\cite[Proposition~2.21]{DM} after neutralization. For an empty
CM subproduct the multiplier is again surjective, by the residue
field Frobenius on Tate powers. In particular every plane projection
contains its special linear group.

We justify the rank equality without first assuming Ogus fullness
for the product. Over $L$ the group of the de Rham fiber functor
is the stabilizer of all the mixed Ogus tensors from the unit.
Indeed \eqref{eq:ogusdescseven} with $X=\one$ identifies the
invariant spaces with the $L$-spans of the rational morphisms.
The projector argument of Proposition~\ref{p:vilattice} thus applies
after neutralization. By Noetherianity a finite set of the original
tensors suffices. Outside a finite set of places $x$ of $L$ we have
good reduction, $L_x/\Q_p$ is unramified and each of these tensors
is fixed by the local semilinear Frobenius $\phi_x$. Write
$f_x=[L_x:\Q_p]$. The iterate $F_x=\phi_x^{f_x}$ is $L_x$-linear
and satisfies the finitely many stabilizer equations, hence belongs
to $J_L(L_x)$.

Use the semisimple part $F_{x,s}$ of this iterate. It belongs to
$J_L(L_x)$ by multiplicative Jordan decomposition in characteristic
zero. Its eigenvalues with multiplicities are those of $F_x$, so
good reduction comparison of crystalline and \'etale characteristic
polynomials for abelian varieties gives the eigenvalues used in
Lemma~\ref{l:ixrank}, as in \cite[\S3.1]{TangVI}. Reversing the
Frobenius convention inverts all eigenvalues and leaves the
multiplicative rank unchanged. The identity component of the Zariski
closure of $\langle F_{x,s}\rangle$ over $\overline{L_x}$ is a
torus in $(J_L^\circ)_{\overline{L_x}}$ of dimension $r_x$ by
the monomial calculation of Lemma~\ref{l:ixrank}. No assertion
of semisimplicity of the original iterate is needed.
That lemma, applied over $L$ outside the finite
exceptional set, supplies a place with $r_x=\rk U$ by the already
proved $\ell$-adic comparison for the product. Hence
$\rk J=\rk U$. Lemma~\ref{l:planesgroupseven}(2) proves equality,
including the possible component issue.

Finally descend each arithmetic assertion to $K$. A morphism
between realized words gives, over $L$, the projected class of a
rational cycle combination, with $\Q_\ell$ coefficients in the
\'etale case. Its class is fixed by $\operatorname{Gal}(L/K)$
in the \'etale or de Rham realization by functoriality, using the
de Rham component also for de Rham--Betti. Apply normalized
transfer to the geometric representative. After restriction its
class is the Galois average of the given invariant class, hence realizes
the original morphism since extension on those underlying vector
spaces is faithful. This proves fullness on words over $K$.
Faithfulness on the transferred category follows from the comparison
of equivalences in \cite[Theorem~3]{KahnCL}. Semisimplicity of
degree one over $K$ and lifting idempotents as in
Proposition~\ref{p:kahnreal} prove essential surjectivity.
The argument was for the given $A$ after an isogeny over $L$,
so it already treats arbitrary forms. Tensor equivalences and
their inverses preserve the state operations, preorder and
pointwise topology, giving the last assertion.
\end{proof}

The use of a common maximal Frobenius torus prevents two individually
full Ogus factors from being identified diagonally. For higher-dimensional simple blocks the two-dimensional
argument excluding such identifications would need a replacement. The component formula of Theorem~\ref{t:formgroupseven}
now describes the arithmetic form of these equivalences. In this
family $U$ is connected, so the finite quotient is precisely the
Galois action on geometric endomorphisms. The comparison does not
require the smaller algebra generated by divisors already defined over
the ground field to contain all transfers.

\begin{proof}[Proof of Theorem~\ref{AG}]
Lemma~\ref{l:formsseven} gives the possible descent data.
Computing the groups of the descended objects by
Theorem~\ref{t:formgroupseven} proves the first assertion.
Theorem~\ref{t:glfullseven} applies to every one of those objects,
since the hypothesis on the geometric factors is unchanged by
the twist. This proves all four comparisons in the stated family.
\end{proof}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Simplicity, descent and prescribed graphs}}
{\centering\small\scshape Simplicity, descent and prescribed graphs\par}\nopagebreak
\section{A spectral criterion for the simplicity variant of Kahn's question}\label{kh13:sec}
Kahn \cite[Question~6.3]{KahnCL} asks in a variant whether simple
objects for his functor (4.1) stay simple modulo numerical
equivalence. O'Sullivan's counterargument, recorded there, settles
the unrestricted yes-or-no question negatively. We characterize
preservation on a tensor subcategory, give a bound for detecting
failure from a missing endomorphism, and construct examples where
every two-site character extends and three-site extension fails by
an unbounded margin. For disconnected groups we reduce the
remaining question to finitely many crossed algebras. A family
of simultaneous quartic twists distinguishes simplicity from
fullness and from the existence of a Lefschetz projector for a
prescribed inclusion in the dominant-map case. The general
Chow problem still involves the tests of
Section~3~\cite{series4}. We also give a direct argument for
exactness of continuous descent as in (5.6) of \cite{KahnCL},
without assuming semisimplicity.

\subsection{One group and its connected part}
Let $A$ be a positive-dimensional abelian variety over a subfield
$k\subseteq\C$, and fix $\bar k\subseteq\C$. In the smaller category
$\operatorname{LMot}_{\rm num}(k)_0$ of \cite[Corollary~4.1]{KahnCL},
use the full tensor subcategory $\mathcal L$ generated by $V=Lh^1(A)$.
Use $\mathcal N$ generated by $h^1(A)$ in ordinary numerical motives.
Write $J:\mathcal L\to\mathcal N$ for (4.1) on these categories.
Use rational coefficients and modified symmetry on both sides.
In particular, the source uses products of divisors defined over $k$,
without adjoining transfers of arbitrary geometric products.

The two categories are semisimple neutral Tannakian with the Betti
fiber and have algebraic groups $U$ and $H$ with $H\subseteq U$.
Indeed Kahn \cite[Theorem~3, Corollary~4.1 and \S5.5]{KahnCL}
gives the source, including generation of $Lh(A)$ by $V$. For the
target use Jannsen and Lieberman \cite{JannsenFive,LiebermanFive}
as in Section~\ref{s:appfive}. For a cycle defined over $k$, numerical
triviality over $k$ implies it over $\bar k$ by transferring a
complementary test cycle from a finite extension. Over $\C$ the
same follows by spreading a test cycle and specializing it to a
$\bar k$-point as in that section. Thus Betti realization is faithful
on the numerical quotient over $k$. In both categories a polarization
supplies the Tate line. Their groups act faithfully on the common
Betti space of $V$, and restriction of representations along the
closed immersion gives $J$ by reconstruction \cite{DM}.

\begin{thm}[Simplicity and three sites]\label{kh13:criterion}
If $U$ is connected the following are equivalent.
\begin{enumerate}
\item Every rational simple object of $\mathcal L$ stays simple under $J$.
\item The image of $J^*:\Delta_3(\mathcal N)\to\Delta_3(\mathcal L)$
is dense.
\item $J$ is fully faithful, equivalently every rational numerical
class on each power of $A$ over $k$ is a sum of products of divisor
classes over $k$.
\item All geometric endomorphisms of $A$ up to isogeny are defined
over $k$, and all rational numerical classes on every power of
$A_{\bar k}$ are generated by geometric divisors.
\end{enumerate}
For arbitrary $U$, failure of the density test always gives a
rational simple $S$ of Betti dimension greater than one with
$\one$ a summand of $JS$.
\end{thm}

\begin{proof}
A rational line $L$ of $\mathcal L$ for which $JL\simeq\one$ has
$L^{\otimes 2}\simeq\one$ already in $\mathcal L$. To see this,
embed it in a tensor word in $V$ and Tate twists, projecting to
a single nonzero word after splitting a sum and using the
polarization to replace duals. Its Hodge type is $(0,0)$.
The word has weight zero, and its tensor polarization restricts
nontrivially to this rational line by positivity on type $(0,0)$.
This pairing is in $\mathcal L$, since it is built from the
polarization of $A$, symmetries and Tate pairings. The induced
map $L^{\otimes2}\to\one$ is a nonzero map of lines and hence an
isomorphism. In particular such a line is trivial on $U^\circ$.

Suppose every simple $S$ with $\ch(\one,JS)\ne0$ has dimension one.
Its image is then trivial, so by the preceding paragraph it is a
finite-monodromy object of $\mathcal L$. For each $X\in\mathcal L$
all maps $\one\to JX$ therefore factor through $J(X_{\rm fin})$,
by decomposing $X$ into simples. The connected detection criterion
of Corollary~\ref{c:subfull} gives density. The contrapositive
proves the last assertion, since any nonzero map from the unit
splits by semisimplicity. Preservation of every simple implies the
hypothesis just used by faithfulness of the Betti fiber.

If $U$ is connected, density gives $H^\circ=U$ by
Theorem~\ref{t:subdetect}, and hence $H=U$. Conversely, full
faithfulness gives an equivalence since the image generates and
all idempotents lift. Such an equivalence preserves simplicity.
The cycle formulation in (iii) follows by taking maps from the
unit into twisted powers of $h(A)$ and, in reverse, by taking
matrices and corners of correspondences on products of powers.

We give the descent argument for (iv) explicitly. For a numerical
geometric class $x$ on a twisted power choose its finite orbit
$x_1,\ldots,x_e$ under $\operatorname{Gal}(\bar k/k)$. Underlying
Betti vectors need no action of Galois on Betti cohomology here.
The orbit is taken on algebraic cycles modulo numerical
equivalence. The tensors
\[
              \sum_{i=1}^e x_i^{\otimes j}\quad(1\le j\le e)
\]
are classes over $k$ by normalized transfer, using exterior
products and multiplying the average by $e$. They are fixed by
$H$. In the symmetric algebra of the ambient Betti space, the
Newton identities therefore make the coefficients of
$\prod_i(t-x_i)$ fixed. Unique factorization after extension to an
algebraic closure of $\Q$ shows that $H$ permutes these vectors.
The connected group $H^\circ$ fixes them individually. If
$H=U$ is connected, each $x_i$ consequently comes from a
Lefschetz class over $k$ by reconstruction. Betti equality implies
numerical equality. Apply the same argument to endomorphisms on
$h^1$, or to their graphs, to see that the geometric endomorphisms
are Galois fixed. The action of endomorphisms on degree one is
faithful by the complex uniformization of an abelian variety, and
Galois-fixed endomorphisms descend, clearing denominators first.

Conversely, under (iv) all geometric divisor classes on each power
descend with rational coefficients. Indeed a polarization over $k$
identifies the geometric rational N\'eron--Severi space with the
Rosati-symmetric part of the endomorphisms up to isogeny, on powers
using matrices. Invariance gives descent by averaging. A class over
$k$ becomes a polynomial in these divisors geometrically. It equals
that polynomial over $k$ since restriction on rational numerical
classes is injective by the projection formula. This proves (iii).
\end{proof}

In particular, for $A$ geometrically isogenous to a product of
elliptic curves, the second half of (iv) is automatic by
Imai \cite{ImaiCat} and the divisor argument of
Corollary~3.5~\cite{series3}, applied over the algebraic closure.
With $U$ connected this gives a criterion for forms of products,
including those which have no elliptic factor over $k$.

\subsection{What remains for a disconnected group}
The finite correction can be stated using just twists by lines
once a test on finite objects has passed. We retain rational
coefficients, so an endomorphism algebra of a simple need not be
the coefficient field.

\begin{prop}\label{kh13:finite}
For arbitrary $U$ the following three conditions together are
equivalent to preservation of every simple by $J$.
\begin{enumerate}
\item The image on three-site spectra is dense.
\item Every finite-monodromy simple $F$ with $\ch(\one,JF)\ne0$
is a line.
\item Let $\Lambda$ consist of the isomorphism classes of lines
$L$ with $JL\simeq\one$. For each simple $S$ in $\mathcal L$ the
following algebra, with product specified below, is a division
algebra:
\[
       \bigoplus_{L\in\Lambda}\ch_{\mathcal L}(L\otimes S,S).
\]
\end{enumerate}
The group $\Lambda$ is finite of exponent dividing two.
\end{prop}
\begin{proof}
The line argument above makes $\Lambda$ a subgroup of the
characters of the finite geometric component group with values
in $\{\pm1\}$, proving the bound. Conditions (i) and (ii) are
necessary by Theorem~\ref{kh13:criterion} and simplicity.
Assume them. By (i) a simple having an $H$-fixed vector contains
a nonzero $U^\circ$-fixed subspace since $H^\circ=U^\circ$.
This subspace is defined over $\Q$ and $U$-stable, hence is
the entire simple. By (ii) the contributing simples are precisely
the lines in $\Lambda$.

Choose representatives and isomorphisms $t_L:\one\to JL$,
taking the identity for the unit. Identify $L\otimes M$ with
the chosen representative of its class by the unique isomorphism
carrying $t_L\otimes t_M$ to $t_{LM}$ after applying $J$.
This is possible by rescaling any isomorphism over $\Q$.
Multiply $f$ of degree $L$ and $g$ of degree $M$ by
$f(1_L\otimes g)$ under this identification. The map
$f\mapsto Jf(t_L\otimes1_{JS})$ is an algebra map to
$\operatorname{End}_{\mathcal N}(JS)$. It is bijective by rigidity
and the decomposition of $S\otimes S^\vee$ into simples, since
only the indicated lines contribute maps from the unit after $J$,
each with a one-dimensional invariant space. This proves
associativity as well. Semisimplicity makes division of the
endomorphism algebra equivalent to simplicity of $JS$. This
gives both directions. Theorem~\ref{kh29:finite} below replaces this
quantification over simples by finite data from the two groups.
\end{proof}

\subsection{A bound on a first splitting witness}
The original argument of O'Sullivan uses a deficiency of divisor
classes. A nontrivial field of definition of endomorphisms gives
a bound on the codimension where one must look, even without an
assumption on geometric generation by divisors.

\begin{thm}\label{kh13:bound}
Assume $U$ connected and let $D$ be the geometric endomorphism
algebra acting on degree one, with nontrivial finite Galois
image $\Pi$. With the notation of Theorem~4.1~\cite{series3} for
the representation $D$, there exists
\[
 2\le r\le\beta(D)\le\beta(\Pi)\le|\Pi|
\]
such that $(V^\vee\otimes V)^{\otimes r}$ contains a rational
simple $S$ of dimension greater than one whose image contains
$\one$. There is a numerical class of codimension $r$ on $A^{2r}$
over $k$ outside the divisor algebra. If $D$ is commutative
one can always take $r=2$.
\end{thm}
\begin{proof}
Regard $D$ as a subspace of the Betti endomorphisms of $V$.
Every $\Pi$-invariant element of $\operatorname{Sym}^r D$, included
by averaging permutations into the tensor power, gives an
$H$-fixed vector by transfer. In degree one these lie in the
$U$-invariants by Kahn's correspondence calculus for graphs of
homomorphisms \cite[Corollary~4.1]{KahnCL}. If $U$ fixed all the
indicated invariants through $\beta(D)$, multiplication in the
ambient symmetric algebra would make it fix all higher degrees
by the definition of that bound. This implication does not
require $U$ to preserve $D$. Applying the finite-orbit polynomial
argument of Theorem~\ref{kh13:criterion} to each element of $D$
would make all of $D$ fixed by $U$. This would imply descent of
every endomorphism, a contradiction.

Thus an $H$-fixed vector fails to be $U$-fixed at some indicated
degree. Project to a nontrivial rational simple summand with
nonzero component. It cannot be a line by connectedness and
the line argument. The tensor power embeds in $h^{2r}(A^{2r})(r)$
by the polarization $V^\vee\simeq V(1)$ and the degree-one
projectors on each factor. Both inclusion and retraction are
Lefschetz correspondences. Hence the class obtained this way
cannot be a product sum of divisors over $k$.

If $D$ is commutative it is a product of number fields. The
pairing $(a,b)\mapsto\operatorname{Tr}_{D/\Q}(ab)$ is nondegenerate
and invariant under all algebra automorphisms. Its inverse tensor
in $\operatorname{Sym}^2 D$ has image exactly $D$ under contraction
in the ambient endomorphism space. If $U$ fixed this tensor,
conjugation would preserve $D$ and act by algebra automorphisms.
That automorphism group is finite since over an algebraic closure
it permutes the primitive idempotents. Connectedness would fix
$D$ pointwise, again a contradiction. This proves the claim.
\end{proof}

\subsection{Weil restrictions with an unbounded spectral discrepancy}
Take a number field extension $L/k$ of degree $d\ge2$ and an
elliptic curve $E/L$ without CM whose $d$ conjugates are pairwise
geometrically nonisogenous. Put $A=\operatorname{Res}_{L/k}E$.

\begin{cor}\label{kh13:weil}
The pullback on two-site spectra is surjective. At three sites
the image misses a nonempty open set meeting every ordinary fiber,
and the valuation rank difference is
\[
                  \rho_3(U)-\rho_3(H)=d(d-1).
\]
A simple witnessing failure of preservation occurs on $A^4$
in codimension two for all $d$.
\end{cor}
\begin{proof}
The geometric algebra is $\Q^d$ with transitive permutation action,
so the rational endomorphism algebra over $k$ is $\Q$. Thus
$U=\operatorname{GSp}_{2d}$ by \cite[\S5.5]{KahnCL}.
The orbit polynomial argument above forces $H^\circ$ to centralize
the geometric idempotents. Use the product polarization, which
descends by permutation invariance. The centralizer in $U$ is the
product of $d$ copies of $\mathrm{GL}_2$ with equal determinants.
Conversely, $H^\circ$ contains the Mumford--Tate group, since
all numerical correspondences are represented by Hodge classes
and the latter group is connected. That group contains the
product of the $d$ copies of $\mathrm{SL}_2$ by Imai
\cite[p.~368]{ImaiCat}, as well as the common homotheties.
Together these generate the displayed centralizer geometrically,
by taking a square root of the common multiplier. Thus $H^\circ$
is this centralizer. The two absolute ranks are $d+1$ and the
dimensions are $2d^2+d+1$ and $3d+1$, respectively.
Apply Theorems~\ref{t:subdetect} and~\ref{t:subval}. The final
assertion is Theorem~\ref{kh13:bound} for $\Q^d$.
\end{proof}

Such curves exist for each extension. Choose a prime of $k$
splitting completely in a normal closure by Chebotarev
\cite{ChebRes}. Choose $j\in L$ with negative valuation at one
prime of $L$ above it and valuation zero at all others, using
the reciprocal of an element chosen by the Chinese remainder
theorem. Use the elliptic model of Corollary~\mbox{7.5~\cite{companion5}}.
At the primes of the normal closure over the chosen prime, the
negative valuation sets of distinct conjugates are nonempty and
disjoint because the decomposition group is trivial. The integrality
of singular moduli and preservation of local integrality of $j$
under isogeny \cite{SutherlandK} give the required properties.

There is also a finite test on states. In a semisimple neutral
category let $u(X)$ be the largest $r$ for which the neutral
diagonal $D_2(r)$ is a restriction of the coevaluation of $X$,
allowing $r=0$. Then $u(X)=\dim\ch(\one,X)$, since every map
from either leg to a sum of units factors through its unit
isotypic summand and on those summands coevaluation is the
ordinary identity matrix. For the witness $S$ above one has
$u(S)=0$ and $u(JS)\ge1$. Both coevaluations give exactly the
same rational Betti matrix in the same bases. Direct sums of
$t$ copies give a difference of at least $t$, by additivity of
the unit multiplicity. Consequently no rule using only that
underlying matrix and its total cohomological weight can recover
the test in both categories. This statement concerns the loss
of information under forgetting the local maps. It does not
preclude the group-theoretic proof above or other proofs using
additional data.

\subsection{A sharp obstruction on the square and a prescribed graph}
The preceding family permits a more precise calculation. Put
$B=A^2$, $g=2d$ and let $\Pi$ be the transitive permutation group
on the $d$ embeddings of $L/k$ obtained from a normal closure.
Let $s$ and $t$ count its orbits of unordered pairs of distinct
embeddings for which the setwise stabilizer does, respectively
does not, contain a permutation interchanging the pair. Write
$X=Lh^4(B)(2)$ in the smaller category.

\begin{thm}\label{kh13:square}
For the Weil restrictions of Corollary~\ref{kh13:weil},
\[
 u_{\mathcal L}(X)=6,\qquad
 u_{\mathcal N}(JX)=1+6s+9t .
\]
In particular a rational simple witnessing failure already occurs
in $Lh^4(A^2)(2)$. There exists a dominant generically finite rational
map $f:B\dashrightarrow\mathbb P^g$ over $k$ whose normalized graph
projector $p_f$ of (3.1)~\cite{series4} satisfies
\[
 p_f\in\widetilde L^g(B\times B),\qquad
 (p_f)_{\rm num}\notin L^g_{\rm num}(B\times B).
\]
The first assertion about the projector holds in rational Chow.
The same summand up to isomorphism also admits a projector in
$L^g(B\times B)$ over $k$.
\end{thm}
\begin{proof}
Over a normal closure write $B=\prod_i B_i$ with
$B_i=E_i^2$ for the conjugates $E_i$. Since the curves are
pairwise nonisogenous, geometric numerical divisors split as a
direct sum of the three-dimensional spaces $D_i$ on $B_i$.
Each $D_i$ has the same ordered basis given by the two coordinate
origin divisors and the diagonal, by the polarization description
using symmetric two-by-two matrices. The group simply permutes
these labeled bases. Put $o_i=[(0,0)]$ on $B_i$, using the same
notation after pullback to $B$.

All numerical classes in codimension two geometrically are generated
by divisors as above. Their space is the direct sum
\[
          \bigoplus_i\Q o_i\quad\oplus\quad
          \bigoplus_{i<j}D_i\otimes D_j .
\]
Indeed these products span, and independence follows from the
distinct K\"unneth multidegrees and injectivity on the individual
factors in Betti realization. Descent by transfer gives the
invariants. The first summand contributes one dimension. Each
pair orbit contributes the full tensor square of a three-space
if there is no swap and its symmetric square otherwise. This
gives the second count. The divisors over $k$ are the diagonal
copy of the three-space. Projecting products of two such divisors
to any one pair gives symmetrization, injective on the symmetric
square. Thus their span has dimension six and has zero intersection
with the first direct summand. In particular
$\eta=\sum_i o_i$ descends but lies outside the span. The
coevaluation test gives the first count as well. Projection of
$\eta$ to a nontrivial simple proves the splitting assertion as
in Theorem~\ref{kh13:bound}.

Let $Y$ be the union of the $d$ inverse images of the origins
of the $B_i$. This reduced union descends to $k$ since its ideal
is invariant under the finite Galois action. Its codimension is
two and its fundamental class is $\eta$. On a splitting field
its ideal is the product of the pulled-back origin ideals.
On affine product charts this follows by choosing a vector-space
complement to each ideal in the corresponding coordinate ring.
The intersection of the pulled-back ideals consists precisely of
the tensor product of the ideals. The product of the individual
blowups is therefore the blowup of $Y$. Indeed on such charts the
Rees algebra is the equal-degree subalgebra of the tensor product
of the Rees algebras. Localizing at a product of degree-one
generators and taking degree zero gives the tensor product of the
individual degree-zero localizations, by clearing denominators
to a common degree. These charts cover the two schemes and
the identifications glue. The exceptional divisor $E$ is the
sum of the individual exceptional divisors $F_i$ pulled back to
this product, by the product formula for the ideal.

Choose a very ample class $D$ on $B$ over $k$ and write
$\pi:\operatorname{Bl}_Y B\to B$. For $b$ large
$b\pi^*D-E$ is very ample by the embedding argument of
Lemma~3.6~\cite{series4}. Choose $g+1$ sections with empty common
zero locus, possible over the infinite field $k$ since this is
a nonempty open condition. The morphism to $\mathbb P^g$ is
finite surjective since no curve is contracted. Restrict off
$Y$ to obtain $f$. As in that lemma,
\[
 a_j=f^*H^j=\pi_*\big((b\pi^*D-E)^j\big),\qquad
 a_2=b^2D^2-\eta .
\]
Here $H$ is the hyperplane class. On each surface blowup the
exceptional curve pushes to zero, its square pushes to $-o_i$
by the normal bundle $\mathcal O(-1)$, and higher powers vanish.
Expanding on the product therefore shows that every $a_j$ on
the splitting field is a polynomial in $D$ and the $o_i$.
These are products and sums of divisors even in rational Chow.
Consequently $\sum_j (a_{g-j}\times a_j)/m_j$ belongs to the
transferred divisor algebra by normalized descent.

The positivity and normalization argument of
Lemma~3.3~\cite{series4} and (3.1)~\cite{series4} works over $k$.
The positive intersection numbers can be checked after embedding
in $\C$ and the projective bundle formula holds over $k$.
If the resulting $p_f$ were numerically Lefschetz over $k$, its
action on $D^2$ would be numerically Lefschetz by Kahn's
pushforward theorem \cite[Theorem~1]{KahnCL}. This action is
$\deg(D^2 a_{g-2})a_2/m_2$, a nonzero multiple because $a_{g-2}$
is effective and nonzero numerically, by the same positivity
argument. This contradicts the assertion about $\eta$.
Finally, using $g+1$ general sections of $bD$ on $B$ itself
gives a finite morphism to the same projective space. Its
columns are powers of $bD$, so the corresponding projector
lies in the smaller divisor algebra and its image is again
$h(\mathbb P^g)$. This proves the last assertion.
\end{proof}

For a cyclic extension of odd degree $d\ge3$ one has $s=0$ and
$t=(d-1)/2$, by the regular cyclic action on the embeddings.
Such extensions occur in unbounded degrees already in the
cyclotomic fields of conductor $p^2$ for odd primes $p$, by
taking a cyclic quotient of order $p$. Thus the first count stays
six while the second grows without bound, for a single
cohomological summand each time. This distinction is invisible
on the common underlying Betti coevaluation. The graph example
separates a prescribed projector from its isomorphism class in
the special case of Kahn's question. It does not decide membership
for a general splitting.

\subsection{The growth of the two-site discrepancy detects the three-site obstruction}
The preceding example has equal absolute ranks. Nevertheless the
growth of a finite two-site test knows the loss of dimension. This
test uses the number of unit diagonals obtainable by exact restriction,
which need not be detected by the monotone characters on two sites.
The analytic argument belongs to classical asymptotics of invariant
tensors. See the work of Stolz and Tate extending Biane
\cite{kh13:ST} and, for comparison of a group with its maximal torus,
the recent manuscript of Zeng \cite{kh13:Zeng}. We include the
argument for arbitrary subgroup inclusions, allowing disconnected
groups and reducible generators, to specify its relation to spectral
extension and the finite index.

\begin{thm}[A multiplicity criterion for spectral extension]\label{kh13:growth}
Let $H\subseteq U$ be a closed inclusion of algebraic groups over
$\Q$ with reductive identity components. Choose a faithful
representation $V$ of $U$. For $W=\one\oplus V$ put
$X_n=(W^\vee\otimes W)^{\otimes n}$ and
\[
 R_n=\frac{u_{\operatorname{Rep} H}(X_n)}
            {u_{\operatorname{Rep} U}(X_n)} .
\]
Then for some $c>0$,
\[
 R_n\sim c\, n^\delta,\qquad
 \delta=\tfrac12(\dim U-\dim H)
       =\rho_3(U)-\rho_3(H)-\tfrac32(\rho_2(U)-\rho_2(H)).
\]
Boundedness of $R_n$ is equivalent to density of the pullback on
three-site spectra. In that case
$R_n\to[U(\C):H(\C)]$. In particular $R_n\to1$ if and only if
$H=U$.
\end{thm}
\begin{proof}
For $G=U,H$ this test counts the dimension of
$\operatorname{End}_G(W^{\otimes n})$ by the coevaluation formula.
Invariants commute with extension to $\C$ since the defining
linear equations do. Take a maximal compact subgroup $K$ of
$G(\C)$. By the compact form theorem it meets every component,
its real dimension is $\dim G$, and it is Zariski dense
\cite[Lemma~4.18 and its proof]{kh13:Jab}. Give $W_\C$ a
$K$-invariant Hermitian form by averaging. The Haar probability
average of the action on $X_n$ projects onto the invariants.
Writing $D=\dim W$ and $f(g)=|\operatorname{Tr}_W(g)|^2/D^2$,
its trace gives
\[
  u_{\operatorname{Rep}G}(X_n)=D^{2n}\int_K f(g)^n\,dg .
\]
We have $0\le f\le1$, and equality at the upper end forces all
unitary eigenvalues to be equal. The summand $\one$ forces the
common eigenvalue to be one and faithfulness then gives $g=1$.
This is the reason for adding the unit.

Write $m=\dim G$. If $m=0$, only the identity contributes at
leading order, with mass $1/|K|$. Otherwise choose real linear
coordinates on the Lie algebra of $K$, writing $iB_x$ for the
infinitesimal action of $x$, with $B_x$ Hermitian. Expansion at
the identity gives
\[
 f(\exp x)=1-Q(x)+O(|x|^4),\qquad
 Q(x)=D^{-1}\operatorname{Tr}(B_x^2)
             -D^{-2}(\operatorname{Tr}B_x)^2 .
\]
Indeed the expansion is even by unitarity. The quadratic term
is the variance of the eigenvalues of $B_x$, positive for
$x\ne0$ since a scalar infinitesimal action must vanish on the
trivial summand and the differential is injective. In a small
coordinate ball we have $f(\exp x)\le e^{-b|x|^2}$ for some
$b>0$, and Haar measure has smooth positive density $j(x)$ in
these coordinates. Outside the ball compactness bounds $f$ by
a number strictly below one. Rescale $x=y/\sqrt n$ in the ball.
The rescaled integrand tends to $j(0)e^{-Q(y)}$ and is dominated
by a constant times $e^{-b|y|^2}$. Dominated convergence gives
\[
        \int_K f^n\,dg\ \sim\
        n^{-m/2}j(0)\int_{\R^m} e^{-Q(y)}\,dy.
\]
Dividing the two estimates gives the exponent and positive
constant claimed. The valuation expression follows from
Theorem~\ref{t:subval}. Boundedness means equality of dimensions,
equivalently $H^\circ=U^\circ$, hence density by
Theorem~\ref{t:subdetect}.

In this last case use $K$ for $U$ and $K\cap H(\C)$ for $H$.
The intersection is Zariski dense in $H$ since $H$ is a union
of components. It has Haar mass $1/[U(\C):H(\C)]$ inside $K$.
The integral on the omitted components is exponentially small
since none contains the identity. Normalizing on the intersection
therefore gives exactly the asserted limit, which is one precisely
for equality.
\end{proof}

For the numerical functor in Theorem~\ref{kh13:criterion} the
same $X_n$ occurs on the two sides, with identical underlying
Betti coevaluation and identical weight grading. If $U$ is
connected, boundedness of this single sequence is equivalent to
preservation of all rational simples. For the Weil restrictions
of Corollary~\ref{kh13:weil} we get
\[
                   R_n\sim c\,n^{d(d-1)} .
\]
Thus the two-site spectral pullback can be surjective while the
exact unit multiplicity ratio grows with an arbitrarily large
polynomial exponent. The ordinary matrices alone give identical
values on both sides under any test invariant under forgetting
the local action. The group calculation of the exponent also
explains why this is no claim of logical independence from other
mathematical methods.

\subsection{A finite test with rational coefficients}\label{kh29:test}
Proposition~\ref{kh13:finite} tests a division algebra for each
simple. We can replace this infinite list by a finite one once the
two algebraic groups are given. It matters here that simplicity
is taken over the coefficient field. A module which splits after
a field extension can pass the rational test.

Let $F$ be any field of characteristic zero. In this subsection let
$H\subseteq U$ be linear algebraic groups over $F$ with the same
reductive identity component $G$. In the motivic application
$F=\Q$, and equality of identity components is precisely the
three-site density condition of Theorem~\ref{t:subdetect}.
Choose a finite Galois extension $K/F$ splitting $G$ and providing
a point of every geometric component of $U$. Write
\[
 \Sigma=\operatorname{Gal}(K/F),\qquad
 \Gamma=\pi_0(U)(K)\rtimes\Sigma,\qquad
 \Gamma'=\pi_0(H)(K)\rtimes\Sigma .
\]
Use a split Borel pair $(B,T)$ in $G_K$, with character lattice
$X=X^*(T)$ and dominant monoid $X^+$. For each
$\gamma=(p,\sigma_\gamma)\in\Gamma$ choose $r_\gamma\in U(K)$
in component $p$ such that $n_\gamma=r_\gamma\sigma_\gamma$
preserves $(B,T)$ by semilinear conjugation, with $r_1=1$.
This is possible by conjugacy of split Borel pairs over $K$.
The normalizer of the pair in $G_K$ is $T$, so
\[
 t_{\gamma,\eta}
 =r_\gamma\sigma_\gamma(r_\eta)r_{\gamma\eta}^{-1}\in T(K).
\]
Transport of characters gives an action on $X$ preserving $X^+$,
determined by
$(\gamma\lambda)(n_\gamma x n_\gamma^{-1})
=\sigma_\gamma(\lambda(x))$ for $x\in T(K)$.
The torus factors $t_{\gamma,\eta}$ act trivially on $X$.

For $\lambda\in X^+$ write $D=\operatorname{Stab}_\Gamma(\lambda)$
and $D'=D\cap\Gamma'$. Define an $F$-algebra $C_\lambda(D)$ with
left $K$-basis $(e_d)_{d\in D}$ and relations
\[
  e_d x=\sigma_d(x)e_d,\qquad
  e_d e_f=\lambda(t_{d,f})e_{df}\qquad(x\in K).
\]
The factor set satisfies the cocycle identity by associativity of
the $n_d$ and invariance of $\lambda$. The same relations give a
subalgebra $C_\lambda(D')$. These finite-dimensional algebras are
semisimple. Indeed, averaging a $K$-linear projection onto a
submodule under conjugation by the $e_d$ gives a module projection.

\begin{lem}[Descent and restriction]\label{kh29:descent}
The simple $F$-representations of $U$ with geometric highest
weights for $G$ in the orbit $\Gamma\lambda$ correspond to the
simple left $C_\lambda(D)$-modules $M$. The corresponding
representation remains simple on $H$ if and only if
\[
 \Gamma=\Gamma'D\qquad\text{and}\qquad
 M\ \text{is simple over } C_\lambda(D').
\]
\end{lem}
\begin{proof}
We spell out the descent in the highest-weight construction,
combining the two actions that arise in the connected case
\cite{kh29:Tits} and the geometric component-group case
\cite[Theorem~2.16]{co21:AHR}. Over $K$ a representation with
descent data carries an action of $U(K)\rtimes\Sigma$,
semilinear through $\Sigma$ and algebraic on $G_K$. Conversely
such an action gives descent data. Indeed the algebraic action
extends from $G_K$ to each component by translating by a
representative in $U(K)$. The group law and the descent identities
hold on $K$-points and hence as morphisms by density.

Decompose the restriction to the split group $G_K$ into isotypic
summands. The $n_\gamma$ permute them according to the indicated
action on highest weights. Thus simplicity allows just one orbit.
In the $\lambda$-summand, the space of highest weight vectors is
stable under each $n_d$ for $d\in D$. Their products act there by
the displayed relations, since $t_{d,f}$ acts by $\lambda(t_{d,f})$.

Conversely let $W_\lambda$ be the split irreducible of highest
weight $\lambda$, with highest vector $v$. For $d\in D$ there is
a unique $\sigma_d$-semilinear intertwiner $P_d$ for conjugation
by $n_d$ fixing $v$. Indeed the transported representation has the
same highest weight, and fixing $v$ removes the scalar ambiguity.
Writing $\rho$ for the action of $G_K$, comparison on $v$ gives
\[
 P_d P_f=\lambda(t_{d,f})^{-1}\rho(t_{d,f})P_{df}.
\]
Hence $n_d$ acts on $W_\lambda\otimes_K M$ by $P_d\otimes e_d$
with exactly the required multiplication law. Induce from the
preimage of $D$ in $U(K)\rtimes\Sigma$ by taking one copy for
each coset $\gamma D$, transporting scalars by $\sigma_\gamma$.
Explicitly a representative $n_\gamma$ identifies the original
copy with its translate semilinearly, and a product is rewritten
as the next representative times an element of the preimage of
$D$. This action is algebraic on $G_K$ by construction.
The resulting object recovers $M$ on the highest weight space.
Conversely the evaluation map from $W_\lambda$ tensored with
the space of multiplicities identifies the original isotypic
summand, with multiplicities identified with highest vectors by
evaluation at $v$. Translating this identification recovers all
other summands. Submodules correspond under these operations.

On restriction, distinct $\Gamma'$-orbits give separate descended
summands. There is one orbit precisely when $\Gamma=\Gamma'D$.
In that case the same construction for $H$ replaces $D$ by $D'$
and retains the same highest weight space, proving the criterion.
\end{proof}

The key finiteness observation is that the required algebra and
its subalgebra only depend, up to simultaneous isomorphism, on
the exact stabilizer and a bounded residue of the weight.

\begin{thm}[A finite list of weights]\label{kh29:finite}
For every subgroup $D\le\Gamma$, choose generators
$m_1,\ldots,m_s$ of the additive monoid $X^+\cap X^D$.
For this $D$ retain the weights
\[
 \lambda=\sum_{i=1}^s b_i m_i,\qquad
 0\le b_i<|D|(|\Gamma|-|D|+1),\qquad
 \operatorname{Stab}_\Gamma(\lambda)=D,
 \quad b_i\in\mathbb Z .
\]
Every simple $F$-representation of $U$ stays simple on $H$ if
and only if the two conditions of Lemma~\ref{kh29:descent}
hold for each retained weight and every simple module of its
algebra, up to isomorphism.
\end{thm}
\begin{proof}
The generators exist by Gordan's lemma for the rational
polyhedral dominant cone in the fixed lattice, including both
signs of generators in the lineality space. Suppose $\lambda,\mu$
have the same stabilizer $D$ and $\lambda-\mu=|D|\xi$ in $X$.
Torsion-freeness gives $\xi\in X^D$. Set $c(d,f)=\xi(t_{d,f})$
and $q_d=\prod_{h\in D}c(d,h)$. The cocycle identity multiplied
over $h$ gives
\[
           c(d,f)^{|D|}=q_d\sigma_d(q_f)/q_{df}.
\]
Thus sending $e_d$ for $\lambda$ to $q_d e_d$ for $\mu$ is an
isomorphism respecting the indicated subalgebras.

Now write an arbitrary weight of exact stabilizer $D$ as
$\sum_i a_i m_i$ and reduce $a_i$ to residues $r_i$ in
$[0,|D|-1]$. Put $b_i=r_i+|D|x_i$. For each $\gamma\notin D$
choose a coordinate of $(\gamma-1)\sum_i b_i m_i$ nonzero at
the original coefficients. The product of these affine
polynomials is nonzero of total degree at most $|\Gamma|-|D|$.
By interpolation in each variable it cannot vanish everywhere
on the grid $0\le x_i\le|\Gamma|-|D|$ of integers. A nonvanishing
point gives a retained weight with the required residue and
exact stabilizer. The lemma and the simultaneous isomorphism
prove the result.
\end{proof}

For the transitivity condition alone one can use a single
dominant weight. Outside the finitely many proper fixed subspaces
its stabilizer is the kernel of the action on $X$, which is
contained in every other stabilizer. Such an integral weight
exists since the dominant cone spans $X\otimes\Q$ and has
nonempty relative interior. For $J$, Theorem~\ref{kh13:criterion}
already excludes preservation when the identity components differ.
Otherwise Theorem~\ref{kh29:finite} applies. This reduction requires
the two groups as input. Computing the group cut out by all
numerical classes is a separate problem.

\subsection{Simplicity without fullness for an abelian fourfold}
Return to the motivic setting over $k\subseteq\C$ with
coefficients in $\Q$. We give a family in which the distinction
between simplicity and absolute simplicity changes the answer.
In particular the connectedness hypothesis in
Theorem~\ref{kh13:criterion} cannot simply be removed.

\begin{thm}\label{kh29:example}
Let $k$ be a number field containing $\sqrt 2$ but not $i=\sqrt{-1}$,
and suppose $k(i)$ embeds in a cyclic quartic extension $L/k$.
There is an abelian fourfold $A/k$ such that $[U:H]=2$ and every
rational simple in $\mathcal L$ stays simple under $J$.
Already on $A$ the algebra generated by divisors over $k$ misses
nine dimensions of numerical classes in codimension two. With algebraically
closed coefficients of characteristic zero, preservation of all
simples fails.
\end{thm}
\begin{proof}
Put $d_1=1$, $d_2=2$, and $F_j=\Q(\sqrt{-d_j})$. Take elliptic
curves $E_j/\Q$ with complex multiplication by the two fields,
for instance the curves of $j$-invariants $1728$ and $8000$
in \cite{kh29:curves}. They are geometrically nonisogenous.
Both CM fields generate $k(i)$ over $k$. The action on geometric
endomorphisms is the usual action on each CM field, as one sees
by taking differentials with respect to an invariant differential
over $\Q$.

Twist $E_j^2$ over $k$ using the homomorphism from
$\operatorname{Gal}(L/k)$ sending a chosen generator to
\[
                   R=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
This is descent by polarized automorphisms since $R$ preserves
the product polarization. Denote the two forms by $A_j$, put
$A=A_1\times A_2$ and write $V_j=H^1(A_j,\Q)$ for Betti
cohomology. Over $\bar k$ let $z_j$ be scalar multiplication
by $\sqrt{-d_j}$ on the two copies, also viewed as a rational
linear operator on $V_j$. The algebra over $k$ is
\[
 D_j=\operatorname{End}^0_k(A_j)
    =\{X\in M_2(F_j):R\bar X R^{-1}=X\}
    \simeq (-1,-d_j)_{\Q}.
\]
Indeed $R$ and $\operatorname{diag}(\sqrt{-d_j},-\sqrt{-d_j})$
anticommute, square to $-1$ and $-d_j$, and generate a
four-dimensional algebra, the full fixed space by descent.
Both are negated by the Rosati involution. Both quaternion
algebras are isomorphic to the Hamilton algebra over $\Q$,
since multiplying the second generator for $d_1=1$ by $1+R$
changes its square to $-2$. Passing to an opposite algebra
on cohomology leaves these descriptions unchanged.

By \cite[\S5.5]{KahnCL} the group $U$ centralizes the two
quaternion actions and preserves the two polarizations up to
a common multiplier $\nu$. Conversely these conditions preserve
all divisor tensors on powers by the description through
Rosati-symmetric matrices. Over $\overline{\Q}$ each $V_j$ is
a tensor product of the standard two-dimensional matrix module
and a multiplicity plane $W_j$. The involution on the matrix
algebra is symplectic, so the alternating polarization factors
as the alternating form on that module times a nondegenerate
symmetric form on $W_j$. Consequently
\[
 U_{\overline{\Q}}=
 \operatorname{GO}(W_1)\times_{\mathbf G_m}\operatorname{GO}(W_2).
\]
Its identity component is the three-dimensional torus
\[
 T=\{(x_1,x_2)\in
   \textstyle\prod_j\operatorname{Res}_{F_j/\Q}\mathbf G_m:
   N_{F_1/\Q}(x_1)=N_{F_2/\Q}(x_2)\}.
\]
Indeed scalar CM multiplication gives this connected subgroup
and the displayed orthogonal groups give the dimension.
The two independent signs $\epsilon_j=\det_{W_j}/\nu$ act by
conjugation on the lines $\Q z_j$. This follows by diagonalizing
$z_j$ on the multiplicity plane, where its two eigenlines are
isotropic and the nonidentity component interchanges them.
Thus the signs are defined over $\Q$.

The Mumford--Tate group of $V_1\oplus V_2$ equals $T$.
It lies in $T$ by geometric CM endomorphisms and the polarizations.
Choose the two CM characters $\lambda_j$ of $T$ on the
holomorphic eigenspaces, with conjugates $\nu/\lambda_j$.
The three characters $\nu,\lambda_1,\lambda_2$ form a basis.
In the corresponding coordinates the Hodge cocharacter has
exponents $(1,1,1)$ up to overall sign. Its Galois conjugates
include $(1,0,1)$ and $(1,1,0)$ up to that sign because the
two quadratic fields over $\Q$ are distinct. They span the
cocharacter space. This calculation uses the coefficient
field $\Q$, even though the two CM extensions of $k$ coincide.

All numerical correspondences have Hodge realizations, so
$T\subseteq H$. The tensor $z_1\otimes z_2$ descends by normalized
transfer since both factors change sign together. Thus
$H\subseteq\ker(\delta)$ where $\delta=\epsilon_1\epsilon_2$.
If $H=T$, the endomorphism $z_1$ would be represented by a
numerical correspondence over $k$ by reconstruction. Equality
on Betti cohomology gives equality numerically over $\bar k$,
contradicting Galois conjugation of the nonzero class $z_1$
to $-z_1$. Hence $H=\ker(\delta)$, since this kernel has just
two components. The tensor $z_1\otimes z_2$ is fixed by $H$
and negated by one component of $U$. Via the two polarizations
and the degree-one projectors it gives the claimed class in
$H^4(A^4,\Q)(2)$, as in Theorem~\ref{kh13:bound}. The sharper count on $A$
is proved separately in Corollary~\ref{kh29:defect} below, using
only the two group descriptions just established.

It remains to check every rational simple $U$-module $S$.
The $T$-weights of $S$ form one orbit under the two sign
changes. Indeed the Galois action on characters also acts by
these changes, so each such orbit of weight spaces descends
to a rational $U$-submodule. Choose a weight
$\nu^r\lambda_1^m\lambda_2^n$ with $m,n\ge0$, replacing an
eigencharacter by its conjugate as needed and adjusting $r$.
Put $B=\operatorname{End}_U(S)$. The conjugation action of
$U/H$ on $\operatorname{End}_H(S)$ gives an even part $B$
and an odd part consisting of operators transforming by $\delta$.

If $m=0$, the subgroup of the first orthogonal group with
multiplier one, acting trivially on the second factor, acts on
$S$ through its component sign. Indeed its connected torus acts
trivially on all weights. This normal subgroup and its sign are
defined over $\Q$, and its sign quotient has trivial conjugation
action by $U$. Its two possible eigenspaces are therefore rational
$U$-submodules, so the action is scalar. As $\delta$ restricts
nontrivially to it, the odd part vanishes. The same proof applies
when $n=0$.

Suppose now $m,n>0$. Regard $z_j$ as a rational Lie algebra
element of $T$ with zero entry in the other factor, using
$\operatorname{Tr}_{F_j/\Q}(z_j)=0$. In the representation
$\rho$ of $S$ put
\[
       P=\frac{d\rho(z_1)}m\,\frac{d\rho(z_2)}n .
\]
On each weight space the factors have eigenvalues
$\pm\sqrt{-d_1}$ and $\pm\sqrt{-d_2}$. Thus $P^2=2$.
It commutes with $B$ and transforms by $\delta$. Multiplication
by $P$ identifies the two parts, giving
\[
        \operatorname{End}_H(S)=B\oplus BP
                  \simeq B\otimes_\Q\Q(\sqrt2).
\]

To check division after this extension, take in
$V_1^{\otimes m}\otimes V_2^{\otimes n}\otimes\nu^r$
the sum $Y$ of the four weight spaces in the chosen orbit.
It descends to $\Q$. Each space has dimension $2^{m+n}$ since
all tensor factors of each kind must use the same eigencharacter.
Over $\overline{\Q}$ the component group acts freely and
transitively on these four weights. An equivariant map is
therefore specified by an arbitrary map on the chosen weight
space, transported to the other three. This is well defined
because its stabilizer is $T$, acting by scalars. In particular
$Y$ contains $S$ over $\Q$ by base change of equivariant Hom,
and the commutant of $Y$ has dimension $4^{m+n}$. It contains
the central simple algebra
$D_1^{\otimes m}\otimes_\Q D_2^{\otimes n}$ acting on the
individual factors, faithfully since its unit acts as the
identity. Equality follows by dimension. Thus $B$, a primitive
corner, is $\Q$ or the Hamilton quaternion algebra according
to the parity of $m+n$. Both remain division algebras over
$\Q(\sqrt2)$, the latter by its positive definite norm at a
real place. Semisimplicity proves the desired simplicity.

Over $\overline{\Q}$ take one line in the chosen weight space
and its three translates. They form a simple $U$-module since
the four weights are distinct and form one orbit. The diagonal
sign subgroup has two orbits, giving a splitting on $H$.
\end{proof}

For explicit fields take $k=\Q(\sqrt2,\sqrt{-3})$, whose three
quadratic subfields exclude $\Q(i)$. Let $\sigma$ generate
$\operatorname{Gal}(k(i)/k)$. Set $a=(1+\sqrt{-3})/2$,
$b=(1-\sqrt{-3})/2$, $w=a+ib$ and $u=1+w^2$.
Then $w\sigma(w)=a^2+b^2=-1$, $u\ne0$ and
$\sigma(u)=u/w^2$. If $u=v^2$ in $k(i)$, then
$\sigma(v)=\pm v/w$ and $\sigma^2(v)=-v$, a contradiction.
Hence $L=k(i,\sqrt u)$ has degree four over $k$. The lift of
$\sigma$ sending $\sqrt u$ to $\sqrt u/w$ has order four,
as required.

\subsection{The defect on powers and a graph over the ground field}
We now compute what the simplicity test misses. For a nonnegative
integer $a$ and $r\ge1$ put
\[
 c_a=\binom{2r}{a},\qquad
 b_a^\pm=\tfrac12 c_a\big(c_a\pm(-1)^a\big),
\]
with $c_a=0$ for $a>2r$. Write $L^p_{\rm num}$ for the ordinary
algebra generated by numerical divisors in codimension $p$, and
$N^p$ for all rational numerical classes.

\begin{cor}\label{kh29:defect}
For the fourfold constructed above, over $k$ one has
\[
 \dim L^p_{\rm num}(A^r)=\sum_{a+b=p} b_a^+ b_b^+,\qquad
 \dim\big(N^p(A^r)/L^p_{\rm num}(A^r)\big)
                    =\sum_{a+b=p} b_a^- b_b^-.
\]
In codimension two the defect is $r^2(2r+1)^2$. On $A$ the two
spaces $L^2_{\rm num}$ and $N^2$ have dimensions $3$ and $12$.
\end{cor}
\begin{proof}
Compute the invariants of $U$ and $H$ on twisted degree $2p$
cohomology over $\overline{\Q}$. They measure the two spaces by
reconstruction and base change of linear equations. In degree one
on $A_j^r$, each of the two eigencharacters of $T$ has multiplicity
$2r$. Independence of $\nu,\lambda_1,\lambda_2$ forces equal
exterior degrees in each eigencharacter pair for a $T$-invariant
after twisting. Call these equal degrees $a$ on the first factor
and $b$ on the second, so $a+b=p$. On the first factor a
multiplier-one reflection exchanging the two eigenlines of
$W_1$ identifies the two multiplicity spaces. On the tensor
product of their $a$th exterior powers it acts by exchange with
sign $(-1)^{a^2}=(-1)^a$. Its trace is $(-1)^a c_a$, giving
the two eigenspace dimensions $b_a^\pm$. The second reflection
gives $b_b^\pm$ in the same way. Invariance under both independent
signs selects the two positive eigenspaces. Invariance under the
diagonal sign admits in addition the product of the two negative
eigenspaces. Finally $b_0^-=0$ and $b_1^-=r(2r+1)$, giving
the codimension-two formula.
\end{proof}

The following map realizes a nonzero direction of this defect
without passing to a power of $A$. In particular preservation
of every rational simple does not guarantee the existence of
a Lefschetz retraction for a specified graph.

\begin{cor}\label{kh29:graph}
There exists a dominant generically finite rational map
$f:A\dashrightarrow\mathbb P^4_k$ such that for every extension
$K/k$ the following are equivalent. We use $i\in K$ to mean
that $-1$ is a square in $K$, and take the normalized graph
projector of (3.1) in \cite{series4}.
\begin{enumerate}
\item $i\in K$.
\item The normalized graph projector $p_{f_K}$ belongs to the
ordinary divisor algebra in rational Chow groups over $K$.
\item The graph inclusion admits a retraction whose projector
belongs to the ordinary numerical divisor algebra over $K$.
\end{enumerate}
The abstract motive of $\mathbb P^4_k$ also occurs on $A$ with
a Lefschetz projector over $k$.
\end{cor}
\begin{proof}
Over $L$ regroup the four elliptic curves as two copies of
$E_1\times E_2$, pairing the first coordinates and then the
second. Write $D_{j,h}$ for the origin divisor of coordinate
$h$ in $E_j^2$, where $h=1,2$. Set
\[
 Y_h=D_{1,h}\cap D_{2,h},\qquad
 \eta=[Y_1]+[Y_2].
\]
The subschemes $Y_h$ meet transversely at the origin. The twist
exchanges the two columns under a generator and preserves their
union $Y$, so $Y$ descends to $k$. The class $\eta$ is outside
$L^2_{\rm num}(A)$ even after any extension $K/k$ not containing
$i$. Indeed, in that case the image on $L$ of the absolute Galois
group of $K$ is the whole cyclic quartic group, since every proper
subgroup fixes $k(i)$. Hence the numerical divisor spaces are
unchanged by the endomorphism and polarization description
above. Here geometric homomorphisms of abelian varieties are
unchanged under extensions of algebraically closed fields by
rigidity. On each $A_j$ the descended divisor space is the line
spanned by $D_{j,1}+D_{j,2}$, since the symmetric part of the quaternion algebra $D_j$
is scalar. There are no cross homomorphisms. The mixed part of
a product of descended divisors therefore lies on the line
spanned by the product of the two sums. This line misses $\eta$,
as the four coordinate products $D_{1,h}D_{2,l}$ are independent
by intersection with complementary coordinate products.

Let $D$ be very ample over $k$. On the blowup
$\pi:\operatorname{Bl}_Y A\to A$ with exceptional divisor $E$,
choose five sections without common zeros of $t\pi^*D-E$ for
$t$ sufficiently large. As in Theorem~\ref{kh13:square}, they
give a finite map on the blowup and hence the required rational
map $f$. Write $a_j$ for the graph pullback of the $j$th power
of the hyperplane class. Over the splitting field the blowup is
the product of the two surface blowups at the origin. Thus
$a_2=t^2D^2-\eta$, and the same exceptional-divisor computation
as in that theorem makes every $a_j$ a polynomial in $D$ and
the two $[Y_h]$ in rational Chow groups. When $i\in K$, all
four coordinate divisors descend to $K$, since the square of
the twisting generator acts by negation. The polynomial
identities descend by injectivity of rational Chow restriction
over a finite extension. Hence the normalized graph formula
gives (ii), which implies (iii).

Conversely, let $q$ be a numerical projector as in (iii). On
codimension two its image is the line spanned by $a_2$, and
it fixes $a_2$. If $q$ is Lefschetz then
$w=({}^tq)_*D^2$ is Lefschetz by \cite[Theorem~1]{KahnCL}.
Suppose $i\notin K$. Write $P_j=D_{j,1}+D_{j,2}$. The three
classes $P_1^2,P_1P_2,P_2^2$ span the numerical divisor algebra
in codimension two, and their intersection matrix has $4$ on
the antidiagonal and zero elsewhere. Hence the pairing is
nondegenerate. Since $\deg(w a_2)=\deg(D^2a_2)>0$ for $t$ large,
some class $\alpha$ in this basis satisfies
$\deg(w\alpha)=\deg(D^2 q_*\alpha)\ne0$. Thus $q_*\alpha$ is a
nonzero multiple of $a_2$ and must be Lefschetz. This would make
$\eta$ Lefschetz, a contradiction proving (i).
Finally a finite morphism from $A$ to $\mathbb P^4$ given by
five general sections of a very ample bundle over $k$ has
columns which are powers of one divisor. Its normalized
projector realizes the same abstract motive over $k$.
\end{proof}

This treats a family in the dominant-map case of
\cite[Question~6.3]{KahnCL} and separates that question from
its simplicity variant. A prescribed Chow idempotent carries
additional information modulo rational equivalence. The finite
representation test alone does not decide that membership problem.

\subsection{When simultaneous quartic twists preserve every simple}
The mechanism of Theorem~\ref{kh29:example} persists for arbitrarily
many factors. Two separate arithmetic conditions govern the answer,
one on quadratic characters and one on quaternion algebras.

\begin{thm}\label{kh29:family}
Let $s\ge2$. Choose positive squarefree integers $d_j$ with
distinct imaginary quadratic fields $F_j=\Q(\sqrt{-d_j})$
for $1\le j\le s$. Suppose a number field $k$ admits elliptic
curves $E_j/k$ with CM by $F_j$, and all $kF_j$ coincide with
the quadratic intermediate field of a cyclic quartic $L/k$.
Twist each $E_j^2$ by the same $R$ as above and let $A$ be
the product of the resulting surfaces. Then $[U:H]=2^{s-1}$
and
\[
 \dim\big(N^2(A^r)/L^2_{\rm num}(A^r)\big)
        =\binom{s}{2}r^2(2r+1)^2\qquad(r\ge1).
\]
Every rational simple stays simple if and only if both of the
following conditions hold.
\begin{enumerate}
\item The $-d_j$ are independent in $\Q^\times/\Q^{\times2}$.
\item The quaternion algebras $D_j=(-1,-d_j)_{\Q}$ are all
isomorphic.
\end{enumerate}
Such examples preserving every rational simple exist for every $s$.
\end{thm}
\begin{proof}
As before, $U$ is geometrically the product of $s$ orthogonal
similitude groups of planes with common multiplier. Its identity
component $T$ is the CM torus with equal norms, with character
basis $\nu,\lambda_1,\ldots,\lambda_s$. This is still the full
Mumford--Tate group. Indeed, in rational coordinates
$\nu,2\lambda_1-\nu,\ldots,2\lambda_s-\nu$ in additive notation,
the Hodge cocharacter and its conjugates have coordinates,
up to a common sign,
\[
       (1,\chi_1(g),\ldots,\chi_s(g)),
       \qquad g\in\operatorname{Gal}(F_1\cdots F_s/\Q),
\]
where $\chi_j$ cuts out $F_j$. The distinct characters, including
the trivial one, are linearly independent as functions by
orthogonality. Thus these cocharacters span even if there is
a multiplicative relation between the characters. Transfer of
$z_j\otimes z_l$ for every pair forces the signs in $H/T$ to
coincide, and non-descent of $z_1$ forces the full diagonal sign.
This proves the index. In Corollary~\ref{kh29:defect} the same
calculation now sums over $a_1+\cdots+a_s=p$. For each such
tuple the dimension for $H$ is the sum of the products
$\prod_j b_{a_j}^{\pm}$ with an even number of negative choices,
whereas $U$ takes just the all-positive choice. In codimension
two only two distinct entries equal to one can contribute to
the difference. This proves the stated formula.

For a rational simple $S$ write its chosen weight as
$\nu^u\prod_j\lambda_j^{m_j}$ with $m_j\ge0$ and put
$I=\{j:m_j>0\}$. As in Theorem~\ref{kh29:example}, the
$U$-orbit of weights is stable under Galois, and hence is the
entire weight set. Each inactive sign acts through scalars
on restriction to the corresponding multiplier-one subgroup.
For $j\in I$ let $P_j=d\rho(z_j)/m_j$, where $\rho$ is the
representation on $S$. These operators commute with each other
and with $B=\operatorname{End}_U(S)$. They transform by the
respective signs and satisfy $P_j^2=-d_j$. The characters of
$U/H$ are precisely the even products of signs. Decomposing
under conjugation and multiplying by the invertible sign
operators gives
\[
 \operatorname{End}_H(S)
    =\bigoplus_{\substack{J\subseteq I\\ |J|\ {\rm even}}}
        B\prod_{j\in J}P_j .
\]
Indeed a character involving an inactive sign cannot occur,
and an operator of any remaining character becomes invariant
after dividing by the indicated product.

If (i) fails, a nonempty relation involves an even subset $J$,
by negativity of each $-d_j$. There exists a simple with
$I=J$, by taking a constituent containing the extreme weight
$\prod_{j\in J}\lambda_j$ in $\bigotimes_{j\in J}V_j$.
Then $\prod_{j\in J}P_j$ has square a nonzero rational square
and transforms nontrivially under $U$. After rescaling it gives
a nonscalar involution on restriction to $H$, so simplicity fails.

For clarity, the primitive corner computation for any $I$ gives
$B$ the Brauer class of $\bigotimes_{j\in I}D_j^{\otimes m_j}$.
Indeed the orbit block in
$\bigotimes_{j\in I}V_j^{\otimes m_j}\otimes\nu^u$ has
$2^{|I|}$ weights of common multiplicity $2^{\sum_j m_j}$.
On active factors the component action is free on these weights
and inactive factors act trivially on the block at multiplier
one. To realize $S$ one twists the block by those inactive
signs which act negatively on $S$. After that twist the
stabilizer acts identically on corresponding weight spaces,
so there is a nonzero equivariant map over $\overline{\Q}$,
hence over $\Q$. As before the tensor product of quaternion
algebras already exhausts the commutant by dimension. Taking
a simple summand gives the asserted corner.

If (ii) fails, take two different quaternion classes, say at
$j,l$, and a constituent with $m_j=m_l=1$ and all other
exponents zero in $V_j\otimes V_l$. The class of $B$ is the
nonzero sum of these two classes, since quaternion classes
have order dividing two. Over $\Q(\sqrt{d_jd_l})$ the ratio
$d_j/d_l$ becomes a square. The two quaternion algebras
therefore become isomorphic and their sum of classes vanishes.
The displayed endomorphism algebra is then
$B\otimes_\Q\Q(\sqrt{d_jd_l})$, a split matrix algebra of
degree greater than one, proving necessity of (ii).

Conversely, under (i), the commutative subalgebra generated by the
even products of the $P_j$ is a totally real field. For
$I\ne\varnothing$ fix $j_0\in I$. The products $P_{j_0}P_j$
for $j\ne j_0$ in $I$ generate it, and their squares
$d_{j_0}d_j$ have independent square classes by (i).
They thus generate the multiquadratic field of degree
$2^{|I|-1}$, as also follows by comparing the distinct signs.
For empty $I$ the subalgebra is $\Q$. By (ii) the division
algebra $B$ is $\Q$ or a definite quaternion algebra. Either
remains division over this totally real extension. The displayed
direct sum is exactly this scalar extension of $B$, so every
restriction is simple.

Finally take $d_1=1$ and the remaining $d_j$ distinct primes
congruent to $1$ modulo $4$. The square classes are independent,
and each $d_j$ is a sum of two squares, so all the $D_j$ are
Hamilton quaternions. Indeed multiplying the second generator
by $x+yR$ changes its square by the norm $x^2+y^2$. For each
$j$ the lattice $\mathbb Z+\mathbb Z\sqrt{-d_j}$ gives a real
algebraic $j$-invariant by conjugation and the class polynomial
theorem \cite{kh29:CM}. Take a real number field $k_0$ containing
these invariants and all $\sqrt{d_j}$, and take elliptic models
over it. Choose a positive integer $h$ with $\sqrt{1+h^2}\notin
k_0$. This is possible since $k_0$ has only finitely many
quadratic subfields. Make $h$ divisible by every prime occurring
in the squarefree radicands of those fields. Then $1+h^2$ is
coprime to each such prime and is not a square in $\Q$.
Put $k=k_0(\sqrt{-(1+h^2)})$. Then $i\notin k$, and all
$kF_j=k(i)$. For the nontrivial automorphism $\sigma$ of
$k(i)/k$, the element $w=h+i\sqrt{-(1+h^2)}$ has
$w\sigma(w)=-1$. The construction with $u=1+w^2$ following
Theorem~\ref{kh29:example} gives the required cyclic quartic
extension.
\end{proof}

\subsection{Exactness for continuous descent without semisimplicity}
There is a separate question about component groups immediately
after \cite[Proposition~5.16]{KahnCL}. Kahn proves exactness of
his sequence (5.6) there for a semisimple category and points
to \cite[Theorem~4.6]{KahnGalSeven} for the related theorem on
stacks. We give a direct proof in the language of continuous
descent data, to isolate which hypotheses are needed. This
argument uses neither the simplicity test nor the calculation
for abelian varieties.

\begin{prop}\label{kh29:exact}
Let $\mathcal A$ be a Tannakian category over a coefficient
field $F$ with fiber functor $\omega$ over an extension $K/F$.
Let a profinite group $\Pi$ act by $F$-linear tensor
autoequivalences and let $\mathcal B$ be the category of
continuous descent data as in \cite[\S5.4]{KahnCL}.
Write $\iota:\mathcal B\to\mathcal A$ for the forgetful functor.
Assume the properties of \cite[Proposition~5.16]{KahnCL}.
In particular the induced action on each space of morphisms
between forgotten objects is continuous with the discrete
topology, and every object of $\mathcal A$ is a retract of a
forgotten object. Then the sequence
\[
 1\longrightarrow\operatorname{Aut}^{\otimes}(\omega)
 \longrightarrow\operatorname{Aut}^{\otimes}(\omega\iota)
 \longrightarrow\Pi_K\longrightarrow 1
\]
is exact, with $\Pi_K$ the inverse limit of constant groups of
finite continuous quotients. At the middle term the retract
hypothesis may be weakened to existence of an embedding into
a forgotten object.
\end{prop}
\begin{proof}
The two ends are \cite[Proposition~5.16(c),(e)]{KahnCL}.
The last arrow is restriction to descent data on finite direct
sums of the unit, which identify with continuous finite-dimensional
representations of $\Pi$ over $F$. Write $\lambda$ for this
embedding. Let $R$ be any commutative $K$-algebra and let $g$
be an $R$-point of the kernel. For $X,Y\in\mathcal B$, every
map $f:\iota X\to\iota Y$ belongs to a finite-dimensional
$\Pi$-stable subspace $W$ of this morphism space. Indeed its
orbit is finite by continuity. Evaluation is a morphism
\[
                       \lambda(W)\otimes X\longrightarrow Y
\]
in $\mathcal B$ by the conjugation formula for the action on
morphisms. Since $g$ acts trivially on $\lambda(W)$, naturality
on evaluation gives $g_Y\omega_R(f)=\omega_R(f)g_X$, with
$\omega_R=\omega\otimes_K R$. This holds for all maps between
forgotten objects.

For any $M\in\mathcal A$ choose an embedding $M\hookrightarrow
\iota Y$ and, by duality, a surjection $\iota X\twoheadrightarrow
M$. Naturality on their composite preserves its image after
applying $\omega_R$, because $\omega$ is exact and $R$ is flat
over the field $K$. Thus $g$ induces an automorphism of
$\omega_R(M)$, equally obtained on the quotient or on the
subobject. Varying one choice at a time gives independence.
Composing any map of objects with a chosen surjection at its
source and embedding at its target proves naturality. Taking
tensor products of the choices proves tensor compatibility.
This gives the unique lift to
$\operatorname{Aut}^{\otimes}(\omega)(R)$, functorially in $R$.
Conversely every such lift acts trivially on sums of the unit.
This proves equality of the kernel and the image as group
functors.
\end{proof}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Tensor invariants on products}}
{\centering\small\scshape Tensor invariants on products\par}\nopagebreak
\section{One spectral fiber and a bounded test for all powers}\label{mot20:sec}

There are two ways to reduce the amount of information required by
Theorem~\ref{t:viarith}. With the two groups available, we can
replace a statement about all geometric two-site characters by
a question about a single fiber. With only the realization group
available, we can replace that fiber by two specified projectors.
In both approaches the last step tests integral relations among
weights, including their finite indices.

For context, finite recognition of connected groups by tensors
on products was treated in \cite[\S4.2 and Theorem~6.2]{Series11}.
The projector onto the Lie algebra used there detects the
infinitesimal obstruction. Goel \cite[Theorems~3.1 and 3.3]{Goel20}
uses equations of the group closure and their orthogonal projectors
for a bounded stabilizer in the Hodge setting. Our argument in degree
one uses the weights of a maximal torus to control both outer
automorphisms and central components. We need no period conjecture.

\subsection{A fiber with rational coordinates}
Work over an algebraically closed coefficient field $P$ of
characteristic zero. Let $I\subseteq J\subseteq\mathrm{GL}(V)$
be closed with $I$ connected reductive and $J^\circ$ reductive.
Write $n=\dim V\ge1$. Choose a maximal torus $T$ of $J^\circ$ and
a basis $\chi_1,\ldots,\chi_b$ of its character lattice. For distinct
rational primes $p_i$ let $x$ be the additive functional
$x(\chi_i)=\log p_i$. We denote by $F_x$ the geometric two-site
character of $J$ which on coevaluation of $W$ has value
\[
  F_x(W)=\sum_\chi \dim(W_\chi)\exp(x(\chi)).
\]
As in Theorem~\ref{t:vifinite}, the values on general two-site
tensors are the evaluations on their images. The displayed
numbers are positive rationals for $W\ne0$.

\begin{prop}[One fiber for every subgroup]\label{mot20:fiber}
Let $q:D_{2,P}(I)\to D_{2,P}(J)$ be restriction on characters.
If $\rk I<b$, then $q^{-1}(F_x)$ is empty. Otherwise its size is
\[
             [\widetilde W_J:W_I],
\]
with the tori identified by conjugacy inside $J^\circ$. In particular
a singleton fiber is equivalent to $I=J^\circ$ and $\Omega_J=1$.
For all $I$ simultaneously, the equations defining this fiber
can be restricted to the coevaluations of
$\bigwedge^j V$ for $1\le j\le n$ and at most one more
$J$-module depending only on $J,V,x$.
\end{prop}
\begin{proof}
The exterior values are the elementary symmetric functions of
the $n$ positive numbers $\exp(x(\chi))$ for the weights of $V$,
with multiplicities. These numbers generate a multiplicative group
of rank $b$. Indeed the weights generate $X^*(T)$ by faithfulness,
and the map $\exp\circ x$ is injective by unique factorization.
The corresponding rank at any point for $I$ is at most $\rk I$.
This proves the first assertion. At equal rank, $x$ has trivial
stabilizer under $\widetilde W_J$ by the same injectivity, so
Theorem~\ref{t:vifinite} gives the formula and the singleton test.

On the ambient spectrum the exterior values leave at most $n!$
points. For every matching of the two lists of roots, the values
on the weights determine a functional on the entire lattice if
one exists. For each remaining point distinct from $F_x$, take
a module separating the two points. Such a module exists because
an image of a two-site state is a module. Enumerate the resulting
modules $W_1,\ldots,W_e$. The value difference at each competing
point for $\bigoplus_{i=1}^e W_i^{\oplus N^{i-1}}$ is a nonzero
polynomial in $N$. Pick a positive integer avoiding the finitely
many roots. The resulting equations distinguish $F_x$ in the
ambient spectrum and hence define its preimage for every $I$.
\end{proof}

This finite observation has a limitation. A central element can
belong to a component that acts trivially on every character.
We next give an explicit length bound for the additional tests
needed in weight one.

\subsection{From weights to invariant vectors}
Assume that $I$ contains the homotheties and is generated as an
algebraic group by cocharacters with weights in $\{0,1\}$ on $V$.
Take a maximal torus $T_I$ of $I$, put $r=\rk I$ and list the
distinct weights of $V$ as $\lambda_1,\ldots,\lambda_m$.
Each weight belongs to a unique isotypic summand, as proved below.
The tensor length of a mixed word counts all factors, including duals.
An invariant word with nonzero fixed space has equally many primal
and dual factors. Half its length is called its codimension here.

\begin{lem}[Weight sums in tensor products]\label{mot20:sum}
Each simple constituent of $V$ or $V^\vee$ is minuscule, allowing
the trivial derived action. Given a sequence of such constituents
and one weight of each, their tensor product contains the simple
module with highest weight the dominant representative of the sum.
In particular, a zero sum supplies a nonzero invariant vector.
\end{lem}
\begin{proof}
Conjugate the generating cocharacters into $T_I$ and take their
Weyl orbits. They span $X_*(T_I)_\Q$. Their projections span the
abelian quotient because they generate it. On each simple factor
of the derived Lie algebra some projection is nonzero, or that
adjoint factor would be missed. Subtracting a suitable reflection
of such a vector gives a nonzero coroot multiple supported on that
factor. The Weyl orbit spans the factor by irreducibility of its
root system. These observations prove the spanning claim.

For a root $\alpha$ choose one of these cocharacters $u$ with
$\langle\alpha,u\rangle\ne0$. If $\lambda$ is a weight, then so is
$s_\alpha\lambda$. Their values on $u$ differ by at most one.
Consequently
\[
 |\langle\lambda,\alpha^\vee\rangle|
 \,|\langle\alpha,u\rangle|\le1.
\]
This proves the minuscule condition, also for duals. All weights
of each simple constituent are in one Weyl orbit, since the
highest weight generates by lowering along simple roots and
each nonzero lowering step is a reflection. Thus two constituents
with a common weight have the same highest weight.

For clarity, the tensor product rule follows from the Weyl
character formula \cite[\S\S21--24]{HumphreysVI}. Let $\eta$ be
dominant, let $\xi$ run over the weights of the next minuscule
module, and write $\rho$ for the half-sum of positive roots.
Multiplying the alternating numerator for $\eta+\rho$ by the
character gives the sum of the alternating numerators for
$\eta+\xi+\rho$, with weight multiplicities. Their simple coroot
pairings are nonnegative. Those on walls vanish and every remaining
term gives the character of highest weight $\eta+\xi$. Central
characters add throughout. To append a chosen weight, first move
the previous partial sum to the dominant chamber, moving the
chosen weight by the same Weyl element. The new sum pairs at
least $-1$ with each simple coroot. Reflect any negative pairing.
It equals $-1$, so the previous dominant weight has pairing zero
there and is fixed. The added weight stays in its orbit. This
process reaches a dominant weight because its pairing with a
strictly dominant coweight increases in a finite orbit. The
tensor rule now applies. Induction proves the assertion.
\end{proof}

Choose $r$ rationally independent cocharacters among the above and
the scalar cocharacter, using the latter first. Their pairings with
the $\lambda_i$ form an $r$ by $m$ matrix $B$ of zeros and ones with
first row constant one. Write $\Delta$ for its largest absolute
$r$-rowed minor. Subtracting the first row from twice every other
row gives a sign matrix on each square submatrix, so Hadamard's
inequality gives
\[
 1\le\Delta\le r^{r/2}/2^{r-1}.
\]
One can use the actual minors in the following result.

\begin{lem}[An integral basis of short relations]\label{mot20:short}
The lattice $\ker(B:\Z^m\to\Z^r)$ has a basis of vectors $a$
satisfying $\|a\|_1\le(r+1)\Delta$. For each basis vector one can
choose a nonzero $I$-invariant $u_a$ of codimension
$\|a\|_1/2$ so that, for $z$ acting by scalars $z_i$ on the
weight spaces and constant on each isotypic summand,
\[
 z u_a=\prod_i z_i^{a_i}\,u_a .
\]
Such a $z$ fixes all the $u_a$ exactly when $z\in T_I$.
\end{lem}
\begin{proof}
Write $B=[B_0\ B_1]$ with $|\det B_0|=\Delta$. Projection
to the last $m-r$ coordinates identifies the kernel with
\[
 L=\{v\in\Z^{m-r}:B_1v\in B_0\Z^r\}.
\]
Its index is the order of the image of $B_1$ modulo $B_0\Z^r$,
at most $\Delta$. Take a triangular basis of $L$ with positive
pivots $d_j$, each vector having earlier entries reduced to
$[0,d_i-1]$ and later entries zero. This is obtained by choosing
the least positive pivot in each successive coordinate among
vectors with later entries zero, then reducing earlier entries
in descending order. Successive division proves generation.
Each basis vector satisfies
\[
 \|v_j\|_1\le d_j+\sum_{i<j}(d_i-1)
 \le\prod_i d_i=[\Z^{m-r}:L]\le\Delta .
\]
Every entry of $B_0^{-1}B_1$ has absolute value at most one by
Cramer's rule. Lifting by $v\mapsto(-B_0^{-1}B_1v,v)$ gives the
claimed bound, including the empty basis if $m=r$.

Independence of the chosen rows gives
$Ba=0$ exactly when $\sum_i a_i\lambda_i=0$ in the character
lattice. Use $a_i$ copies of a constituent carrying $\lambda_i$
for positive entries and $-a_i$ dual copies for negative ones.
Lemma~\ref{mot20:sum} supplies $u_a$, and the first row gives
its codimension. The scalar action is as stated. Finally the
weights generate $X^*(T_I)$, so the relations tested are exactly
the relations defining the image of $T_I$ in $(\mathbf G_m)^m$.
This last assertion also follows by factoring the homomorphism
$e_i\mapsto z_i$ through $\Z^m/\ker B\simeq X^*(T_I)$.
\end{proof}

\subsection{Two alternatives for the noncentral part}
Now assume $E_I(V)=E_J(V)$. We keep $I$ and $J$ over $P$.
For the second alternative below, denote by
$\Pi$ any $I$-equivariant projection of $\operatorname{End}V$
onto $\operatorname{Lie} I$. It is an invariant of codimension
two. We construct a second projector to detect outer actions.

Choose a real linear functional taking distinct values on all
distinct weights. Let $\bar\lambda=m^{-1}\sum_i\lambda_i$,
nonzero by the scalar cocharacter. Choose $\beta_1,\ldots,\beta_{r-1}$
successively as the highest valued weight outside the span of
$\bar\lambda$ and all previously chosen weights. Set
\[
   \gamma=\sum_{j=1}^{r-1}(r-j)\beta_j,\qquad k=\binom r2 .
\]
An automorphism of the lattice preserving the set of weights fixes
$\bar\lambda$. For each $j$, the sum of the values on its images
of the first $j$ chosen weights is at most the sum for the original
choice. Indeed the greedy choice picks from each upper segment of
the ordered list the largest possible number of independent weights
modulo $\bar\lambda$, up to the limit $j$. The count is the minimum
of $j$ and the rank of the segment in that quotient. Thus the sorted
values dominate term by term, with equality only for the same
unordered subset. Summing over $j$ proves that an automorphism
fixing $\gamma$ fixes every prefix, and hence a rational basis.
Its action on the lattice is trivial.

By Lemma~\ref{mot20:sum}, the dominant representative of $\gamma$
occurs as a highest weight in $V^{\otimes k}$. Write $P_\gamma$
for the projector onto its isotypic summand along the other
isotypic summands. For $r=1$ this is the identity on the unit.

\begin{thm}[Recognition including all components]\label{mot20:recognize}
Under the preceding hypotheses each of the following is equivalent
to $I=J$.
\begin{enumerate}
\item The fiber of Proposition~\ref{mot20:fiber} is a singleton
and $J$ fixes the $u_a$ of Lemma~\ref{mot20:short}.
\item The group $J$ fixes $\Pi$, $P_\gamma$ and the $u_a$.
\end{enumerate}
The first test needs at most $m-r$ invariant vectors in addition
to the fiber. The second needs at most $m-r+2$ tensors.
\end{thm}
\begin{proof}
With a singleton fiber, Proposition~\ref{mot20:fiber} says that
$J$ normalizes $I$ and acts on it by inner automorphisms.
For the second test, invariance of $\Pi$ implies preservation of
its image under conjugation. Hence $J$ normalizes $I$, since
connected algebraic subgroups in characteristic zero with equal
Lie algebras are equal. Indeed their intersection has the same
Lie algebra and is smooth, so has the same dimension.

Given $j\in J$, multiply it by an element of $I$ to arrange that
it normalizes $T_I$. Its lattice action permutes the weights of
$V$. Preservation of the selected isotypic summand means that this
action takes the Weyl orbit of $\gamma$ into itself, by transport
of highest weights under a change of Borel. After multiplication
by a representative of a Weyl element, it fixes $\gamma$.
The preceding argument makes its action on $T_I$ trivial. As in
Theorem~\ref{t:vifinite}, an automorphism fixing a maximal torus
pointwise is inner.

Thus in either test each element of $J$ is a product of an element
of $I$ with one centralizing $I$. The latter belongs to
$E_I(V)^\times$ and commutes with $E_J(V)=E_I(V)$, hence acts by
scalars on the isotypic summands. Lemma~\ref{mot20:short} puts
it in $T_I$. This proves equality. Conversely equality gives both
tests by construction.
\end{proof}

A polarization can reduce the number of remaining vectors
substantially, even if the character lattice has torsion quotients.

\begin{cor}[One test per missing independent weight pair]\label{mot20:pairs}
Suppose further that $J$ preserves a nondegenerate alternating
form up to a multiplier $\nu$. Suppose the $I$-weights occur in
$q$ distinct pairs $\{\lambda,\nu-\lambda\}$, with no singleton
orbit. Then $q+1-r$ vectors suffice in place of the $m-r$ vectors
in both tests. The same codimension bound applies.
\end{cor}
\begin{proof}
Keep one weight per pair and also the partner of the first
weight. These $q+1$ weights generate $X^*(T_I)$, since the first
pair gives $\nu$ and every omitted weight can be recovered by
subtraction. Apply the integral basis construction to the submatrix
on these columns. Its maximal minor is at most $\Delta$.
For the centralizing element $z$ in the proof of
Theorem~\ref{mot20:recognize} this gives a torus element agreeing
with $z$ on the retained weights. Their multipliers agree by
the first pair. Indeed the form pairs each weight space perfectly
with that at the partner weight and both operators are scalar
there. The same identity recovers the omitted scalars, giving
the equality on $V$.
\end{proof}

\subsection{The resulting cycle classes}
We now use the groups of Section~\ref{s:viarithmetic}, taking
$J=G_P$ and $I=M_P$ or $H_P$ as appropriate. The common commutant
is Lemma~\ref{l:vizcentral}. The generating cocharacters are those
of Pink \cite[Fact~5.9, Theorem~5.10 and Corollary~5.11]{PinkT8}.
For the arithmetic assertion over a finitely generated field,
one specialization step is needed in applying the number field
theorem. Spread $A$ over a smooth geometrically connected variety
over the relative algebraic closure of $\Q$ in the ground field.
For a fixed prime, choose a Galois-generic closed point for its
degree-one local system by Hilbert irreducibility
\cite[\S4.2, before Theorem~4.2.2]{MoonenFive}. After transport of
the fiber, its image has finite index in the generic image, hence
has the same connected Zariski closure. The same procedure works
for two primes at once, by the finite-quotient form of the argument.
Indeed each compact linear $\ell$-adic image has an open finitely
generated pro-$\ell$ subgroup with open Frattini subgroup, so a
finite quotient suffices to ensure surjectivity onto that image.
Take the joint image in the two finite quotients and apply Hilbert
irreducibility to its connected finite cover. This also justifies
the use of Pink in Theorem~3.2~\cite{series12} over such fields.

The Hodge group with homotheties contains the scalars by weight.
For the connected arithmetic group, take a good place of the
specialization away from $\ell$. Every multiplicative relation on
the Frobenius eigenvalues has exponent sum zero by their common
absolute value $\sqrt q>1$. Thus the closure of the powers of
semisimple Frobenius contains the scalar torus by the character
description in Lemma~\ref{l:ixrank}. This torus is connected.
There is a generating cocharacter on which both weights occur,
since the groups contain a nonscalar Hodge cocharacter or its
arithmetic counterpart in Pink's theorem. The multiplier on it
has exponent one by the perfect pairing of weights. A singleton
orbit would have weight $\nu/2$, of nonintegral pairing with
this cocharacter. Thus Corollary~\ref{mot20:pairs} applies with
$q\le g$. Finally both ranks are at most $g+1$ by the inclusion in
$\mathrm{GSp}_{2g}$. The same arguments on the Betti side apply
to any complex $A$ by choosing a finitely generated field of definition.

\begin{cor}[A bound from the actual weights]\label{mot20:cycle}
In either realization set
\[
 D(I)=\max\left\{2,\binom r2,
          \left\lfloor (r+1)\Delta/2\right\rfloor\right\}.
\]
For any $d\ge D(I)$ the all-powers assertion of
Theorem~\ref{t:cyclesfive} is equivalent to algebraicity in the
summand $V^{\otimes 2d}(d)$ of the classes of the chosen realization
on $A^{2d}$. With the singleton fiber established, it suffices to
test at most $q+1-r\le g+1-r$ vectors $u_a$ alone. In particular
if $r=g$ at most one such vector is required, and if $r=g+1$
the fiber suffices. Here algebraicity of a vector over $P$ means
membership in the scalar extension of the cycle span.
\end{cor}
\begin{proof}
Use the polarization to replace each dual by $V(1)$.
The tests in Theorem~\ref{mot20:recognize} are now invariant
vectors in $V^{\otimes 2e}(e)$ for $e\le D(I)$.
To reach $d$, tensor with $d-e$ copies of the identity in
$V\otimes V^\vee$. These identities are nonzero and fixed by $J$.
The resulting tensors are in the indicated K\"unneth summand.
After scalar extension, the classes in the realization are exactly
the $I$-fixed vectors and the cycle span is the $J$-fixed space,
as in Theorem~\ref{t:viarith}. Hence the hypothesis forces $J$ to
fix each padded vector. Tensoring with a fixed nonzero vector is
injective, so $J$ fixes the original vectors. Recognition gives
$I=J$, which proves the all-powers assertion by
Theorem~\ref{t:cyclesfive}. The converse follows by projection
with the algebraic degree-one projectors. The alternative test is
the first part of Theorem~\ref{mot20:recognize}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{CR}]
The bound on $\Delta$ yields
$(r+1)\Delta/2\le (r+1)r^{r/2}/2^r$.
For $r=1,2$ the two values are $1$ and $3/2$. The ratio of
successive terms is
$\frac{r+2}{r+1}\frac{\sqrt{r+1}}{2}(1+1/r)^{r/2}$, greater
than one at $r=2$ and for every $r\ge3$. Hence
$D_g\ge D(I)$ in both realizations. Apply Corollary~\ref{mot20:cycle}.
In the arithmetic case equality at one prime gives
$H_\ell=M_{\Q_\ell}=G_{\Q_\ell}$ by the inclusions of
Section~\ref{s:appfive}. For any other prime the two connected
arithmetic ranks agree by simultaneous specialization as above
and Lemma~\ref{l:ixrank} over the resulting number field.
Theorem~\ref{t:viarith} and connectedness of $G$ now give the
conclusion at every prime.
\end{proof}

The reduction can be much shorter when the center and the diagram
automorphisms are known. We give a case where the dimension bound
can be removed altogether.

\begin{cor}[A single degree-four tensor]\label{mot20:small}
Suppose $Z(E_A)=\Q$ and each simple ideal of the derived Lie
algebra of $I$ has trivial Dynkin diagram automorphism group.
Then the all-powers assertion for this realization is equivalent
to algebraicity of one specified tensor over $P$ in
$V^{\otimes4}(2)$ on $A^4$. In particular this applies to any
number of factors of type $A_1$ under the center hypothesis.
\end{cor}
\begin{proof}
The center hypothesis means that $V$ has one geometric isotypic
summand. Thus $Z(I)$ consists of the scalars. Split
$\operatorname{End}V$ equivariantly into the simple ideals of
$\operatorname{Lie}I^{\rm der}$ and a complementary space. Give
each ideal a distinct nonzero integer eigenvalue and give the
complement eigenvalue zero. The resulting endomorphism is the
specified tensor. Its stabilizer in $J$ preserves every simple
ideal. Each induced automorphism is inner by the assumption
on the diagrams \cite[Chapter~23]{MilneAG}. The adjoint image of
$I$ is the product of the adjoint simple groups, so one element
of $I$ implements all these actions. After removing it the
stabilizing element centralizes the derived group and the scalars,
hence centralizes $I$. The common commutant argument in
Theorem~\ref{mot20:recognize} makes it scalar, hence in $I$.
If the derived algebra is zero the same argument applies directly.
The cycle interpretation is that of Corollary~\ref{mot20:cycle}.
\end{proof}

For Mumford fourfolds the literature already gives criteria on the
square, including the exceptional-class criterion discussed by
Santini \cite[Theorem~1.1 and discussion of prior work]{Santini20}.
Our last corollary concerns a prescribed tensor in a broader class
of representations. It does not construct a cycle representing that
tensor. More generally Theorem~\ref{CR} bounds the degree of a
remaining cycle problem, while Proposition~\ref{mot20:fiber}
requires information about the actual groups to specify the point.
Neither supplies an algorithm for deciding the cycle-span test.

\section{The exact cost of a uniform lift}\label{lift20:sec}
A finite group acting by inner automorphisms can disappear from
all positive spectra. We ask for the least size of one auxiliary
state that repairs every restriction lost on passing from a subgroup
to the ambient group. Fritz \cite{lift20:fritz} studies catalytic
containment for a given pair of representations. Here the auxiliary
state must work simultaneously for all pairs. The finite-index
construction extends the regular label argument of
\mbox{Proposition~7.1~\cite{series1}}.

Work over an algebraically closed field of characteristic zero.
Denote the field by $K$ and let $I\subseteq J$ be closed linear algebraic groups with reductive
identity components. For a two-site state the image of its associated
map from the dual of the first leg to the second is a $J$-module
$C$. The state is mutually restricting with the coevaluation on
$C$, by splitting off kernel and cokernel. Its rank is $\dim C$.
Call it a uniform lift if every exact two-site restriction between
$J$-states by $I$-maps can be performed by $J$-maps after taking
the sitewise product on both sides with this same state. Say it
contains the unit if $C^J\ne0$. Let $a(I,J)$ be the minimum rank
with that requirement, with infinite minimum for an empty set.

\begin{thm}[Index and exact two-site lifting]\label{lift20:index}
With infinite index interpreted as infinity, one has
\[
                     a(I,J)=[J:I].
\]
Every minimizing module containing the unit is the permutation module
on $J/I$. Every nonzero uniform lift of rank $D$, even without a unit,
satisfies $D^2\ge[J:I]$. For each finite index and each arity $k\ge2$
one shared coset diagonal suffices for every restriction.
Consequently a finite two-site lift exists exactly when the
three-site spectral map has dense image.
\end{thm}
\begin{proof}
By complete reducibility, restriction of two-site states is precisely
containment of their image modules, with the target contained in the
source. For each simple $J$-module $S$ put $s_S=\dim S^I$.
From the coevaluation of $S$ one obtains $s_S$ copies of the unit
by $I$-maps. The lifting property forces $C\otimes S$ to contain
$s_S$ copies of $C$. Taking $J$-invariants gives
\[
 [C:S^\vee]\ge s_S\dim C^J .
\]
Here the bracket denotes multiplicity. The sum of $s_S\dim S$
over the simple types is the dimension of the functions in $K[J]$
invariant under right translation by $I$, where $K$ is the
coefficient field. Indeed, a left equivariant map $S^\vee\to K[J]^I$
is determined by evaluation at the identity, an element $v\in S^I$.
Its inverse construction is $\phi\mapsto(g\mapsto\phi(gv))$.
Every regular function lies in a finite-dimensional translate
module, so complete reducibility gives the dimension assertion.

These functions separate distinct cosets. To see this, use
Chevalley's theorem \cite[Theorem~4.27]{MilneAG} to write $I$ as a
subspace stabilizer in a $J$-module. An $I$-equivariant projector
onto that subspace has stabilizer exactly $I$ under conjugation.
Its orbit coordinates thus separate the cosets. On any finite
subset of distinct cosets products of affine linear differences
interpolate their indicators. Consequently the dimension is the
index in the finite case and is unbounded otherwise. Summing the
multiplicity bounds proves the lower bound, and equality forces
the stated permutation module since it is self-dual. For arbitrary
$C$ the module $C\otimes C^\vee$ still lifts every restriction
by tensoring the lifted maps with identities, and contains the
unit. This proves the square bound.

If the index is finite, set $D_k=\sum_{gI}e_{gI}^{\otimes k}$ in
the permutation modules. Given local $I$-maps $u_i$ implementing
a restriction, use on the $gI$ summand the map $g u_i g^{-1}$
with the respective target and source actions. These maps are
well-defined and assemble into $J$-maps. Both original states
are $J$-invariant, hence each summand makes the required conversion
and returns its coset label. At two sites this attains the bound.
Finally finite index is equivalent to $I^\circ=J^\circ$ by dimension
and connectedness. Apply Theorem~\ref{t:subdetect}.
\end{proof}

The unit requirement can really change the answer. For the quaternion
group of order eight take its center as $I$. Its two-dimensional
irreducible $C$ restricts to the nontrivial central character twice.
The four linear characters of $J$ restrict trivially, each fixes
$C$ under twisting, and $C\otimes C$ is their direct sum.
Indeed the usual matrices $\operatorname{diag}(i,-i)$ and
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
give trace zero off the center and traces $2,-2$ on it. Squaring
this character yields the indicated sum and the sum of the squares
of the five dimensions is eight. Thus containment upon restriction
to $I$ is exactly containment after tensoring by $C$. The minimum
without a unit is two, and the minimum with one is four.

\begin{cor}[Inner components]\label{lift20:inner}
Suppose $I=J^\circ$ and $J=I Z(J)$. Every uniform two-site lift
has rank divisible by $[J:I]$. The minimum over all nonzero
lifts equals $[J:I]$.
\end{cor}
\begin{proof}
The quotient $D=J/I$ is finite abelian. Each of its characters
and the unit become isomorphic on $I$. Lifting both directions
gives $C\otimes\chi\simeq C$ for all these characters. Their
action on simple $J$-modules by twisting is free. Indeed, central
elements act by nonzero scalars on every simple, and $Z(J)$ maps
onto $D$, so an isomorphic twist has trivial character. Multiplicities
are constant on each orbit and dimensions do not change. Each
orbit contributes a multiple of $|D|$ to the total dimension.
Apply Theorem~\ref{lift20:index}.
\end{proof}

The same index is forced at each cut in higher arity. This
strengthening also clarifies which size of a shared label is needed
if one must lift all diagrams of a given arity.

\begin{cor}[Every cut of a uniform auxiliary state]\label{lift20:cuts}
Let $k\ge2$. Suppose a nonzero $k$-site state permits every restriction
of $J$-states by $I$-maps to be lifted with its exact return. If the
unit is obtainable from the auxiliary state by $J$-maps, every
nontrivial cut has rank at least $[J:I]$. The shared coset diagonal
attains equality at every cut simultaneously for finite index.
Without the unit condition every cut rank is at least
$\sqrt{[J:I]}$ and is a multiple of the index when
$I=J^\circ$ and $J=I Z(J)$.
\end{cor}
\begin{proof}
Choose one site on each side of the cut and pad an arbitrary
two-site problem by units on the remaining sites. After applying
the assumed lift, group the sites on each side, placing the original
factor first by symmetry. The grouped auxiliary state thus lifts
every two-site test. Grouping also preserves the restriction to
the unit. Apply Theorem~\ref{lift20:index} and
Corollary~\ref{lift20:inner}. In the coset diagonal the tensors of repeated
basis labels on either side are linearly independent.
\end{proof}

For the two cycle comparisons of Theorem~\ref{t:viarith}, use
the split groups $I=M_P$ or $H_P$ and $J=G_P$ as in
Corollary~\ref{mot20:cycle}. The next formula separates a failure
of density, a finite obstruction and equality.

\begin{cor}[Cost of lifting realization restrictions]\label{lift20:cycles}
The minimum with the unit is infinite if the corresponding
three-site comparison fails density, and otherwise equals
$|\pi_0(G_P)|$. The all-powers cycle assertion is equivalent
to its being one. If the fiber of Proposition~\ref{mot20:fiber}
is a singleton, even the unrestricted minimum is
\[
                  [\Lambda_I:\Lambda_J]=|\pi_0(G_P)|.
\]
\end{cor}
\begin{proof}
The source is connected. Density gives $I=J^\circ$ and index
one is the equality of groups in Theorem~\ref{t:cyclesfive}.
The singleton gives inner action on $I$, so $J=I C_J(I)$.
Here $C_J(I)$ is central since each of its elements belongs
to $E_I(V)=E_J(V)$ and hence commutes with $J$. Apply
Corollary~\ref{lift20:inner} and Proposition~\ref{p:vilattice}.
\end{proof}

In particular, even equality of the positive spectra in every
arity can conceal a nontrivial exact cost. For example take
$J=I\times\boldsymbol\mu_m$ with $I$ connected reductive and the
first factor as subgroup. Theorem~\ref{t:vifinite} gives singleton
fibers and surjectivity at every arity, while the least rank is
$m$. This example concerns representation categories. It does
not assert the existence of an abelian variety with that component
group.

\section{Certificates for simultaneous products of quintic Jacobians}\label{prod20:sec}
The single-factor calculation of Corollary~\ref{c:globalix}
can be used at different places for different factors. What is
missing is a test that two entries cannot belong to the same
geometric isogeny class. We give a test involving only factorization
of the quintics, then calculate the size of the spectral data
certified for all subproducts at once.

\begin{prop}[A test by factorization types]\label{prod20:type}
Let $f_i$ be monic integral quintics satisfying both tests of
Corollary~\ref{c:globalix}, with $J_i$ the Jacobian of $y^2=f_i(x)$.
If $J_i,J_j$ are geometrically isogenous, the cycle partitions
of $f_i,f_j$ at every odd prime of common squarefree reduction
are the same. Thus a difference at one such prime
certifies $\operatorname{Hom}_{\overline\Q}(J_i,J_j)=0$.
\end{prop}
\begin{proof}
The two groups are $S_5$ and both geometric endomorphism rings
are $\Z$ by \cite{ZarJacIX}. In particular the surfaces are
geometrically simple. In the isogenous case their geometric
homomorphisms form a free group of rank one, by composing with
a quasi-inverse in the isogeny category. Galois acts on a generator
by signs. Its map on two-torsion therefore commutes with Galois.
It is nonzero since a homomorphism killing all two-torsion factors
through multiplication by two and would be divisible by two.

As in Proposition~\ref{p:localix}, the module is the permutation
representation on five letters modulo the constant line. Identify
it with the even-sum subspace since five is odd. This is simple
over $\mathbb F_2$ for $S_5$. A nonzero vector has unequal
coordinates and adding the vector obtained by exchanging them gives
a pair of ones. Its orbit spans. The map on two-torsion is thus an
isomorphism. A permutation has on this module its original order
by faithfulness, and fixed dimension the number of cycles minus
one by the direct splitting. These two integers distinguish all
seven partitions of five. Frobenius at a common squarefree prime
has precisely the cycle partition of the reduction. The last
assertion follows since any nonzero homomorphism would be an isogeny.
\end{proof}

For a list of $m$ quintics require both individual tests at each
index and a distinguishing prime for each pair. We call the list
certified. Different tests may use different primes.

\begin{cor}[Spectral dimensions on every subproduct]\label{prod20:dim}
For a certified list, any subproduct of $j\ge1$ distinct indices
with arbitrary positive multiplicities satisfies the rational
Hodge and potential Tate assertions on all powers, at every prime,
and the Mumford--Tate conjecture. On each ordinary fiber of each
split realization group the maximum rational valuation rank is
\[
                   (k-1)+(6k-10)j\qquad(k\ge2).
\]
More generally, without the pair tests, replace $j$ by the number
of geometric isogeny classes represented in the subproduct.
Hence on a pair the three-site ranks $10$ and $18$ distinguish
coincident and distinct classes.
\end{cor}
\begin{proof}
Identify repeated geometric isogeny classes. By
Corollary~4.4~\cite{series12}, applied with type I and relative dimension
two, the Hodge group is a product of $j$ standard symplectic groups
$\mathrm{Sp}_4$, with the corresponding assertions about cycles
and monodromy. Here $j$ counts the remaining classes, which are
all distinct for certified indices by Proposition~\ref{prod20:type}.
Adding the common homotheties increases both dimension and rank
by one since the intersection is finite. Thus the dimension is
$10j+1$ and the rank is $2j+1$. Apply Theorem~\ref{t:subval}.
\end{proof}

The cycle assertions use established results on these surfaces.
The extra calculation certifies the simultaneous list and the
valuation ranks. The next bound counts ordered tuples of coefficients.
The ambient box includes singular models and is taken to infinity
for each fixed number of indices.

\begin{prop}[Coverage for products]\label{prod20:coverage}
Choose $m$ pairs independently in the integer box $[-B,B]^2$
and use $f_i=X^5+a_iX+b_i$. Using only odd primes up to $997$,
the limiting probability of failure of certification is at most
\[
       6.966\cdot10^{-17}m+
        2.474\cdot10^{-119}\binom m2 .
\]
In particular, for a million factors this is below $7\cdot10^{-11}$.
\end{prop}
\begin{proof}
At $p$ put $h=p^2$, and denote the singular count by $z$ and
the counts of the seven squarefree partitions by $n_\tau$.
Put $I=n_{(5)}$ except $I=0$ at five, and
$T=n_{(3,2)}+n_{(2,1,1,1)}$. By the Chinese remainder theorem,
the failure probability for a single index and the probability
of failing to distinguish two random indices are respectively
\begin{align*}
 f&=\prod_p(1-I/h)+\prod_p(1-T/h)-\prod_p(1-(I+T)/h),\\
 b&=\prod_p\left((2zh-z^2+\sum_\tau n_\tau^2)/h^2\right).
\end{align*}
Indeed either member of a pair may be singular, and otherwise
the partitions must agree to escape distinction. Uniform measure
on the finite residue grid is the limiting box measure. The union
bound gives $mf+\binom m2 b$ without any assumption of independence
between pairs.

For a reproducible evaluation compute the discriminant
$3125 b_i^4+256 a_i^5$ modulo $p$ by the resultant with the derivative.
One may also evaluate the polynomial at the four derivative roots
using $x^5=-a_i x/5$ and clear the denominator, giving the same
polynomial identity before reduction. For each $a_i,x$ increment
the root count at $b_i=-x^5-a_i x$. The sign of Frobenius is
the quadratic character of the nonzero discriminant, since it acts
by its sign on the Vandermonde product. The following table gives
the complete decoding, with a second verification using
$n_e=\deg\gcd(f_i,X^{p^e}-X)$ for $e=1,2$.
\[
\begin{array}{c|rrrrrrr}
\tau&5&32&221&41&311&2111&11111\\\hline
n_1&0&0&1&1&2&3&5\\
\text{sign}&+&-&+&-&+&-&+\\
n_2&0&2&5&1&2&5&5
\end{array}
\]
For the second computation test squarefreeness by the derivative.
If $a_i b_i\ne0$, changing $X$ to $uX$ and dividing by $u^5$
gives $(a_i/u^4,b_i/u^5)$. Exactly one choice $u=b_i/a_i$
makes the entries equal. The action is free since $u^4=u^5=1$
forces $u=1$. Count each nonzero diagonal representative with
multiplicity $p-1$ and count the axes individually.
For the $167$ primes the two computations agree in each entry.
The singular total is $76125$, and the seven totals in order are
\[
 (9876792,8206526,6148668,12336306,8206526,4091793,402639).
\]
Multiplication of the per-prime rational factors gives
$6.965\cdot10^{-17}<f<6.966\cdot10^{-17}$ and
$2.473\cdot10^{-119}<b<2.474\cdot10^{-119}$. The inequalities
use the individual rows, since the totals alone lose the dependence
on the prime.
\end{proof}

\section{Mixed determinant cycles and the last finite index}\label{ht21:sec}

We apply the single-fiber test of Section~\ref{mot20:sec} to
products on which the determinant equations need not belong to
individual factors. There are two different bounds in this
application. A basis of integral relations suffices for recognition
of the group. Generators under cup product must also account for
relations which cannot be split without cancelling a weight.

The geometric input is Markman's algebraicity theorem for the Weil
plane of a sixfold of determinant $-1$ and its fourfold consequence
\cite[Theorem~1.5.1 and the proof of Corollary~1.6.1]{ht21:markman}.
For a threefold with an auxiliary elliptic curve see already
Milne \cite[Proposition~1.6 and Corollary~1.11]{MilneFive}.
Pineda Montoya \cite[Lemma~4.2 and Proposition~4.3]{ht22:mixed}
already gives the completion by elliptic factors, the contraction
and a mixed product theorem under unitary group hypotheses.
For related finite determinant tests see
\cite[Proposition~7.10]{Series09} and \cite[\S\S9--11]{Series11}.
For individual low-dimensional varieties, including cases with
extra endomorphisms, see also \cite{ht21:oai}. We do not need
the latter input here.

We verify the groups in both realizations for the stated list,
track integral relations through each codimension and compute
the dimensions of the spaces of minimal generators. The last
subsection extends the recognition and degree calculations beyond
the range of the geometric input. It specifies separately the
products to which two further results of Severn apply.

\subsection{The determinant relations before any cycle construction}

Take representatives $B_i$ of the distinct geometric isogeny
classes, $1\le i\le t$, and put $A=\prod_i B_i^{a_i}$,
$a_i\ge1$. We use the hypotheses of Theorem~\ref{ht21:CV}
on the fields and signatures. Write $K_i=\operatorname{End}^0(B_i)$,
$n_i=\dim B_i$, $(p_i,q_i)$ for the ordered signature with
$p_i\ge q_i$ and $b_i=p_i-q_i$. Fix one complex embedding of
each distinct field $K$ and choose its identification with each
corresponding $K_i$ so that this embedding has multiplicity $p_i$
on the holomorphic differentials. Thus $n_i=p_i+q_i$.
All calculations with characters below are over an algebraically
closed coefficient field $P$ of characteristic zero, with embeddings
transported under comparison. We use the groups with homotheties
of Section~\ref{s:appfive}. The letter $I$ denotes either the
Mumford--Tate group or the connected arithmetic group after extension
to $P$.

Let $W_i$ denote the first eigenspace on $H^1(B_i)$, of dimension
$n_i$. A polarization pairs it perfectly with the other eigenspace
$W_i'=W_i^\vee\otimes\nu$, where $\nu$ is the common multiplier
on the line of weight two. In fact the Rosati involution on an
imaginary quadratic field is conjugation. After splitting the
similitude centralizer of all geometric endomorphisms is
\[
 L=\mathbb G_m\times\prod_i\mathrm{GL}(W_i).
\]
The first coordinate is $\nu$. The matrix algebras on the
multiplicity spaces force the same action on every copy of each
$W_i$. Write $d_i=\det(W_i)$ for the corresponding character.
Let $\mathcal K$ consist of the fields occurring with some
$b_i>0$, and put $s=|\mathcal K|$. Define a lattice and its
characters by
\begin{align}
 \Lambda&=\left\{u\in\Z^t\,\middle|\,\sum_{i:K_i=K} b_i u_i=0\ \text{for each }K\right\},
 \label{ht21:lambda}\\
 \eta_u&=\prod_i d_i^{u_i}\,\nu^{-\sum_i q_i u_i}
       =\prod_i d_i^{u_i}\,\nu^{-\frac12\sum_i n_i u_i}
       \qquad (u\in\Lambda).\label{ht21:eta}
\end{align}
In particular $\Lambda$ is saturated of rank $t-s$, and
$u\mapsto\eta_u$ identifies it with a saturated sublattice of
$X^*(L)$ by projection to the $d_i$ coordinates.

\begin{prop}[The two connected groups on a mixed product]\label{ht21:group}
In both realizations one has
\[
       I=\bigcap_{u\in\Lambda}\ker\eta_u,
 \qquad I^{\rm der}=\prod_i\mathrm{SL}(W_i).
\]
Its dimension and rank are respectively
$1+s+\sum_i(n_i^2-1)$ and $1+s+\sum_i(n_i-1)$.
These assertions use no algebraicity assumption on the Weil planes.
\end{prop}
\begin{proof}
Adjoin a CM elliptic curve $E_K$ for every field involved, retaining
only one copy if already present. In the arithmetic case we may
make a finite extension to do so. Write $z_K$ for its first
eigencharacter, oriented with multiplicity one on the holomorphic
differentials. On this enlarged product the relations
\begin{equation}\label{ht21:det}
              d_i=\nu^{q_i} z_{K_i}^{b_i}
\end{equation}
hold on the rational Mumford--Tate group after splitting. Indeed the
quotient character is trivial on the Hodge cocharacter, since
$p_i=q_i+b_i$. Conjugation of the embedding replaces $d_i$ by
$\nu^{n_i}/d_i$ and $z_{K_i}$ by $\nu/z_{K_i}$, inverting
the quotient. The simultaneous kernel is defined over $\Q$ and
contains the Hodge cocharacter. The connected arithmetic group is
contained in the same kernel by Section~\ref{s:appfive}. The
projection to the elliptic product gives the full torus with free
coordinates $\nu,z_K$ in both cases, by Imai's theorem and CM
comparison as in Proposition~\ref{p:kahnreal}. The elliptic
comparison over a finitely generated field follows as well by
taking the auxiliary curves over a number field and passing to the
relative algebraic closure of that field in the ground field.
The restriction of absolute Galois groups to this constant field
is surjective by regularity.

We prove that the enlarged connected group, denoted temporarily
by $I^+$, contains the full product of the special linear groups.
Its split commutant on one copy of each degree-one space is
the product of the split endomorphism fields, by
Lemma~\ref{l:vizcentral}. Consequently the $W_i,W_i'$ for
$n_i>1$ are irreducible and mutually inequivalent. An irreducible
module stays irreducible on the derived group since the connected
center acts by scalars.

Use the generating cocharacters of weights in $\{0,1\}$ from
Section~\ref{mot20:sec}, including its specialization argument
for finitely generated fields. For multiplier exponent zero or
two the cocharacter acts respectively by weight zero or weight one
throughout, by the perfect pairing. For multiplier exponent one
the number of ones on $W_i$ is $q_i$ or $p_i$, by
\eqref{ht21:det}. Thus on each nonelliptic eigenspace both weights
occur. The same is true on $W_i'$.

In particular, two of these nonelliptic eigenspaces cannot become
equivalent on the derived group. Otherwise their intertwiner line
would give an isomorphism up to a character of $I^+$. The character
would shift the multiset of weights by a constant on each generating
cocharacter. In the nonscalar case both multisets have minimum zero
and maximum one, and in the scalar case they are identical. The
shift therefore vanishes on all generators. This would give an
isomorphism for $I^+$ itself, a contradiction. In particular
$W_i$ is not self-dual on the derived group.

For precision, the simple tensor factors are those in Pink's
Table~4.2 and Corollary~5.11 \cite{PinkT8}. In dimensions three
through six the only non-self-dual possibilities for an irreducible
module of the derived group are the standard representation of
$\mathrm{SL}_{n_i}$ or its dual, and in dimension six the tensor
product of the standard two- and three-dimensional modules up to
duality. Indeed the additional small symplectic and orthogonal
modules, the exterior square in type $A_3$ and the tensor product
of two planes are self-dual. In the last six-dimensional possibility
some generating cocharacter must act projectively nontrivially
on the three-dimensional factor. After lifting a positive multiple
to the central isogeny, at most one tensor factor can have two
different weights, since two such factors give at least three
distinct sums. Every weight multiplicity would then be even,
contrary to the required $3,3$. Thus the image of the derived
group on each nonelliptic $W_i$ is $\mathrm{SL}(W_i)$.

A simple ideal mapping onto two such Lie factors would identify
their standard modules up to duality, since automorphisms of
$\mathfrak{sl}_n$ are inner up to negative transpose. Replacing one
by its partner if necessary contradicts the preceding intertwiner
argument. Each target ideal therefore comes from a distinct simple
ideal. Equality of the connected derived groups follows by dimension.
Together with the surjection onto the elliptic torus, this proves
that \eqref{ht21:det} cuts out the entire enlarged group.

Project away the added elliptic curves. For each $K$, the image
of $z_K\mapsto(z_K^{b_i})_{K_i=K}$ is the subtorus cut out by
the integral relations among the $b_i$. This follows by duality
of split tori, including when their nonzero exponents have a
common factor. If $E_K$ was retained, its coordinate is one of
the $d_i$ with $b_i=1$. The projected group is the realization
group of the original product, by projection of Zariski closures
or of Mumford--Tate groups. This gives the equations stated.
The quotient by the derived group has rank $1+s$, proving both
formulas.
\end{proof}

\subsection{A singleton and a prescribed finite group}

For $u\in\Lambda$ let $u_i^+=\max(u_i,0)$ and
$u_i^-=\max(-u_i,0)$, and put
$e(u)=\sum_i n_i|u_i|/2$. The parity is integral by
\eqref{ht21:eta}. The line
\[
 D(u)=
 \bigotimes_i
       (\textstyle\bigwedge^{n_i}W_i)^{\otimes u_i^+}
 \otimes
 \bigotimes_i
       (\textstyle\bigwedge^{n_i}W_i')^{\otimes u_i^-}
 \otimes\nu^{-e(u)}
\]
has character $\eta_u$, since $\det W_i'=\nu^{n_i}/d_i$.
It occurs in the twisted cohomology of a power by using separate
copies for the determinant factors. An equation from this line
means fixation of a nonzero vector, rather than preservation of the
line as a subspace.

\begin{thm}[Exact residual index for determinant tests]\label{ht21:index}
For a sublattice $S\subseteq\Lambda$ let $J_S\subseteq L$ fix
the nonzero vectors of $D(u)$ for $u$ in a basis of $S$. The fiber of
Proposition~\ref{mot20:fiber} for $I\subseteq J_S$ is empty if
$\operatorname{rank}S<t-s$ and is a singleton otherwise. In the
latter case the least uniform two-site lifting rank, with or
without the unit condition, is
\[
          [\Lambda:S].
\]
In particular the tests from $h\Lambda$ for any integer $h\ge1$
give a singleton and cost $h^{t-s}$. Fixing the remaining
primitive basis vectors reduces the cost to one.
\end{thm}
\begin{proof}
The character lattice of $L/I$ is $\Lambda$ via
\eqref{ht21:eta}. This follows from the split determinant
coordinates and Proposition~\ref{ht21:group}. Thus $J_S/I$ is the
diagonalizable group with character group $\Lambda/S$. A free
part increases the absolute rank, so the fiber is empty in this
case. For full rank, $I=J_S^\circ$. Every element of $J_S$
acts on each matrix factor by conjugation by a determinant-one
matrix, after dividing by a scalar root of its determinant.
The tuple of these matrices belongs to $I^{\rm der}$. Removing
it leaves a block scalar in $Z(J_S)$. This gives
$J_S=I Z(J_S)$ and trivial outer action. Apply
Proposition~\ref{mot20:fiber} and Corollary~\ref{lift20:inner}.
The order of the finite quotient is the lattice index in
characteristic zero.
\end{proof}

The intermediate group $J_S$ uses only the specified tests.
Its component group need not survive in the group defined by all
cycles. We now construct the vectors which decide this issue.

\subsection{Primitive classes from lower-dimensional Weil planes}

We use algebraic classes over $P$ in the sense of
Corollary~\ref{mot20:cycle}. The construction needs only
correspondences, exterior products and integration along CM
elliptic curves, once the initial Weil classes are given.

\begin{lem}[Completion and contraction]\label{ht21:cycles}
Every $D(u)$ above is spanned by an algebraic class. Each such
class can be obtained by contracting Weil classes on fourfolds
and on sixfolds of determinant $-1$ with polarizations and
endomorphism projectors.
\end{lem}
\begin{proof}
For $n_i>1$ use the product
\[
            C_i=B_i\times E_{K_i}^{\,b_i}.
\]
Equip the elliptic copies with the conjugate action of $K_i$.
Its first eigenspace in $H^1(C_i)$ is then
$W_i\oplus (U_{K_i}')^{\oplus b_i}$, where $U_K$ is the
holomorphic eigenline of $E_K$ and $U_K'$ its conjugate.
The signature is $(p_i,p_i)$ and $\dim C_i=2p_i$ equals
four or six. Start with a product polarization, which is
compatible since the Rosati involutions restrict to conjugation.
If $p_i=3$ and $b_i>0$, its Hermitian determinant has a
negative rational representative $c$. Scaling the form on just
one elliptic summand by the positive rational $-1/c$ makes
the determinant $-1$. Clearing denominators changes the determinant
by a sixth power, a norm. Rational rescaling on that summand is
available by rescaling its rational polarization, inversely if
using the dual convention. This uses the argument of
\cite[Proposition~1.6]{MilneFive} and
\cite[Lemma~4.2]{ht22:mixed}. When $b_i=0$ in dimension
six the determinant condition is the stated hypothesis. In dimension
four no determinant condition is needed.

Markman's theorem \cite{ht21:markman} now supplies algebraic
representatives spanning the Weil plane. Its two lines after
splitting are
\begin{equation}\label{ht21:lines}
 \det W_i\otimes(U_{K_i}')^{\otimes b_i}\otimes\nu^{-p_i},
 \qquad
 \det W_i'\otimes U_{K_i}^{\otimes b_i}\otimes\nu^{-p_i}.
\end{equation}
Indeed they are the top exterior powers of the two eigenspaces,
with the indicated twist. They can be separated algebraically.
For instance choose $\alpha\in K_i^\times$ such that the two
values of $\alpha^{2p_i}$ under the embeddings differ. Such
elements exist since only finitely many roots of unity have order
dividing $2p_i$ and the ratios $\alpha/\bar\alpha$ vary over
an infinite set. On the Weil plane the two interpolation
projectors in $\alpha^*$ split the lines. One can clear a common
integer denominator in $\alpha$ first. For an elliptic factor
itself take $E_{K_i}=B_i$ up to isogeny. The two lines for that
index in \eqref{ht21:lines} are the projections of the cross
term of the Poincar\'e divisor on the elliptic square. Both
components are nonzero by the perfect pairing.

For each positive coefficient of $u$ take the first class of
\eqref{ht21:lines} the prescribed number of times, and for each
negative coefficient take the second with its absolute multiplicity.
The auxiliary slots of each field occur equally often with
the two orientations by \eqref{ht21:lambda}. Pair them in any
bijection. For each pair pull back along the diagonal on the
corresponding elliptic square and push forward along the resulting
elliptic curve. This integrates $U_K\otimes U_K'$ to $\nu$
by a perfect one-dimensional pairing, so the resulting vector
is nonzero. All these operations are algebraic. The remaining
twist has exponent
\[
 -\sum_i p_i|u_i|+\frac12\sum_i b_i|u_i|=-e(u),
\]
and the remaining line is $D(u)$.

For the arithmetic assertion, a cycle over $\C$ representing
a class on a variety over an algebraically closed subfield
$\bar F\subset\C$ can be replaced by one over $\bar F$ with
the same class. Spread out its finitely many components over a
smooth connected base of finite type over $\bar F$ and shrink to
flat families. The class in the constant cohomology of the fixed
variety is locally constant. Specialization to a $\bar F$-point
therefore preserves it. Apply this to rational representatives of
the Weil plane and use comparison. Over an arbitrary coefficient
extension the construction is linear in their classes, so it
asserts membership in the extended cycle span.
\end{proof}

We apply the group calculation to the cycle comparison, keeping track of which classes must be realized algebraically.

\begin{cor}[The cycle comparison on every power]\label{ht21:full}
For $A$ as in Theorem~\ref{ht21:CV}, the specified geometric
two-site fiber for the algebraic cycle group is a singleton in
both realizations. The least uniform lifting rank is one and
the cycle assertions hold on all powers. The Mumford--Tate
conjecture holds at every prime in the arithmetic setting.
\end{cor}
\begin{proof}
Let $G_P$ be the group from Section~\ref{mot20:sec}. It lies
between $I$ and $L$, since endomorphisms and polarizations are
algebraic. For a basis of $\Lambda$ take the classes of
Lemma~\ref{ht21:cycles}. Their exterior products on two copies
give equations for $2\Lambda$, so already
$I\subseteq G_P\subseteq J_{2\Lambda}$ gives a singleton by
Theorem~\ref{ht21:index} and the inner action on $I$.
Indeed any intermediate group has identity component $I$, and
all its elements act on $I$ by inner automorphisms.
The undoubled classes cut out all remaining components since
their characters generate $\Lambda$ integrally. Thus $G_P=I$.
Apply Corollary~\ref{lift20:cycles} and Theorem~\ref{t:cyclesfive}.
Comparison of the two descriptions in
Proposition~\ref{ht21:group} gives Mumford--Tate. Isogenies
preserve all statements by transport of degree one and of cycle
classes. For invariants over a specified finite extension in the
arithmetic case, averaging a representative over a finite Galois
extension gives the desired class over that field, as in
Lemma~4.1~\cite{series12}.
\end{proof}

Here the squared tests illustrate exactly what a singleton can
leave undetected. Their construction uses the primitive classes
themselves. In particular, there is no extraction of an algebraic
square root from an arbitrary algebraic square.

\subsection{A sharp bound for cup products}

Passing from recognition to generation of the ring requires
retaining the signs of determinant factors. For instance, a
contraction along an auxiliary elliptic curve need not be a
multiplication inside the ring of the original product.

\begin{thm}[Generation and sharpness]\label{ht21:ring}
On any such product with any multiplicities, divisors together
with products of one, two or three determinant tensors generate the
rational Hodge ring and, in the arithmetic setting, the potential
Tate ring. Each mixed determinant uses a single imaginary
quadratic field. The uniform bound seven on their codimensions
cannot be lowered, even for two distinct geometric isogeny
classes.
\end{thm}
\begin{proof}
Work first over $P$. The cohomology algebra is the exterior algebra
on the direct sum of copies of $W_i$ and $W_i'$. On tensors, the
invariants of the product of the special linear groups are spanned
by products of pairings between opposite slots of the same $i$
and determinants of $n_i$ equally oriented slots of that $i$.
For clarity, if a word has $a$ positive and $c$ negative slots
at $i$, scalar roots of unity force $a-c$ divisible by $n_i$.
If $a-c=n_i v$ with $v\ge0$, append $v$ dual determinant
tensors. The result from any invariant has weight zero on scalars
and is invariant under the full linear group. Expand by the
general linear first fundamental theorem \cite[\S4]{KraftSharp}
and pair the appended groups with fixed volume tensors, normalized
to evaluate to one. The resulting expansion consists of pairings
and determinants. The other sign follows by dualizing. This
argument covers $n_i=1$ as well. Projecting to exterior powers
retains a spanning family because antisymmetrization splits in
characteristic zero. Slot labels may be in different copies of
a factor.

The opposite pairings give divisor classes after twisting, by
Lefschetz and Faltings as in the proof preceding
Theorem~4.3~\cite{series12}. For a positive determinant record
$b_i$ and for a negative determinant record $-b_i$, each with
its field. By \eqref{ht21:det} a product in cohomological degree
$2e$, with twist $e$, is invariant precisely when these numbers
sum to zero separately at each field. Indeed the independent
$z_K$ detect all the sums and the scalar weight then cancels
the multiplier. We may keep only such monomials, since the torus
decomposition is direct.

A minimal nonempty zero-sum list in $\{0,\pm1,\pm2\}$ consists
of a zero, an opposite pair, or $(1,1,-2)$ up to sign and order.
After zeros and opposite pairs are removed, the only possible
positive and negative entries have distinct absolute values,
which proves the list. Each such subproduct has even degree by
$n_i\equiv b_i\bmod 2$. Zero entries have degree at most six,
opposite pairs at most ten. In a triple the two unit entries
have degree at most five each and the double entry has degree
four. Thus the degree is at most fourteen. If a determinant and
its opposite come from the same $i$, their product expands into
pairings by the determinant identity. In every other case the
minimal subproduct comes from the corresponding $D(u)$ by
polarizing and choosing the slots. More explicitly, the
alternating volume tensor in $(W_i)^{\otimes n_i}$ is obtained
from $\det W_i$ by pulling back by the sum of $n_i$ copies
and taking multidegree $(1,\ldots,1)$. The projectors are
polynomials in multiplication maps. Pullback by the desired
coordinate maps then assigns the slots, including repetitions.
The same construction works for the partner. This proves
the claimed generation by algebraic classes over $P$. The images
of the finitely many multiplication maps in each degree commute
with field extension, so the bound descends to the original
coefficient field.

For sharpness take a fivefold $B$ and a fourfold $C$ over one
imaginary quadratic field, with signatures $(3,2)$ and $(3,1)$
and with precisely that field as geometric endomorphism algebra.
Such examples exist. On $K^n$ choose a diagonal Hermitian form
of the required signature and take the trace after multiplication
by a nonzero purely imaginary element to obtain a rational
alternating form. Positive $p$-planes and their negative orthogonal
complements give polarized complex structures by multiplication
by $i$ and $-i$, choosing the sign of the alternating form for
positivity. On a lattice, after clearing denominators, these give
abelian varieties by the Riemann bilinear relations. For each
rational endomorphism its commutation with the varying complex
structure is a closed real analytic condition. An endomorphism
commuting with all of them commutes with the special unitary
Lie algebra. Indeed the differences of conjugates of the
complex structure span a nonzero adjoint-stable subspace in
$\mathfrak{su}(p,q)$, which is simple. The commutant is exactly
$K$, since after complexification the standard module and its
dual are irreducible and inequivalent, giving commutant of
dimension two. Avoid the countably many proper loci by Baire's
theorem. The endomorphism algebra being a field also gives
simplicity. These varieties and the required endomorphisms admit
models over a finitely generated subfield of $\C$.

On $B^2\times C$, the lattice is generated by $(2,-1)$.
Every nonzero determinant imbalance therefore requires at least
$2\cdot5+4=14$ slots. In smaller degrees the counts must balance
at each individual index, so the general linear invariant
theorem gives only divisor products. The tensor $D(2,-1)$
in degree fourteen is nonzero on the indicated separate copies,
algebraic by Lemma~\ref{ht21:cycles}, and transforms by a
nontrivial character of $L$. Divisor products are fixed by $L$
with their twists. The strict inclusion descends by extension
of scalars in both realizations. This proves sharpness.
\end{proof}

\subsection{Cubic covers with the same certificates as the double covers}

The mixed determinant already appears on an explicit family of
products of fourfolds. The prime tests in
Section~\ref{prod20:sec} can be reused because an isogeny of
the cubic-cover Jacobians preserves a projective representation
of the same permutation group.

\begin{prop}[Projective separation for cubic covers]\label{ht21:cubic}
For a certified list as in Section~\ref{prod20:sec}, let $B_i$
be the Jacobian of the smooth projective model of $y^3=f_i(x)$.
These are pairwise geometrically nonisogenous simple fourfolds
of signature $(3,1)$ and geometric endomorphism ring
$\Z[\zeta_3]$.
\end{prop}
\begin{proof}
The individual tests give $S_5$ by Corollary~\ref{c:globalix}.
Use Zarhin's theorem \cite[Theorem~1.1]{ht21:zarhin} for the
endomorphism ring and simplicity. The map to the line has full
ramification at five roots and infinity, giving genus four by
Riemann--Hurwitz. A basis of regular differentials is
\[
      dx/y,\qquad x^j\,dx/y^2\quad(0\le j\le2).
\]
At a branch root $y$ has order one and $dx$ order two. At
infinity the orders of $x,y,dx$ are $-3,-5,-4$. This verifies
regularity, and the eigenvalues of the deck transformation give
the stated signature.

Write $\lambda=1-\zeta_3$. The kernel $B_i[\lambda]$ is
Galois-stable over $\Q$ since conjugation changes $\lambda$
by a unit. It is the quotient of the permutation module on the
five roots over $\mathbb F_3$ by the constants. Indeed send the
root $a$ to $[P_a-P_\infty]$ where $P_a=(a,0)$.
The divisors of $x-a$ and $y$ give the relations of order three
and of constant sum. If a linear combination of these degree-zero
divisors is principal, its defining function is an eigenfunction
for the deck transformation, because its divisor is fixed. It
has the form $y^r h(x)$, so its orders at the five finite branch
points are all equal modulo three. This gives no other relation.
The resulting subgroup has order $3^4$, the full kernel size
since $\lambda^2$ is a unit times three and $B_i$ has dimension
four.

Suppose two such fourfolds are geometrically isogenous. Every
nonzero geometric homomorphism between them is an isogeny.
Conjugation by it identifies their quadratic fields with the
same orientation since the two eigenspace multiplicities differ
and the deck generators are chosen consistently. The homomorphism
module is torsion-free of rank one over $\Z[\zeta_3]$, by
composition with a rational inverse isogeny. This ring is
Euclidean, so take a generator $\varphi$. It induces a nonzero
map on $\lambda$-torsion. Otherwise it factors through the
quotient by that kernel, namely multiplication by $\lambda$,
contrary to primitivity. Every Galois conjugate is again a
generator, by the semilinear action on the module, hence differs
by a unit. The induced map on the two permutation quotients
therefore intertwines Galois up to scalars in $\mathbb F_3^\times$.
Its kernel is stable and the source irreducible. In fact the
quotient identifies with the sum-zero subspace since $3\nmid5$,
and subtracting a transposed vector from a nonconstant vector
gives a nonzero multiple of a coordinate difference. Its conjugates
span. Thus the induced map is invertible.

The projective permutation representation is faithful. Its
kernel is normal in $S_5$ and a three-cycle is not scalar on
the sum-zero subspace, so the kernel cannot contain $A_5$.
Consequently the projective order distinguishes the cycle
partitions except for the two types of involutions. A transposition
has unordered eigenspace dimensions $\{3,1\}$ there, and a
double transposition has $\{2,2\}$. These distinguish them
even up to scalars. Thus isogenous factors would have identical
partitions at every common squarefree prime, by taking a common
Frobenius lift on the roots. This argument uses the permutation
quotient even at the prime three. The distinguishing tests give
the contradiction.
\end{proof}

For a product the additional question is whether classes involving distinct indices require further generators.

\begin{cor}[Mixed classes on the certified products]\label{ht21:mixed}
Take $j\ge1$ distinct indices and put $Y=\prod_i B_i^{a_i}$,
$a_i\ge1$. On all powers, Hodge and potential Tate hold, as
does Mumford--Tate. Classes are generated in codimensions one
and four. In codimension four the dimension modulo products of
divisors on $Y$ is
\begin{equation}\label{ht21:count}
         2\sum_{i<l}\binom{a_i+3}4\binom{a_l+3}4 .
\end{equation}
A spanning tree gives $j-1$ primitive determinant tests over $P$.
Their $h$-th tensor powers give a singleton fiber of lifting cost
$h^{j-1}$. The maximum valuation rank on every ordinary fiber is
\[
       d_k=(9k-15)j+2(k-1),\qquad k\ge2.
\]
Adjoining arbitrary powers of the double-cover Jacobians at $v$
distinct certified indices preserves the cycle assertions and
\eqref{ht21:count}, and adds $(6k-10)v$ to $d_k$.
\end{cor}
\begin{proof}
Use Proposition~\ref{ht21:cubic} and Corollary~\ref{ht21:full}.
All $b_i$ equal two and the field is common. The lattice is
therefore the sum-zero lattice, with basis the differences along
any oriented spanning tree, as is seen by eliminating leaves.
Apply Theorem~\ref{ht21:index}. Only opposite pairs of determinants
occur in the minimal lists of Theorem~\ref{ht21:ring}, giving
codimension four. For $i\ne l$ one can take the first Weil
class of \eqref{ht21:lines} for $i$ and the second for $l$ on
the two sixfolds, identify the two pairs of elliptic slots
and integrate over $E^2$. This yields the mixed line
$\det W_i\otimes\det W_l'\otimes\nu^{-4}$ on $B_i\times B_l$.
It is the corresponding Weil line for the action conjugated on
the second factor. Concretely choose a nonzero rational Weil
class on each auxiliary sixfold. Both its split components
are nonzero, since coefficient conjugation interchanges them.
Perform the two projections and contractions over
$K=\Q(\zeta_3)$ to obtain $w$. The two rational classes
$w+\bar w$ and $(\zeta_3-\bar\zeta_3)(w-\bar w)$ are independent,
since $w$ and $\bar w$ have distinct $L$-characters.
Conjugation here acts on the coefficients of algebraic cycle
combinations. Taking the two traces therefore gives rational
cycle combinations as well.

To count the classes, the degree-four exterior space on the first
eigenspaces of $B_i^{a_i}$ contains a determinant space of
multiplicity $\dim\operatorname{Sym}^4(P^{a_i})=\binom{a_i+3}4$.
Indeed in four tensor slots the alternating volume tensor spans
the determinant line, so the copy indices must be symmetric
after antisymmetrization of the whole tensor. The same argument
applies to the partner at $l$. The opposite ordered pairs have
distinct nontrivial $L$-characters after twisting. Every class
in the trivial character belongs to the divisor algebra by the
general linear invariant theorem. This proves \eqref{ht21:count}
after descent of dimensions. The dimension and rank of the
group are $15j+2$ and $3j+2$ by Proposition~\ref{ht21:group}.
Insert them into Theorem~\ref{t:subval}.

For the double covers, Corollary~\ref{prod20:dim} and
Corollary~4.4~\cite{series12} give the symplectic factors, geometrically
disjoint from the simple fourfolds. Theorem~3.2~\cite{series12}
then gives a product over the common multiplier. Each distinct
surface adds ten to dimension and two to rank. Its invariants
are generated by divisors, so in codimension four the only
contribution beyond divisors comes from degree zero on the
surface product, by Theorem~4.3~\cite{series12}. This proves
the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ht21:CV}]
Apply Corollary~\ref{ht21:full} and Theorem~\ref{ht21:ring}
to the isogeny factors. For the final assertion put every
$a_i=1$ in Corollary~\ref{ht21:mixed}.
\end{proof}

\subsection{The group seen through a given codimension}

We now separate the part independent of Weil cycles. Retain
the simplicity, endomorphism and isogeny hypotheses. Allow a
CM elliptic curve and all signatures with
$3\le n_i\le7$ and $p_i\ge q_i\ge1$, with no discriminant
condition. We call this the enlarged range. We continue to work
in either realization over $P$.

\begin{prop}\label{ht22:range}
Proposition~\ref{ht21:group} and Theorem~\ref{ht21:index}
hold in the enlarged range. In particular Mumford--Tate holds
on these products, independently of the cycle question.
\end{prop}
\begin{proof}
The determinant and intertwiner arguments use only $q_i>0$
for nonelliptic factors. In dimension seven, primality and
Pink's list \cite[Table~4.2]{PinkT8} leave only the standard
module or its dual among non-self-dual possibilities. In dimension
six, the remaining signatures are $(4,2)$ and $(5,1)$.
In the tensor product of a plane and a three-dimensional space,
a generating cocharacter acting projectively nontrivially on
the plane must act by scalars on the other factor, by the
two-weight argument above. Its multiplicities would be $3,3$.
Some generator must act projectively nontrivially on this plane, so neither new signature is possible for this tensor
product. All subsequent group arguments are unchanged.
\end{proof}

Let $R=\bigoplus_{d\ge0} R_d$ be the ring of Hodge or potential
Tate classes on $A$, extended to $P$, with the twist in each
codimension understood. For an integer $c\ge0$ put
\[
 \mathcal U_c=\{u\in\Lambda:\ |u_i|\le a_i\ \text{for all }i,\
                  e(u)\le c\},\qquad
 S_c=\langle\mathcal U_c\rangle_{\Z}.
\]
Write $J(c)$ for the pointwise stabilizer in $L$ of
$\bigoplus_{d\le c}R_d$. These definitions use the classes of
the realization before asking which of them are algebraic.

\begin{thm}[Saturation through a codimension]\label{ht22:cut}
In the enlarged range $J(c)=J_{S_c}$. If for each field at
most three distinct positive values of $b_i$ occur, then for
every $c$ the subgroup $S_c$ is saturated in $\Lambda$. In
particular this holds whenever $p_i\le4$ for all $i$.
Under this restriction the following conditions are equivalent.
\begin{enumerate}
 \item the fiber of Proposition~\ref{mot20:fiber} for
 $I\subseteq J(c)$ is nonempty,
 \item that fiber is a singleton,
 \item $S_c$ has rank $t-s$,
 \item $J(c)=I$.
\end{enumerate}
Thus at full rank the least uniform lifting rank is one.
At such a cutoff, algebraicity of the classes through
codimension $c$ on $A$ implies the cycle assertion on all
powers of $A$. It suffices to exhibit one nonzero algebraic
vector for each character in a generating subset of
$\mathcal U_c$ for $S_c$.
\end{thm}
\begin{proof}
Every character on $R$ is some $\eta_u$ because $L/I$ is a
torus. In a homogeneous word let $r_i^+,r_i^-$ count the
two orientations of $i$. Evaluating on the scalar matrices of
$\mathrm{GL}(W_i)$ at $\nu=1$ gives
$r_i^+-r_i^-=n_i u_i$. Each count is at most $n_i a_i$ and
the total degree is at least $2e(u)$. Conversely every $u$ in
$\mathcal U_c$ occurs on the separate copies as $D(u)$, already
in codimension $e(u)$. This identifies the pointwise stabilizer.

Here is an integral argument for saturation. It works for
arbitrary positive integral costs $n_i$ and capacities $a_i$.
The constraints separate by field since restriction of a
feasible vector to one field is still feasible. At a zero weight
the individual coordinate vector is available whenever the
coordinate occurs. Discard zero weights and work over one field.

Call an index active if some feasible vector has nonzero
coordinate there. Inactive indices can be dropped since they
remain zero in the rational span. For each distinct active
weight choose an active index $j$ of least cost. Write $f_i$
for the coordinate vectors. For another active index $i$ of the
same weight, choose a feasible $u$ with $u_i>0$, changing sign
if necessary. If $u_j<a_j$, the vector $u-f_i+f_j$ is feasible
since the cost does not increase. If $u_j=a_j$, then $f_i-f_j$
itself is feasible since $a_j\ge1$ and $u_i>0$. Either way
$f_i-f_j\in S_c$.

Project by summing the coordinates of each active weight.
The kernel is now contained in $S_c$. The projected feasible
vectors are precisely the integer points of a centrally symmetric
convex body inside the real relation space. Indeed impose the
same constraints on real coordinates and project. Given integral
projected sums, one can minimize the cost separately at each
weight by using a single sign and filling the cheapest copies
first. Cancelling opposite signs only saves cost, and exchanging
a more expensive slot for an available cheaper slot cannot
increase it. As the capacities and sums are integral this yields
an integral lift within the budget.

There are at most three distinct active weights, so the relation
space has dimension at most two. Choose a real basis of the span
of the projected feasible vectors from among those vectors.
For any integral point in this span, subtract the basis vectors
with coefficients rounded to the nearest integers. The remainder
is integral and the sum of the absolute values of its new
coefficients is at most one. By symmetry and convexity it belongs
to the projected body. Hence the projected feasible vectors
generate every integral point in their span. The kernel
calculation lifts saturation to the original coordinates.

Theorem~\ref{ht21:index} now gives all the equivalences. At
full rank the indicated algebraic vectors force the group of
algebraic cycles into $J_{S_c}=I$. The reverse inclusion always
holds, so Theorem~\ref{t:cyclesfive} gives the assertion on all
powers.
\end{proof}

Thus the finite indices of Theorem~\ref{ht21:index} can occur
for selected powers of tests even when every complete list of
classes through a given codimension gives a connected stabilizer.
One must distinguish a complete list of invariant classes from
a list of available algebraic cycles.

\subsection{Minimal generators and additional Weil inputs}

For a fixed product the same determinant calculation gives the
whole space of generators modulo products. Call $u\in\Lambda$,
$u\ne0$, minimal if it cannot be written as $u=v+w$ for nonzero
$v,w\in\Lambda$ with $|u_i|=|v_i|+|w_i|$ at every index.
Write $\mathcal M$ for all minimal $u$ with $|u_i|\le a_i$.
Both signs are counted. For $0\le m\le a$ put
\[
 F(n,a,m)=\prod_{r=1}^m\prod_{s=m+1}^a
                 \frac{n+s-r}{s-r}.
\]
Empty products have value one.

\begin{thm}[The dimensions of the minimal generators]\label{ht22:gen}
In the enlarged range put $R_+=\bigoplus_{d>0}R_d$.
Then
\[
 \sum_{d>0}\dim_P(R_+/R_+^2)_d\,T^d
 =T\sum_i a_i^2+
 \sum_{u\in\mathcal M} T^{e(u)}
                 \prod_i F(n_i,a_i,|u_i|).
\]
If $p_i\le4$ for all $i$, the sharp uniform bound for
generation of either ring by cup products is fourteen in
codimension. These statements concern invariant classes and use
no algebraicity theorem for Weil classes.
\end{thm}
\begin{proof}
The invariant expansion of Theorem~\ref{ht21:ring} works with
all these signatures. The trivial character of $L$ gives the
divisor algebra, with one pairing per ordered pair of copies at
each $i$. They are independent by the decomposition by oriented
slots, so their dimension in codimension one is $\sum_i a_i^2$.
No nontrivial determinant character occurs in that codimension.
The only possibility with two elliptic slots would require
distinct elliptic isogeny classes with the same CM field, which
are isogenous over $\C$.

In character $\eta_u$ with $u\ne0$, a monomial of codimension
above $e(u)$ has an opposite pairing after expanding any pair
of opposite determinants at the same index. It is therefore
decomposable. At $e(u)$ the word has just one orientation at
each occupied index. If $u$ splits as in the definition, every
spanning monomial splits into the corresponding two products of
determinants. Conversely a product in this degree forces equality
in the triangle inequality for $e$ on the two character vectors,
since each factor requires at least its own minimum degree.
A positive-degree factor of trivial character would give strict
inequality. Hence for a minimal $u$ the entire component at
$e(u)$ survives.

At a single index put $n=n_i$, $a=a_i$ and $m=|u_i|$.
For either orientation let $W$ be the chosen eigenspace.
The multiplicity of $(\det W)^m$ in
$\bigwedge^{nm}(W\otimes P^a)$ is the dimension of the
Schur module on $P^a$ of rectangular shape $(n^m)$.
Indeed in Schur--Weyl duality on the two tensor powers the
sign representation for simultaneous permutations pairs
transposed partitions, and the determinant power has shape
$(m^n)$. The Weyl dimension formula for highest weight
$(n,\ldots,n,0,\ldots,0)$ with $m$ entries $n$ gives exactly
$F(n,a,m)$. Multiplying over the indices proves the formula.
The calculation commutes with descent since images of
multiplication maps commute with scalar extension.

When $p_i\le4$, the allowed positive weights are $1,2,3$
with maximum dimensions $7,6,5$, respectively. A zero contributes
at most six slots. Besides opposite pairs, the minimal equalities
of multisets of positive weights, up to interchanging sides,
are
\[
 1+1=2,\qquad 1+2=3,\qquad 1+1+1=3,\qquad
 2+2=1+3,\qquad 2+2+2=3+3.
\]
Indeed after removing common entries the sides have disjoint
supports. For singleton supports on both sides use the least
common multiple. If one side uses two weights, the other
cannot consist of ones by minimality. Against threes, a one
and a two already give a three. Against twos, two ones would
already suffice, so there is a single occurrence of one and it pairs with
one three. These arguments exhaust the possibilities.
The largest codimensions of the displayed types are respectively
$10,9,13,12,14$. Opposite pairs give at most seven.
For sharpness take $B^3\times C^2$ with the same field,
signatures $(4,2),(4,1)$ and exactly that endomorphism field.
The existence argument of Theorem~\ref{ht21:ring} works
unchanged. The vector $(3,-2)$ is minimal and the two signs
give two generators in codimension fourteen.
\end{proof}

As an example take three simple factors over one field of
signatures $(4,3),(4,2),(4,1)$ with multiplicities $3,3,2$.
The vectors $(1,1,-1)$ and $(2,-1,0)$ occur in codimensions
nine and ten. The list above shows that ten is the first
cutoff giving a singleton. Yet $(0,3,-2)$ still gives generators
in codimension fourteen. On adjoining three copies of a CM
elliptic curve for this field, the three individual completions
occur in codimension four and give an integral basis. Four is
then the first cutoff giving a singleton, while the same
generators in codimension fourteen survive.

\begin{cor}[Extension using specified Weil planes]\label{ht22:extend}
Suppose $p_i\le4$ in the enlarged range. In addition to the
factors in Theorem~\ref{ht21:CV}, allow
\begin{enumerate}
 \item signatures $(4,1),(4,2),(4,3)$ over
 $K=\Q(\sqrt{-3})$ and signature $(3,3)$ over this field
 with arbitrary discriminant, using Severn's
 \cite[Theorems~A and~B]{ht22:eisen},
 \item signature $(3,3)$ over $\Q(i)$ of discriminant
 $[-3]$, using Severn's \cite[Theorem~A]{ht22:gauss}.
\end{enumerate}
With the indicated external inputs, all Hodge and potential
Tate classes on all powers of the resulting products are
algebraic. The bound fourteen is sharp already for the first
extension.
\end{cor}
\begin{proof}
For $p_i=4$ append $b_i>0$ elliptic factors as in
Lemma~\ref{ht21:cycles}. The product has signature $(4,4)$.
For a positive determinant representative $c$ multiply the form
on one elliptic summand by $1/c$. Clearing denominators changes
the determinant by a norm, so the resulting discriminant is
split. Theorem~A of \cite{ht22:eisen} supplies the Weil plane
even on this product. For the new balanced sixfolds use exactly
the other indicated inputs. The projection and contraction
argument now gives every $D(u)$. Since their characters cut
out $I$, the proof of Corollary~\ref{ht21:full} applies. For
sharpness choose the two factors of
Theorem~\ref{ht22:gen} over $\Q(\sqrt{-3})$ in the sense of
their endomorphism fields.
\end{proof}

Two Jacobians over the rationals illustrate the dependence on the dimension of each factor.

\begin{ex}[A fourfold and a sixfold over $\Q$]\label{ht22:curves}
Let $X_m$ be the Jacobian of the smooth projective curve
$y^3=x^m-x-1$ for $m=5,7$. Zarhin
\cite[Theorem~1.1 and Examples~1.3(1)]{ht21:zarhin}
gives simplicity and geometric endomorphism ring
$\Z[\zeta_3]$ in both cases. Their dimensions are four and six,
so there are no cross homomorphisms. For $m=7$ the regular
differentials are spanned by $x^j\,dx/y$ for $0\le j\le1$
and $x^j\,dx/y^2$ for $0\le j\le3$. At infinity their orders
are $3-3j$ and $10-3j$, respectively, and the branch-point
check is the same as for $m=5$. This gives signatures $(3,1)$
and $(4,2)$, hence the same weight two.

On $X_5^a\times X_7^b$, with $a,b\ge1$, the first cutoff
giving a singleton is five. The only minimal generators beyond
divisors are in codimension five, with dimension
\[
            2\binom{a+3}{4}\binom{b+5}{6}.
\]
Indeed the two minimal vectors are $\pm(1,-1)$.
Theorems~\ref{ht22:cut} and~\ref{ht22:gen} give both assertions
without a Weil input. With \cite[Theorems~A and~B]{ht22:eisen},
all these classes are algebraic in both realizations. One can
complete each factor with two elliptic curves, taking the split
discriminant for the eightfold. Integrating the two complementary
orientations over the common elliptic square produces the two
lines on $X_5\times X_7$. This use of the eightfold theorem
is confined to $\Q(\sqrt{-3})$.
\end{ex}

Corollary~\ref{ht22:extend} depends on the cited preprint results of
Severn. Neither the group calculation nor the saturation test
supplies the missing Weil plane on an arbitrary split eightfold.

\section{One test for all restrictions and the role of arity}\label{co21:sec}
We now classify the auxiliary states in Theorem~\ref{CU} without
a unit requirement. The two-site calculation is governed by
induction of modules. A third site replaces the multiplicity data
by a finite set with an action. This difference persists for
arbitrarily large indices.

Keep the hypotheses of Section~\ref{lift20:sec}, including the
algebraically closed ground field $K$ of characteristic zero.
An auxiliary state $C\ne0$ at $k$ sites is \emph{uniform for $I$}
if, for any $J$-states $T,U$ at those sites,
\[
     T\ord_I U\quad\Longrightarrow\quad
     T\bp C\ord_J U\bp C .
\]
Here the subscript specifies the group for the local maps. Infinite
index is excluded by Corollary~\ref{lift20:cuts} and
Theorem~\ref{lift20:index}. Put $n=[J:I]<\infty$ and
$G=J/J^\circ$, $H=I/J^\circ$. We have $J^\circ\subseteq I$
since a connected group acts trivially on the finite coset set.

\subsection{Direct summands and fixed points}
At each site the minimal support of a tensor is the span of all
contractions on the other sites. A tensor on these spaces is called
concise. For invariant tensors the supports are submodules.
Complete reducibility gives equivariant projections onto them, so
passing to these supports preserves mutual restriction. We use
ordinary direct sums, with the local spaces split at every site.
The summands below are taken over $K$ before imposing equivariance.

\begin{lem}[The set of summands]\label{co21:cent}
Let $k\ge3$. Every nonzero concise tensor $C$ has a canonical
decomposition into indecomposable direct summands up to reordering.
Write $\Omega(C)$ for the finite set indexing them. For a $J$-state
the action on this set factors through $G$. Equivariant local
isomorphisms preserve the set with its action and
\[
          \Omega(C\bp D)\simeq\Omega(C)\times\Omega(D)
\]
for any two such states, with the diagonal action.
\end{lem}
\begin{proof}
We recall the center argument of multilinear form theory
\cite{co21:HLYZ} in a form keeping track of the group action.
Write $A_i^{(i)}$ for the operator acting by $A_i$ on site $i$ and
by the identity elsewhere. The centroid $Z(C)$ consists of tuples
$(A_i)_i$ of endomorphisms with all $A_i^{(i)}C$ equal. At each
site the map to outputs $A_i\mapsto A_i^{(i)}C$ is injective by
conciseness. For two tuples $A,B$ and distinct $i,j,l$,
\[
 (A_i B_i)^{(i)} C=A_i^{(i)} B_j^{(j)} C
 = B_j^{(j)} A_l^{(l)} C=(A_l B_l)^{(l)} C .
\]
In the penultimate expression commute the two different sites,
move $B_j$ to site $i$ on $C$, commute back and move $A_l$ to
site $i$. This gives $(B_i A_i)^{(i)} C$. Thus componentwise
composition gives a commutative unital algebra.

A family of orthogonal idempotents summing to one splits every
local space into images. The tensor has no cross terms, since
a projector at one site can be moved to any other site and
distinct projectors multiply to zero. Conversely every direct
decomposition gives these projectors. The primitive idempotents
of a finite-dimensional commutative algebra are unique as a set,
by its decomposition into local factors. They give the asserted
indecomposable summands. Conjugation by local isomorphisms
transports the idempotents, and $J^\circ$ fixes this finite set.

Let $L_i(C)$ be the space of all outputs at site $i$. The centroid
identifies with $\bigcap_i L_i(C)$. The supports of the product
are the tensor products of the supports by taking contractions,
and after regrouping factors,
$L_i(C\bp D)=L_i(C)\otimes L_i(D)$. The intersection of the latter
spaces is $(\bigcap_i L_i(C))\otimes(\bigcap_i L_i(D))$. Indeed,
impose first the restrictions on the first factor alone and then
those on the second, using bases of the unrestricted factor.
Thus tensoring local operators gives an algebra isomorphism
$Z(C)\otimes Z(D)\simeq Z(C\bp D)$. A tensor product of two
finite local $K$-algebras with residue field $K$ is local, since
the sum of their extended maximal ideals is nilpotent with quotient
$K$. Hence the primitive idempotents are precisely the products
of primitive idempotents. All the identifications commute with
the group action.
\end{proof}

We next select the test independently of the auxiliary tensor.
For a finite $G$-set $X$ put
$D_k(X)=\sum_{x\in X} e_x^{\otimes k}$ on permutation modules.
Write $L\lesssim H$ when $L$ is contained in a conjugate of $H$.

\begin{lem}[A pair of test sets]\label{co21:mark}
There are nonempty finite $G$-sets $X,Y$ which are isomorphic
upon restriction to $H$ and which satisfy, for every $L\le G$,
\[
             |X^L|=|Y^L|\quad\Longleftrightarrow\quad L\lesssim H.
\]
\end{lem}
\begin{proof}
Use the classical table of marks \cite{co21:MP}. On representatives
of conjugacy classes of subgroups the matrix with entries
$|(G/M)^L|$ is triangular in order of subgroup size, since a
nonzero entry requires $L\lesssim M$. Its diagonal entries are
$|N_G(L)/L|$. It is invertible over $\Q$. Prescribe zero on
$L\lesssim H$ and one on all remaining classes, solve for the
rational combination of transitive sets and clear denominators.
Take positive and negative parts as $X,Y$ and add one fixed point
to both. The marks agree on every subgroup of $H$, hence the
restricted sets are isomorphic by the same triangular argument
for $H$. This is a calculation over the integers, independent of
the tensor coefficient field.

One can also avoid computing the table. In the Burnside ring put
$P=G/H$ and expand $\prod_{j=1}^n(P-j\,[\mathrm{pt}])$. Its mark
at $L$ vanishes precisely when $P^L$ is nonempty, since taking
fixed points respects sums and products. Taking the positive
and negative monomials separately gives two nonempty sets of
equal size $(2n)!/(2\,n!)$, since the sum of their sizes is
$\prod_{j=1}^n(n+j)$. Thus a formula depending only on the coset
action works at every arity at least three.
\end{proof}

Passing from a chosen frame to its stabilizer removes the choice of coordinates from the classification.

\begin{thm}[Classification by stabilizers]\label{co21:class}
For $k\ge3$, take $X,Y$ as in Lemma~\ref{co21:mark}. For any
nonzero $J$-state $C$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $C$ is uniform for $I$.
\item $D_k(X)\bp C\ord_J D_k(Y)\bp C$.
\item On minimal supports there is a $G$-map
$\Omega(C)\to G/H$.
\end{enumerate}
If $I$ is normal one may take $X=J/I$ with the regular action and
$Y$ a trivial set of cardinality $n$.
\end{thm}
\begin{proof}
The restricted permutation diagonals are isomorphic by $I$-maps,
giving (i) to (ii). For (ii) we may work on minimal supports.
Both tensors are concise there and have equal local dimensions
since $|X|=|Y|$. Every local map in the restriction must be
surjective onto the corresponding support, hence is invertible.
By Lemma~\ref{co21:cent} it induces an isomorphism
$X\times\Omega(C)\simeq Y\times\Omega(C)$ of $G$-sets, as the
diagonal has the indicated one-dimensional summands. For the
stabilizer $L$ of any point of $\Omega(C)$ we have
\[
      (|X^L|-|Y^L|)\,|\Omega(C)^L|=0,\qquad |\Omega(C)^L|>0.
\]
Thus $L\lesssim H$. On every orbit choose an $L$-fixed point
of $G/H$ as image of the chosen representative and extend by the
action. This proves (iii). For normal $I$ the two sets in the
statement already have the required marks.

For the converse identify $G/H$ with $J/I$. Suppose $u_i$ are
$I$-maps realizing $T\ord_I U$. On the auxiliary summand indexed
by $\omega$ with image $gI$, use the local operator
\[
     \bigl(\rho_{T,i}(g)u_i\rho_{U,i}(g)^{-1}\bigr)
                  \otimes\operatorname{id}_{C_{i,\omega}},
\]
where the $\rho$ denote the actions on the indicated local spaces
and $C_{i,\omega}$ is the local space of the summand.
This is independent of the representative $g$. Equivariance of
the label map means that the block operators together intertwine
$J$. On each block the translated operators take $U$ to $T$ by
invariance. The tensor in that block returns unchanged, so adding
the blocks gives (i).
\end{proof}

\subsection{Sharp ranks and simultaneous restrictions}
A rank across a cut is the rank of the linear map obtained by
grouping the sites on each side and dualizing the source. We use
only cuts with both sides nonempty. Unlike the grouped two-site
test, the following result keeps every local operator separate.

\begin{cor}[Cut ranks and all minimizers]\label{co21:cuts}
For $k\ge3$ every cut rank of a uniform state is a positive
multiple of $n$. The least rank $n$ is attained at every cut by
$D_k(J/I)$. A uniform state attains all these minima if and only
if, on minimal supports, it is obtained from $k$ one-dimensional
$I$-modules whose characters have product one, by inducing the
local spaces to $J$ and summing the translates of a nonzero
product tensor over $J/I$.
\end{cor}
\begin{proof}
The rank is additive on direct sums at every nontrivial cut.
On one $G$-orbit the summand ranks are equal and the size of
the orbit is divisible by $n$ by Theorem~\ref{co21:class}.
This proves divisibility. If all single-site cuts have rank $n$,
there are exactly $n$ summands forming one orbit and each local
space of each summand is a line. The label map to $J/I$ is
bijective, so the lines above $I$ have stabilizer $I$ as a block.
Their product character fixes the nonzero summand tensor and is
therefore trivial. Taking translates gives the asserted induced
spaces and state. Conversely these translated product tensors
form $n$ direct summands, each of rank one on every cut, with
the required label map.
\end{proof}

The same classification handles several different subgroups
and distinguishes repeated copies from genuinely different
auxiliaries.

\begin{cor}[Intersections and powers]\label{co21:many}
Let $I_1,\ldots,I_t$ be finite-index closed subgroups of $J$ and
$k\ge3$. The minimum rank on any fixed cut of one state uniform
for each subgroup separately is
\[
       \min_{g_1,\ldots,g_t\in J}
       \left[J:\bigcap_{i=1}^t g_i I_i g_i^{-1}\right].
\]
One state attains all cut minima simultaneously. For a single
subgroup, $C$ is uniform if and only if $\pow Cb$ is uniform for
some integer $b\ge1$.
\end{cor}
\begin{proof}
The simultaneous condition is existence of a $J$-map from the
summands to $\prod_i J/I_i$. The image of any orbit has size at
least the displayed minimum by the stabilizer formula. The
permutation diagonal on a smallest target orbit works. For
powers use $\Omega(\pow Cb)=\Omega(C)^b$ and the equivariant
diagonal and projection maps between these sets.
\end{proof}

For example, for the Klein four group, two distinct subgroups of
order two give two coset diagonals. Neither is uniform for the
trivial subgroup, but their product is, since the two stabilizers
intersect trivially. No power of just one diagonal can achieve
this. More generally uniformity for $I_1$ implies uniformity for
$I_2$ for all auxiliary states exactly when $I_1$ is contained
in a conjugate of $I_2$. Compose label maps in one direction and
test the diagonal on $J/I_1$ in the other.

\begin{cor}[Components in a realization]\label{co21:real}
For either cycle comparison in Corollary~\ref{lift20:cycles}
and $k\ge3$, the minimum on any fixed nontrivial cut, without
requiring the unit, is infinite if three-site density fails and
otherwise equals $|\pi_0(G_P)|$. In the dense case the test uses
only the regular diagonal of $\pi_0(G_P)$ and the trivial diagonal
of the same size. The all-powers assertion is equivalent to
minimum one.
\end{cor}
\begin{proof}
Failure of density gives infinite index by
Theorem~\ref{lift20:index}, so Corollary~\ref{lift20:cuts}
applies. Under density the connected realization group is the
identity component of $G_P$. Use Theorem~\ref{co21:class} for
this normal subgroup, Corollary~\ref{co21:cuts} for its index,
and Theorem~\ref{t:cyclesfive} for equality of groups.
\end{proof}

In particular the component count here requires no singleton
assumption. Finding the group defined by the cycles can still
require geometric information.

\subsection{Descent of the test for finite groups}
The proof with permutation sets is valid in modular characteristic
when the auxiliary is already on its minimal supports. Descent
requires keeping the action on geometric summands as well as the
action of the finite group.

\begin{prop}[Finite groups over arbitrary fields]\label{co21:descent}
Let $J$ be a finite group, $I$ a subgroup, $F$ any field and
$C$ a nonzero concise $J$-state at $k\ge3$ sites over $F$. Write
$\Gamma_F$ for the absolute Galois group. Uniformity over $F$
is equivalent to the single restriction in
Theorem~\ref{co21:class} for $G=J,H=I$, and to the existence
of a $J\times\Gamma_F$-map
\[
     \Omega(C_{\overline F})\longrightarrow J/I
\]
with trivial Galois action on the target. The cut rank divisibility
holds over $F$.
\end{prop}
\begin{proof}
The centroid proof over $\overline F$ uses no division by group
orders. Its idempotents are defined over a separable closure.
Indeed the center is the solution of linear equations defined over
$F$, so it commutes with scalar extension. Over the separable
closure each of its local factors has a finite purely inseparable
residue field. After extension to $\overline F$ this residue field
tensors to a local algebra, since its generators have a unique
root for their respective purely inseparable equations and the
differences from these roots are nilpotent. The original nilpotent
radical creates no additional idempotents.

An isomorphism from the single restriction is defined over $F$,
so its bijection of geometric summands commutes with both actions.
Factor the latter actions through $J\times\Gamma'$ with $\Gamma'$
a finite Galois quotient. For the stabilizer of a geometric
summand in this product, the fixed points on $X,Y$ are precisely
the fixed points of its projection to $J$. The mark argument
shows that projection is contained in a conjugate of $I$, giving
the required equivariant map. Conversely the translated local
operators of Theorem~\ref{co21:class} are constant on blocks with
the same label. The sum of the projectors of each label lies over
the separable closure and is Galois invariant, hence defined over
$F$. These operators give the required maps on all of the local
auxiliary spaces by conciseness. Ranks are unchanged by extension
to $\overline F$, where the orbit divisibility argument applies.
\end{proof}

\subsection{The two-site induction cone}
Return to the algebraically closed field $K$ of characteristic zero
and the algebraic groups of Section~\ref{lift20:sec}. At two
sites denote the image module by $M$, so that the auxiliary state
is equivalent to its coevaluation. We say that $M$ is uniform
when this coevaluation is uniform. A direct multiple $bM$ means
the direct sum of $b$ copies. For finite index the induced module
$\operatorname{Ind}_I^J W$ is the sum of the translates of $W$
indexed by the left cosets, with the action defined by changing
coset representatives using the action of $I$. It is algebraic
since the cosets are open and closed. Write $[U:S]$ for the
multiplicity of a simple module $S$ in $U$.

\begin{thm}[Induction up to direct multiples]\label{co21:cone}
A nonzero $J$-module $M$ is uniform if and only if
\[
         bM\simeq\operatorname{Ind}_I^J W
\]
for some positive integer $b$ and some $I$-module $W$.
For any proposed $M$ the condition is a finite rational linear
feasibility problem.
\end{thm}
\begin{proof}
For sufficiency suppose $U|_I$ contains $T|_I$. Induce after
tensoring with $W$. The tensor identity
\[
 \operatorname{Ind}_I^J(U|_I\otimes W)
       \simeq U\otimes\operatorname{Ind}_I^J W
\]
follows by acting on $U$ with the chosen representative in each
coset. Thus $b(U\otimes M)$ contains $b(T\otimes M)$ and cancelling
the positive integer in each simple multiplicity suffices.

For necessity take the finite-index normal subgroup
$N=\bigcap_{g\in J}gIg^{-1}$, a finite intersection. Let
$\mathcal E$ be the finite union of $J$-orbits of simple
$N$-types occurring in $M^\vee|_N$. There are only finitely many
simple $J$-types above $\mathcal E$, since any such type occurs
in induction from one of these $N$-types. Indeed reciprocal
multiplicities follow by evaluating an equivariant map out of
an induced module on its identity summand and extending by
translation. The same finiteness holds for $I$. A simple for
either group restricts to $N$ with its types in a single orbit,
since the sum of isotypic subspaces in an orbit is stable.

Form the matrix $R_{W,S}=[S|_I:W]$ on these finite lists, using
$I$-types for rows and $J$-types for columns. Let $m$ be the column
of multiplicities of $M^\vee$. For every integral vector $x$ with
$Rx\ge0$, write $x$ as the difference of the multiplicity vectors
of $U$ and $T$. Uniformity implies that $U\otimes M$ contains
$T\otimes M$. Taking the difference of unit multiplicities gives
$m^{\mathsf t}x\ge0$. Thus $m$ lies in the rational cone of the
rows of $R$ by the linear theorem of alternatives. Explicitly,
a separating vector could be scaled to satisfy
$Rx\ge0$, $m^{\mathsf t}x\le-1$, and any feasible system of
rational weak linear inequalities has a rational solution by
elimination, contradicting the integral test after clearing
denominators. The same rationality applies to the nonnegative
coefficients expressing $m$. Each row is the full multiplicity
vector of $\operatorname{Ind}_I^J W$ by reciprocity and the orbit
condition. Clearing denominators and dualizing proves the claim,
as induction here commutes with duality by the finite coset model.
\end{proof}

This characterization quantifies over all restrictions in the
definition of uniformity. Only the unit multiplicity was needed
to force every one of the multiplicity inequalities.

\subsection{The minimum for normal subgroups}
Suppose $I$ is normal. For each $J$-orbit of simple $I$-modules
choose one representative $W$. Write $E_W$ for its stabilizer in
$J$ and
\[
       d_{S,W}=[S|_I:W],\qquad
       g_W=\gcd_{S:\ d_{S,W}>0} d_{S,W},
\]
with $S$ simple over $J$. The list for a given $W$ is finite by
reciprocity. These are the usual orbit multiplicities in
Clifford theory, cf.~\cite{co21:AHR} for disconnected reductive
groups. We use only their elementary sum of squares.

\begin{thm}[The unrestricted two-site minimum]\label{co21:gcd}
For normal $I$ the uniform modules, together with zero, form the
free additive monoid generated by
\[
          M_W=\bigoplus_{S:\ d_{S,W}>0}
                     S^{\oplus d_{S,W}/g_W}.
\]
Equivalently a nonzero module is uniform exactly when its
character vanishes on $J\setminus I$. With $d$ the largest
positive integer whose square divides $n$, the minimum is
\[
        \min_W\frac{n\dim W}{g_W},
        \qquad \text{and every uniform rank is divisible by }n/d.
\]
For two independent normal inclusions the minima multiply under
direct product of the inclusions.
\end{thm}
\begin{proof}
Each simple $S$ lies above one orbit, and the rows of $R$ for
one orbit are equal since translation identifies the corresponding
induced modules. Distinct orbits have disjoint column supports.
The integral points on a single rational ray generated by a row
are exactly the nonnegative integer multiples of that row divided
by its gcd, by B\'ezout. Theorem~\ref{co21:cone} gives the monoid
and the minimum since $g_W M_W\simeq\operatorname{Ind}_I^J W$.
Induction from a normal subgroup has trace zero off the subgroup
by the coset permutation. Conversely if the character of $M$
vanishes there, the tensor identity shows that
$\operatorname{Ind}_I^J(M|_I)$ has the same trace as $nM$,
by looking at the regular character of $J/I$. Equal characters
give isomorphic semisimple modules. Indeed the span of the group
on the sum of two such modules is a finite-dimensional semisimple
algebra by faithfulness and semisimplicity, and the traces of its
central primitive idempotents recover multiplicities in
characteristic zero.

Restricting $\operatorname{Ind}_I^J W$ back to $I$ gives the sum
of the conjugates of $W$ over $J/I$. Comparing the multiplicity
of $W$ gives
\[
         \sum_S d_{S,W}^2=[E_W:I].
\]
Consequently $g_W^2\mid [E_W:I]\mid n$ and $g_W\mid d$, giving
the claimed divisibility. For a product of groups, simple modules
are external tensor products. This follows by using an isotypic
space for the first group and its multiplicity space for the
second. The restriction multiplicities are pairwise products,
so their gcd is the product of the two gcds by B\'ezout. The
minimum formula now factors.
\end{proof}

The square bound from Theorem~\ref{lift20:index} has a particularly
rigid equality case even when normality was not assumed. The
character condition in the next statement is the fully ramified
case familiar in finite group theory \cite{co21:Lad}.

\begin{cor}[Equality in the square bound]\label{co21:square}
For any inclusion of finite index $n$, a uniform two-site state
of rank $D$ with $D^2=n$ exists exactly when $I$ is normal and
there is a $J$-invariant linear character $\lambda$ of $I$ with
$\operatorname{Ind}_I^J\lambda\simeq D M$ for a simple
$J$-module $M$ of dimension $D$.
\end{cor}
\begin{proof}
Take the image module $M$ of such a state. Its endomorphism
module is uniform and contains the unit. By equality in
Theorem~\ref{lift20:index} this module is the permutation module
on $J/I$. Thus $\dim\operatorname{End}_J M=1$ and $M$ is simple.
Theorem~\ref{co21:cone} gives a simple $I$-module $W$ whose
induction is a positive direct multiple $mM$. Dimension and
reciprocity give
\[
      m=D\dim W,\qquad m\dim W\le D.
\]
Hence $W$ is a line and $M|_I$ is $D$ copies of its character.
The subgroup acts by scalars, so fixes the entire endomorphism
module. It therefore fixes every coset of $J/I$, proving normality.
The scalar character is invariant under conjugation. The reverse
implication follows from Theorem~\ref{co21:cone}.
\end{proof}

Here is a family attaining every possible saving of the form
$e$ with $e^2\mid n$. It also exhibits the sharp change of cost
on passing from two to three sites.

\begin{ex}[Arbitrary square divisors]\label{co21:heis}
For every $n\ge1$ and $e\ge1$ with $e^2\mid n$ there is a normal
inclusion of finite groups of index $n$ whose minimum two-site
rank is $n/e$, whereas the minimum at every cut in arity at least
three is $n$.
\end{ex}
\begin{proof}
Set $A=\Z/e\Z$. On $A^3$ use the group law
\[
   (a,b,c)(a',b',c')=(a+a',b+b',c+c'+ab')
\]
and the central subgroup $I_0$ given by the last coordinate.
For a primitive $e$-th root $\zeta$ the operators on $K^A$
\[
     (U_{a,b,c}f)(x)=\zeta^{c+bx}f(x+a)
\]
give a representation by direct composition. The diagonal operators
separate the coordinate lines and the translations permute them
transitively, giving simplicity. On $I_0$ this is $e$ copies of the
character $c\mapsto\zeta^c$, and reciprocity and dimension give
the induction in Corollary~\ref{co21:square}. Thus the minimum
is $e$. Take the product of this inclusion with the trivial
subgroup in a cyclic group of order $n/e^2$. Its two-site minimum
is $n/e^2$ by Corollary~\ref{lift20:inner}. Multiplicativity gives
$n/e$, and Corollary~\ref{co21:cuts} gives the higher-arity costs.
\end{proof}

Taking $e=d$ attains the lower bound of Theorem~\ref{co21:gcd}.
Together with Theorems~\ref{co21:class} and~\ref{co21:cone} and
Corollary~\ref{co21:cuts}, this proves Theorem~\ref{co21:main}.

\section{An optimal simultaneous certificate for the cubic covers}\label{fam21:sec}

We now give explicit products in Corollary~\ref{ht21:mixed}.
The question is how many pairwise separated factors can be certified
with the same finite budget of auxiliary primes. It matters here that
the criterion is the two local tests of Corollary~\ref{c:globalix}
and the distinguishing test of Section~\ref{prod20:sec}.

\begin{prop}[Capacity of a fixed set of primes]\label{fam21:cap}
With $t\ge1$ distinct primes greater than five, the maximum length
of a list certified using only these primes is at most
\[
                   M_t=7^t-6^t-5^t+4^t .
\]
Equality holds among $X^5+aX+b$ with fixed integral $a$ if each
prime admits all seven squarefree types for that $a$.
\end{prop}
\begin{proof}
Record a word in the seven partitions of five, leaving a blank
at each nonsquarefree reduction. Any two words disagree at a
coordinate where both are filled. Arbitrary completions are
therefore distinct. Each completed word contains the letter $(5)$
and at least one of $(3,2),(2,1,1,1)$. Inclusion and exclusion
gives the bound. Conversely choose a representative $b$ at each
prime for each letter, and use the Chinese remainder theorem
for every admissible word. Distinct words force distinct residues
modulo the product. The tests give all the assertions without
any assumption about disjointness of the splitting fields.
\end{proof}

To make the construction uniform we need an effective bound on local
realizability. The following proof reduces the finite check to small
residue fields. It uses a geometric cover with fixed branch behavior.

\begin{thm}[The last exceptional prime]\label{fam21:last}
Every prime $p>1741$ and every $a\in\mathbb F_p^\times$ admit all
seven types among $X^5+aX+b$. At $p=1741$ the assertion fails
for $a=1$. The portion up to $10201$ is computational.
\end{thm}
\begin{proof}
For $p>5$ consider the map $x\mapsto -x^5-ax$.
Its four finite critical points satisfy $x^4=-a/5$.
They are simple and their images $-4ax/5$ are distinct.
The cover of degree five is separable and tame, with indices
two at the finite branch values and five at infinity.
Geometric monodromy contains a five-cycle and a transposition,
hence is $S_5$ by the connected graph argument of
Corollary~\ref{c:globalix}. Arithmetic monodromy acts faithfully
on the same roots and is therefore equal to geometric monodromy.
The smooth projective Galois closure is geometrically connected
and has genus $g$ given by Riemann--Hurwitz,
\[
             2g-2=120(-2+4/2+4/5)=96 .
\]
For any permutation $\tau$, twist this curve so that its
rational points correspond to $\operatorname{Frob}_p(y)=\tau y$
on the original curve, using arithmetic Frobenius on points.
Indeed deck transformations are defined over the ground field,
so $\tau^{-1}\operatorname{Frob}_p$ is a descent datum over the
extension of degree $\operatorname{ord}(\tau)$. The map to the
line descends as well. The Hasse--Weil bound gives at least
$p+1-98\sqrt p$ points on the twist. At most
$4\cdot60+24=264$ geometric points lie above branch values.
For $\sqrt p\ge101$ the lower bound exceeds 264 and is increasing.
An unramified rational point therefore exists. Its image gives
the cycle type of $\tau$ on the five roots, unchanged by inversion.

For $7\le p\le10201$ it suffices to run over one $a$ per coset
modulo fourth powers, by substituting $X=uY$ and dividing by $u^5$.
In the following order record the least $0\le b<p$ per type,
with $p$ for absence:
\[
 (5),\quad (3,2),\quad (2,2,1),\quad (4,1),\quad
 (3,1,1),\quad (2,1,1,1),\quad (1,1,1,1,1).
\]
The root count and the sign of Frobenius distinguish these
seven types. The sign is the quadratic character of the
discriminant $3125b^4+256a^5$ by the Vandermonde determinant,
and zero discriminants are removed. An independent method
uses $\deg\gcd(f,X^{p^j}-X)$ for $j=1,2$ on the squarefree
polynomials. The ordered pairs in that order are
$(0,0),(0,2),(1,5),(1,1),(2,2),(3,5),(5,5)$.
The $1249$ primes give $3736$ rows with $155$ incomplete rows.
The last incomplete row is $(1741,1)$ with entries
$(17,3,0,7,1,40,1741)$. Both computations give identical
tables as detailed in Section~\ref{s:code}.
\end{proof}

The next example illustrates the size of a certificate combining several local requirements.

\begin{cor}[A product of dimension 264]\label{fam21:example}
Take $a=1$ and the following local representatives, with columns
in the preceding order:
\[
\begin{array}{c|rrrrrrr}
p&1&2&3&4&5&6&7\\ \hline
73&7&4&3&5&1&9&0\\
79&8&5&0&2&4&1&6\\
83&12&4&0&7&2&8&35
\end{array}
\]
For each admissible word use its least nonnegative CRT representative
$b$ modulo $478661$. On the product of the $66$ Jacobians of
$y^3=x^5+x+b$, Hodge and potential Tate hold on all powers.
In codimension four the quotient by divisor products has dimension
$4290$. For the tree tests the singleton fiber with squares has
lifting cost $2^{65}$, reduced to one by the primitive classes.
\end{cor}
\begin{proof}
The displayed entries are verified by the two degree tests above.
Proposition~\ref{fam21:cap} gives $M_3=66$.
Apply Corollary~\ref{ht21:mixed} with all multiplicities one.
The $65$ oriented edges of any tree form a basis for the
sum-zero lattice, so the index for the squares is $2^{65}$.
This is a cost for the partial test group, not the cost for
the stabilizer of all algebraic cycles.
\end{proof}

\section{The connected monodromy field and the first fixed classes}\label{add22:sec}

For which abelian varieties does the field of definition of the
endomorphisms already give connected monodromy? This is
Question~1.1.6 of Cantoral-Farf\'an, Lombardo and Voight
\cite{add22:CLV}. Strict containment is classical, including
examples using a common CM field and twists
\cite{SZGalSeven}. For an algorithm for potentially CM Jacobians
see \cite{add22:GL}. We give an explicit criterion in a family
of products of non-CM fourfolds. Here the index left by determinant
tests can occur for the actual arithmetic group. Its recovery
from a bounded number of copies is a separate question from
algebraicity of potential classes.

Use the data of Theorem~\ref{add22:main}. Fix an arbitrary prime
$\ell$ and take $P=\overline{\Q}_\ell$. Denote by $J_F$ the full
algebraic monodromy group on degree one over a number field
$F\subset\overline\Q$, after extending coefficients to $P$.
Let $I=J_F^\circ$ and use $L,W_i,d_i,\nu$ as in
Section~\ref{ht21:sec}. All the $W_i$ correspond to the same
eigenvalue of the deck transformation, by the differential basis
in Proposition~\ref{ht21:cubic}. For $F\supseteq K$ set
\[
 \Lambda=\{u\in\Z^j:\textstyle\sum_i u_i=0\},\quad
 S_F=\{u\in\Lambda:\textstyle\prod_i\Delta_i^{u_i}\in(F^\times)^6\},
 \qquad N_F=[\Lambda:S_F].
\]
Below, a Tate class over $F$ means a class in degree $2r$ twisted
by $r$ and fixed by the full absolute Galois group of $F$.
All statements about dimensions descend to $\Q_\ell$.

\subsection{A finite character on the family}

The key calculation concerns ratios. The common arithmetic factor
in the determinant of one eigenspace need never be evaluated.
For the geometric calculation compare the Burau representation
\cite{add22:Ven}. For arithmetic determinant characters of
superelliptic Jacobians see \cite[Section~5]{add22:Garnek}.

\begin{lem}\label{add22:disc}
Write $\kappa(a)(\sigma)=\sigma(\sqrt[6]{a})/\sqrt[6]{a}$ for
$a\in K^\times$, using a fixed embedding of the sixth roots of
unity into $P$. On the absolute Galois group of $K$ one has
\[
           d_i/d_h=\kappa(\Delta_i/\Delta_h)^\epsilon,
            \qquad \epsilon\in\{1,-1\}
\]
with one choice of sign for the entire list.
\end{lem}
\begin{proof}
Work over the space $U$ of separable monic quintics over $K$.
The cubic covers form a smooth proper family. At infinity the
chart $v=1/x$, $z=yv^2$ gives $z^3=v(1+\cdots)$, smooth at
$v=0$. The relative degree-one cohomology splits under the deck
action. Compare the determinant of the chosen rank-four summand
with the character of the sixth root of the universal discriminant.

It suffices to compare on geometric monodromy. Indeed the quotient
of the two characters, after the choice of sign, then factors
through the absolute Galois group of $K$ by the fundamental group
sequence. Its specializations cancel in a ratio. By comparison
over $\C$ and density of the topological fundamental group
\cite{MilneInt8}, it suffices to check elementary exchanges of
adjacent roots. These generate the braid group of the unordered
configuration space and are conjugate.

Move two roots as $\pm\sqrt t$ in a small disk with the other
three fixed outside, taking $t$ once around zero. The discriminant
has a simple zero at $t=0$. The covering of the boundary circle
is connected since the total local exponent is two modulo three.
Thus first homology splits into the interior and exterior parts
by Mayer--Vietoris, since the common boundary bounds on each side.
Over the exterior the smooth family with boundary extends across
zero, hence has trivial monodromy. Inside, absorb the nonvanishing
factor by a holomorphic cube root. The substitutions
$x=t^{1/2}X$, $y=t^{1/3}Y$ identify the moving piece, at fixed
$|t|$, with the part of $Y^3=X^2-1$ above a large disk.
Its compactification adds a disk at infinity by total ramification,
leaving first homology unchanged. This elliptic curve has
differential $dX/Y^2$. The return automorphism changes the sign
of $X$ and multiplies $Y$ by a primitive cube root, acting on
the differential and its conjugate by primitive sixth roots.
Each deck eigenspace gets one line from this piece. Its determinant
on the whole exchange is therefore a primitive sixth root, equal
to the Kummer value or its inverse. This verifies the comparison,
including either convention for cohomological transport.
\end{proof}

\subsection{The group and the lifting problem}

We keep track of the ground field because complex conjugation
interchanges the two eigenspaces. The inner components over $K$
and the outer component over $\Q$ have different effects on the
spectral fiber.

\begin{thm}\label{add22:group}
For $F\supseteq K$ one has
\[
 J_F=\bigcap_{u\in S_F}\ker(\eta_u:L\to\mathbb G_m),
 \qquad J_F/I\simeq\operatorname{Gal}(FM/F),\qquad N_F=[FM:F].
\]
The endomorphism field over $\Q$ is $K$. Both the connected
monodromy field and the least field fixing all potential Tate
classes on all powers over $\Q$ are $M$. The two-site fiber of
Proposition~\ref{mot20:fiber} for $I\subset J_F$ is a singleton,
and the minimum uniform rank at two sites and at each cut in
every arity $k\ge3$ equals $N_F$. For $I\subset J_{\Q}$ the
fiber has size two and the corresponding minima are $2N_K$.
\end{thm}
\begin{proof}
Over $K$ all endomorphisms are defined by
Proposition~\ref{ht21:cubic}, and complex conjugation acts
nontrivially on the deck transformation. In particular
$J_F\subset L$ for $F\supseteq K$. Proposition~\ref{ht21:group}
identifies $L/I$ with the torus of ratios $d_i/d_1$ for $i>1$,
with character lattice $\Lambda$. Lemma~\ref{add22:disc} identifies
the image there with the Galois group of $FM/F$, since fixing
all the chosen roots is exactly the common kernel. A character
$u$ annihilates this image exactly when the corresponding product
of roots belongs to $F$, equivalently $u\in S_F$ since
$\mu_6\subset F$. Duality for finite subgroups of a split torus
gives the displayed assertions. The component over a conjugation
$c$ exchanges $W_i$ and $W_i'$ and inverts the ratios. Thus
$J_{\Q}/I$ is the semidirect product of $J_K/I$ by an involution
acting by inversion. The kernel of the component action on the
absolute Galois group cuts out $M$.

The same kernel is detected by classes on powers. The graph of
the deck transformation on a square detects conjugation, since
its action on degree one differs from that of its inverse.
Over $K$ the mixed lines of Corollary~\ref{ht21:mixed} detect
all ratios. Conversely the identity component fixes every
potential class by connectedness. The field here concerns classes,
without a claim that each particular cycle representative descends.

The group $J_F$ is generated by $I$ and the scalars in $J_F$
acting separately on each $W_i$ and by the prescribed dual
action on $W_i'$. Indeed these scalars realize arbitrary determinant
ratios in the component group by taking fourth roots in $P$.
This proves the fiber and rank assertions over $F$ by
Proposition~\ref{mot20:fiber} and Corollaries~\ref{lift20:inner}
and~\ref{co21:cuts}. Conjugation acts on the common determinant
$d$ of $I$ by $d\mapsto\nu^4/d$, hence is outer. This gives
the fiber size over $\Q$ and the higher-arity minima follow
from Corollary~\ref{co21:cuts}.

For the remaining two-site minimum every simple $I$-module $W$
extends to $J_K$. Extend its central character from $I\cap Z(J_K)$
to $Z(J_K)$ by character duality for diagonalizable groups, and
use $J_K=I Z(J_K)$. Inducing this extension to $J_{\Q}$ gives
$W\oplus W^c$ on restriction to $I$. Hence the multiplicity
gcd $g_W$ of Theorem~\ref{co21:gcd} is at most two and is one
if $W^c\not\simeq W$. If $\dim W=1$ and $W^c\simeq W$, then
$W$ is a power of $\nu$, since $X^*(I)$ has basis $\nu,d$.
It extends to $J_{\Q}$, giving $g_W=1$ again. Thus
$\dim W/g_W\ge1$, with equality for the unit. Apply
Theorem~\ref{co21:gcd}.
\end{proof}

In particular the two fields in the connectedness question agree
over $\Q$ precisely when all discriminant ratios are sixth powers
in $K$. The rank statement uses uniform return of the auxiliary
state in the full representation category. It does not give a
lower bound for the degree of a cycle representing a fixed class.

\subsection{Recovery on four copies and the degree of generators}

The number of copies needed to measure the cost can be smaller
than the number needed to exhibit a class outside the divisor
algebra. We compute both quantities by retaining the integral
weights of the torus $L/I$ on potential classes.

\begin{prop}\label{add22:recover}
For $F\supseteq K$, the set of weights of Tate classes over $F$
on $Y^a$, in all codimensions together, is
\[
        \mathcal U_a(F)=S_F\cap[-a,a]^j .
\]
A weight $u$ in this set first occurs in codimension
$2\sum_i|u_i|$. The zero weight is exactly the divisor algebra.
In particular
\[
 S_F=6\Lambda+\langle\mathcal U_4(F)\rangle_{\Z},
 \qquad
 N_F=\frac{6^{j-1}}{|\langle\mathcal U_4(F)\bmod 6\Lambda\rangle|}.
\]
Thus $N_F$ is maximal precisely when all Tate classes over $F$
on $Y^4$ are in the divisor algebra.
\end{prop}
\begin{proof}
Since $J_F/I$ is a subgroup of $L/I$, the fixed space is the
sum of the weight spaces for $u\in S_F$. In a summand of
the exterior algebra let $r_i,s_i$ be the numbers of slots from
$W_i,W_i'$ respectively, each at most $4a$. A scalar on $W_i$
forces $r_i-s_i=4u_i$. This proves both lower bounds. They
are attained by taking the volume of the indicated eigenspace
on $|u_i|$ distinct copies of the $i$-th factor, choosing the
primed space for negative entries. The twist cancels the
multiplier because $\sum u_i=0$. The zero weight is precisely
the $L$-invariant part, generated by contractions as in
Corollary~\ref{ht21:mixed}. These divisors are fixed over $F$.
All these fixed classes are spanned by cycle classes over $F$
by that corollary and averaging over a finite extension of
definition of cycle representatives.

The quotient $S_F/6\Lambda$ is generated by its elements of orders
two and three. View it inside the sum-zero subgroup modulo six.
For order two the entries are zero or three with an even number
of threes, so half the threes can be lifted to $-3$. For order
three take entries $0,2,-2$. If their sum is $6h>0$, at least
$3h$ entries equal two. Change $h$ of these to $-4$. For negative
sum reverse signs. In each case the resulting sum-zero lift belongs
to $S_F$ and has absolute entries at most four. This proves the
two formulas and the criterion.
\end{proof}

At maximal component order every character relation must survive the full component group.

\begin{cor}\label{add22:max}
Assume $j\ge2$ and $N_F=6^{j-1}$. On every power the Tate ring
over $F$ is generated in codimensions one and $24$. No class
outside divisor products occurs on fewer than six copies or
in smaller codimension than $24$. In that codimension on $Y^6$
the quotient by divisor products has dimension $j(j-1)$. If
$F=K$, the corresponding dimension over $\Q$ modulo the
intersection with the geometric divisor algebra is $j(j-1)/2$.
\end{cor}
\begin{proof}
Now $S_F=6\Lambda$. A smallest nonzero weight is
$6(e_i-e_h)$ for distinct coordinate vectors $e_i,e_h$.
These ordered pairs exhaust the equality cases. In codimension
$24$ on six copies the two nonempty exterior factors then have
top degree, each contributing a line. Conjugation exchanges the
two opposite weights and is an involution, giving one fixed
dimension per unordered pair over $\Q$.

For generation use the spanning tensors of
Theorem~\ref{ht21:ring}. Contract opposite determinant volumes
on the same factor by expanding their product as a determinant
of pairings. The remaining volumes on each factor all have one
sign, and their number is a multiple of six. Pair groups of
six positive volumes with groups of six negative volumes.
Each group pair gives a fixed class of codimension $24$ after
alternation, with the other slots supplying divisor products.
Full alternation factors through alternation on the blocks,
so these products span. Descent of surjectivity gives generation
over $\Q_\ell$.
\end{proof}

For the earlier product the component order can now be read from its local data.

\begin{cor}\label{add22:example}
The product of Corollary~\ref{fam21:example} has $N_K=6^{65}$.
Its dimensions in Corollary~\ref{add22:max} are $4290$ and
$2145$. The four-copy bound in Proposition~\ref{add22:recover}
is optimal even for a subproduct of three factors, allowing
variation of the field $F$.
\end{cor}
\begin{proof}
For each of the $66$ positive discriminants
$\Delta_i=3125b_i^4+256$, start with $c_i=\Delta_i$ and divide
$c_i$ repeatedly by its gcd with $6\prod_{h\ne i}\Delta_h$
until the gcd is one. For all $66$ entries the resulting
integer is neither a square nor a cube. This finite calculation
is reproduced in Section~\ref{s:code}. Thus among unramified
primes of $K$ over primes dividing only this discriminant there
is an odd valuation and one not divisible by three. Applied to
the defining condition for $S_K$ they force $6\mid u_i$.
This proves maximality also for every subproduct.

Take three factors and let $v=(2,2,-4)$. Set
$F=K((\Delta_1^2\Delta_2^2\Delta_3^{-4})^{1/6})$.
The character corresponding to $v$ has order three on the full
component group over $K$, and its kernel fixes exactly $F$.
Thus $S_F=6\Lambda+\Z v$ by finite duality. Neither $v$ nor
$-v$ modulo six admits a sum-zero representative with entries
in $[-3,3]$, since all three entries would be two or all three
would be minus two. The Tate subspaces on three copies coincide
over $K$ and $F$, although the ranks differ by a factor of three.
\end{proof}

Maximality occurs in arbitrarily large products. Choose enough
primes above $10201$ for Proposition~\ref{fam21:cap} and
Theorem~\ref{fam21:last} with quintics $X^5+X+b$. Choose one
more distinct prime $p_i>5$ per factor at which $3125b^4+256$
has a root. Infinitely many are available since for any finite
list of excluded primes, taking $b$ a positive multiple of $256$
and of all those primes makes $(3125b^4+256)/256$ an integer
greater than one and congruent to one at each excluded prime.
Every such root is simple. Impose valuation one modulo $p_i^2$
on the corresponding discriminant by choosing any lift except
the unique root lift, and take $b_h=0$ modulo $p_i$ for every
$h\ne i$. The Chinese remainder theorem preserves all original
certificates and gives $S_K=6\Lambda$ by valuations.

\begin{proof}[Proof of Theorem~\ref{add22:main}]
Combine Theorem~\ref{add22:group},
Proposition~\ref{add22:recover} and
Corollaries~\ref{add22:max} and~\ref{add22:example}.
\end{proof}

This realizes every finite abelian group of exponent dividing six
as $J_F/I$ for a suitable product and number field. Indeed such
a group embeds in $(\Z/6)^{j-1}$ for sufficiently large $j$.
Take its fixed field in $M$ for a maximal product. Thus the
single spectral point is compatible with all these component
groups even for full Galois images after Zariski closure.

\subsection{A second family}

For a fixed degree seven in place of five, the character
calculation has the same finite part. Increasing the dimension
does change the first codimension of an exceptional fixed class.

\begin{cor}\label{add22:seven}
Take pairwise geometrically nonisogenous Jacobians of
$y^3=f_i(x)$ for monic septics over $\Q$ of Galois group $S_7$.
Use their discriminants in the definitions of $M$ and $S_F$.
Theorem~\ref{add22:group} and the four-copy formula of
Proposition~\ref{add22:recover} hold unchanged. Weight $u$
first occurs in codimension $3\sum_i|u_i|$ when it occurs.
For maximal $N_F$ and $j\ge2$, Corollary~\ref{add22:max}
holds with $36$ in place of $24$. Algebraicity in this
extension uses Corollary~\ref{ht22:extend}.
\end{cor}
\begin{proof}
Zarhin's theorem \cite[Theorem~1.1]{ht21:zarhin} and the
differentials of Example~\ref{ht22:curves} give signature
$(4,2)$ and endomorphism ring $\Z[\zeta_3]$.
Proposition~\ref{ht22:range} gives the same ratio torus.
In Lemma~\ref{add22:disc} the normalization at infinity has
local parameter described by $w^3=v$ times a unit, taking
$w=x^2/y$. The other five fixed roots leave the exchange
calculation unchanged. In Theorem~\ref{add22:group} take
sixth roots for the scalar matrices and replace $\nu^4/d$
by $\nu^6/d$. The mixed determinant lines now have six
slots of each sign. They are potential classes by the
connected group calculation. The scalar equation in
Proposition~\ref{add22:recover} becomes $r_i-s_i=6u_i$,
with both counts at most $6a$. The same sum-zero lifts apply.
Grouping the volumes in sixes gives the asserted generation
and count as in Corollary~\ref{add22:max}.
\end{proof}

For existence with maximal degree choose distinct primes $p_i>7$
and impose $f_i=X^7-7X+6+p_i$ modulo $p_i^2$. Its derivative
has six simple roots in the residue algebraic closure and only
the root $1$ is common to the polynomial modulo $p_i$.
The resultant with the derivative has valuation one since the
value at $1$ is $p_i$ modulo $p_i^2$. Impose split squarefree
reduction on every other polynomial at $p_i$. At two further
primes larger than seven impose irreducibility and squarefree
type $(2,1,1,1,1,1)$, respectively, by the Chinese remainder
theorem. A seven-cycle and a transposition generate $S_7$
since the translates of any edge by a seven-cycle form a
connected graph. At $p_i$ inertia acts as a transposition
on the roots of $f_i$ by the simple discriminant and trivially
on the others. Indeed after unramified extension the five simple
roots lift and the residual quadratic has discriminant of odd
valuation. The permutation quotient argument of
Proposition~\ref{ht21:cubic} applies since $3\nmid7$ and the
two multiplicities differ. It distinguishes this transposition
from the identity projectively, excluding geometric isogenies.
Valuations at the $p_i$ give maximality as before.

The calculation of the field and the generation of fixed
classes use arithmetic monodromy and the geometric cycle input
of Section~\ref{ht21:sec}. The spectral fiber and the sharp
cost of lifting all restrictions use the tensor comparison
theorems. The latter alone do not establish algebraicity.

\section{Cyclotomic determinants and the number of copies}\label{sp23:sec}
We extend Section~\ref{add22:sec} by retaining the primitive part
of a prime power cover. A single transposition acts with several
different determinant characters. Together these can measure the
lifting index on fewer copies of the product.

Zarhin \cite[Theorem~4.17]{sp23:zar} gives the endomorphism
ring of each new part. Xue \cite[Theorem~1]{sp23:xue} gives
its Hodge group. Indeed $p\nmid n$, and the alternatives are
$n=q+1$ or $n\not\equiv1\pmod q$. In the latter case, when
$p=2$, our range also gives $n\not\equiv q-1\pmod{2q}$.
Both results apply with coefficient field of the polynomials
equal to $\Q$. The use of permutations and the kernel of the
product of the deck characters to extract a determinant goes back
to Schoen \cite[Lemma~1.1 and Remark~1.4]{SchoenVIII}. For a broader treatment of
determinant correspondences and Hodge classes at tensor Hodge-generic
points see \cite{sp23:oai}. We use a common quotient of two powers
to pair their determinant lines directly.

\subsection{The connected group and its cycles}
Use Theorem~\ref{sp23:main} and write $q=p^e$, $N=n-1$,
$C_i$ for the smooth complete curve, $B_i$ for its new part
and $j$ for the number of factors. Work over algebraically closed
coefficients of characteristic zero. Under comparison write
$W_{i,a}$ for the $\zeta_q^{-a}$-space in degree one,
$a\in(\Z/q)^\times$. Choose a set $A$ of representatives up to
sign. Opposite spaces are dual up to the multiplier $\nu$.
For $0<a<q$ the holomorphic multiplicity is
$h_a=\lfloor na/q\rfloor$. Indeed $x^b dx/y^a$ for
$0\le b<h_a$ are regular by the orders $-q,-q-1,-n$ of
$x,dx,y$ at infinity and total ramification at the roots.
The sum over all $a$ gives the genus by Riemann--Hurwitz.
Hence $\dim W_{i,a}=h_a+h_{q-a}=N$. Set $d_{i,a}=\det W_{i,a}$.

\begin{lem}[A common quotient for the determinants]\label{sp23:cycles}
For every $i,h,a$ the line of character $d_{i,a}/d_{h,a}$
given by the two opposite volumes with twist $N$ has an
algebraic generator on $B_i\times B_h$ over $\overline\Q$,
with extended coefficients.
\end{lem}
\begin{proof}
Map $C_i^N$ finitely to $\operatorname{Sym}^N\mathbb P^1=
\mathbb P^N$. First quotient by
$G=\ker((\mu_q)^N\rtimes S_N\to\mu_q)$, where the map
multiplies the deck entries. Over the open set of distinct
finite unbranched points the intermediate field is obtained
by adjoining $z=\prod_b y_b$. For the monic polynomial $P(T)$
of the divisor one has $z^q=(-1)^{nN}\prod_{f_i(t)=0}P(t)$.
In homogeneous coordinates this is a product of $n$ independent
evaluation forms divided by the $n$th power of the leading
coefficient form. Evaluation at the $n=N+1$ roots is a basis
by interpolation. The leading form uses every basis vector
with nonzero coefficient by the same formula. Rescale these
coordinates and $z$ over $\overline\Q$ to obtain
\[
                z^q=\frac{\prod_{b=1}^n X_b}
                                {(\sum_{b=1}^n X_b)^n}.
\]
Normalization identifies all intermediate quotients as one
variety $Z$ compatibly with the residual deck group.

The top cycle of $C_i^N\times_Z C_h^N$ intertwines residual
deck actions on $G$-invariants. Its composite with the transpose
is $|G|$ times the sum of graphs of $G$. Indeed this holds on
the common finite \'etale locus, and the triple fiber product
is finite over the first factor, so the intersection is proper
and any part above the complement has dimension less than $N$.
Thus the correspondence is invertible on the invariants.
In primitive character $a$, phase invariance requires the same
character in every slot. Only first cohomology contributes.
The Koszul sign for the permutations yields exactly
$\bigwedge^N W_{i,a}$. Project and use duality to obtain the
two volumes, reversing the correspondence if necessary. Transport
slots by the Poincar\'e correspondence to the Jacobian, pull back
to the new part and multiply separately. Exterior multiplication
on the alternating tensor contributes a nonzero factorial, which
is invertible here.
\end{proof}

We first isolate the calculation for the identity component. The finite quotient acts on the resulting classes.

\begin{prop}[The connected calculation]\label{sp23:conn}
In both realizations the connected group $I$ with homotheties
is the subgroup of
$L=\mathbb G_m\times\prod_{i=1}^j\prod_{a\in A}\mathrm{GL}(W_{i,a})$
given by $d_{i,a}=d_{1,a}$. On every power the rational Hodge
and potential Tate classes are algebraic.
\end{prop}
\begin{proof}
By \cite[Theorem~4.17]{sp23:zar} each $B_i$ is absolutely
simple and has geometric endomorphism algebra $K$. The product
has geometric endomorphism algebra $K^j$ by nonisogeny. All primitive spaces, including both signs, are irreducible and
mutually inequivalent for $I$ by Lemma~\ref{l:vizcentral}.
The determinant equalities follow from Lemma~\ref{sp23:cycles}.
Here $I$ means the Mumford--Tate group or the identity component
of the arithmetic monodromy group.

Cocharacters of weights zero and one exist with multiplicity of
one on every $W_{i,a}$ simultaneously equal to $h_{ba}$, for each
$b\in(\Z/q)^\times$. For Hodge take the conjugates of the Hodge
cocharacter. For arithmetic use the Hodge--Tate decomposition
over the completed algebraic closure at a place above $\ell$,
compatible with the deck maps \cite{SchB8,BrinonConradB8}.
Use the convention in which the holomorphic part has weight
one. The grading cocharacter belongs to the group after scalar
extension.
Indeed it preserves every Galois-stable subspace in tensor
constructions by functoriality and exactness, so one can apply
the stabilizer-of-a-line characterization of closed subgroups.
Its image is connected. Conjugating by global Galois over $\Q$
permutes the deck labels by all units because the curves and
the primitive projectors are rational.

On each space some cocharacter has multiplicities $1,N-1$
since $h_1=1$. An irreducible connected group acting on
$U\oplus V$ with this grading, $\dim U=1$, has Lie algebra
containing $\mathfrak{sl}(U\oplus V)$. Indeed if $D$ is the
off-diagonal graded piece in $\operatorname{Hom}(U,V)$, then
$U\oplus D U$ is stable under all three graded pieces.
Thus $DU=V$, so $D=\operatorname{Hom}(U,V)$. Duality gives
the opposite piece, and brackets give the assertion.
Identifying two simple Lie projections would identify their
standard modules on the derived group, possibly after switching
one sign. On $I$ they would differ by a character. As both
weights occur in each space a constant shift is impossible.
Hence their holomorphic multiplicities agree. Strict increase
of $h_a$ gives equal labels. The character has trivial $N$th
power by the determinant equalities, hence is trivial by
connectedness. This contradicts inequivalence. The derived
group is therefore the full product of special linear groups.

The centered determinant exponents are translates of the odd
function $a\mapsto h_a-N/2$. Its sum against any odd character
$\chi$ is
\[
       (n-\chi(n)^{-1})\sum_{a\in(\Z/q)^\times}\chi(a)a/q
                  \ne0
\]
with least positive representatives. Write the floor as a
difference and reduce to the primitive conductor as in
Section~3~\cite{series2}. This reduction works also for $p=2$
since no new prime enters the conductor. These translates
span all odd functions. Homotheties supply the multiplier.
The proposed group is connected since the determinant fibers
are products of special linear groups. This proves equality.

As in Theorem~\ref{ht21:ring}, take products of contractions
and volumes before exterior multiplication. On each label pair
the signed volume counts sum to zero across $i$ by independence
of the common determinants with multiplier fixed. Each pair
of opposite volumes is algebraic by Lemma~\ref{sp23:cycles},
or by expanding a determinant of pairings on one factor.
To distribute a volume over copies, pull it back by $\sum t_i x_i$
and extract coefficients by interpolation in the integers $t_i$.
Each specified distribution is obtained up to a nonzero scalar
by alternation. The contractions are algebraic by polarizations
and deck projectors. Descent of spanning from the coefficient
field proves the assertion.
\end{proof}

\subsection{Discriminants and the lifting index}
Let $J_F$ be the full arithmetic group over $F\supseteq K$ and
set $M=K((\Delta_i/\Delta_1)^{1/m}:i>1)$. We can orient the
labels $a\in A$ so that the corresponding determinant ratios
on Galois elements equal
\begin{equation}\label{sp23:det}
 \frac{d_{i,a}}{d_{1,a}}=\kappa_m(\Delta_i/\Delta_1)^{c_a},
 \qquad \{c_a:a\in A\}=\{c:1\le c<m/2,\ \gcd(c,m)=1\},
\end{equation}
where $\kappa_m$ denotes the Kummer character with values in
$\mu_m$. Identify this group with the corresponding roots of
unity in the coefficient field.

To see this, repeat the braid calculation of
Lemma~\ref{add22:disc} with the smooth complete family of monic
separable polynomials of degree $n$. The compactification at
infinity is smooth locally on the base since $q$ and $n$ are
coprime. In a coordinate $v=1/x$ remove the root of a unit
\'etale locally and normalize $y^q=v^{-n}$ by $v=t^q$,
$y=t^{-n}$. At a collision use the local model
$Y^q=X^2-1$ as in that lemma. When $q$ is even the boundary
has two components exchanged by the deck generator. Its
homology, in degrees zero and one, has no primitive character
since $q>2$. Thus the Mayer--Vietoris argument and capping
the boundary still work on every primitive character. The
double cover $X^2=1+Y^q$ has regular differentials
$Y^{a-1}dY/X$ for $1\le a\le\lfloor(q-1)/2\rfloor$.
Together with their conjugates these give one line for each
primitive character. Return sends $(X,Y)$ to
$(-X,\zeta_q Y)$, giving the values $-\zeta_q^{\pm a}$ up
to the character convention. For $q$ odd their exponents
modulo $2q$ are $q\pm2a$, and for $q$ even their exponents
modulo $q$ are $q/2\pm a$. Both lists exhaust the units
without repetition. Changing orientation inverts the ratio.
Comparison on elementary braids and cancellation of the common
arithmetic character give \eqref{sp23:det}.

Let
\[
 D=\{v\in(\Z/m)^j:\textstyle\sum_i v_i=0\},\qquad
 R_F=\{v\in D:\textstyle\prod_i\Delta_i^{v_i}\in(F^\times)^m\}.
\]
For a matrix $u=(u_{i,a})$ of integers with zero column sums
put $\pi(u)_i=\sum_a c_a u_{i,a}\bmod m$. The domain of
$\pi$ is the character lattice of $L/I$. The map onto $D$
is surjective since one column has coefficient one. Integer
lifts in this column can be made to sum to zero by adjusting
one entry by a multiple of $m$.

\begin{prop}[Weights and a minimum]\label{sp23:weight}
On $Y^b$ the determinant weights of Tate classes over $F$ are
precisely
\[
 \mathcal T_b(F)=\{u:\text{column sums zero},\
                    |u_{i,a}|\le b,\ \pi(u)\in R_F\}.
\]
All these classes are algebraic over $F$. The two-site fiber
for $I\subseteq J_F$ is a singleton and the uniform minima in
Theorem~\ref{sp23:main} equal $[D:R_F]$.
\end{prop}
\begin{proof}
By \eqref{sp23:det} the kernel of the action on the ratios is
the absolute Galois group of $FM$, and the image is finite.
Proposition~\ref{sp23:conn} identifies the kernel inside $L$
of all ratios with $I$. Thus $J_F/I$ is the Galois group of
$FM/F$. Its character group is $D/R_F$ by Kummer duality.
For a given matrix the signed count of entries from a label
and its partner is $Nu_{i,a}$, bounded in absolute value by
$Nb$. Conversely use $|u_{i,a}|$ volumes with the chosen
sign on distinct copies for that label. Different labels use
independent spaces. The column sums give the required twist.
This proves the formula. To see the field assertion, take any
fixed rational Tate class. Proposition~\ref{sp23:conn} expresses
it as a linear combination of classes of cycles over a finite
extension. This spanning assertion descends from extended
coefficients by flatness. Trace those cycles and divide by the
extension degree, since their combined class is fixed. The
same argument works for a number field not containing $K$ by
first adjoining $K$.

As in Theorem~\ref{ht21:index}, we have $J_F=I Z(J_F)$ by
dividing each matrix by a scalar of the same determinant.
Proposition~\ref{mot20:fiber} and
Corollaries~\ref{lift20:inner} and~\ref{co21:cuts} now give
the fiber and every asserted minimum.
\end{proof}

\subsection{Sharp recovery from bounded entries}
We give the integral lifting argument because the degree of the
Kummer extension alone does not determine the number of copies.
In particular, observing the weights is different from observing
only the first degree outside the algebra of divisors.

\begin{lem}[Small lifts]\label{sp23:lift}
Let $b$ be the entry in the table of Theorem~\ref{sp23:main}.
For every subgroup $R\subseteq D$, its elements admitting
a lift under $\pi$ with entries in $[-b,b]$ generate $R$.
\end{lem}
\begin{proof}
Put $c=(c_a)$. Suppose $c\cdot z$ with coordinates of $z$
in $[0,b]$ covers a coset of a subgroup $U\subseteq\Z/m$.
Choose one such $z$ for each value in that coset. A zero-sum
list of residues in $U$ lifts by taking successive differences
of the chosen vectors along its partial sums translated into
the coset. The first and last vectors agree, giving zero column
sums and the asserted bound.

For odd $q$, split $R$ into its two-primary and odd parts.
On the first, pair occurrences of $q$ and lift each pair by
opposite vectors representing $q$. For $q=3,5,7,9$ such
vectors in increasing order of $c_a$ are respectively
$(3),(2,1),(-1,1,1),(2,0,1)$. The odd part has even residues.
For $q=3,5,7$ the boxes at the stated bounds cover every
even residue, using respectively $c=(1),(1,3),(1,3,5)$.
For $q=9$, the box $[0,2]^3$ with $c=(1,5,7)$ covers every
odd residue, giving the other coset of the same subgroup.
For $q=4,8$, the boxes for $c=(1),(1,3)$ cover every residue.

For odd $q\ge11$ the subset sums alone cover every residue
modulo $2q$. Here are details of the elementary interval check.
The sum of eligible entries is
$S=(p-1)(q^2/p-1)/4$, by subtracting odd multiples of $p$.
For each initial segment shown the subset sums contain the
indicated interval, as is checked by starting at $\{0\}$ and
adjoining the translate by each next entry.
\[
\begin{array}{c|c|c}
p&\text{initial entries}&\text{interval}\\ \hline
3&1,5,7,11,13,17,19 &[16,57]\\
5&1,3,7,9,11 &[7,24]\\
7&1,3,5,9,11,13 &[8,34]\\
\ge11&1,3,5,7,9 &[3,22]
\end{array}
\]
Every next entry is at most four larger than its predecessor.
Each interval and its translate therefore meet or are adjacent,
and the property persists by induction. With left endpoint $d$
the final interval is $[d,S-d]$. For the first three rows
$q\ge25$, so $S-2d+1\ge(q^2\cdot 2/3-6)/4-31\ge2q$.
In the last row for $q\ge13$ use
$S-2d+1\ge(10q^2/11-q)/4-5\ge2q$. For $q=11$ add the
sums $1,24$ to $[3,22]$ and reduce modulo $22$.

For $q$ a power of two at least $32$, the odd numbers through
$q/2-1$ have the same last initial interval and total
$q^2/16$, which suffices. Finally let $q=16$ and
$c=(1,3,5,7)$. Let $E_x$ consist of the vectors in
$\{-1,0,1\}^4$ with dot product $x$ modulo $16$, setting
$E_0=\{0\}$. Call a pair of nonzero residues bad if
$E_{x+y}\not\subseteq E_x+E_y$. Multiplication by any odd
unit acts on the coordinates by a signed permutation, so
the following four rows suffice.
\[
\begin{array}{c|cccc}
 x&1&2&4&8\\ \hline
 \text{bad }y &5,13&6&8&4,12
\end{array}
\]
For reproducibility the entire check is the following finite
loop, with sums and subscripts reduced modulo $16$ where
appropriate. For each displayed $x$ and $1\le y<16$, visit
each vector $v$ of dot product $x+y$ selected
from the 81-element box, using only zero when $x+y=0$. Mark $y$ if for
some such $v$ none of the $81$ possible $w$ in the box has
dot product $x$ with $v-w$ in the box. This gives the table.
No three entries can be pairwise bad. Indeed the odd neighbors
of $1$ differ by a ratio of $9$, which is not a bad neighbor
of $1$. The neighbors of $8$ are opposites and the other two
rows have only one neighbor each. No residue is bad with itself.
No pair of opposite entries is bad. Remove zeros, merge a
good pair and lift the shorter zero-sum list by induction.
The merged row can be split by the definition of a good pair,
with any zero row taken to be the zero vector. This completes
the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sp23:main}]
Propositions~\ref{sp23:conn} and~\ref{sp23:weight} and
Lemma~\ref{sp23:lift} prove all the positive assertions except
unboundedness. We now construct products with $R_K=0$
of arbitrary length. For each $i$ use a distinct prime
$P_i>2n$ at which $f_i$ is prescribed to be
$X^n-nX+n-1+P_i$ modulo $P_i^2$. Its discriminant has valuation
one by the resultant calculation of Corollary~\ref{add22:seven}.
Indeed the derivative has simple roots, and at an
$(n-1)$st root of unity $z$ the unperturbed value is
$(n-1)(1-z)$. Prescribe split squarefree reduction for all
other factors there. At two more large primes prescribe
irreducible and squarefree type $(n-1,1)$ reductions for
every factor. The Chinese remainder theorem gives the required
monic polynomials. The Galois group is transitive and contains
an $(n-1)$-cycle, hence is doubly transitive. Inertia at $P_i$
acts by a transposition, by lifting the simple roots and
retaining the quadratic with discriminant of valuation one.
Consequently the group is $S_n$.

We verify nonisogeny also when $K$ has nontrivial class group.
Write $\lambda=1-\zeta_q$. On $B_i$ the $\lambda$-kernel
identifies over $\mathbb F_p$ with the permutation quotient
on the roots modulo constants. Indeed take
$(q/p)[P_a-P_\infty]$ at the branch points above the roots.
The eigenfunction argument of Proposition~\ref{ht21:cubic}
with orders modulo $q$ gives exactly the stated relations.
These classes lie in the connected kernel of the norm to the
level $q/p$, namely $B_i$. The norm kills them by the divisor
of $x-a$ downstairs. Its kernel is connected since the map on
integral first homology is onto. Every loop avoiding the branch
points can have its monodromy canceled by a loop around one
totally ramified point without changing its homology class.
The resulting loop lifts. For $q=p$ the lower Jacobian is zero.
Finally the kernel has order $p^N$ by the norm of $\lambda$
on the rank-$N$ cyclotomic module. This proves the identification.

An isogeny would identify the endomorphism fields preserving
the labeling since the holomorphic multiplicities are distinct.
The geometric homomorphisms form a torsion-free module of rank
one over $\Z[\zeta_q]$. Localize at $(\lambda)$ and choose
an integral homomorphism generating there. Its restriction to
the kernel is nonzero by factorization through the quotient
if it vanished. Every Galois conjugate differs locally by a
unit, yielding an intertwiner up to scalars modulo $\lambda$.
It is invertible since the permutation quotient is irreducible
as in Proposition~\ref{ht21:cubic}, using $p\nmid n$.
Inertia at $P_i$ acts by a nonscalar transposition on one
quotient and trivially on every other, a contradiction.

The private valuations above $P_i$ in $K$ are still one since
$P_i$ is unramified. Hence $R_K=0$, giving degree $m^{j-1}$.
By the resulting perfect Kummer pairing every subgroup
$R\subseteq D$ occurs as $R_F$ by taking the fixed field in
$M$ of its annihilator.

To prove sharpness, compare $R=0$ with the following nonzero
subgroups. For $q=3$ take the example in
Corollary~\ref{add22:example}. For $q=5,9$ take the subgroup
generated by $(q,-q)$, since $q$ cannot be expressed with
signed entries bounded by one using respectively $(1,3)$
and $(1,5,7)$. For $q=7$ take the subgroup generated by
seven entries equal to two. A unit modulo fourteen permutes
the three columns up to sign, so it suffices to exclude this
generator. Its only possible rows at bound one are
$(-1,1,0)$ and $(0,-1,1)$, which cannot have zero column sums.
For $q=4,8$ take the subgroup generated by $q$ entries equal
to one and compare with twice that subgroup. At the preceding
bound, two and one respectively, an odd constant list cannot
lift. For $q=4$ each odd residue has just one allowed lift.
For $q=8$ the odd residues are represented only by signed
coordinate vectors. In both cases the observations agree but
the indices differ. This proves the claimed optimality.
\end{proof}

The minimum measured here concerns uniform return on all
restrictions. The determinant correspondences giving the cycles
exist before that comparison. Even when the detected index is
large, it gives no lower bound on the field needed to represent
one fixed class.

\begin{cor}[Arbitrary finite abelian quotient with a singleton]\label{sp23:all}
Every finite abelian group occurs as $J_F/I$ in a product
of the above families over a number field containing all the
deck roots. The distinguished fiber is a singleton. Its
uniform lifting minima are the order of the group and are
detected by at most four copies. Hodge and Tate hold on
all powers.
\end{cor}
\begin{proof}
Use one $q$ per prime divisor $p$ of the desired order,
with $q$ a sufficiently large power of $p$. Choose
$n=q+1$ for $p=2$ and $q+2$ otherwise, increasing the powers
to make all $N$ distinct. The special linear groups then
remain independent by the Lie argument above. The centered
determinant directions remain independent as well. Indeed
the embeddings vary independently by the Chinese remainder
theorem, and changing one by a sign reverses exactly that
block. Hence the connected group is the product with
multipliers identified. Its invariants are generated by the
same classes since each block of contractions and volume
pairs already carries an integral power of the multiplier.
Use disjoint private primes away from all degrees in the
construction above, imposing split squarefree reductions
on every other polynomial at those primes.

Over the composite cyclotomic field the Kummer groups are
independent. A product of their radical generators lying in
the field has integral valuation at each private prime.
At the prime for a noninitial discriminant this forces its
exponent to be a multiple of its own radical degree. Thus
the joint image has trivial annihilator in the full product
of character groups. Each desired primary group embeds into
the corresponding product of cyclic groups by taking enough
factors. Take $F$ to be the fixed field of the product of
these subgroups. The arithmetic quotient is exactly that
product. The rank and fiber arguments of
Proposition~\ref{sp23:weight} still apply, and the observations
on each individual block recover its index. A single factor
suffices for the trivial group.
\end{proof}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Crossings and costs in the transfer quotient}}
{\centering\small\scshape Crossings and costs in the transfer quotient\par}\nopagebreak
\section{The first even degree with a negative crossing}\label{inn24:sec}

Cohomological transfers affect the space of allowed
correspondences. They also affect the permutation of two
tensor factors. We compute the first degree in which that
permutation detects a sign, then show that the sign can be
measured by a conversion of algebraic classes.

\subsection{The symmetry modulo transfers}

For an odd prime $\ell$ put $R=\Z_\ell$ and
$\kappa=\mathbb F_\ell$. Following Section~7~\cite{series2},
let $G=\langle s\rangle$ be cyclic of order $\ell$,
$P=R[G]$, $T=R$ with trivial action,
$S=(s-1)P$ and $N=1+s+\cdots+s^{\ell-1}$.
An $R[G]$-lattice is a finite free $R$-module with a $G$-action. As in that section, underline denotes passage
to the quotient by maps through finite free $P$-modules.
The description by two parities has an antecedent in the
integral Tate category at a point
\cite[Corollary~3.5.5]{inn24:LL}. We give the direct
lattice argument to fix the symmetry as well.

\begin{lem}[Parity coordinates]\label{inn24:equiv}
The quotient is equivalent as a symmetric tensor category
to finite dimensional super vector spaces over $\kappa$
with even maps. The images of $T$ and $S$ correspond to
the even and the odd line, respectively.
\end{lem}
\begin{proof}
The additive generators are $\underline T,\underline S$,
since $\underline P=0$. There are no maps between the two
different generators in either direction. In one direction
this follows from $S^G=0$ and in the other from $NS=0$
and the torsion freeness of $T$. The endomorphism ring of $\underline T$ is $\kappa$.
Indeed each map $T\to P$ sends $1$ to a multiple of $N$,
while a map $P\to T$ is a multiple of augmentation.
Their composites give precisely $\ell R$, also after allowing
finite free intermediate modules. Tensoring by an invertible
object preserves the endomorphism ring, giving the same result
for $\underline S$, which is invertible by
Lemma~7.1~\cite{series2}. Choose an isomorphism
$u:\underline S\otimes\underline S\to\underline T$.
To send the odd line to $\underline S$ with this multiplication,
the only associativity check beyond the unit constraints is
$u\otimes1=1\otimes u$ on three odd factors, using the
canonical associations. Naturality of interchange identifies
the two maps after moving the first factor past the other
two. This move is the identity, being the composite of two
negative interchanges by Lemma~7.1~\cite{series2}. The same
lemma gives the super symmetry. Extension over direct sums
now gives a fully faithful and essentially surjective
symmetric tensor functor.
\end{proof}

Let $k=\mathbb F_q$, $k_\ell=\mathbb F_{q^\ell}$ and $A$
satisfy the hypotheses of Theorem~\ref{inn24:main}. Write
$M=H^1(\bar A,R)$, with the chosen normalized action. For
a power $Z$ of $A$ use the objects
\[
                   H_Z(i)=H^{2i}(\bar Z,R(i)).
\]
Choose a basis of $R(1)$, using its powers for all twists.
On $H_Z(i)$ the ordinary Frobenius action is the exterior
action of the chosen normalization on first cohomology.
In particular it factors through $G$ even when the negative
square root was chosen. We allow finite sums, tensor products
and images of idempotents. Correspondences are taken with
$R$-coefficients over $k$ and are identified by their maps
on the indicated cohomology, modulo corestrictions from
$k_\ell$. For example a map $H_Z(i)\to H_W(j)$ uses
codimension $\dim Z-i+j$ on $Z\times W$. States are maps
from the unit, represented by algebraic classes.

This category maps faithfully to the lattice quotient.
Indeed equivariant maps from $B$ to $B'$ modulo maps
through free modules are
\[
       (B^\vee\otimes B')^G/N(B^\vee\otimes B').
\]
This follows by duality from the formula for maps out of
the unit in Section~7~\cite{series2}. The dual of $H_Z(i)$
is $H_Z(\dim Z-i)$ by integral Poincar\'e duality. Thus
K\"unneth identifies each map space before taking invariants
with a direct summand in a twisted even cohomology group.
Over $k_\ell$ all even classes with the indicated twists are
fixed. They are sums of products of divisors over that field. To see this,
first split each basis wedge into pairs, then apply the
integral divisor result of Section~4~\cite{series2}. Hence
every norm in the displayed formula comes from an algebraic
transfer. Conversely such transfers act by norms. The same
argument applies to products and sums and then to their
retracts by composing with the projectors. Composition and
tensor product respect the equivalence since maps through
free modules form a tensor ideal. In particular a nonzero
state in this category remains nonzero in parity coordinates.

\subsection{Realizing the required local maps}

The following construction only needs divisors and products
of conjugates of divisors. It does not require a surjectivity
theorem for cycles pairing orbits of unequal length.

\begin{prop}[The first odd summand]\label{inn24:slots}
In the setting of Theorem~\ref{inn24:main}, the first even
cohomological degree containing an odd line is the stated
$D$. When $D$ is finite, $H_{A^4}(D/2)$ contains three even
lines and one odd line as summands modulo transfers.
On the tensor category they generate, every even linear
map in parity coordinates is realized by a correspondence.
\end{prop}
\begin{proof}
For a power of $A$, decompose the exterior algebra according
to the individual summands $T,S,P$ of first cohomology.
By Lemma~7.1~\cite{series2}, a surviving multidegree uses
zero or one entry of each $T$, between zero and $\ell-1$
entries of each $S$, and zero or all $\ell$ entries of
each $P$. The parity of the resulting line is the total
number of $S$ entries modulo two. For this number to be odd
in even degree, the number of occupied $T$ and $P$ summands
together must be odd. These conditions give the lower bound
$D$ on every power, including the infinite case.

Inside $A^4$ the multiplicities are $4a,4b,4c$.
If $ab>0$ take three distinct pairs of $T$ entries for the
even lines and one $T$ and one $S$ entry for the odd line.
If $a=0$ and $bc>0$ take $\ell-1$ entries from one $S$ and
two from another for an even line. Using copies numbered
$(1,2),(3,4),(1,3)$ gives three distinct multidegrees.
This works also
for $\ell=3$. For the odd line take one $S$ entry together
with the top wedge of one $P$.

We verify that the summands and all the necessary maps are
algebraic in the quotient. Realize a matrix unit between
tensor words of equal parity as an invariant in the tensor
product of the dual source and the target. Use complementary
multidegrees in the source, by the perfect exterior pairing
into the top degree. The total number of $S$ entries is
even, since each full $S$ has even rank. When $ab>0$, each
selected line uses zero regular volumes and its complementary
multidegree uses $4c$ of them. When $a=0$, the number of
regular volumes in each selected line agrees with its parity,
and taking the complement preserves this congruence. Thus in
both cases the total number of regular volumes is even.
Even cohomological degree now also gives an even number of
$T$ entries.

Pair the $T$ entries and pair the $S$ entries separately.
For each pair of $S$ entries take an integral invariant
representing the inverse of $u$ in
Lemma~\ref{inn24:equiv}. Exterior projection on each
copy of $S$ induces an isomorphism in the quotient, by
Lemma~7.1~\cite{series2}. Hence multiplying the pair classes
gives a generator on the selected entries. Each pair
class is a divisor over $k$ by Section~4~\cite{series2}.
For two regular volumes take orbit bases
$s^i v,s^i w$ for $0\le i<\ell$. Over $k_\ell$ the
degree-two class $v\wedge w$ with its twist is a divisor.
The product of its conjugates is a cycle over $k$ by
Lemma~4.1~\cite{series2} and represents
\[
        \bigwedge_{i=0}^{\ell-1}(s^iv\wedge s^iw)
          =(-1)^{\ell(\ell-1)/2}
           \left(\bigwedge_{i=0}^{\ell-1}s^iv\right)
             \wedge
           \left(\bigwedge_{i=0}^{\ell-1}s^iw\right).
\]
Here both slots are normalized together, so the twist of
the pair has absorbed the Frobenius scalar.

The resulting product generates the required one-dimensional
invariant space modulo norms. Multiplication by a lift of a
nonzero scalar of $\kappa$ fixes the normalization of the
matrix unit. Its action vanishes on the other multidegrees
by the exterior pairing. This includes the projectors onto
the chosen lines, and the empty word covers maps from or to
the unit. Taking sums proves the assertion.
\end{proof}

A supersingular curve provides an example in which the Frobenius action can be tracked directly.

\begin{ex}[A supersingular realization]\label{inn24:example}
Let $E/k$ be an elliptic curve with scalar Frobenius
$\pm\sqrt q$ and let
\[
 B=\ker\bigl(\operatorname{Res}_{k_\ell/k}E_{k_\ell}
                      \xrightarrow{\ \mathrm{sum}\ } E\bigr),
 \qquad A=E\times B .
\]
Over $k_\ell$ the map is addition on $\ell$ copies and its
kernel is isomorphic to $E^{\ell-1}$ by solving for the last
entry. On first cohomology the pullback by addition is
diagonal and restriction to the kernel gives the quotient
by this diagonal, integrally, by the same coordinates.
With the matching normalization the first cohomology of
the restriction of scalars is $P^2$ and the diagonal is
$(RN)^2$. Multiplication by $s-1$ identifies $P/RN$
with $S$. Thus $(a,b,c)=(2,2,0)$ and $\dim A=\ell$.
One copy of $A$ already suffices for the construction in
degree two. Use $\bigwedge^2 T^2$, the exterior square of
each $S$, and a mixed $T,S$ pair. The matrix-unit argument
applies unchanged because there are no regular summands.
For instance the smooth elliptic curve $y^2+y=x^3$ over
$\mathbb F_2$ has three rational points, hence trace zero.
Over $\mathbb F_4$ its Frobenius is $-2$ by the quadratic
equation for Frobenius. This gives examples for every odd
$\ell$ in one characteristic. The second finite
threshold also occurs. Taking $A=B\times
\operatorname{Res}_{k_\ell/k}E_{k_\ell}$ gives $(a,b,c)=(0,2,2)$
and $D=\ell+1$.
\end{ex}

\subsection{Four sites and exact return}

We adapt the crossing comparison of
\cite[Theorem~E]{series1} using a pair of even labels
at the source and a full auxiliary bit on each wire.
The argument below uses one quartet. All comparisons are
in the cohomological quotient just defined.

\begin{proof}[Proof of Theorem~\ref{inn24:main}]
Proposition~\ref{inn24:slots} proves the threshold.
Suppose $D$ is finite. At each of four sites choose the
three even basis vectors $e_0,e_1,f_0$ and the odd basis
vector $f_1$ in parity coordinates. Put
\[
 X=\sum_{x,y} e_x\otimes e_y\otimes e_x\otimes e_y,
 \qquad
 Y=\sum_{x,y} f_x\otimes f_y\otimes f_x\otimes f_y ,
\]
where all indices are bits and additions of bits are modulo
two. Every word has even total parity. The proposition gives
algebraic representatives for the states and for all even
maps between their chosen summands. We may work on these
summands since their inclusions and projections are allowed.

In fact one may choose the original integral classes to be
locally isomorphic over $\Q_\ell$ even before passing to
the quotient. Choose representatives $X_0,Y_0$ by the
construction of Proposition~\ref{inn24:slots}, applied to
each word separately. The products of pair classes used there
are supported in their indicated exterior multidegrees.
Consequently the first-site supports of $X_0$ and $Y_0$ lie
in disjoint sums $V_e,V_f$ of whole multidegrees over $R$.
Use the integral classes
\[
               X_0+\ell Y_0,\qquad Y_0+\ell X_0.
\]
Their images are $X,Y$ since $\ell$ times an invariant is
a norm. On the first site multiply $V_e$ by $\ell$, $V_f$
by $\ell^{-1}$ and their multidegree complement by one.
This equivariant rational map takes the first class to the
second. Both it and its inverse are realized by rational
$\ell$-adic correspondences over $k$. Indeed, the invariant
classes representing the maps by Poincar\'e duality become
sums of products of divisors over $k_\ell$, and transfer
divided by $\ell$ realizes the given rational maps. Thus
even complete rational local isomorphism data can miss the
cost in the transfer quotient.

For two states use $\bp$ for tensoring and interleaving
their outputs at each site, using the indicated symmetry.
A neutral diagonal of size $d$ is
$\Delta_d=\sum_{j=1}^d h_j^{\otimes4}$ with all labels even.
The cost is the least $d\ge1$ such that one local map at
each site carries
\[
          \Delta_d\bp\pow Xn\bp C
               \quad\text{to}\quad \pow Yn\bp C
\]
for some finite nonzero state $C$ in the quotient. Return is
equality there. The comparison model uses the same graded
coordinate spaces and even maps but interleaves with no sign.

In that model take the auxiliary state
$C_0=\sum_{a,b} f_a\otimes f_b\otimes f_a\otimes f_b$.
At sites one and three use the even bijection
\[
            e_x\otimes f_a\longmapsto f_x\otimes f_{a+x}
\]
between the indicated two-by-two spaces. Use $y,b$ at sites
two and four. For fixed $x,y$ the auxiliary labels are
permuted, so $X\bp C_0$ and $Y\bp C_0$ are locally isomorphic.
The same auxiliary state works successively for all powers.
Every normalized additive multiplicative monotone has value
at least one on $C_0$ by projection onto the all-zero word.
Cancelling this value gives equality of all the stated
spectral values.

In the geometric quotient, move the third site before the
second to form the cut $13|24$. The grouped coefficient
matrices on the repeated-label bases are
\[
                 \begin{pmatrix}1&1\\1&1\end{pmatrix},
                 \qquad
                 \begin{pmatrix}1&1\\1&-1\end{pmatrix}
\]
for $X,Y$, respectively. The second sign is
$(-1)^{xy}$ by Lemma~\ref{inn24:equiv}.
The ranks are one and two since $\ell$ is odd.
Each grouped side of either state is even. Thus grouping
a product with any auxiliary state gives the ordinary tensor
product of the cut matrices up to invertible rearrangements
internal to each side. In particular the nonzero auxiliary
rank cancels and the rank of $\Delta_d$ is $d$. Local maps
cannot increase cut rank, so $d\ge2^n$.

For the reverse inequality take the auxiliary state
\[
           C=\sum_{a,b}(-1)^{ab}
                  f_a\otimes f_b\otimes f_a\otimes f_b .
\]
It has all coefficients one after grouping. Compute in
grouped order, which is legitimate by naturality of the
symmetry. The source interleaves without signs. At the
target, interleaving inside the first pair of sites
contributes $(-1)^{x(a+x)}$, and inside the second pair
it contributes $(-1)^{y(b+y)}$. Apply the same bit
bijections as above and supply these signs at sites one
and two, respectively. The remaining grouped sign is
provided by $\Delta_2$ with bit label $z$, using
\[
                    (-1)^{xy}
                     =\sum_{z=0}^1{\bf1}_{x=z}(-1)^{zy}.
\]
Multiply by the indicator at site one and the sign at site
two and forget $z$ at every site. Each operation is even.
Reindexing the auxiliary bits now gives exactly the grouped
target with $C$ returned. Invert the grouping and repeat
the one-copy conversion using the same $C$. Since $n$
diagonals of size two combine to size $2^n$, this attains
the lower bound.
\end{proof}

The comparison keeps the parity coordinates fixed while
changing their crossing. It gives no obstruction to a
calculation which retains the true interchange and then
uses ordinary matrix rank. Nor does equality modulo
transfers assert equality of the chosen cycles in the
Chow group.

\subsection{Sharpness for four ordered sites}
One can strengthen the separation while keeping the field,
the abelian variety and the degree fixed. Use finite direct
sums at a site as allowed above. The next statement is the
parity case of the ordered-cut comparison
\cite[Theorem~H]{series1}. We give the construction to
specify its algebraic realization.

\begin{cor}[Optimal ratio at the alternating cut]\label{inn24:sharp}
Under the finite-threshold hypothesis of
Theorem~\ref{inn24:main}, two rationally locally isomorphic
integral representatives can be chosen so that, on their
images in the quotient, the neutral diagonal costs for $n$
copies with exact return are $1$ under the ordinary flip
and $4^n$ under the induced symmetry. For any pair agreeing
on every ordinary graded spectral point the ratio of the
two ranks in the induced symmetry at $13|24$ is at most
four on one copy. This bound is attained.
\end{cor}
\begin{proof}
Take two copies of each parity line at each site, with
basis $|x,u\rangle$ of parity $x$ for bits $x,u$. On the
words
\[
       |x,u\rangle\,|y,v\rangle\,|x,u\rangle\,|y,v\rangle
\]
take coefficients $(-1)^{xy}$ for $X$ and $(-1)^{uv}$ for
$Y$, and zero on other words. All words have even parity.
Proposition~\ref{inn24:slots} supplies algebraic representatives
and local maps. To arrange rational isomorphism, take the
first site in two disjoint copies, one supporting each
representative. Use the same two combinations with coefficients
$1,\ell$ as in the preceding proof. The rational scaling
on the two copies is now a diagonal correspondence.
The two embeddings into disjoint copies and the projections
are available locally, so they do not alter either cost.

For the ordinary flip use the auxiliary sum of repeated
bit words $(a,b,a,b)$ in the parity basis. The site map on
the first and third positions sends $(x,u,a)$ to
$(u,x,a+x+u)$ and on the other two sends $(y,v,b)$ to
$(v,y,b+y+v)$. These parity-preserving bijections exchange
the two coefficient rules and return the auxiliary sum.
For the induced symmetry the grouping multiplier is
$(-1)^{xy}$. The two rank matrices on the repeated words
therefore have entries $1$ and $(-1)^{xy+uv}$, of ranks one
and four. The second matrix times its transpose is $4I$.
The auxiliary rank cancels as above. Conversely a neutral
label $(a,b)$ of size four suffices. On site one select
$(x,u)=(a,b)$, and on site two multiply by $(-1)^{ay+bv}$.
Discard the label at all sites and iterate. This proves
the claimed costs.

Finally, in a block of fixed total parity on side $13$,
the sign matrix for grouping has at most two distinct rows,
as its entries use only the parity at site three and that
at site two. Entrywise multiplication thus changes each
matrix rank by a factor between $1/2$ and $2$. Summing
over blocks preserves these bounds. The ordinary cut rank
is an ordinary graded spectral point by multiplicativity,
additivity and monotonicity. Equality of these ranks gives
the ratio bound of four.
\end{proof}

This optimum concerns a specified cut of four ordered
sites. It does not bound the cost of every possible
conversion by the ratio of those cut ranks.

\section{The price of returning an auxiliary state in the transfer quotient}\label{price25:sec}
The example at four sites separates two symmetries. A stronger
question asks how much neutral diagonal one can save by increasing
the auxiliary support, keeping the two classes fixed. We give
the full tradeoff at powers of two. We use the category and
finite-threshold hypothesis of Theorem~\ref{inn24:main}.
Write $o$ for ordinary interchange in the parity coordinates
and $s$ for their induced symmetry. The support of an auxiliary
state means the number of distinct tuples of parities with
nonzero component, irrespective of multiplicities within a tuple.
Let $P_b(X,Y;S)$ be the minimum neutral diagonal size for
$X$ to give $Y$ with exact return of a nonzero auxiliary state
of support at most $S$, using symmetry $b$.

\begin{thm}[An exact support budget]\label{price25:price}
For $r\ge1$ there are fixed algebraic states $X,Y$ on $2r+2$
alternating sites with rationally locally isomorphic integral
representatives, such that for $0\le j\le 2r$,
\[
           P_o(X,Y;2^j)=2^{2r-j},\qquad
           P_s(X,Y;2^j)=2^{2r}.
\]
The auxiliaries attaining the first values use local dimensions
at most two. For all $n\ge1$ the induced cost for $n$ copies
is $4^{rn}$ even with unrestricted auxiliary support. In the
ordinary model the single auxiliary state for $j=2r$ gives
cost one at every length. For all $n$ the ordinary cost with
budget $2^j$ is again $2^{2r-j}$.
\end{thm}
\begin{proof}
Use the cut $A_1,B_1,\ldots,A_{r+1},B_{r+1}$ grouped by letter.
For the even-sum binary strings on each side the exponent of
the sign of grouping is
\[
                        \sum_{i>h}a_i b_h .
\]
It is a perfect pairing. Indeed orthogonality to all $a$ forces
the prefix sums of $b$ to be constant and therefore zero,
and its last entry is then zero by parity. Take dual linear
coordinates $a=a(x), b=b(y)$ with $x,y\in\mathbb F_2^r$,
so the exponent is $x\cdot y$. Binary indices describe parity,
while all coefficients lie in the odd-characteristic residue field.

At each $A_i$ repeat a full label $(x,u)$ of parity $a_i(x)$,
and at each $B_h$ a full label $(y,v)$ of parity $b_h(y)$.
All four vectors range independently over $\mathbb F_2^r$.
On precisely these repeated words take the respective coefficients
\[
                         (-1)^{x\cdot y},\qquad (-1)^{u\cdot v}.
\]
Proposition~\ref{inn24:slots} realizes the words and even maps
using finite sums. As in Corollary~\ref{inn24:sharp} place
the two representatives in disjoint summands at the first
site and take their two linear combinations with coefficients
$1,\ell$ in opposite orders. Rational diagonal scaling gives
the asserted local isomorphism without altering the quotient.

After grouping with $s$ the two ranks are $1$ and $4^r$ by
the invertibility of the binary character matrix. Induced
multiplicativity cancels the nonzero auxiliary rank. A neutral
diagonal indexed by $(x,u)$ attains the cost without an auxiliary
by selecting that label on one site and multiplying by
$(-1)^{x\cdot y+u\cdot v}$ on a site of the other side.
Iterate to prove the induced assertion.

For the ordinary lower bound let an auxiliary state have $S'$
occupied parity tuples. Write it as the sum of those components
and let $M_0>0$ be the largest induced cut rank of a component.
For a single such component the induced rank of an ordinary
product with a main state is the product of the induced ranks.
Indeed, its parity tuple is fixed, so all extra signs are row
and column scalings. Projecting to that tuple on the output
only selects rows and columns. The rank bound on an ordinary
conversion with neutral diagonal size $d_0$ therefore gives
\[
                 M_0 R_s(Y)\le d_0 S'M_0 R_s(X).
\]
This is the support bound of \cite[Theorem~I and its proof]{series1}
in the present coordinates. It gives $d_0\ge4^r/2^j$.

Choose subsets $I,J\subseteq\{1,\ldots,r\}$ with $|I|+|J|=j$.
Sum with coefficient one over auxiliary words of local bits
$a(z),b(w)$ with $z$ supported in $I$ and $w$ in $J$.
There are exactly $2^j$ tuples. Exchange $x_i,u_i$ for $i\in I$
and $y_i,v_i$ for $i\in J$ at every site of the corresponding
side. With primed output labels, add to the auxiliary bits
the local components of $a(x+x')$ and $b(y+y')$. Each site
knows its own correction. This is an even bijection and
permutes the allowed auxiliary words for each main label.

It remains to supply the coefficient ratio with exponent
$x\cdot y+u'\cdot v'$. At position $i$ the binary bilinear
form in the input labels has rank zero if both exchanges
occur, one if precisely one occurs, and two otherwise.
Indeed in the middle case the expression is $x_i(y_i+v_i)$
or $(x_i+u_i)y_i$. The total rank is $2r-j$. Write this
bilinear form as a dot product of that many linear forms
on the two sides. A neutral label giving the first vector
of values selects it at one site of side $A$ and supplies
its character at one site of side $B$. Summing over the
label yields the exact target with the auxiliary returned.
For $j=2r$ iteration costs one at all lengths.

First take ordinary powers of odd length $n$. In the
induced grouping the extra sign uses the sums of the $n$
parities on each side. In each coordinate the exponents
for the source and target have binary matrices $I_n+J_n$
and $\operatorname{diag}(J_n,I_n)$ on their active variables,
where $J_n$ is all ones. Their ranks are $n-1$ and $n+1$.
A binary bilinear matrix of rank $t$ gives a sign matrix of
rank $2^t$ by invertible basis changes, so the same ratio
$4^r$ gives the lower bound. For the upper bound split the
copy space into the all-ones line and its orthogonal complement.
The line has norm one for odd $n$. In dual bases the first
coordinates are the coordinate sums, hence only these affect
parity. Exchange the other coordinates on both sides for free
and apply the one-copy construction to the first. This
proves the assertion for odd lengths.

For even $n$ use the ordinary cut rank after fixing the
parity at every main site. Fixing the $A$ and $B$ parities
prescribes the sums of $x$ and $y$ over the copies.
In one coordinate the two inputs then range over affine
translates of the hyperplane orthogonal to the all-ones
vector. The dot product restricted to that hyperplane has
rank $n-2$, since its radical is exactly the all-ones line.
Translations change only row and column signs. Thus each
nonempty fixed-parity block of the source has ordinary
rank $2^{r(n-2)}$. Each such block of the target has rank
$2^{rn}$ since $u,v$ are unrestricted.

Project the output onto a nonempty main parity block and
an auxiliary tuple of maximum ordinary rank $M_1$. For
each occupied input auxiliary tuple, preservation of total
parity at every site forces a unique main input parity
tuple. Its block is either empty or has the source rank
just computed. The rank inequality is now
\[
            M_1 2^{rn}\le d_0 S' M_1 2^{r(n-2)} .
\]
This proves the same lower bound.

For attainment choose dual bases of the two copy spaces
in which the sum of the $x$ entries is coordinate one and
the sum of the $y$ entries is coordinate two. Such bases
exist because the two sum functionals pair to zero for
even $n$. On the first side take the all-ones vector as
second basis vector, choose the first with coordinate sum
one and complete inside the zero-sum hyperplane. Use the
dual basis on the other side. Use the same changes for
$u,v$ respectively. These are relabellings of the repeated
indices. In coordinates numbered three and higher exchange
$x,u$ and $y,v$ on both sides, without affecting any parity.
In coordinate one always exchange $y,v$ and in coordinate
two always exchange $x,u$. The two remaining exchanges,
on the first side in coordinate one and on the second
side in coordinate two, are made in the $r$ bit positions
selected by $I,J$ respectively, with the same auxiliary
corrections as before. Each omitted exchange costs one
bilinear term of rank one and each performed exchange
leaves none. The neutral diagonal of size $2^{2r-j}$
therefore suffices. This completes the proof, including
Theorem~\ref{price25:main}.

\end{proof}

These prices are measured after quotienting by transfers.
In particular the support lower bound does not assert
a lower bound for the number of cycles needed to write a class.

\begin{cor}[Prescribed sites of variable auxiliary parity]\label{price25:active}
Allow the auxiliary parity to vary only on prescribed sets
of $t_A,t_B$ sites on the two sides. Under the same support
budget and at every length the ordinary cost is
\[
   2^{2r-\min\{j,(t_A-1)_++(t_B-1)_+\}},
   \qquad h_+=\max(h,0).
\]
To save exactly $j>0$ binary digits of diagonal size one
needs at least $j+1$ active sites for $j\le r$, and at
least $j+2$ for $j>r$. Both minima are attained.
\end{cor}
\begin{proof}
The main states have zero total parity separately on each
side. Thus one may restrict the returned state to any
nonzero component of fixed side totals. Indeed each local
map preserves total parity at its own site, so the equation
of conversion restricts to these two prescribed totals.
There are then at most $2^{(t_A-1)_++(t_B-1)_+}$
auxiliary tuples. Apply the preceding lower bound.

In the even-string spaces let $U_A,U_B$ be the subspaces
supported on the allowed sites. Choose a basis on the
first side adapted simultaneously to $U_A$ and the
annihilator of $U_B$ under the perfect pairing. Extend a
basis of their intersection to bases of each and then
complete the union. The dual basis on the second side
is adapted to $U_B$. These changes merely relabel the
full repeated indices, using dual changes on $x,y$ and
on $u,v$, so both coefficient rules and all physical
degrees are unchanged. The masks in the construction
can now be selected from the available basis vectors
on either side. Each chosen bit saves one binary digit.
One side can supply at most $r$ bits and a nonempty
selection needs one more site than bits. This proves
both minima.
\end{proof}

\section{Multiplication in the transfer quotient}\label{app26:sec}
The difference between symmetry rules at three sites is invisible
to cut ranks. We now realize it by algebraic classes. The cycles
constructed in Sections~12~\cite{series2} and~6~\cite{series6}
do not enter this argument.

\begin{proof}[Proof of Theorem~\ref{app26:main}]
Use the two parity objects and direct sums at degree $D$ from
Theorem~\ref{inn24:main}. At three sites take $X$ to be the
diagonal of size two on even labels and take
\[
 Y=|000\rangle+|011\rangle+|101\rangle+|110\rangle ,
\]
where the bits denote parities. Every displayed word has total
parity zero. The matrix units and word classes in the construction
of Theorem~\ref{inn24:main} realize these arrays and all parity
preserving local maps by algebraic correspondences in the quotient.
The split ranks at each site are two, including for the signed
regrouping since the two rows have disjoint nonempty supports.
Work over the odd-characteristic residue field $K$.

Here $Y$ is the group tensor for the two-element group.
For the flip, both indices of \cite[Section~16]{series1}
are one. For the induced sign they are respectively one and two.
The classification there gives the two exact-return assertions.
For additional neutral diagonal in the direction from $X$ to
$Y$ at common length $n$, write $h_n$ for its least size.
By \cite[Theorem~K]{series1} we have
\[
  \left\lceil 2^{n(\omega_K/2-1)}\right\rceil
        \le h_n\le
  \left\lfloor 2^{n(\omega_K/2-1)}\right\rfloor+1 .
\]
In the reverse direction the least size is precisely two at
every length. Every auxiliary in the upper bounds is a finite
parity array, so the same realization of word classes applies
to it. Conversely the representation by parity spaces carries
a proposed comparison to a comparison of arrays, including
the nonzero auxiliary. Taking $n$-th roots proves the rate
assertion.
\end{proof}

The auxiliary in the forward direction must occupy all four
even-sum parity tuples, since the target has this support
and a neutral source adds no tuples. These statements concern
the specified quotient by transfers. They impose no lower
bound on the cost of constructing an individual cycle before
passing to the quotient.

\section{Limitations and open problems}\label{s:open}
A comparison of connected groups still needs control of the component group. Costs in a quotient by transfers concern operations on classes in that quotient. They do not bound the cost of constructing individual algebraic cycles before passage to it.

\smallskip
\noindent\textit{Question.} For which realization functors can one
recover the component group and its action from a finite list
of spectral fibers, in addition to the connected comparison of
Theorem~\ref{T}?

\smallskip
\noindent\textit{Question.} Can the required determinant classes in
Corollary~\ref{ht22:extend} be realized for the other endomorphism
fields and discriminants? The saturation calculation of that section
does not construct these cycles.

\smallskip
\noindent\textit{Question.} Which restrictions in the transfer
quotient lift to restrictions by integral algebraic correspondences
with the same neutral diagonal cost?

\section{Code and reproducibility}\label{s:code}
Zenodo hosts the software and reference outputs
\cite{zen32b}. The persistent identifier is
\href{https://doi.org/10.5281/zenodo.25852265}{10.5281/zenodo.25852265}.
The file \path{programs.csv} maps each article to its programs.
The finite component tests are in \path{origin/questions} and \path{origin/checks}. The two files named \path{receipt.json} are distinguished by their directories \path{calculos/types} and \path{calculos/patterns}.

The script \texttt{questions/kh13check.py} checks finite orbit dimensions for the codimension-two permutation model. No numerical calculation is an input to the dimension cut or the descent of graph projectors in Section~10~\cite{series3}.

For Corollary~\ref{add22:example}, run \path{python3 calculos/add22.py}
with Python 3.10 or later. It checks the CRT representatives in
\path{calculos/types/family.csv} and prints the discriminants and
their coprime parts using integer arithmetic. Compare with
\path{calculos/add22.log}.

For Lemma~\ref{co21:mark}, \path{calculos/cost21.py} constructs
the marks for $S_3,A_4,S_4,A_5$ and checks the resulting pairs
by orbit stabilizers. Run with Python 3.10 or later and assertions
enabled to reproduce \path{calculos/cost21.json}. This check is
supplementary.

For Theorem~\ref{fam21:last} work in \path{calculos/types}.
The CUDA program \path{scan.py} generated the table digest in
\path{receipt.json} by counting roots and computing discriminant
signs for $17\,886\,792$ pairs over the indicated fourth-power
representatives. The NVIDIA GeForce RTX 3050 run used the
PrimeLabCUDA 2.0 wheel for the primes, with a separate trial
division check. Compile \path{verify.cpp} with C++17 and compare
its output with \path{witnesses.json}. It independently uses
polynomial greatest common divisors and stops a row only when
all types have appeared or the row ends. Run \path{certificate.py}
to check the table, orbit representatives, completeness claims
and \path{family.csv}. It also checks the three small rows by
counting roots over quadratic extensions.

For Proposition~\ref{prod20:coverage} the directory
\path{calculos/patterns/} contains two independent implementations.
The C++17 program \path{pattern_check.cpp} uses polynomial gcds
and scaling orbits and writes \path{counts.json} to standard output.
The Python program \path{patterns_cuda.py} uses CUDA 12 and a prime
list from PrimeLabCUDA, checked by trial division. Its two kernels
tabulate roots and discriminants over $49\,345\,375$ pairs in 167
batches on an NVIDIA RTX 3050. The CUDA receipt in \path{receipt.json}
includes the digest of the ordered rows. Run \path{coverage.py}
to check it and the exact rational inequalities. The CPU calculation
suffices to reproduce the bounds independently of GPU access.

\subsection{Testing independent elliptic factors against the diagonal}\label{s:kahncheck}
The independence of the two rank-one groups in
Theorem~\mbox{16.8~\cite{companion2}} has a visible effect on invariant spaces.
For two nonisogenous non-CM elliptic curves compare their product
Hodge group, as given by Imai \cite[p.~367]{ImaiCat}, with the
diagonal subgroup obtained after identifying the two standard
representations. The smaller group serves as a test of what happens
if the two factors are identified. Both the standard representations
and the identification can be taken over an algebraically closed
field of characteristic zero. We are comparing algebraic group
actions, without making a choice of comparison between period rings.

Write $U_1,U_2$ for the two standard modules. For $n\ge1$ and
$0\le j\le2n$ form
\[
 T_j=U_1^{\otimes j}\otimes U_2^{\otimes(2n-j)}
                           \otimes(\det U_1)^{-n}.
\]
The last factor cancels the common scalar on the cover in
Theorem~\mbox{16.8~\cite{companion2}}, since $t^{2n}(t^2)^{-n}=1$.
Thus the invariant calculation for the full group reduces to that
for $\mathrm{SL}_2\times\mathrm{SL}_2$. On the diagonal the same
cancellation applies.

For $h\ge0$ let $m(a,h)$ be the multiplicity of $V_h$ in the $a$th
tensor power of the standard $\mathrm{SL}_2$-module. With binomials
taken as zero at lower indices outside $\{0,\ldots,a\}$, including
nonintegral indices, we have
\[
 m(a,h)=\binom{a}{(a-h)/2}-\binom{a}{(a-h)/2-1}.
\]
Indeed the two terms count weights $h$ and $h+2$. Each simple
containing the second weight contains the first with the same
multiplicity, and the only additional simple contributing to the
first is $V_h$. By \mbox{(3.1)~\cite{companion2}}, the pair $V_h\otimes V_l$ has
a one-dimensional diagonal fixed space precisely for $h=l$, and
zero diagonal fixed space otherwise. Under independent actions
both factors must be trivial. Hence for
\[
 B_{jh}=m(j,h)m(2n-j,h),\qquad
 C_n=m(2n,0)=\frac{1}{n+1}\binom{2n}{n},
\]
the product fixed space has dimension $B_{j0}$ and the diagonal
fixed space has dimension $\sum_{h=0}^n B_{jh}=C_n$. Indeed
$h\le\min(j,2n-j)\le n$ in a contributing pair, and on the
diagonal the standard modules are identified.

There is a way to recover the full row of multiplicities from
one exact two-site evaluation. Decompose each side of the cut
into individual simple copies for the diagonal group. In every
pair of equal highest weights choose a nonzero invariant vector.
Form their \emph{external} sum $Z_j$, with a fresh summand on
each side for each pair. This use of external sums is essential
when a simple copy occurs in more than one pair. In the notation
of Proposition~\mbox{3.3~\cite{companion2}}, each chosen line contributes the
price of $W_{12,h}$, since a nonzero constant rescaling is a local
isomorphism. With $b=C_n+1$, the price at $d=\log b$ gives an integer
after scaling,
\[
 b^n F_{\log b}(Z_j)
   =\sum_{h=0}^n B_{jh}\sum_{i=0}^h b^{n+h-2i}.
\]
All exponents are nonnegative and each coefficient is at most
$C_n<b$. Thus no carries occur. If $a_p$ denotes the digit of
$b^p$, extended by zero for $p>2n$, then
$a_{n+h}=\sum_{l\ge h,\ l\equiv h\bmod 2} B_{jl}$, with $l\le n$.
Subtracting $a_{n+h+2}$ recovers $B_{jh}$. In particular the
product fixed dimension is $a_n-a_{n+2}$. The construction uses
a decomposition adapted to the two factors and a specified test
state. It makes no assertion that a numerical spectrum without
the test state determines a group.

For $n=15$ the program \texttt{kahn\_gpu.py} enumerates all
$2^{30}=1\,073\,741\,824$ binary words. By \mbox{(3.1)~\cite{companion2}},
tensoring by $V_1$ takes height $h$ to $h+1$ or $h-1$, with
the second choice allowed only at $h\ge1$. Consequently $m(a,h)$
counts nonnegative walks of length $a$ from zero to $h$. A
nonnegative return walk of length $30$ at height $h$ after $j$
steps decomposes uniquely into such a walk of length $j$ and
the reversal of one of length $30-j$. The program therefore
counts $B_{jh}$ by recording each surviving walk's heights at all
$31$ cuts. Its $64$ launches have $65\,536$ blocks of $256$ threads
each. The six high bits select a launch and the remaining $24$
bits select a thread within it. Every counter receives at most
$2^{30}$ increments, so unsigned $32$-bit atomic addition is exact.

Independently, \texttt{kahn\_cpu.py} uses the weight difference
formula in arbitrary-precision integers. All $31\cdot16=496$
entries agree, including the $360$ zeros. All $31$ digit decodings
at $b=9\,694\,846$ recover their complete rows. The diagonal
dimension is $9\,694\,845$ throughout. At the cut $14\mid16$,
the product dimension is $613\,470$, a difference of $9\,081\,375$.
At $15\mid15$ the product dimension vanishes since each length is
odd. The records test the representation calculation after the
group has been identified. They provide no independent test of
the geometric identification of the group or of fullness.

\subsection{Exact coverage of a bounded two-prime search}\label{s:gpu6}

We now measure how often the certificate of
Corollary~\ref{c:globalix} can be obtained using only primes below
one hundred. Our objects here are ordered coefficient pairs for
$X^5+aX+b$. Different pairs may give isomorphic curves. The denominator
includes every residue pair, including singular reductions.

\begin{prop}[Coverage by congruence classes]\label{p:crtsix}
Let $\mathcal P$ consist of the odd primes at most $97$ and
$L=\prod_{p\in\mathcal P}p$. The proportion $\delta$ of pairs in
$(\Z/L\Z)^2$ certified by the two patterns at primes in $\mathcal P$
satisfies
\[
 0.99235113527<\delta<0.99235113528.
\]
This is also the limiting proportion in symmetric integral boxes for
this bounded search. Every integral lift of a certified pair satisfies
the conclusions of Corollary~\ref{c:globalix}.
\end{prop}

\begin{proof}
For each $p$ let $I_p$ count eligible irreducible reductions, taking
$I_5=0$. Let $A_p,B_p$ count squarefree reductions of degrees $(2,3)$
and $(2,1,1,1)$ respectively, and put $T_p=A_p+B_p$.
The following is the full table used for the computation.
\begin{center}
\begin{tabular}{rrrr@{\qquad}rrrr}
\hline
$p$ & $I_p$ & $A_p$ & $B_p$ & $p$ & $I_p$ & $A_p$ & $B_p$\\
\hline
3 & 2 & 0 & 1 & 43 & 336 & 336 & 105 \\
5 & 0 & 0 & 0 & 47 & 552 & 276 & 253 \\
7 & 12 & 6 & 3 & 53 & 624 & 416 & 260 \\
11 & 18 & 20 & 5 & 59 & 696 & 580 & 261 \\
13 & 24 & 36 & 0 & 61 & 768 & 600 & 300 \\
17 & 48 & 48 & 16 & 67 & 726 & 858 & 231 \\
19 & 90 & 36 & 45 & 71 & 1176 & 700 & 525 \\
23 & 132 & 66 & 55 & 73 & 1224 & 720 & 576 \\
29 & 168 & 140 & 56 & 79 & 1092 & 1170 & 351 \\
31 & 204 & 150 & 75 & 83 & 1230 & 1230 & 451 \\
37 & 288 & 216 & 108 & 89 & 1848 & 1056 & 880 \\
41 & 312 & 280 & 120 & 97 & 1920 & 1536 & 768 \\
\hline
\end{tabular}
\end{center}
For reproducibility, loop over $0\le a,b<p$, set $f=X^5+aX+b$,
discard $\deg\gcd(f,f')>0$, and compute
\[
 h_0=X,\qquad h_j=h_{j-1}^p\bmod f,\qquad
 n_j=\deg\gcd(f,h_j-X)\quad (j=1,2).
\]
The roots of $X^{p^j}-X$ are precisely $\mathbb F_{p^j}$ and are
simple. Thus $n_1$ is the number of linear factors and $n_2-n_1$
is twice the number of irreducible quadratic factors. In degree five,
$(n_1,n_2)=(0,0)$ forces irreducibility since any proper
factorization has a factor of degree at most two. The pairs $(0,2)$
and $(3,5)$ force exactly the other two types. These rules give the
table, suppressing the four irreducible residues at $5$.

A second computation gives all the root counts independently.
For a nonsquare $d$ modulo $p$, write
$x=u+vt$ with $t^2=d$ and $x^5=R+St$. For each $v\ne0$ there
is exactly one coefficient pair admitting this root, namely
$a=-S/v$, $b=-R-au$. For $v=0$ loop over $a$ and set
$b=-u^5-au$. Each rational root contributes to both counts and
each remaining root only to $n_2$. For the repeated-root flag
use $256a^5+3125b^4=0$ in $\mathbb F_p$. Indeed the resultant
of $f'$ and $f$ in characteristic zero is
$5^5\prod_{\beta^4=-a/5}(b+4a\beta/5)=3125b^4+256a^5$,
counting roots with multiplicities. This integral discriminant
identity specializes also at $5$. The script
\texttt{genus\_cpu.py} compares both methods for every local pair,
including the discarded ones. All $65\,792$ triples of flags and
root counts agree.
For $(a,b)=(-1,1)$ one obtains $(n_1,n_2)=(0,0)$ at $3$ and
$5$, and $(0,2)$ at $7$, with all three reductions squarefree.
Thus $3$ and $7$ certify Example~\ref{e:ixpilot}, whereas the
calculation at $5$ illustrates Example~\ref{e:exceptionix}.

The Chinese remainder theorem makes choices at different primes
independent under uniform counting. The two events at any one prime
are disjoint. Inclusion and exclusion therefore give the exact value
\[
 \delta=1-\prod_{p\in\mathcal P}\left(1-\frac{I_p}{p^2}\right)
          -\prod_{p\in\mathcal P}\left(1-\frac{T_p}{p^2}\right)
          +\prod_{p\in\mathcal P}\left(1-\frac{I_p+T_p}{p^2}\right).
\]
Substitution gives $\lfloor 10^{11}\delta\rfloor=99235113527$
with nonzero remainder. Each residue of one coordinate occurs
$(2B+1)/L+O(1)$ times in $[-B,B]$ for integral $B$. Multiplying
the two counts and summing over the fixed set of successful pairs
proves the limiting assertion. The two witnesses persist for every
lift because both are conditions on reductions.
\end{proof}

The record \texttt{genus\_cpu.json} gives the exact rational value
and local digests. The independent CUDA implementation
\texttt{genus\_gpu.py} assigns a thread to each $(a,b,u,v)$ for
$360\,663\,848$ trials and compares the resulting table digests
and totals with this record. The arithmetic of that kernel was also
executed serially as C++ by \texttt{genus\_serial.py}, matching all
24 digests. The CPU checks were followed by a CUDA replay on the device of
Section~\ref{s:cuda8}. Its output also matched all local records.
Failure of the bounded search
leaves open whether larger primes supply the certificate.

\subsection{Quadratic signs, device comparisons and mirror counts}\label{s:cuda8}
The sign calculation of Theorem~7.4~\cite{series12} admits an
exhaustive check in small dimensions. For $1\le n\le6$ the
program \texttt{forms8.py} orders all binary quadratic forms by
their linear bits and the lexicographically ordered upper triangular
bits of the polar matrix. For rank $2a$ it records the byte
$3a+\delta$, with $\delta=0,1,2$ for zero, positive and negative
Gauss sum respectively. The CPU splits off symplectic planes.
The device eliminates the binary polar matrix and sums
$(-1)^{q(x)}$ over every vector.

Here is an independent check on the histogram. For rank $2a$
choose a radical of codimension $2a$ and a nondegenerate
alternating form on the quotient. This gives
\[
 \genfrac{[}{]}{0pt}{}{n}{2a}_{2}\,
    |\mathrm{GL}_{2a}(\mathbb F_2)|/|\mathrm{Sp}_{2a}(\mathbb F_2)|
\]
possibilities, by transitivity on symplectic bases. The Gaussian
binomial counts the subspaces by dividing the number of ordered
independent tuples by the number of bases. Of the $2^n$ refinements
of each polar form, $2^n-2^{2a}$ are nonzero on the radical,
since two refinements differ by a linear form. Translation there
cancels the sum in pairs. The others descend, and on the quotient
squaring the sum and changing variables to $(x,x+y)$ kills all
terms with $y\ne0$ by character orthogonality. The two signed
values are therefore $\pm2^a$ before multiplication by the radical
size. Summing over the linear shifts of a fixed refinement kills
all vectors except zero, giving total $2^{2a}$. Thus the counts
are $(2^{2a}\pm2^a)/2$. The program checks all these counts.

The CUDA runs used a GeForce RTX 3050 6GB Laptop GPU, Python
3.14.4, CuPy 14.2.0 and runtime 12.9. All $2\,131\,018$ quadratic
forms agreed byte for byte, including $499\,968$ positive and
$388\,864$ negative full-rank cases at $n=6$. The genus-two
kernel ran $360\,663\,848$ trials and reproduced every prime
record from the CPU, and the Witt kernel matched all $196\,608$
pairs. The $2\,160$ additional graded tests ran on the CPU.
The separate CPU program \texttt{mirror8.py} checks the sixteen
smooth residues at $17$ by both counts in
Corollary~12.3~\cite{series12}. These are finite calculations.
The structural implications use the proofs above.

Run \path{python3 calculos/sp23.py} with assertions enabled
for the subset sums and the four-row table in
Lemma~\ref{sp23:lift}. Compare with \path{calculos/sp23.log}.
The script enumerates the signed box and checks the absence
of three pairwise bad entries.
It also verifies the lower-bound examples for $q=4,5,7,8,9$,
including all six generators in the case $q=7$.

For the degree-four check in Theorem~E~\cite{series2}, run
\path{python3 calculos/exterior23/degree4.py --cpu}. Without
the last flag the Windows CUDA 12 version enumerates all
$17\,178\,876$ four-element subsets of the orbit basis.
The $495$ stationary subsets, $528$ mixed ones and
$5\,725\,951$ free orbits agree with the independent counts
$\binom{12}{4}$, $12\cdot44$ and the remaining count divided
by three. The program checks signs and counts, independently
of the proof of algebraicity.

For Theorem~\ref{inn24:main}, \path{calculos/crossing24/inn24.py} compares the
local maps in physical order with a direct permutation of the
target tensors. It checks $16$ input words without signs and
$32$ with signs, including the diagonal label, and obtains
the prescribed $16$ output coefficients in either case.
It also checks the integer Gram matrices of the grouped sign
arrays for one through six copies. This tests signs, not the
geometric realization.

For Proposition~4.5~\cite{series6}, run
\path{calculos/crossing24/cyc24.py} with SymPy. In the first
mixed case it computes Smith factors $1,3$ for the transfer
and $1,1$ upon adjoining the mixed class. This calculation
concerns the lattice. See Theorem~E~\cite{series6} for a
geometric construction under additional assumptions.

The CUDA path of \path{calculos/crossing24/cuts.py}
enumerates the $10\,668\,000$ degree-four basis wedges in the
split model of Theorem~F~\cite{series2} for $n=32$.
It finds $496$ pairs of full blocks and $32\,768$ mixed
choices, in agreement with the independent formula
$\binom{32}{2}+32^3$. Run with \texttt{--cpu} for
the combinatorial counts.

\subsection{Pair products and return of auxiliary states}
In the folder \texttt{lattice25}, \texttt{ballot.py} enumerates
all binary words of every positive even length through $24$ on
CUDA. It tests every split between positive and zero heights
in Theorem~11.2~\cite{series2}. There are $544\,327\,452$
word and split pairs. The $168$ counts agree with the central
binomial coefficients. The option \texttt{--cpu} repeats the
direct count through length $14$. The separate program
\texttt{paircheck25.py} tests ranks of actual pair products
in small residue fields. For Theorem~\ref{price25:price},
\texttt{pricecheck25.py} checks small instances of the
binary construction. The scripts concern linear algebra only.
The assertions on cycle classes use the proofs above.

\section*{Provenance and review}
ChatGPT and Codex assisted with mathematical development, literature searches, computation, writing and editing. The arguments are offered for independent review. No formal verification, complete human certification or assertion of priority is implied.

\end{document}